\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,booktabs,array,longtable}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{enumitem,graphicx,xcolor}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Computing the Lusztig--Vogan Bijection II}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{algorithm}[theorem]{Algorithm}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Or}{\mathrm O}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\IC}{\mathrm{IC}}

\DeclareMathOperator{\dom}{dom}
\newcommand{\lvcell}[1]{\fbox{\makebox[1.25em][c]{\rule[-.15em]{0pt}{1em}\ensuremath{#1}}}\kern-\fboxrule}
\newcommand{\lvrow}[1]{\hbox{#1}\kern-\fboxrule}
\newcommand{\lvdiagram}[1]{\vcenter{\offinterlineskip\setlength{\fboxsep}{1pt}#1}}
\numberwithin{equation}{section}
\setlist{topsep=.35\baselineskip,itemsep=.15\baselineskip}
\AddToHook{cmd/section/before}{\clearpage}
\allowdisplaybreaks[1]
\title{Computing the Lusztig--Vogan Bijection II}
\dedicatory{Contributed by David B Rush}
\thanks{This article extends the contributor's doctoral work on the Lusztig--Vogan bijection.
The contributor posed the questions and directed the research.
\mbox{GPT-6.2 Astra} developed the proposed new algorithms and proofs and wrote the first draft.
\mbox{GPT-6.3 Astra} obtained further results and prepared the present version.}
\date{}

\begin{document}
\begin{abstract}
We compute the Lusztig--Vogan bijection $\gamma$ for every connected complex reductive algebraic group $G$.
For $\GL_n(\C)$, Rush, simplifying work of Achar, presented the first polynomial-time algorithm computing $\gamma$ in 2017.
We present a linear-time version of Rush's algorithm that extends, for each $G$ of classical type, to an algorithm that computes $\gamma$ in time linear in the rank of $G$.
For the five exceptional types, we compute $\gamma$ via Ostrik's graded canonical basis and triangular elimination.
\end{abstract}
\maketitle
\tableofcontents
\section*{Overview}

\phantomsection\label{not:lv-parameters}Lusztig and Vogan independently
conjectured a canonical bijection for every connected complex reductive
group \(G\). On one side are the dominant weights of \(G\). On the other
are pairs \((e,V)\), where \(e\) is a nilpotent element of its Lie
algebra and \(V\) is an irreducible algebraic representation of its
stabilizer \(G^e\). These pairs are taken up to \(G\)-conjugacy, with
\(V\) transported along with \(e\). Lusztig arrived at the conjecture
through cells in affine Weyl groups~\cite[\S10.8]{LusztigCellsIV}
and Vogan through associated varieties and equivariant \(K\)-theory
\cite{VoganAssociated,VoganMethod}. Bezrukavnikov constructed the
geometric bijection~\cite{Bez} and related it to cells
\cite{BezCells,BezFlags}. For the two formulations see
\cite[\S3.4.2]{AcharRicheICM}, and for the passage to reductive
groups see \cite[\S\S1.1 and~2.3]{AHR}.
To compute the Lusztig--Vogan bijection is to find the particular
dominant weight assigned to a given pair. In the reverse direction we
must recover both the orbit of \(e\) and the representation \(V\).

One can give the same pair in geometric terms. If \(\mathcal O=G\cdot e\),
the representation \(V\) gives a \(G\)-equivariant vector bundle
\(\mathcal E=G\times^{G^e}V\) on \(\mathcal O\). Conversely, taking the
fibre at \(e\) recovers \(V\) with its \(G^e\)-action
\cite[\S1.1]{AHR}. Write \(\Omega_G\)
for the resulting isomorphism classes of pairs \((\mathcal O,\mathcal E)\),
and \(X^+(G)\) for the dominant weights in the character lattice \(X^*(T)\)
of a maximal torus \(T\), for a fixed choice of positive roots. We write
the bijection in the direction we call \emph{forward},
\[
       \gamma_G:\Omega_G\longrightarrow X^+(G),\qquad
       (\mathcal O,\mathcal E)\longmapsto\lambda .
\]

What singles out \(\lambda\)? Consider the Grothendieck group of
\(G\)-equivariant coherent sheaves on the nilpotent cone \(\mathcal N_G\).
It has a basis indexed by dominant weights, the Andersen--Jantzen classes.
It also has a basis indexed by the pairs \((\mathcal O,\mathcal E)\).
The class for a pair comes from the perverse-coherent intermediate
extension of the bundle from its orbit to its closure, with the
appropriate cohomological shift. Expand this class in the weight-indexed
basis. There is a unique highest weight in the expansion for the
dominance order, and that weight is \(\gamma_G(\mathcal O,\mathcal E)\)
\cite{Bez}. For the classical types we compute this weight from a
labelled diagram in time linear in the rank. For the five exceptional
types we compute the relevant terms of the change of basis itself.

\subsection*{A calculation in the general linear group}
For \(G=\GL_N\), the Jordan blocks of \(e\) give a partition of \(N\).
Draw a row of boxes for each block. If \(m\) blocks have the same
length, changes of basis among them give a \(\GL_m\) factor in the
reductive quotient of \(G^e\). For each such factor the bundle specifies
an irreducible representation, whose highest weight is a weakly
decreasing list of \(m\) integers. Thus the bundle
puts one integer label on each row, whereas the weight we seek has one
coordinate for every \emph{box}.

In Rush's eight-box example~\cite[Example~2.7]{Rush}, the row lengths
are \(3,2,2,1\) and the bundle labels are \(15,8,8,4\), respectively.
The labels prescribe the \emph{sums} of the rows. The left-hand filling
below is what Rush's column algorithm computes. The middle diagram
shows how to read the weight from that filling.
\[
 \lvdiagram{
  \lvrow{\lvcell4\lvcell5\lvcell6}
  \lvrow{\lvcell4\lvcell4}
  \lvrow{\lvcell4\lvcell4}
  \lvrow{\lvcell4}}
 \quad\xrightarrow{\ \text{shift each column}\ }\quad
 \lvdiagram{
  \lvrow{\lvcell7\lvcell7\lvcell6}
  \lvrow{\lvcell5\lvcell4}
  \lvrow{\lvcell3\lvcell2}
  \lvrow{\lvcell1}}
 \quad\xrightarrow{\ \text{sort}\ }\quad (7,7,6,5,4,3,2,1).
\]
Down a column of height \(h\) the shifts are \(h-1,h-3,\ldots,1-h\),
the coordinates of \(2\rho\) for \(\GL_h\). Here this adds
\((3,1,-1,-3)\), \((2,0,-2)\), and \((0)\) to the three columns.
Sorting all eight entries now gives the dominant weight. The
difficulty is choosing the filling. The top row has average \(5\).
Putting \(5\) in each of its three boxes and \(4\) everywhere else
also gives the required row sums, yet the same shifts produce a weight
whose largest coordinate is \(8\).

Achar gave algorithms for \(\GL_N\) in both
directions~\cite{AcharThesis,Achar,AcharCorr}. His forward algorithm
uses local moves to bring a filling with the prescribed row sums to a
canonical form, the \emph{distinguished diagram}. In our example this
differs from Rush's filling only in the top row, which is \((4,4,7)\).
Both fillings yield the same weight after shifting and sorting.

Even a single row can require a long search. Achar suggests putting
the entire row sum in the first box~\cite[p.~51]{AcharThesis} and
does so in his released code~\cite{AcharGAP}. Take a row of \(N\) boxes
labelled \(N2^N\). In a single distinguished row the entries differ by
at most one, so every box must end with \(2^N\). Each move removes at
most one unit from the first box. This forces at least \((N-1)2^N\)
moves, exponential in \(N\), for a label of just
\(N+\lfloor\log_2 N\rfloor+1\) binary digits.\footnote{Achar's theorem permits
other initial fillings. In Appendix~\ref{app:fast-a-costs} we obtain a
polynomial-time modification of his algorithm by balancing the initial
rows and grouping transfers. Recomputing ranks after each exchange as
in Achar's code costs \(\Omega(N^4)\) comparisons in the worst case
(Example~\ref{ex:balanced-quartic}). On the same inputs even our fastest
version of Achar's algorithm makes \(\Omega(N^2)\) adjacent row exchanges.
By comparison, a literal implementation of Rush's 2017 algorithm takes
\(O(N^3)\) arithmetic operations, the ranking-free version of
Section~\ref{sec:a-columns} takes \(O(N\log N)\), and batched row
insertion (Section~\ref{sec:fast-a}) takes \(\Theta(N)\).}

Rush's 2017 algorithm~\cite[\S2.2]{Rush} constructs the filling one
column at a time. It ranks the rows, fills the first column in that
order, and subtracts each entry from its row sum. It then deletes the
column and repeats the procedure on the remaining diagram. In our
eight-box example the first column consists of four \(4\)'s, leaving
rows of lengths \(2,1,1\) with sums \(11,4,4\). The number of recursive
steps is simply the number of columns, regardless of the magnitudes of
the row sums. Even if the rows are ranked from scratch at each step,
the entire algorithm takes only \(O(N^3)\) arithmetic operations, and
the intermediate integers have polynomial bit length.
This gave the first polynomial-time forward
algorithm for \(\GL_N\).

\subsection*{Computing the weight by row insertion}
In Section~\ref{sec:a-columns} we reproduce Rush's columns without
ranking the rows. We fill shorter rows first. Once a row's length
and sum are fixed, only shorter rows affect its entries. Adding a
longer row therefore changes the column shifts but leaves the old
entries intact.

Our main algorithm, batched row insertion, is a linear-time reformulation
of Rush's column algorithm. We insert rows from shortest to longest,
updating the dominant weight directly without constructing the columns.
For the eight boxes the calculation is
\[
        (4)\ \xrightarrow{\ \text{two rows of sum }8\ }\ (6,5,4,3,2)
        \ \xrightarrow{\ \text{one row of sum }15\ }\ (7,7,6,5,4,3,2,1).
\]
Here the initial \(4\) comes from the one-box row. To understand the
last arrow, consider inserting a row of length \(d\) with sum \(u\).
Choose the largest integer \(t\) satisfying
\[
 dt+\#\{\text{old entries greater than }t\}
      -\#\{\text{old entries less than }t\}\ \leq\ u .
\]
Move the old entries at most \(t\) down by one and the others up by one.
Insert \(d\) entries equal to \(t\) or \(t+1\), using the unique
multiplicities for which the total increases by \(u\). Here \(d=3\)
and \(u=15\). The left side is \(14\) at \(t=6\) and \(16\) at \(t=7\),
so the cut is at \(6\). All five old entries decrease by one. The three
new ones must therefore sum to \(20\), which gives \(6,7,7\).
Appendix~\ref{app:jm} relates this insertion rule to the multiple
partitions of Jacob and Mathieu~\cite{JacobMathieu}.

We gain speed by inserting all rows of a common length together.
Their labels specify cuts by rank in a common ordered set of insertion
positions. Inserting one row moves these positions but preserves their
ranks, so we can locate all cuts in advance. Recording multiplicities
lets us shift equal entries together.
Section~\ref{sec:fast-a} shows that the total work over all batches is
\(\Theta(N)\) on input ordered by row length and, within each length,
by label. We count integer arithmetic, comparisons, and indexed
accesses at unit cost. The output alone has \(N\) coordinates.
In the other direction Achar's inverse extracts successive columns from
a dominant weight and recovers the row labels, also in \(\Theta(N)\)
time. Section~\ref{sec:fast-a} illustrates both directions on the
eleven-box example from Achar's and Rush's theses~\cite{AcharThesis,RushThesis}.

Why is the answer \(\gamma_{\GL_N}\)? Undoing insertions shows that
every dominant weight occurs. Geometry shows that the true weight
of each pair is at most its computed weight in dominance order.
For any dominant \(\lambda\), the set \(I\) of dominant weights at
most \(\lambda\) is finite. Every input with computed weight in \(I\)
has true weight in \(I\). There are at least \(|I|\) such inputs by
surjectivity and exactly \(|I|\) with true weight in \(I\) by
bijectivity. The two preimages coincide for every \(\lambda\),
forcing equality of the weights
(Section~\ref{sec:a-proof}).
Appendix~\ref{app:alternation} returns to the diagrams and explains
why alternating ceilings and floors recovers Achar's distinguished
filling column by column.

\subsection*{The other classical groups}
Rush raised the possibility of extending his algorithm to the other
classical groups~\cite[p.~3, n.~2]{Rush}. We show that batched row
insertion extends to every nilpotent orbit and every irreducible
equivariant vector bundle in types \(B\), \(C\), and \(D\).

For \(\Sp_{2n}\) the reduction to \(\GL_{2n}\) is easiest to see from the
weight side. Complete a dominant symplectic weight by reflection,
\[
   (w_1,\ldots,w_n)\longmapsto(w_1,\ldots,w_n,-w_n,\ldots,-w_1).
\]
Apply Achar's inverse to this list. Theorem~\ref{c:main} gives a rule
on the resulting rows and their labels that recovers the symplectic
orbit and its bundle. Conversely, starting from a symplectic pair,
we reverse this rule to obtain a labelled general linear diagram,
apply batched row insertion, and keep the first \(n\) coordinates.

The rule has to account for disconnected stabilizers. On the smallest
nonzero orbit of \(\Sp_8\), for example, the Jordan shape is
\((2,1,1,1,1,1,1)\) and the reductive quotient of the stabilizer is
\(\Sp_6\times\{1,-1\}\). Take the trivial representation of \(\Sp_6\)
and let the remaining factor act by either of its characters. The
trivial character gives eight general linear rows of length one, all
labelled zero, and hence the symplectic weight \((7,5,3,1)\). The
sign character gives a row of length two labelled zero and six
one-box rows labelled \(1,1,1,-1,-1,-1\). Its weight is
\((7,5,3,0)\). Even when the orbit and the representation of the
identity component are fixed, changing the action on the fibre can
therefore change the shape of the general linear input
(Figure~\ref{fig:c-min-eight}).

For the special orthogonal groups there are two cases. In odd
dimension, and in even dimension when the last weight coordinate is
zero, one obtains the orthogonal orbit by removing a column from a
symplectic diagram. In even dimension with nonzero last coordinate,
one instead applies the general linear inverse to the absolute values
of the weight coordinates and repeats each resulting row twice.
The sign of the last coordinate distinguishes two bundles on one orbit
or two orbits of the same Jordan shape (Section~\ref{sec:orthogonal}).
Passing to a spin group also admits bundles on whose fibres the
nonidentity element of the kernel of \(\Spin\to\SO\) acts by \(-1\).
The corresponding weights have half-integral coordinates, to which
we extend the diagram calculation.
Theorem~\ref{thm:spin-identity} proves it in every rank.

With \(h\) Jordan blocks the number of distinct weight coordinates
lies between \(h\) and \(2h\) in type A and is \(\Theta(h)\) in all
classical types. Listing each
value with its multiplicity reduces the cost in both directions to
\(O(h\log(h+1))\) operations, and \(O(h)\) for a rectangle
(Corollary~\ref{cor:forms-multiplicities}).

\newpage
\subsection*{The exceptional types}
For \(G_2,F_4,E_6,E_7,E_8\) we compute the change of basis in the
equivariant \(K\)-group. Given a dominant weight, we compute its
element of Ostrik's graded canonical basis~\cite{Ostrik}. By
Bezrukavnikov's results this is, up to sign and grading shift, the
class of the simple perverse-coherent sheaf for the pair we seek
\cite{BezTilting}. Its Hilbert series gives the dimension of the dense
orbit in its support. Pushing the class into the Lie algebra gives
a Laurent polynomial with character coefficients, the numerator
of the equivariant Hilbert series. For each orbit of that dimension,
evaluate this numerator along the cocharacter of an \(\mathfrak{sl}_2\)-triple
for the orbit. Only the desired orbit gives a nonzero answer.
Let \(a\) be the lowest degree in that answer. Multiply the
cocharacter by an element of the reductive part of the stabilizer
and evaluate again. The coefficient in degree \(a\) gives the trace
of that element on the fibre, up to a common sign fixed at the
identity (Theorem~\ref{thm:universal-lv}).

In the forward direction we follow Vogan's proposal to eliminate terms
coming from smaller orbits~\cite[slide~19]{VoganLV}. Start with a class
on the orbit closure that restricts to the given bundle, using Achar's
construction as described by Adams and Vogan~\cite{AdamsVogan}.
Expand this class in the
ordinary specializations of the canonical basis elements. Exactly one
term restricts nontrivially to the given orbit. All others are supported
on its boundary, which has smaller dimension. To recognize the
desired term, put \(k=\tfrac12\operatorname{codim}_{\mathcal N_G}\mathcal O\).
In the Andersen--Jantzen expansion of each candidate, multiply the
coefficient of \(A_\mu\) by \(\|\mu\|^{2k}\) and add. The sum vanishes
on every boundary term and is nonzero on the term we seek
(Theorem~\ref{thm:char-moment}). Thus triangular elimination
can stop as soon as that term appears.

For example, the reductive stabilizer on the subregular orbit of
\(G_2\) is \(S_3\). Its trivial and sign representations both give
line bundles. Their traces on a transposition are \(1\) and \(-1\),
so the character calculation distinguishes them even though their
ranks agree. Their weights are \(\omega_1\) and \(2\omega_1\),
respectively, with \(\omega_1\) the highest weight of the
seven-dimensional representation. Section~\ref{sec:exceptional} gives
the full table for \(G_2\), compares it with the calculations of Ostrik
and Zhang~\cite{Ostrik,ZhangG2}, and gives closed formulas on the
minimal nonzero orbit in each of the five types.

\subsection*{From simple groups to connected reductive groups}
The isogeny type of the group matters even when its Lie algebra is
fixed. For example, \(\SL_N\) and \(\mathrm{PGL}_N\) have the same
nilpotent orbits. On the regular orbit, whose elements have one
Jordan block, the reductive quotient of the stabilizer in \(\SL_N\)
is its centre \(\mu_N\). Its \(N\) characters give \(N\) equivariant
line bundles. Only the trivial character gives a line bundle for
\(\mathrm{PGL}_N\), because descent requires \(\mu_N\) to act
trivially on the fibre. On the weight side the same condition selects
the weights in the character lattice of \(\mathrm{PGL}_N\).

In general, write \(G\) as a quotient of a torus times simply
connected simple groups by a finite central subgroup. Compute the
bijection on each factor. On the torus a character specifies both
the fibre at the origin and its weight. The product of the central
characters must be trivial on the kernel of the quotient. Since the
bijection preserves this product, the fibres descend exactly when
the weights do (Section~\ref{sec:forms}).

\begin{theorem}[Computation for connected reductive groups]\label{thm:main-global}
For every connected complex reductive group \(G\), the algorithms
of this paper compute \(\gamma_G\) and \(\gamma_G^{-1}\). If all
simple factors are classical, both directions take
\(O(\operatorname{rank}G)\) arithmetic operations on admissible ordered
inputs in factor coordinates, with no rank-dependent preprocessing.
The fibre is specified by highest weights and the discrete data of
the stabilizer representation.
\end{theorem}

\section{Introduction}\label{sec:introduction}

Let \(G\) be a connected complex reductive group. Given a nilpotent
orbit \(\mathcal O\) and an irreducible \(G\)-equivariant bundle
\(\mathcal E\) on it, Bezrukavnikov's triangularity theorem
\cite[Corollary~4]{Bez}, in the reductive setting of \cite[\S2.3]{AHR},
characterizes \(\gamma_G(\mathcal O,\mathcal E)\) as the index of a
leading term in equivariant \(K\)-theory. Fix a maximal torus and
positive roots, and write \(X^+(G)\) for the dominant weights.

Write \(\mathcal B\) for the flag variety, and let
\(\pi:T^*\mathcal B\to\mathcal N_G\) be the Springer resolution of
the nilpotent cone. A weight \(\xi\) gives a line bundle
\(\mathcal L_\xi\) on \(\mathcal B\), with the convention that for
dominant \(\xi\) its global sections have highest weight \(\xi\).
Writing \(q:T^*\mathcal B\to\mathcal B\) for the projection,
let \(A_\xi=[R\pi_*q^*\mathcal L_\xi]\) be the resulting
Andersen--Jantzen class in the Grothendieck group of \(G\)-equivariant
coherent sheaves on \(\mathcal N_G\). The classes \(A_\xi\) for
\(\xi\in X^+(G)\) form a basis. In this basis, the class of the simple
perverse-coherent intermediate extension of \(\mathcal E\) from
\(\mathcal O\) has the form
\begin{equation}\label{eq:intro-lv}
 [\IC(\mathcal O,\mathcal E)]
       =\pm A_\lambda+\sum_{\xi<\lambda}c_{\xi,\lambda}A_\xi,
 \qquad \lambda=\gamma_G(\mathcal O,\mathcal E).
\end{equation}
Here \(\lambda-\xi\) is a nonempty sum of simple roots. The sum in
\eqref{eq:intro-lv} is finite, and the sign accounts for the
cohomological shift. For \(\GL_N\) a restriction of representations
will identify the leading weight. In all types a graded refinement of
the same class will recover the orbit and fibre from the weight.

\subsection{A minimum in type A}
Take \(G=\GL_N\) and a nilpotent matrix \(e\) of Jordan shape
\(\alpha\). The number \(m_d\) of rows of length \(d\) is the dimension
of the multiplicity space for blocks of that length. The column
heights \(h_j\) are the dimensions of \(\ker e^j/\ker e^{j-1}\).
These two families of spaces give the groups
\[
 H_\alpha=\prod_{d:\,m_d>0}\GL_{m_d},
 \qquad L_\alpha=\prod_{j:\,h_j>0}\GL_{h_j}.
\]
A Jordan basis realizes \(H_\alpha\) as a reductive part of \(G^e\).
Each block of length \(d\) contributes once to each of the first
\(d\) kernel quotients. Thus the \(\GL_{m_d}\) factor acts on its
multiplicity space in each of the first \(d\) columns, giving an
embedding \(H_\alpha\hookrightarrow L_\alpha\).

Let \(V_\nu\) be the fibre, of highest weight \(\nu\) for \(H_\alpha\).
A dominant weight \(\mu\) of \(L_\alpha\) is \emph{admissible} for
\((\alpha,\nu)\) if the irreducible module \(V_\mu\) contains \(V_\nu\)
on restriction to \(H_\alpha\). Each lift gives a candidate
\(\operatorname{dom}(\mu+2\rho_\alpha)\) for the leading weight, where
\(2\rho_\alpha\) is the sum of the positive roots of \(L_\alpha\).
In each column of height \(h\), add \((h-1,h-3,\ldots,1-h)\) to
its highest weight, then sort all \(N\) entries in decreasing order.

For the complexity bounds, rows appear in decreasing order of length,
with weakly decreasing labels at each length. Dominant weights come
in ordered coordinates. Integer arithmetic, comparisons, and indexed
accesses have unit cost.

\begin{theorem}[Type A]\label{thm:intro-general-linear}
For every labelled partition \((\alpha,\nu)\) of \(N\),
\[
 \gamma_{\GL_N}(\alpha,\nu)
     =\min_{\mu\text{ admissible for }(\alpha,\nu)}
        \operatorname{dom}(\mu+2\rho_\alpha)
\]
in dominance order. The column recursion of
Section~\ref{sec:a-columns} constructs an admissible \(\mu\) attaining
this minimum in \(O(N\log(N+1))\) arithmetic operations. Batched row
insertion computes the least weight itself in \(\Theta(N)\) operations,
and Achar's inverse recovers \((\alpha,\nu)\) from that weight in
\(\Theta(N)\) operations.
\end{theorem}

Achar formulated the norm minimum over admissible \(\mu\)
\cite[Claim~2.3.1]{AcharThesis}, also stated in
\cite[Proposition~2.1]{AS}. His published criterion minimizes over
weight diagrams~\cite[Corollary~8.9]{Achar}. Rush justified the
passage to the full branching condition and constructed a minimizing
\(\mu\) by ranking the rows in each column
\cite[\S2.2, Corollary~3.13 and Theorem~4.17]{Rush}.
Here we prove the stronger minimum in dominance order.
In our recursion the entry of a row depends only on
its length and sum and on entries already assigned to shorter rows.
The direct proof in Section~\ref{sec:a-proof} uses the branching
condition above to bound the geometric weight from above and the
reversibility of row insertion to force equality. When only the
dominant weight is required, insertions of a common row length can be
performed together (Section~\ref{sec:fast-a}).

The two orbits of \(\GL_2\) illustrate both directions of the theorem,
as in Rush~\cite[\S1.4]{Rush}. At the zero orbit, \(H_\alpha=L_\alpha
=\GL_2\), so a fibre of highest weight \((a,b)\) has just one
admissible lift. At the regular orbit, \(H_\alpha=\GL_1\) embeds
diagonally in \(L_\alpha=\GL_1\times\GL_1\). A character \(z\mapsto
z^k\) therefore admits every lift \((u,v)\) with \(u+v=k\).
The column shift is \((1,-1)\) in the first case and zero in the
second. The two answers are
\[
 \gamma_{\GL_2}(0,V_{a,b})=(a+1,b-1),\qquad
 \gamma_{\GL_2}(\mathcal O_{\mathrm{reg}},z^k)
       =(\lceil k/2\rceil,\lfloor k/2\rfloor).
\]
For a dominant weight \((x,y)\), a gap \(x-y\le1\) thus gives the
regular orbit and its character \(z^{x+y}\). A gap \(x-y\ge2\) gives
the zero orbit and its fibre \(V_{x-1,y+1}\). There is a version of
this test for arbitrary \(N\). If \(m(q)\) is the multiplicity of \(q\)
in the dominant weight \(\lambda\), then the largest Jordan block in
the orbit of \(\gamma_{\GL_N}^{-1}(\lambda)\) has length
\(\max_{q\in\Z}(m(q)+m(q+1))\). Indeed, inserting a last row of
length \(d\) places \(d\) entries on two consecutive levels, and no
two consecutive levels contain more than \(d\) entries
(Proposition~\ref{prop:a-insert} and Corollary~\ref{cor:a-surj}).

\subsection{Symplectic, orthogonal, and spin groups}
Write a dominant weight of \(\Sp_{2n}\) in the usual orthonormal basis
as \(w=(w_1,\ldots,w_n)\), with \(w_1\ge\cdots\ge w_n\ge0\).
Completing this list by its reversed negative gives a general linear
weight
\[
 \iota(w)=(w_1,\ldots,w_n,-w_n,\ldots,-w_1).
\]
The image of \(\iota\) consists of the self-dual dominant general linear weights.
On the orbit side the self-dual pairs for \(\GL_{2n}\) are precisely
those for which the list of fibre labels at each row length equals its
reversed negative. Write \(\Omega_A^{\rm sd}\) for these pairs and
\(\Omega_G\) for all orbit--bundle pairs of \(G\).

\begin{theorem}[Symplectic group]\label{thm:intro-symplectic}
There is an explicit bijection \(\mathcal F:\Omega_A^{\rm sd}
\longrightarrow\Omega_{\Sp_{2n}}\), obtained by transforming the
row lengths and their labels, for which the following square commutes.
\[
\begin{array}{ccc}
 \Omega_A^{\rm sd}&\xrightarrow{\quad\gamma_{\GL_{2n}}\quad}
      &\iota(X^+(\Sp_{2n}))\\
 \big\downarrow{\scriptstyle\mathcal F}&&
      \big\downarrow{\scriptstyle\iota^{-1}}\\
 \Omega_{\Sp_{2n}}&\xrightarrow{\quad\gamma_{\Sp_{2n}}\quad}
      &X^+(\Sp_{2n})
\end{array}
\]
In either direction one general linear calculation on \(2n\) boxes
suffices, including the recovery of the representation of the full
symplectic stabilizer.
\end{theorem}

For instance, take the orbit of shape \((2,2)\) in \(\Sp_4\).
Its reductive stabilizer is \(\mathrm O_2\). For a positive integer \(a\), let \(D_a\)
be its two-dimensional irreducible representation whose restriction to
\(\SO_2\) has weights \(a,-a\). Under \(\mathcal F^{-1}\) the pair
\(((2,2),D_a)\) gives two general linear rows of length two and sums
\(a,-a\). The symplectic weight is
\[
        (1+\lceil a/2\rceil,\ 1+\lfloor a/2\rfloor).
\]
For \(a=3\) the general linear weight is \((3,2,-2,-3)\), so taking
the first two coordinates gives \((3,2)\). This family recovers part
of Achar's rank-two table~\cite[Appendix~B]{AcharThesis}.

The trivial and determinant characters of \(\mathrm O_2\) give
\((1,1)\) and \((2,0)\), respectively. Thus \(\mathcal F\) must
retain the component group action.

Achar had already reduced certain symplectic rectangles of even
multiplicity to type A with a modified shift, conditional on his
minimization criterion~\cite[\S6.3, Theorem~6.3.8]{AcharThesis}.
Rush proposed two rules for even nilpotent orbits in type
\(C\)~\cite[\S7.3]{RushThesis}. When all parts are odd, we prove
his rule for every irreducible equivariant bundle and reduce the
calculation for \(\Sp_{2n}\) to one for \(\GL_n\)
(Theorem~\ref{thm:odd-rush}).
When all parts are even, his rule holds for rectangles
(Corollary~\ref{cor:branching-rectangle}) but fails in general
(Example~\ref{ex:thesis-unspooling}).
For local systems on special classical orbits, Wong computed a related maximum in the
character of global sections~\cite[\S1.2, Theorem~B]{WongClassical}.
We use the intermediate extension in \eqref{eq:intro-lv} throughout.

Theorem~\ref{c:main} identifies \(\mathcal F\) on all orbits.
Reversibility of the row operations leaves a geometric question.
Restriction to a Levi subalgebra gives a Levi orbit in the closure
of the unknown orbit. Parabolic induction bounds the unknown orbit
from above. Even when these bounds agree, one must identify the
bundle. If the embedded Levi orbit meets the unknown orbit itself,
the two weight blocks are strictly separated. The part of greatest
degree for the central cocharacter of the Levi then relates the
highest weights of the two fibres
(Proposition~\ref{geo:face}).

The orthogonal calculation depends on the last weight coordinate.
For \(\SO_{2n}\) we use the convention
\(w_1\ge\cdots\ge w_{n-1}\ge|w_n|\). In odd dimension, and in even
dimension with \(w_n=0\), the algorithm recovers the orbit by deleting
a column of a symplectic diagram. If \(w_n\ne0\) in even dimension,
apply the general linear inverse to \((w_1,\ldots,w_{n-1},|w_n|)\)
and take two copies of each row of the resulting partition. The sign of \(w_n\)
distinguishes the two possible bundles or, when all parts are even,
the two possible orbits. Algorithm~\ref{orth:algorithm} transforms
the fibre labels in each case. Our compact labels record highest
weights on the identity component of the reductive stabilizer and the
discrete data specifying the representation of the full stabilizer.

\begin{theorem}[Orthogonal and spin groups]\label{thm:intro-orthogonal}
For \(G=\SO_{2n+1},\SO_{2n},\Spin_{2n+1}\), or \(\Spin_{2n}\),
both directions of \(\gamma_G\) use \(O(n)\) arithmetic operations
and \(O(n)\) working words on ordered compact labels. This includes
every irreducible stabilizer representation on which the covering
involution of a spin group acts by \(-1\). No preprocessing depending
on the rank is required.
\end{theorem}

In the genuine spin case the weight coordinates are half-integral.
Put \(u_i=|w_i|\). The type A inverse in the diagram now takes the
integral weight
\[
 (u_1,\ldots,u_n,-u_n,\ldots,-u_1)-\tfrac12(1,\ldots,1).
\]
Add \(d/2\) to each resulting label on a row of length \(d\) before
recovering the orthogonal multiplicity spaces. In even
dimension one also retains the central character of the original
weight. Theorem~\ref{thm:spin-identity} proves that this diagram
computes the ordinary bijection in every rank. The choice of input
and output matters even at the origin. The spin representation in
type \(B_n\) is specified by one highest weight, while its full
torus character contains \(2^n\) distinct weights.

\subsection{The graded calculation and the exceptional types}
Grade \eqref{eq:intro-lv} by the action \(x\mapsto v^{-2}x\) on
\(\mathfrak g\). For a dominant \(\lambda\), Ostrik's canonical
class~\cite{Ostrik} gives the graded simple class up to sign and shift
by Bezrukavnikov's results~\cite{BezTilting}
(Section~\ref{sec:universal}). Push it from \(\mathcal N_G\) into
\(\mathfrak g\). Equivariant \(K\)-theory identifies the result with a
virtual graded character \(P_\lambda(v,g)\). Its values determine
both the orbit and the fibre.

\newpage
\begin{theorem}[Recovery from a graded character]\label{thm:intro-character}
Let \(G\) be simply connected and simple. If
\(\gamma_G^{-1}(\lambda)=(\mathcal O,\mathcal E)\), then
\[
          \operatorname{codim}_{\mathfrak g}\mathcal O
               =\operatorname{ord}_{v=1}P_\lambda(v,1).
\]
For each orbit of this codimension take the cocharacter \(h\) of an
\(\mathfrak{sl}_2\)-triple on it. Exactly one has
\(P_\lambda(v,h(v))\ne0\), namely the one for \(\mathcal O\).
Write \(e\in\mathcal O\) for the raising element and \(H\) for
the centralizer in \(G\) of the entire triple. Let \(a\) be the lowest degree
of \(P_\lambda(v,h(v))\) and \(\epsilon\) the sign of the coefficient
in that degree. The character of the fibre at \(e\) is given on \(H\) by
\[
        \operatorname{tr}(z\mid\mathcal E_e)
            =\epsilon\,[v^a]P_\lambda(v,z h(v)),\qquad z\in H .
\]
\end{theorem}

The exponent \(a\) is chosen at the identity and then held fixed.
The coefficient can therefore detect zero traces as well as
nonzero ones on other components of \(H\). Since \(H\) is a reductive
part of \(G^e\), these values specify the whole irreducible fibre.

For the forward map we already know the orbit. It suffices to
recognize its dimension during triangular elimination. We can do this
using only the ordinary Andersen--Jantzen coefficients. Fix a positive
Weyl-invariant quadratic form. For \(j\ge0\) put
\[
 M_j\Bigl(\sum_\mu b_\mu A_\mu\Bigr)
       =\sum_\mu b_\mu\|\mu\|^{2j},\qquad \|\mu\|^0=1
       \text{ even for }\mu=0.
\]

\begin{theorem}[The first nonzero moment]\label{thm:intro-moment}
For \(G\) simply connected and simple, let \(C_\lambda\) be the ordinary simple class in \eqref{eq:intro-lv}
and \(2k=\operatorname{codim}_{\mathcal N_G}\mathcal O\).
For a constant \(c_{\mathcal O}>0\) depending only on the orbit
and the quadratic form,
\[
 M_j(C_\lambda)=0\quad(0\le j<k),\qquad
 |M_k(C_\lambda)|=c_{\mathcal O}\operatorname{rank}\mathcal E.
\]
\end{theorem}

The two dimension formulas use different ambient spaces. The
order of vanishing measured in \(\mathfrak g\) is
\(2k+\operatorname{rank}G\). The moment formula also determines
the support dimension of any nonzero equivariant coherent sheaf
from its ordinary class (Corollary~\ref{cor:char-multiplicity}).

To implement Vogan's elimination~\cite[slide~19]{VoganLV}, we use
Achar's construction as described by Adams and
Vogan~\cite[Corollaries~8.2 and~8.4]{AdamsVogan}.
Lift the fibre character to a virtual
character of the Levi \(Z_G(h)\). The resulting class on
\(\overline{\mathcal O}\) restricts to \(\mathcal E\).
In its expansion in simple classes, only the class for this bundle
can contribute on \(\mathcal O\), since the other irreducible bundles
there have linearly independent characters. All remaining terms
have smaller support dimension. At each step of triangular elimination
we test the column we are about to subtract. The first column with
nonzero \(k\)-th moment has index \(\gamma_G(\mathcal O,\mathcal E)\).
Theorem~\ref{thm:universal-lv} makes both calculations effective.

For example, on the subregular orbit of \(G_2\) we have \(k=1\).
Normalize the squared lengths of the short and long roots to \(2\)
and \(6\). The ordinary columns of indices
\(\omega_1,\omega_2,2\omega_1\) are, up to sign,
\[
 A_0-A_{\omega_1},\qquad A_{\omega_1}-A_{\omega_2},\qquad
 A_{\omega_2}-A_{2\omega_1}.
\]
Their absolute first moments are \(2,4,2\). Thus the middle column
is the one with fibre of rank two. To distinguish the two lines
we can use the trace of a transposition, as in the Overview.

\newpage
\subsection{A formula on the minimal orbit}
There is a single calculation for the minimal nonzero orbit in
every simple type. Let \(G\) be simply connected and simple,
\(\theta\) its highest root, and \(\rho\) the half-sum of positive
roots. The triple centralizer of a highest-root vector is the
kernel of the character \(\theta\) of \(L=Z_G(\theta^\vee)\).
Thus the fibre has a highest weight \(\mu\) for \(L\), well defined
modulo \(\mathbb Z\theta\). Put
\[
       p=\langle\mu+\rho,\theta^\vee\rangle,\qquad
       X=\operatorname{dom}\bigl(\mu+\rho-\tfrac p2\theta\bigr).
\]
In other words, project \(\mu+\rho\) onto \(\theta^\perp\) and move
the projection to the dominant chamber. Changing the lift of the fibre
leaves both \(X\) and the parity of \(p\) unchanged.
By Theorem~\ref{thm:exc-minimal} and Corollary~\ref{cor:minimal-all},
\[
 \gamma_G(\mathcal O_{\min},\mu)=
 \begin{cases}
 X+\rho,&p\text{ even},\\
 X+\rho-\alpha_i/2,&p\text{ odd},
 \end{cases}
\]
where in the odd case \(\alpha_i\) is the unique simple root whose
coroot pairs to zero with \(X\). In each fixed exceptional type the
formula and its inverse take a bounded number of arithmetic operations
independently of the fibre labels.

For the trivial bundle in \(G_2\), take \(\omega_1\) to be the highest
weight of the seven-dimensional representation. Then \(\theta=\omega_2\),
\(p=3\), and \(X=\omega_1/2\) lies on the \(\alpha_2\)-wall.
As \(\alpha_2=-3\omega_1+2\omega_2\), the odd case gives
\(\gamma_G(\mathcal O_{\min},\mathbf1)=3\omega_1\).
Section~\ref{sec:exceptional} derives the full table for \(G_2\)
and compares it with Achar, Ostrik, and Zhang~\cite{AcharThesis,Ostrik,ZhangG2}.

\subsection{Dependence on the group}
The simple-factor calculations determine the answer even when a
finite central quotient links several factors. Choose a central
isogeny
\[
   p:T_0\times\prod_i G_i\longrightarrow G
\]
with \(T_0\) a torus and \(G_i\) simply connected simple groups. The
differential identifies nilpotent orbits upstairs and downstairs.
An irreducible fibre on a product orbit is the exterior tensor product
of a torus character \(\eta\) and a fibre \(V_i\) on each factor orbit
\(\mathcal O_i\). Write \(\chi_i\) for the character by which the
centre of \(G_i\) acts on \(V_i\).

\begin{theorem}[Central descent]\label{thm:intro-descent}
The tuple \((\eta;(\mathcal O_i,V_i)_i)\) defines an orbit and an
irreducible equivariant bundle for \(G\) precisely when
\[
      \eta(k_0)\prod_i\chi_i(k_i)=1\qquad
         \text{for every }(k_0,(k_i)_i)\in\ker p.
\]
For such a tuple the corresponding weight is the unique
\(\lambda\in X^+(G)\) satisfying
\[
          p^*\lambda=(\eta,(\gamma_{G_i}(\mathcal O_i,V_i))_i).
\]
If all simple factors are classical, both directions take
\(O(\operatorname{rank}G)\) arithmetic operations on admissible
ordered compact input in factor coordinates.
\end{theorem}

For \(\SO_4=(\SL_2\times\SL_2)/\langle(-I,-I)\rangle\), a dominant
weight \((m_1,m_2)\) descends precisely when \(m_1+m_2\) is even.
On the regular orbit, take the nontrivial character of each
\(\SL_2\) stabilizer. Each sends \(-I\) to \(-1\), so their product
defines a line bundle downstairs with pullback weight \((1,1)\).
Section~\ref{sec:forms} proves descent by comparing central characters
in the two bases of \eqref{eq:intro-lv}.

We begin with \(\GL_N\). A shortest row of length \(d\) and sum
\(u\) receives \(\lceil u/d\rceil\) in the first column. How do the
shorter rows change this rule for a longer row?

\section{The first Levi column}\label{sec:a-columns}

Let \(e\) be a nilpotent matrix with Jordan partition
\(\alpha=(d_1,\ldots,d_\ell)\vdash N\), in decreasing order.
Write \(m_d=\#\{i:d_i=d\}\) and \(h_j=\#\{i:d_i\ge j\}\).
There are two general linear groups associated with this diagram.
The reductive quotient \(H_\alpha=\prod_d\GL_{m_d}\) of the stabilizer
acts on the multiplicity spaces of its Jordan blocks.  The Levi
\(L_\alpha=\prod_{j=1}^{d_1}\GL_{h_j}\) acts on the successive columns.
A multiplicity space for blocks of size \(d\) occurs once in each of
the first \(d\) columns.  This gives the diagonal embedding
\(H_\alpha\hookrightarrow L_\alpha\).

A bundle label is a list \(\nu=(\nu_1,\ldots,\nu_\ell)\) of integers,
weakly decreasing on each block of equal row lengths.  A Levi weight
\(\mu=(\mu^1|\cdots|\mu^{d_1})\) is \emph{admissible} for
\((\alpha,\nu)\) if \(V_\nu\) occurs in \(V_\mu|_{H_\alpha}\).
Put
\[
 r_h=(h-1,h-3,\ldots,1-h),\qquad
 \tau_\alpha(\mu)=\dom\!\left(\bigsqcup_{j=1}^{d_1}
                                (\mu^j+r_{h_j})\right).
\]
Here and below \(\dom\) puts an integral list into decreasing order.
The shifts in this formula form \(2\rho_\alpha\) for the column Levi.
Rush's recursion \cite[\S2.2, Corollary~3.13 and Theorem~4.17]{Rush}
constructs a minimizing admissible
lift one column at a time.  We begin with a rule that gives each row
its entry directly, keeping the Levi factors visible.

\begin{algorithm}[Ranking-free column recursion]\label{alg:a-columns}
For each current row \(i\), write \(d_i\) for its remaining length
and \(\nu_i\) for its remaining label.  Visit the distinct lengths in
increasing order.  For every row of the current length \(d\), put
\begin{align}
 f_i(u)&=du-\nu_i+\sum_{k:\,d_k<d}(d-d_k)
                          (2\mathbf1_{\{x_k\le u\}}-1),
                  && u\in\mathbb Z,\label{eq:a-crossing}\\
 x_i&=\min\{u\in\mathbb Z:f_i(u)\ge0\}.\notag
\end{align}
Emit \(\dom(x_1,\ldots,x_\ell)\) as the current Levi column.
Discard the finished rows.  Replace each surviving \((d_i,\nu_i)\)
by \((d_i-1,\nu_i-x_i)\) and repeat.  The empty input has empty output.
Denote the column list by \(\mu_{\mathrm{col}}(\alpha,\nu)\) and its
shifted dominant weight by \(F(\alpha,\nu)=
\tau_\alpha(\mu_{\mathrm{col}}(\alpha,\nu))\).
\end{algorithm}

The sum in \eqref{eq:a-crossing} involves only shorter rows.  Its
summands jump upward at their respective \(x_k\), while its linear term
increases by \(d\) at every step.  Thus the first crossing exists.  For
fixed \(d\), increasing a label by one increases its entry by zero or
one.  Both the entries and residual labels are therefore dominant on
their equal-length blocks.  One implementation stores at each shorter
entry the number and sum of the lengths assigned there.  Subtree totals
in a balanced search tree locate the crossing among the occupied values
in one descent.  In the resulting gap a single integer division finds
the affine crossing.  Over the \(N\) boxes, visiting the rows, maintaining
the tree and sorting the columns costs \(O(N\log(N+1))\) arithmetic
operations on ordered input.

\newpage
\begin{example}\label{ex:a-first}
For \(\alpha=(3,2,2,1)\) and \(\nu=(15,8,8,4)\), the singleton takes
\(4\).  The two rows of length two have \(f_i(3)=-3\) and \(f_i(4)=1\),
so they also take \(4\).  The length-three row now sees three shorter
entries at \(4\), with coefficients \(1,1,2\).  Here \(f_1(3)=-10\)
and \(f_1(4)=1\).  Thus all four entries are \(4\), even though the
long row has average \(5\).  The remaining input is
\(((2,1,1),(11,4,4))\).  Its two singletons take \(4\), the long row
takes \(5\), and the last column is \(6\).  We obtain
\[
 \begin{array}{c|c|c}
        &\mu^j & \mu^j+r_{h_j}\\ \hline
 j=1 &(4,4,4,4)&(7,5,3,1)\\
 j=2 &(5,4,4)&(7,4,2)\\
 j=3 &(6)&(6)
 \end{array}
 \qquad F=(7,7,6,5,4,3,2,1).
\]
Its squared norm is \(189\).  Filling each row with its average would
give the three shifted columns \((8,5,3,1),(7,4,2),(5)\), of squared
norm \(193\).  This is the first-column obstruction in
\cite[Example~2.7]{Rush}.

Why does the uneven row do better? Compare the two fillings before
the columns are shifted.
\[
 \lvdiagram{
  \lvrow{\lvcell5\lvcell5\lvcell5}
  \lvrow{\lvcell4\lvcell4}
  \lvrow{\lvcell4\lvcell4}
  \lvrow{\lvcell4}}
 \qquad\xrightarrow{\ \text{move one unit from column 1 to column 3}\ }\qquad
 \lvdiagram{
  \lvrow{\lvcell4\lvcell5\lvcell6}
  \lvrow{\lvcell4\lvcell4}
  \lvrow{\lvcell4\lvcell4}
  \lvrow{\lvcell4}}
\]
The sum of the squares of the entries increases by \(2\).
In the first column, however, the top entry is now equal to each
of the three entries below it. Each of these three equalities saves
\(2\) in the cross term with the column shift. The last column
has height one and carries no shift. The net change is \(2-6=-4\).
\end{example}

In general the cross term measures the sum of the pairwise distances
within each column. The proof below uses this observation to explain
why the first entry of a row can be chosen before we know any of its
later entries.

\section{A direct proof of the type A algorithm}\label{sec:a-proof}

\begin{theorem}\label{thm:a-lv}
For every \(\alpha\vdash N\) and every bundle label \(\nu\),
Algorithm~\ref{alg:a-columns} gives an admissible Levi weight
\(\mu_{\mathrm{col}}\).  In dominance order
\[
 \gamma_{\GL_N}(\alpha,\nu)=F(\alpha,\nu)
     =\min_{\mu\ \mathrm{admissible}}\tau_\alpha(\mu).
\]
In particular the algorithm minimizes \(\|\mu+2\rho_\alpha\|^2\)
on the entire branching support.  All its minimizers have the same
shifted dominant weight.
\end{theorem}

\subsection{Allocating entries to rows}
Let \(z=(z_{ij}:1\le j\le d_i)\) range over integral arrays with
row sums \(\nu_i\), with the rows named as in the input.  Write
\(w^j=\dom(z_{\bullet j})\) and \(Q(z)=\sum_j\|w^j+r_{h_j}\|^2\).
Since \(\langle w,r_h\rangle=\sum_{p<q}(w_p-w_q)\) for \(w\)
decreasing, we have the identity
\begin{equation}\label{eq:a-energy}
 Q(z)-\sum_j\|r_{h_j}\|^2
 =\sum_{i,j}z_{ij}^2+
       2\sum_{i<k}\sum_{j\le\min(d_i,d_k)}|z_{ij}-z_{kj}|.
\end{equation}
Write \(s_i(e)=\sum_{j\le e}z_{ij}\).  If \(d_k=e<d_i\), the contribution
of this pair to the inner sum is at least \(|s_i(e)-\nu_k|\).
For equal lengths the bound is the constant \(|\nu_i-\nu_k|\).
Consequently, after the constant terms are removed, a lower bound for
\(Q\) is a sum of independent minima, one for each row.  Its variables
for a row of length \(d\) and label \(K\) are \(s_0=0,s_1,\ldots,s_d=K\),
and its objective is
\[
 \sum_{j=1}^d(s_j-s_{j-1})^2+\sum_{e<d}V_e(s_e),
 \qquad V_e(b)=2\sum_{i:d_i=e}|b-\nu_i|.
\]
Write \(D_d(K)\) for the minimum.  The last step gives
\begin{equation}\label{eq:a-bellman}
 D_1(K)=K^2,\qquad
 D_{e+1}(K)=\min_{b\in\mathbb Z}
                \{D_e(b)+V_e(b)+(K-b)^2\}.
\end{equation}
Define \(P_1(K)=(K)\).  Choosing the greatest minimizing \(b\) in
\eqref{eq:a-bellman}, define \(P_{e+1}(K)=(P_e(b),K-b)\).

\begin{lemma}\label{lem:a-nesting}
The difference \(P_e(K)-P_e(K-1)\) is a standard unit vector.
The vector \(P_e(K)\) is the lexicographically greatest row minimizing
the indicated objective.
\end{lemma}
\begin{proof}
Write \(\Delta A(k)=A(k)-A(k-1)\) for \(A=D_e+V_e\).
Exchanging one unit of the last entry for one in the prefix, from
\(b=k-1\) to \(b=k\), changes the objective by
\[
                   \Delta A(k)-2(K-k)-1.
\]
At width one the successive costs \(2k-1\) are odd and increasing.
The penalties \(V_e\) add even nondecreasing differences, so assume
inductively that \(\Delta A(k)\) is odd and nondecreasing.  The last
display is strictly increasing in \(k\).  The old increment at \(k\)
first occurs when the total endpoint reaches
\begin{equation}\label{eq:a-rank}
                     K=k+\tfrac12(\Delta A(k)-1).
\end{equation}
We include equality because we chose the greatest minimizing \(b\).
These thresholds are strictly increasing.  When \(K\) increases by
one, precisely one old increment or one unit of the last coordinate
is taken.  The old increment of cost \(2p-1\) is taken with new
coordinate \(p-1\), ahead of the new increment of the same cost.
Thus the new marginal-cost list is the ordered merge of the old list
with \((2t-1)_{t\in\mathbb Z}\), with old increments first at ties.
This proves the induction on costs and the unit-vector assertion.
At a fixed minimizing \(b\), use the lexicographically greatest
prefix by induction.  Increasing \(b\) strictly increases that prefix
lexicographically by the unit-vector assertion.  This proves the
second statement.
\end{proof}

\begin{proposition}\label{prop:a-alloc}
The array whose \(i\)-th row is \(P_{d_i}(\nu_i)\) minimizes \(Q\).
Its entries, column by column in their original named rows, are
exactly those of Algorithm~\ref{alg:a-columns}.  Its sorted Levi
columns give an admissible lift.
\end{proposition}
\begin{proof}
Every prefix of a canonical row \(P_d(K)\) is itself canonical at
its endpoint.  Compare any two rows on the prefix common to them.
By Lemma~\ref{lem:a-nesting}, the two prefixes belong to a single
coordinatewise ordered chain.  All differences in the inner sum in
\eqref{eq:a-energy} have the same weak sign, so the triangle bounds
are attained simultaneously.  Every minimizing array must therefore
attain the individual row minima and all the pairwise bounds.  In
particular the canonical array is simultaneously lexicographically
greatest in each named row among all minimizing arrays.

To find its first entries, follow the increment that changes the
first coordinate from \(t-1\) to \(t\).  Call the integer \(p\) the
\emph{price} of an increment of cost \(2p-1\).  At width one this
increment has rank \(K_1=t\) and price \(p_1=t\).  At width \(e\),
the penalty for the endpoint of row \(k\) changes the price by
\(-1\) on ranks through \(\nu_k\) and by \(+1\) thereafter.  By
\eqref{eq:a-rank} the updates for the chosen increment are
\[
 p_{e+1}=p_e+\sum_{k:d_k=e}(1-2\mathbf1_{\{\nu_k\ge K_e\}}),
 \qquad K_{e+1}=K_e+p_{e+1}-1 .
\]
Writing \(x_i=P_{d_i}(\nu_i)_1\), we have \(x_i\ge t\) exactly when
\(\nu_i\ge K_{d_i}\).  Summing the preceding formulas gives
\[
 x_i\ge t\ \Longleftrightarrow\
 \nu_i\ge d_i(t-1)+1+
       \sum_{k:d_k<d_i}(d_i-d_k)(1-2\mathbf1_{\{x_k\ge t\}}).
\]
The right side is equivalent to \(f_i(t-1)<0\).
This proves the first-column rule.  Fix these first entries.
Additivity of \(Q\) over columns allows substitution of any optimal
residual array.  The remaining entries of each canonical row must
therefore be lexicographically greatest among the rows of residual
optima.  The same characterization holds for the canonical array of
the smaller problem, proving equality of the residual arrays.
Induction identifies all columns.

For admissibility, Rush proves the more general assertion for arbitrary
row-sum arrays \cite[Theorem~3.9 and Corollary~3.12]{Rush}.
Here we can use a single extremal vector in each column.
Within an equal-length block the entries decrease weakly in each
column by Lemma~\ref{lem:a-nesting} and dominance of the labels.
In the column representation \(V_{w^j}\), take an extremal vector
of weight \(z_{\bullet j}\).  To obtain it, move the highest weight
vector by a permutation \(\pi\) taking \(w^j\) to \(z_{\bullet j}\).
Inside each equal-length block choose the original positions of
equal values in increasing order.  Then \(\pi^{-1}\) takes each
positive root of the block to a positive root.  Hence the extremal
vector is highest on the block subgroups.  The tensor product of
these vectors over the columns is a highest vector for the diagonal
\(H_\alpha\), of weight \(\nu\).  This gives admissibility.
\end{proof}

For comparison, an arbitrary admissible \(V_\eta\) contains a Levi
torus weight restricting to the \(H_\alpha\)-weight \(\nu\).
Its entries form a row-sum array, each sorted column dominated by
\(\eta^j\).  Adding \(r_{h_j}\) preserves dominance, and squared norm
increases under strict dominance.  Proposition~\ref{prop:a-alloc}
therefore already gives the minimum over \emph{all} admissible Levi
weights. This last comparison passes from the diagram minimum of
\cite[Corollary~8.9]{Achar} to the full branching problem in
\cite[\S1.3]{Rush}. It remains to recognize the geometric label. For this we
need the following reversible row calculation.

\subsection{Inserting and removing a single row}
Process the rows in increasing order of length.  Suppose the weight
already constructed has multiplicities \(n_v\) and the next row has
length \(d\) and label \(\nu\).  For \(t\in\mathbb Z\) put
\[
 A_t=\sum_{v\le t}n_v,\qquad B_t=\sum_{v>t}n_v,\qquad
 R_t=dt+B_t-A_t+n_t .
\]
Before inserting any rows these multiplicities are zero.

\begin{proposition}[One-row insertion]\label{prop:a-insert}
There is a unique \(t\) with \(R_t\le\nu<R_{t+1}\).
Set \(k=\nu-R_t\) and \(c=n_t+k\).  Translate each old entry
\(v\le t\) to \(v-1\) and each \(v>t\) to \(v+1\).
Adjoin \(d-c\) copies of \(t\) and \(c\) copies of \(t+1\).
After all rows have been inserted the resulting multiset is \(F(\alpha,\nu)\).
\end{proposition}
\begin{proof}
Use the ordered increments of Lemma~\ref{lem:a-nesting}.  Give an
increment a tag \((j,s)\) if it changes the \(j\)-th coordinate from
\(s-1\) to \(s\).  At the creation of coordinate \(j\) there is
one such increment at every integer price \(s\).  The merge retains
the prices of existing increments.  A processed row of length at
least \(j\) shifts the increment \((j,s)\) down in price when that
row takes the increment, and up otherwise.  Here a row with endpoint
\(\nu_i\) takes all increments of rank at most \(\nu_i\). At a fixed
width \(d\) we add the terms \(2|K-\nu_i|\) of \(V_d(K)\) one at
a time. Each term preserves the order of the tagged increments,
since it lowers all prices through a given rank and raises all
subsequent prices. Thus every row of this width reads its canonical
coordinates from the same ordered tags, even after earlier rows of
width \(d\) have changed their prices. The resulting price of
\((j,s)\) is
\[
 M_j(s)=s+\#\{i:d_i\ge j,\ z_{ij}<s\}
              -\#\{i:d_i\ge j,\ z_{ij}\ge s\},
\]
where only processed rows enter the counts.
Write \(b_L\) for the number of coordinates \(j\le d\) with no
increment at price \(L\).  If \(m\) entries in column \(j\) equal
\(v\) and \(l\) are strictly larger, \(M_j(v)=v+h_j-2l-2m\) and
\(M_j(v+1)=v+h_j-2l+1\), using the current height \(h_j\).
The missing prices at this jump are the pairs
\(\{v+h_j+1-2p,v+h_j+2-2p\}\) for \(l<p\le l+m\).
Their first elements are the corresponding shifted column entries.
Consequently
\begin{equation}\label{eq:a-missing}
                         b_L=n_L+n_{L-1}.
\end{equation}
Increasing the width adds new coordinates that miss no prices.

At price \(t+1\) there are thus \(a=d-n_t-n_{t+1}\) increments.
The greatest endpoint before these increments is \(R_t\).  Indeed,
for \(t\) sufficiently negative all processed rows shift every
initial increment down one on its coordinate.  The last raw value
included on coordinate \(j\) up to price \(t\) is then \(t+h_j\).
The sum of these coordinates is \(dt+\sum_v n_v=R_t\).
The identity \(R_{t+1}-R_t=d-n_t-n_{t+1}\) now propagates the
claim to every \(t\).  Thus the endpoint \(\nu\) cuts the list after
\(k\) of these \(a\) increments.  Because \(a\ge0\) and \(R_t\)
tends to \(\pm\infty\) at the two ends, exactly one half-open
interval contains \(\nu\).

The penalty of the inserted row shifts the first \(k\) increments
at this price down by one and its other \(a-k\) increments up by
one.  The three new missing counts at \(t,t+1,t+2\) are
\(d-k,d,d-a+k\).  All remaining missing counts translate down or
up by one on the respective sides.  The multiset in the statement
has precisely these new adjacent sums in \eqref{eq:a-missing}.
Adjacent sums determine a finitely supported multiplicity function
by induction from the left.  This proves the update.
\end{proof}

\begin{corollary}\label{cor:a-surj}
Every dominant integral \(\GL_N\)-weight is \(F(\alpha,\nu)\) for
some labelled partition of \(N\).
\end{corollary}
\begin{proof}
For a nonempty output with multiplicities \(m_v\), take the largest
\(t\) attaining \(d=\max_v(m_v+m_{v+1})\).  Delete all entries
equal to \(t\) or \(t+1\), translate those below \(t\) up by one,
and those above \(t+1\) down by one.  Write \(n\) for the residual
multiplicities, so \(n_t=m_{t-1}\), \(n_{t+1}=m_{t+2}\).  Put
\[
 k=m_{t+1}-m_{t-1},\qquad
 \nu=dt+m_{t+1}
          +\sum_{v>t+1}m_v-\sum_{v<t}m_v .
\]
The neighboring sums satisfy \(m_{t-1}+m_t\le d\) and
\(m_{t+1}+m_{t+2}<d\).  Thus \(0\le k<d-n_t-n_{t+1}\).
In the residual multiset \(\nu=R_t+k\), so the forward update
recovers the target.  Every residual adjacent sum is at most \(d\),
by translation away from the junction and the last strict inequality
at the junction.  Repeated deletion accordingly yields a partition
in decreasing order and terminates at the empty multiset.  At equal
row lengths the penalties \(2|K-\nu|\) add in any order and preserve
the order of increment ranks.  Their effects on prices commute, hence
the labels in each block can be arranged in dominant order before
insertion.  Proposition~\ref{prop:a-insert} now proves the assertion.
\end{proof}

\subsection{Identification with the ordinary bijection}
\begin{proof}[Proof of Theorem~\ref{thm:a-lv}]
For any admissible \(\eta\) and \(p=(\alpha,\nu)\), the geometric
branching bound is
\begin{equation}\label{eq:a-branch-bound}
                        \gamma_{\GL_N}(p)\le\tau_\alpha(\eta).
\end{equation}
We recall its proof to specify exactly which geometry enters.
Take the parabolic stabilizing the kernel flag of \(e\). Its
Richardson resolution is an isomorphism over the orbit of shape
\(\alpha\), since a flag lowered by \(e\) with these dimensions
must be the kernel flag. The parabolic Andersen--Jantzen class
\(A^\alpha_\eta\) is supported on the orbit closure and restricts on
the open orbit to the bundle induced by \(V_\eta\)
\cite[Proposition~2.4 and Corollary~2.5]{Achar}. The full stabilizer
need not act semisimply. Its unipotent radical acts trivially on
each composition factor, and restriction to \(H_\alpha\) splits
the composition series. Thus the coefficient of the simple labelled
by \(p\) is the branching multiplicity up to the common cohomological
sign, in particular nonzero \cite[\S1.3, Lemma~1.4]{Rush}.
The parabolic alternating-sum formula
\cite[Corollary~2.7]{Achar} and ordinary Weyl invariance
\cite[\S2.2]{CO} express this class in Andersen--Jantzen classes
whose indices are the dominant rearrangements
of \(\eta+\rho_\alpha-w\rho_\alpha\), \(w\in W(L_\alpha)\).
In each Levi block, the sum of its \(k\) largest coordinates is at most
the sum of the \(k\) largest coordinates of \(\eta+\rho_\alpha\) plus
the sum of the \(k\) largest of \(-w\rho_\alpha\).  This is the sum
of the \(k\) largest coordinates of \(\eta+2\rho_\alpha\) in that
block.  Taking maxima over choices of \(k\) across the blocks yields
the same dominance bound on the concatenation.  Triangularity of the
simple and Andersen--Jantzen bases \cite[Corollary~4]{Bez} identifies their spans
on every finite lower ideal.  This gives \eqref{eq:a-branch-bound}.

The admissibility in Proposition~\ref{prop:a-alloc} gives
\(\gamma_{\GL_N}(p)\le F(p)\).  For any finite principal lower
ideal \(I\) this implies \(F^{-1}(I)\subseteq\gamma_{\GL_N}^{-1}(I)\).
Corollary~\ref{cor:a-surj} gives at least \(|I|\) elements on the
left, and geometric bijectivity gives exactly \(|I|\) on the right.
The two preimages coincide.  Take \(I\) generated by
\(\gamma_{\GL_N}(p)\).  This ideal is finite since dominance fixes
the coordinate sum and bounds both extreme entries.  Thus
\(F(p)\le\gamma_{\GL_N}(p)\) as well, proving equality.
Equation~\eqref{eq:a-branch-bound} gives the least element claim.
Finally, for dominant \(y\ge x\), with
\(S_j=\sum_{i\le j}(y_i-x_i)\), summation by parts gives
\[
 \|y\|^2-\|x\|^2=\|y-x\|^2+2\sum_{j<N}S_j(x_j-x_{j+1}).
\]
This is strictly positive for \(x\ne y\), proving the assertion
about every norm minimizer.
\end{proof}

\section{Batched row insertion and Achar's inverse}\label{sec:fast-a}

At a fixed length the row labels all cut the same ordered sequence.
Keeping the multiplicities around these cuts makes it possible to insert
an entire block at once.  The forward computation below writes the
dominant weight in decreasing order.  The inverse constructs the physical
weight diagram, recording which boxes in successive columns share a row.

\subsection{Inserting all rows of a given length}

Suppose the rows already inserted contain \(S\) boxes.  Let \(n_q\)
count the entries of their output weight equal to \(q\), and put
\[
                        b_q=n_{q-1}+n_q.
\]
Only the positive \(b_q\)'s need to be stored.  When \(d\) is the next
row length, regard \(d-b_q\) as the number of available positions at
level \(q\).  The last rank below that level is
\begin{equation}\label{eq:batch-origin}
 R(q)=d(q-1)+S-\sum_{j<q} b_j,\qquad
 R(q+1)-R(q)=d-b_q .
\end{equation}
For instance, at the empty weight there are \(d\) positions at each
level, with ranks \(d(q-1)+1,\ldots,dq\).  Increasing the width \(d\)
between batches leaves the stored \(b_q\)'s unchanged.

\begin{algorithm}[Insertion by length]\label{alg:batch}
Start with \(S=0\) and \(b_q=0\) for all \(q\).  Process row lengths in
increasing order.
\begin{enumerate}
\item Let \(u_1\le\cdots\le u_m\) be the labels of the rows of the current
length \(d\).  For every label \(u\) find the unique \(q\) with
\[
                    R(q)\le u<R(q+1).
\]
Record its offset \(k=u-R(q)\).  Use the values of \(R\) at the start
of the batch for all these searches.
\item For each \(q\), let \(g\) count the labels whose level is smaller
than \(q\).  Suppose the offsets at \(q\) are \(k_1\le\cdots\le k_s\).
Set \(k_0=0,\ k_{s+1}=d-b_q\), and \(z=q+2g-m\).  The new counts
on the interval \([z,z+2s]\) are
\begin{align}
 b'_{z+2i}&=d-k_{i+1}+k_i &&(0\le i\le s),\label{eq:batch-even}\\
 b'_{z+2i+1}&=d &&(0\le i<s).\label{eq:batch-odd}
\end{align}
For an untouched level this just moves its old count to \(q+2g-m\).
Compute the intervals for the occupied levels and cut levels, retaining
only positive new counts.  Replace \(b\) by \(b'\) and add \(md\) to \(S\).
\item After the last batch, traverse the positive counts in increasing
order and set \(n_q=b_q-n_{q-1}\), starting with zero below the first
level of each consecutive run.  Write \(q\) with multiplicity \(n_q\)
into the output from right to left.  Empty input returns the empty list.
\end{enumerate}
\end{algorithm}

\begin{proposition}\label{prop:batch}
Algorithm~\ref{alg:batch} computes \(\gamma_{\GL_N}\).  On the usual
ordered input it takes \(\Theta(N)\) integer arithmetic operations and
\(O(N)\) words of storage, where \(N\) counts the boxes.
\end{proposition}
\begin{proof}
First insert one row with label \(u\), cut level \(q=t+1\), and offset
\(k\).  Write \(C_{<}(t)=\sum_{v<t}n_v\) and
\(C_{\le}(t)=\sum_{v\le t}n_v\).  Then
\[
 R(t+1)=dt+S-C_{<}(t)-C_{\le}(t).
\]
This is the lower endpoint \(R_t\) in Proposition~\ref{prop:a-insert}.
The update shifts the old entries through
\(t\) down by one and the larger entries up by one, then inserts \(d-c\)
copies of \(t\) and \(c\) copies of \(t+1\), with \(c=k+n_t\).
Thus the three new counts at \(t,t+1,t+2\) are respectively
\[
                  d-k,\qquad d,\qquad b_{t+1}+k .
\]
In terms of positions, the first \(k\) at level \(q\) move to \(q-1\);
the others move to \(q+1\).  Every position of rank at most \(u\) moves
down by one and every higher rank moves up by one.  Reading \eqref{eq:batch-origin}
on the far left after increasing \(S\) by \(d\) shows that this translation
preserves the ranks of individual positions.  Their order is preserved
throughout.  The same description proves inductively that \(0\le b_q\le d\),
including on increasing the width, so the nondecreasing function \(R\)
assigns each label a unique cut level even when some levels are full.

All cuts at a single width may consequently be made in the original
rank order.  Of the \(k_{i+1}-k_i\) positions between two neighboring
cuts at \(q\), each is moved up by \(g+i\) cuts and down by the other
\(m-g-i\).  This gives \eqref{eq:batch-even} and the intervening empty
levels give \eqref{eq:batch-odd}.  The next old level starts one step
above the last new level of this interval.  Thus the intervals cover
the integer line in order.  A zero count \(b_q\) forces
\(n_{q-1}=n_q=0\), which justifies skipping gaps in the last step.
The data structure and the sum of the costs over all widths are given
in Appendix~\ref{app:fast-a-costs}.
\end{proof}

\begin{example}[Two equal labels on eight boxes]\label{ex:fast-eight}
Take \(\alpha=(3,2,2,1)\) and \(\nu=(15,8,8,4)\)
\cite[Example~2.7]{Rush}.  Reading the rows upwards groups the two
length-two rows in the middle step.
\[
\begin{array}{c|c|c|l}
 d&\text{labels}&(q,k)&\text{output after this batch}\\ \hline
 1&4&(5,0)&(4)\\
 2&8,8&(5,0),(5,0)&(6,5,4,3,2)\\
 3&15&(7,1)&(7,7,6,5,4,3,2,1)
\end{array}
\]
Before the middle step \(b_4=b_5=1\) and \(S=1\).
Both cuts have rank \(R(5)=8\), at the start of level \(5\).  After
the batch the counts \(b_2,\ldots,b_7\) are \(1,2,2,2,2,1\).
The last label lies one place beyond \(R(7)=14\).
\end{example}

\subsection{Computing with multiplicities}\label{sec:a-compressed}

A single row of length \(d\) and sum \(dt+k\), with \(0\le k<d\),
has just \(d-k\) copies of \(t\) and \(k\) copies of \(t+1\) in its
answer.  When \(d\) is large it is natural to return these two
multiplicities.  The same saving is possible in both directions for
arbitrary shapes.

\begin{corollary}\label{cor:a-compressed}
Suppose the partition has \(h>0\) rows, with \(m_d\) rows of length
\(d\), and its dominant weight has \(r\) distinct entries. Then
\(h\le r\le 2h\). With the weight given or returned as an ordered
list of values and their positive multiplicities, either direction takes
\[
   O\left(h+\sum_{d:\,m_d>0}m_d\log(h/m_d)\right)
\]
arithmetic operations and \(O(h)\) words.
\end{corollary}
\begin{proof}
In Proposition~\ref{prop:a-insert} the translated old values avoid
both \(t\) and \(t+1\) and stay distinct from one another. Each row
therefore adds one or two distinct values. For the forward bound,
use the batch estimate \eqref{eq:batch-cost} with at most \(3h\)
records and return the positive \(n_q\)'s directly.

For the inverse let \(f_v\) be the current multiplicities and set
\[
 d=\max_t(f_t+f_{t+1}),\qquad
 U(t)=dt+\sum_{v>t}f_v-\sum_{v<t}f_v .
\]
Consider the maximizing pairs \(\{t,t+1\}\) from right to left,
keeping each pair disjoint from all those kept so far. For every
kept pair emit a length-\(d\) row with label \(U(t)\). Delete the
kept pairs simultaneously. Translate each remaining value up by
the number of kept pairs above it and down by the number below it.

Indeed the rightmost maximizing pair is the first deletion in
Corollary~\ref{cor:a-surj}. Across the new join the adjacent sum is
\(f_{t-1}+f_{t+2}<d\), by adding the two neighbouring inequalities
at \(t-1,t+1\). All other pairs on either side simply translate,
and none on the right attains \(d\). Thus the disjoint selection
gives exactly the consecutive deletions of this length. After \(g\)
earlier deletions the next pair starts at \(t+g\), and the mass
above it has decreased by \(gd\). These changes cancel in the
deletion formula, giving \(U(t)\) from the original list.
Since \(U(t+1)-U(t)=d-f_t-f_{t+1}\ge0\), the labels are already
in decreasing order.

Store occupied values as leaves of an ordered AVL tree with pending
translations, subtree mass, the two extreme records and the maximum
adjacent sum. To combine two subtrees compare their maxima and,
if the two boundary keys are consecutive, the sum of their counts.
A leaf's maximum is its multiplicity. Descend only into subtrees
with maximum \(d\), examining the boundary pair at each visited
node. A leaf of mass \(d\) represents the pair starting at that
leaf, since both neighbours are absent. This omits only a pair
starting one unit earlier at an absent value, which the disjoint
selection would skip. Carry the mass to the left on descent to
evaluate \(U\) in constant time per pair.

For \(m=m_d\) kept pairs there are at most \(2m\) candidates,
since a kept pair excludes at most its immediate left neighbour.
With \(H\) leaves, the number of visited subtrees at height \(j\)
is \(O(\min(m,H\,2^{-j/2}))\). They are disjoint, each contains
a candidate, and the AVL height condition gives at least \(2^{j/2}\)
leaves per subtree by induction. Summing gives
\(O(m[1+\log(H/m)])\) work. Split at the median kept pair, delete
its records and recurse on both sides, translating each uncut
subtree once and joining in order. The same median recursion as
in \eqref{eq:batch-cost} gives the same bound for the update.
Since \(H\le2h\), summing proves the claim.
\end{proof}

One can use the same tree of adjacent sums \(b_q=f_{q-1}+f_q\)
in both directions. A kept pair starting at \(t\) has centre
\(q=t+1\), with \(b_q=d\) and \(U(t)=R(q)\) by
\eqref{eq:batch-origin}. Its deletion contracts the three levels
\([q-1,q+1]\) to one with count \(b_{q-1}+b_{q+1}-d\).
Indeed, only the two outside multiplicities survive at the join.
For \(s\) successive kept centres spaced two apart, these intervals
touch. Contract their union to one level, subtracting \(2sd\)
from its total count since each deleted entry was counted twice.
Discard zero counts. This is the form used in the implementation.

\subsection{Extracting the columns of a dominant weight}\label{ta:inverse}

\begin{algorithm}[Achar's inverse]\label{alg:achar-inverse}
Start with a dominant list \(\lambda\).  Number the columns \(j=1,2,\ldots\).
In the multiset still present, partition the distinct values into maximal
runs of consecutive integers.  From each run take every other value,
starting with the largest for an odd column and the smallest for an
even column.  Take one copy of each chosen value.  Put these values in
decreasing order in column \(j\) of a diagram \(Y\), and remove them.
Repeat until the multiset is empty.

The entries of column one begin its physical rows.  For \(j>1\), attach
the box containing \(y\) in column \(j\) to the unique box of column
\(j-1\) whose value is in \(\{y,y+(-1)^j\}\).  If column \(j\) has
height \(h_j\), replace its entry in vertical position \(p\), counted
among its occupied boxes, by \(y-h_j-1+2p\).  This gives \(X=E^{-1}Y\).
Group its rows by length.  The lengths give the partition and the raw
row sums give the labels, in physical order among rows of equal length.
\end{algorithm}

For the attachment rule, an odd peel leaves each remaining value equal
to a selected value or immediately below it.  An even peel has the
opposite endpoint convention.  The selected values differ by at least
two, and two values in the new column have disjoint possible predecessor
sets.  This proves uniqueness and preservation of vertical order.
Successive raw entries down a column are weakly decreasing because the
shift down the column changes by two.  The labels of equal-length rows
are therefore in dominant order. This is the alternating extraction
in Achar's \(\mathrm{WtD}\) \cite[\S6, Theorems~6.5 and 8.10]{Achar}.
We read the clumps in \cite[Definition~6.2]{Achar} as maximal
consecutive runs, following Achar's \texttt{MultisetClumps}
\cite[section~1]{AcharGAP} and \cite[Definition~A.1]{Rush}.
Merely requiring each value to have a neighbour at distance one
would allow the union of two separated runs. The alternating
choice also matters. In \((4,3,2,1)\) both
\((4,2)\) and \((4,1)\) have maximum length among subsequences
starting at \(4\) with gaps at least two, as specified in
\cite[Appendix~A]{Rush}. Only \((4,2)\) follows Achar's rule.
Appendix~\ref{app:alternation} verifies the inverse directly.
The slot implementation in
Appendix~\ref{app:fast-a-costs} constructs both diagrams in
\(\Theta(N)\) arithmetic operations and \(O(N)\) words.  Composing the
two algorithms of this section therefore also computes the physical
distinguished diagram from the orbit and its bundle in linear time.

\begin{example}[The eleven boxes in the two theses]\label{ex:fast-eleven}
For the shared input \(\alpha=(4,3,2,1,1)\), \(\nu=(15,14,9,4,4)\),
the four batches are as follows
\cite[Appendix~A, pp.~63--66]{AcharThesis}
\cite[Examples~2.4.3, 3.0.8 and 4.1.1--4.1.3]{RushThesis}.
\[
\begin{array}{c|c|c|l}
d&\text{labels}&(q,k)&\text{output after this batch}\\ \hline
1&4,4&(5,0),(5,0)&(5,3)\\
2&9&(6,0)&(6,5,4,2)\\
3&14&(6,0)&(7,6,5,5,4,3,1)\\
4&15&(3,2)&(8,7,6,6,5,4,3,3,2,2,0)
\end{array}
\]
Read the last list backwards through Algorithm~\ref{alg:achar-inverse}.
The four shifted columns have entries
\[
           (8,6,4,2,0)\ \mid\ (7,5,2)\ \mid\ (6,3)\ \mid\ (3).
\]
At the second step the run \(5,6,7\) is read from its smaller end.
The second-column \(7\) attaches to \(8\), and its \(2\) attaches to
\(2\).  The diagram below retains the row positions through all four
peels.
\begingroup
\setlength{\fboxsep}{1.2pt}
\def\fc#1{\fbox{\rule[-.13em]{0pt}{1em}\makebox[1.15em]{\ensuremath{#1}}}\kern-\fboxrule}
\def\fr#1{\hbox{#1}\kern-\fboxrule}
\[
 X=\vcenter{\offinterlineskip
 \fr{\fc4\fc5}\fr{\fc4\fc5\fc5}\fr{\fc4}\fr{\fc4\fc4\fc4\fc3}\fr{\fc4}}
 \qquad\xrightarrow{\ E\ }\qquad
 Y=\vcenter{\offinterlineskip
 \fr{\fc8\fc7}\fr{\fc6\fc5\fc6}\fr{\fc4}\fr{\fc2\fc2\fc3\fc3}\fr{\fc0}} .
\]
\endgroup
The raw row sums from top to bottom are \(9,14,4,15,4\).
Ordering them by row length recovers the five input labels.  For the
eight-box output of Example~\ref{ex:fast-eight}, the same inverse
gives shifted columns \((7,5,3,1)\mid(6,4,2)\mid(7)\) and raw columns
\((4,4,4,4)\mid(4,4,4)\mid(7)\).
\end{example}

\subsection{Row sums, translations, and duality}\label{ta:symmetry}
Let \(a\) be the partition returned by the inverse and put
\(F_e(a)=\sum_i\min(e,a_i)=\sum_{j=1}^e h_j\).
For a physical row \(i\) of length \(e\), write \(y_{ij}\) for its
shifted entries and \(p_{ij}\) for their vertical positions.
Its label \(\kappa_i\) satisfies
\begin{equation}\label{ta:rows}
 \kappa_i-F_e(a)=
 \sum_{j=1}^e \bigl(y_{ij}-2(h_j-p_{ij})-1\bigr).
\end{equation}
This is the sum of the inverse shifts.  When all coordinates of the
ambient weight are positive, each summand on the right is nonnegative:
there are \(h_j-p_{ij}\) entries below \(y_{ij}\), all positive and
separated by at least two.

Translation of every coordinate by \(c\in\mathbb Z\) preserves all
peels and attachments and adds \(ec\) to every length-\(e\) label.
For opposition, put
\(\lambda^\vee=(-\lambda_N,\ldots,-\lambda_1)\).  If \(J\) reverses
the standard basis, the automorphism \(g\mapsto J(g^{-1})^{\mathsf T}J^{-1}\)
preserves the standard Borel and torus and induces this opposition on
highest weights.  It transports the Springer line bundles and the
perverse-coherent intermediate extensions.  On the labelled orbit it
duals each Jordan string, which has the same length, and dualizes the
representation on its multiplicity space.  Consequently
\(\gamma^{-1}(\lambda^\vee)\) has partition \(a\) and the dual label
at each size.  This accounts for the self-dual general linear input
in the symplectic construction.

\section{Ordinary coherent classes, supports and highest faces}\label{geo:foundations}

We work over $\mathbb C$. For the calculation at the origin and the
restriction formula, $G$ may be any connected reductive group. We
then specialize to general linear and symplectic groups.
Write $\mathcal N_G$ for
its reduced nilpotent cone, $\mathcal B_G$ for its flag variety, and
$\pi:T^*\mathcal B_G\to\mathcal N_G$ for the Springer map. A line of
weight $\xi$ on the flag variety is denoted by $\mathcal L_\xi$. We take
the negative Borel, so that the global sections at a dominant weight
have highest weight $\xi$. We use the same symbol for its pullback to
the cotangent bundle. Put
\[
 A^G_\xi=[R\pi_*\mathcal L_\xi]\quad\text{in }G_0^G(\mathcal N_G).
\]
Throughout this section $G_0$ denotes the integral Grothendieck group
of equivariant coherent sheaves. Cone dilation has been forgotten.

We use the following characterizations of ordinary Lusztig--Vogan.
The $A_\xi$ for dominant $\xi$ form a basis. The other basis consists
of the simple intermediate extensions for the middle perverse-coherent
$t$-structure. The simple $C_\lambda$ indexed by a dominant weight
$\lambda$ has an expansion
\begin{equation}\label{geo:triangular}
 C_\lambda=u_\lambda A_\lambda+
          \sum_{\xi<\lambda} c_{\xi\lambda}A_\xi,
 \qquad u_\lambda\in\{1,-1\}.
\end{equation}
The sum is finite and runs over dominant $\xi$ for which
$\lambda-\xi$ is a nonzero nonnegative integral combination of simple
roots. On its dense orbit $C_\lambda$ is the corresponding irreducible
bundle in the degree prescribed by the perversity. For the two bases
see \cite[Corollaries~3--4]{Bez}. For the integral root order and
the identification on the dense orbit, see
\cite[\S2.3, (2.3), properties (1)--(5) and Definition~2.6]{AHR}.
The sign permits a common shift when comparing simple objects on different
spaces. The zero group in a product means the rank-zero factor with its
single weight, orbit and bundle.

Two features of this description will be used repeatedly.
First, $A_{w\xi}=A_\xi$ for every Weyl element $w$ in ordinary $G_0$ \cite[\S2.2]{CO}.
For a simple root $\alpha$ with $\langle\xi,\alpha^\vee\rangle=m>0$, the rank-one
calculation of \cite[proof of Proposition~3, (22)]{Bez} identifies
the two Springer pushes whose line filtrations have weights
$\xi,\xi-\alpha,\ldots,\xi-(m-1)\alpha$ and
$\xi-\alpha,\ldots,\xi-m\alpha$. Subtract their common terms to
obtain the equality for $s_\alpha$. Second, for a closed invariant subset
$Z\subset\mathcal N_G$, the pushforward
\[
       G_0^G(Z_{\rm red})\longrightarrow G_0^G(\mathcal N_G)
\]
is injective with image freely spanned by the simples supported in $Z$.
Indeed the full subcategory of complexes with cohomology supported in
$Z$ inherits both bounded $t$-structures, since restriction to the open
complement is exact for both. Its ordinary heart has Grothendieck
group $G_0^G(Z_{\rm red})$ by d\'evissage along the powers of the
ideal of $Z_{\rm red}$. Its perverse heart is the Serre subcategory
generated by the indicated simples, so its Grothendieck group embeds
by inclusion of a subset of a basis
\cite[Theorem~4.2, Proposition~4.11 and Corollaries~4.13--4.14]{AB},
\cite[Lemma~5.4]{AHR}. Thus one may compare classes in the whole
cone and then restrict the equality to an open orbit of their common
support.

Fix a Weyl-invariant Euclidean norm. On dominant weights it strictly
increases along strict dominance. In fact, if
$(\lambda-\xi,\lambda+\xi)=0$, each simple root used in the difference
is orthogonal to both dominant weights, hence to their difference.
Consequently a term of strictly greatest norm in an AJ expansion with
unit coefficient gives a simple of that index with unit coefficient up
to sign. For product groups we use the sum of the usual squared
coordinate norms and the product rule of Lemma~\ref{lem:forms-product}.

\begin{lemma}[Classes at the origin]\label{geo:point}
For a dominant highest weight $v$, the bundle $V_v$ at the zero orbit
has index $v+2\rho_G$. Up to the shift of the point, its class is
$\sum_{w\in W}(-1)^{\ell(w)}A_{v+\rho_G-w\rho_G}$.
For a determinant power $v=c\mathbf1$ of $\mathrm{GL}_h$ its AJ terms
can equivalently be written with weights $c\mathbf1+w\rho_G-\rho_G$.
\end{lemma}
\begin{proof}
The zero section in $T^*\mathcal B_G$ has conormal bundle the pullback
on the section of $T\mathcal B_G$. Its Koszul class on multiplying by
$\mathcal L_v$ has flag character $e^v\prod_{\alpha>0}(1-e^\alpha)$.
Pushing to the origin gives $V_v$ by Borel--Weil and the higher vanishing
at a dominant weight. The Weyl denominator identity gives the stated
sum. The regular dominant vector $v+\rho_G$ pairs uniquely minimally
with $w_0\rho_G=-\rho_G$ in the orbit of $\rho_G$, so the unique
largest-norm term is $v+2\rho_G$. The supported basis at the point
identifies its index. For a scalar $v$, apply $w^{-1}$ to each weight
and use the Weyl invariance just proved.
\end{proof}

\subsection{A finite restriction calculation}
Let $L$ be a Levi subgroup, and choose a cocharacter $\zeta$ with
centralizer $L$. Introduce $Q=\mathbb G_m$ by pulling equivariance back
along $(l,t)\mapsto l\zeta(t)$ from $L\times Q$ to $G$. The new $Q$
acts trivially on $\mathfrak l$. Its character $q$ records ordinary
central weights. For a sheaf on $\mathcal N_G$, regard it as a sheaf on
$\mathfrak g$ supported on the cone. Take its derived restriction along
the linear embedding $\mathfrak l\subset\mathfrak g$ using the Koszul
complex on $(\mathfrak g/\mathfrak l)^*$. The resulting Tor sheaves on
$\mathfrak l$ have support in $\mathcal N_L$. We take their alternating
sum with support, apply d\'evissage and decompose into the finitely
many central weights. This defines a map
\[
 \mathcal S:G_0^G(\mathcal N_G)\longrightarrow
                  G_0^L(\mathcal N_L)[q,q^{-1}].
\]
For a class with support in $Z$, each coefficient has support in
$(Z\cap\mathfrak l)_{\rm red}$ in the sense preceding Lemma~\ref{geo:point}.

\begin{lemma}\label{geo:transfer}
For every weight $\xi$ one has the finite identity
\begin{equation}\label{geo:transferformula}
 \mathcal S(A^G_\xi)=
 \sum_{w\in W_L\backslash W_G}
       q^{\langle w\xi,\zeta\rangle} A^L_{w\xi}.
\end{equation}
Multiplicity is retained when different cosets give the same weight.
\end{lemma}
\begin{proof}
Let $X=T^*\mathcal B_G$ and $i:X^Q\hookrightarrow X$. Fix a
maximal torus $T$ of $L$. A $Q$-fixed Borel contains $\zeta(Q)$,
hence a maximal torus of $L$, and is therefore $L$-conjugate to a
Borel containing $T$. The fixed flags form copies of $\mathcal B_L$
indexed by $W_L\backslash W_G$, with stabilizer in $L$ the intersection
of the corresponding Borel with $L$. Over each copy the fixed cotangent
vectors form its cotangent bundle, and the Springer map there is the
Springer map for $L$. The line restricts to the line of weight $w\xi$
and $Q$-degree $\langle w\xi,\zeta\rangle$ on the corresponding
component, with $w$ chosen to carry the ambient negative chamber
into the negative Levi chamber.

\phantomsection\label{not:exterior-class}Write
$D=\lambda_{-1}((\mathfrak g/\mathfrak l)^*)$, where
$\lambda_{-1}(E)=\sum_j(-1)^j[\bigwedge^j E]$.
On the smooth varieties here we identify the equivariant vector
bundle group $K_0$ with $G_0$ by \cite[Theorem~5.7]{Thomason}.
In $K_0^L(X)$ we have the integral identity
\begin{equation}\label{geo:euler}
                 i_*i^*[\mathcal L_\xi]=D[\mathcal L_\xi].
\end{equation}
It suffices to check at the $T$-fixed flags on the zero section.
Here is the integral version of the splitting argument in
\cite[proof of Theorem~3.3, Step~2]{EG}, where the coefficients
are complex. For a Borel $B_L\supset T$ of $L$, restriction to $T$
is pullback by $p:X\times L/B_L\to X$ under the identifications
\[
 K_0^L(X\times L/B_L)\simeq K_0^{B_L}(X)\simeq K_0^T(X).
\]
The first is equivariant descent. For the second, filter the unipotent
radical of $B_L$ by root height. This factors $L/T\to L/B_L$ into
equivariant affine bundles with translation spaces given by the
successive vector group quotients. Apply homotopy invariance
\cite[Theorem~4.1]{Thomason} after taking products with $X$.
The projection formula gives $p_*p^*=1$ since
$R\Gamma(L/B_L,\mathcal O)=\mathbb C$. Homotopy invariance also
identifies $K_0^T(X)$ with $K_0^T(\mathcal B_G)$ by the zero section.
In the flag variety the structure sheaves of the Schubert varieties
generate over $R(T)$ by localization along the filtration by affine
cells~\cite[Theorems~2.7 and 4.1]{Thomason}.
Their derived restrictions to the fixed flags form a triangular matrix
in Bruhat order. Each diagonal entry is the conormal Euler class at
the flag in the open cell of the corresponding Schubert variety.
It is a product of nonzero factors $1-\chi$ in the integral domain
$R(T)$, proving injectivity. At every such flag the moving
tangent spaces of the flag variety and its cotangent fibre together
contain exactly the roots outside $L$, once each, with their
$T$-characters. Self-intersection for $i$ now gives the claimed identity.

Pull equivariance back to $L\times Q$, push properly to $\mathcal N_G$,
and take the supported
Koszul restriction to $\mathfrak l$. On the left each fixed
pushforward comes from $\mathcal N_L$, so its Koszul differentials
are zero and restriction multiplies the class by $D$. On the right
restriction commutes with the factor $D$. Thus we obtain
\eqref{geo:transferformula} multiplied on both sides by $D$.
The highest Laurent coefficient of $D$ is, up to sign, the determinant
of the positive-degree part of $(\mathfrak g/\mathfrak l)^*$, a unit
in $R(L)$. Multiplication by $D$ is therefore injective even with
coefficients in $G_0^L(\mathcal N_L)$, which proves the formula.
\end{proof}

\begin{remark}[Semisimple trace]\label{geo:trace}
Let $s\in G$ be semisimple with connected centralizer $L$.
Retain the action of the diagonalizable group $Q$ generated algebraically
by $s$ when taking the supported Koszul restriction to $\mathfrak l$.
The trace of $s$ on its virtual fibre over the regular orbit in
$\mathcal N_L$ is
\[
         \sum_{w\in W_L\backslash W_G}(w\xi)(s)
         \qquad\text{for the class }A_\xi^G.
\]
To see this, use $(l,t)\mapsto lt$ on $L\times Q$. Every $s$-fixed Borel contains
a maximal torus through $s$, and this torus lies in $L$. The proof
of \eqref{geo:euler} still applies, even when $L$ is not a Levi
subgroup of a parabolic. Indeed the moving roots are exactly those
with $\alpha(s)\ne1$, and the verification in $K_0^L(X)$ uses only the maximal
torus $T$ and the corresponding fixed flags.
After pushforward and Koszul restriction, take the trace at $s$ on
the regular orbit. The common factor is now
$\det(1-s\mid(\mathfrak g/\mathfrak l)^*)\ne0$. Each fixed Springer
map is an isomorphism there, and the line on its component contributes
$(w\xi)(s)$, as required.
\end{remark}

\phantomsection\label{not:partition-order}For a partition $p$, write $P_r(p)=\sum_{i\le r}p_i$, padding by zeros.
Use $p\preceq p'$ for $P_r(p)\le P_r(p')$ at every $r$, for partitions
of the same size. This is the nilpotent orbit closure order for
general linear groups~\cite{Gerstenhaber} and, on symplectic
partitions, for symplectic groups~\cite{GerstenhaberClassical,Hesselink}.
Write $D(a)$ for the multiset union of two copies of $a$.

\begin{proposition}[Two support bounds]\label{geo:bounds}
In $\mathrm{Sp}_{2n}$, distribute the signed coordinates of a Weyl
translate of $\lambda$ among general linear blocks and a symplectic
remainder, and take the local canonical orbit partitions $a_i,b$.
The ambient orbit partition $p$ of $\lambda$ satisfies
\begin{equation}\label{geo:two-bounds}
 \bigsqcup_i D(a_i)\sqcup b\ \preceq\ p\ \preceq\ b+2\sum_i a_i.
\end{equation}
The right-hand operation adds rows at equal row indices. In a general
linear group the same bounds hold with an ordinary multiset union on
the left and a single copy of each summand on the right.
\end{proposition}
\begin{proof}
Use the standard Levi with the given block sizes. For the lower
bound take the summand of \eqref{geo:transferformula} for
the specified assignment, after sorting in the Levi. In the transfer of
$C_\lambda$, no lower ambient AJ term reaches its norm. All Weyl images
of the top term have the same coefficient sign. On conversion to the
Levi simple basis, strictly lower Levi indices again have smaller norm.
Thus the simple for this assignment occurs with nonzero coefficient in
its central degree. By support preservation, its product orbit embeds
in the ambient orbit closure. A general linear block acts on a space
and its dual with the same Jordan sizes, proving the left inequality.

For the upper bound choose $P=L U$ containing the negative Borel,
with nilradical $\mathfrak u$. Pull the product of local simples back from $\mathcal N_L$
to $\mathcal N_L+\mathfrak u$ via the smooth quotient map. Descend its
$P$-equivariant structure to $G\times^P(\mathcal N_L+\mathfrak u)$
and push to the cone. This proper operation sends $A_\eta^L$ to
$A_\eta^G$. Indeed the flag map factors through the partial flag, and
refining its flag on the quotient by a Levi Borel is exactly a full
flag. The preimage of the Levi Borel nilradical is the full Borel
nilradical. Flat base change gives the Springer push of the same line.
The product of the local simples has one greatest squared-norm AJ
index with coefficient $\pm1$, so the induced class contains the
ambient $C_\lambda$. Its support belongs to the proper image of the
incidence variety for the indicated orbit closures.

To bound the Jordan partition on that image, view a nilpotent space as
a finite length $\mathbb C[t]$-module, with $t$ the nilpotent operator.
$P_r(p)$ is the largest dimension of a submodule generated by $r$
elements. This follows from the cyclic decomposition, or by bounding
its $j$th column by $\min(r,p'_j)$ and taking the direct sum of the
largest $r$ blocks. Intersect such a submodule with the partial flag.
Each induced graded piece is generated by at most $r$ elements, since
a submodule of an $r$-generated module over a principal ideal domain
is $r$-generated and so is any quotient. Each dimension is bounded by
$P_r$ of the prescribed quotient type, even on its boundary. Summing
gives $P_r(p)\le P_r(b)+2\sum_iP_r(a_i)$. The same argument on an
ordinary flag proves the general linear assertion.
\end{proof}

\subsection{The bundle on a strict highest face}
Cut a dominant index $\lambda$ into a nonempty initial block $H$
and the remaining block $L_0$. We call the cut \emph{strict} if
every head entry exceeds every tail entry and, in the symplectic case,
every head entry is positive even when the tail is empty.
Let $\zeta$ act with weights $(1,0)$ on the two general linear summands,
or with $(1,0,-1)$ on $V\oplus M\oplus V^*$ in the symplectic case.
The local head group is $\mathrm{GL}(V)$. For $|H|$ in the following
paragraph we use the number of its entries. Its coordinate sum will
always be written $\sum H$.

Let $a,b$ be the local orbit partitions of $H,L_0$, respectively.
Suppose the embedded local orbit meets the dense orbit in the support
of $C_\lambda$. Its ambient partition is then $a\sqcup b$ for a
general linear cut or
$D(a)\sqcup b$ for a symplectic cut. At a point $x$ of the local orbit,
write $W_e$ and $T_e$ for the multiplicity spaces on the head and tail
at row size $e$. Thus $V=\bigoplus_e U_e\otimes W_e$, where $U_e$ is
the irreducible $e$-dimensional $\mathfrak{sl}_2$-module and $x$ its
raising operator. The tail decomposes in the same way with $T_e$.
In type C the ambient multiplicity space of size $e$ is
$W_e\oplus T_e\oplus W_e^*$, symplectic for odd $e$ and orthogonal
for even $e$. Put $F_e(p)=\sum_i\min(e,p_i)$.

\begin{proposition}[Highest-face comparison]\label{geo:face}
Under the open-orbit hypothesis above, the cut is necessarily strict.
Write $\kappa_H^{(e)}$ for the local head highest weight at size $e$.
In the general linear case let the ambient highest weight there be
$\kappa^{(e)}=(u_e,v_e)$, the initial block having length $\dim W_e$.
Then the two local highest weights are
\[
       \kappa_H^{(e)}=u_e+F_e(b)\mathbf1,
       \qquad \kappa_{L_0}^{(e)}=v_e-F_e(a)\mathbf1.
\]
In the symplectic case split the nonnegative connected coordinates of
the full ambient bundle similarly into $(u_e,v_e)$. Then
\begin{equation}\label{geo:headshift}
 \kappa_H^{(e)}=u_e+
     \bigl(F_e(a)+(e\bmod2)+F_e(b)\bigr)\mathbf1.
\end{equation}
The tail has coordinates $v_e$. At a nonzero orthogonal tail space its
representation is the tail part of the ambient highest face tensored by
$\det(T_e)^{F_e(a)}$. In particular, whenever a reflection bit is
specified on both sides, their bits differ by $F_e(a)\bmod2$.
A missing orthogonal tail space detects no extension bit of a
zero-endpoint ambient factor.
\end{proposition}
\begin{proof}
For a general linear cut with empty tail the formulas are identities
and strictness is vacuous. Exclude this case.
The global transfer has greatest possible $q$-degree $s=\sum H$.
Let $r$ be the number of cosets attaining this degree in the transfer
of $A_\lambda$. All give the same sorted Levi index $(H,L_0)$.
Moreover $r=1$ precisely for a strict cut. A tie across the cut allows
an exchange of equal entries, and a zero in a symplectic head permits
a sign change there. For a strict cut all maximizing permutations and
residual sign changes lie in the Levi Weyl group.
If $\xi<\lambda$ is dominant then every Weyl translate has degree at
most $s$. If a translate attains $s$, the first $|H|$ dominant
coordinates of $\xi$ sum to $s$ and the assignment places these on the
head (ties give the same Levi dominant weight). In the simple-root
expression for $\lambda-\xi$ equality annihilates the coefficient of
the omitted simple root, since $\zeta$ annihilates precisely the Levi
simple roots. The sorted product index is then strictly below $(H,L_0)$
in Levi order. This includes the Siegel cut with empty symplectic tail,
when equality annihilates the coefficient of the last simple root.
Thus the coefficient of $q^s$ contains the product simple indexed by
$(H,L_0)$ with coefficient $\pm r$ after triangular conversion.

Its open product orbit $S=Lx$ lies on the smooth open orbit $Gx$ of
the support. At each $y\in(Gx)^Q$ the tangent space of the fixed
scheme is $[\mathfrak g,y]^Q=[\mathfrak l,y]$, by exactness of
torus invariants. The smooth orbit $Ly$ has this dimension, so the
fixed scheme is smooth there and $Ly$ is open in it. In particular
$S$ is open in $Z=(\overline{Gx}\cap\mathfrak l)_{\rm red}$.
By the supported basis property we can take the coefficient of $q^s$
in $G_0^L(Z)$ and restrict along this open immersion to
$G_0^L(S)=R(L_x)$. The indicated product bundle retains its nonzero
coefficient. Other product simples on $S$ have distinct generic
bundles, and those on other components or on the boundary restrict
to zero.

On the open $Gx$ the original complex is its bundle $\tau$ up to a
shift. Intersection with $\mathfrak l$ is clean there because the tangent
intersection is $[\mathfrak l,x]$. The excess conormal space is
\begin{equation}\label{geo:excess}
 E^*=\big((\mathfrak g/\mathfrak l)/[x,\mathfrak g/\mathfrak l]\big)^*.
\end{equation}
Indeed on the orbit the linear equations of $\mathfrak l$ generate the
ideal of the smooth fixed intersection, with differential of constant
rank along $S$. A local change of basis selects a regular sequence
cutting out $S$. The remaining generators give exterior Tor on the
kernel of the map to the conormal of $S$ in the orbit. This kernel is
\eqref{geo:excess}. Thus the generic transfer is
$\pm\tau|_{L_x}\,\lambda_{-1}(E^*)$. The unipotent radical of a
stabilizer acts trivially on an irreducible, and restriction to its
reductive part identifies representation groups by a composition
series. We can compute on the multiplicity spaces. No $Q$-weight of
$E^*$ is zero. Its greatest-degree Euler coefficient is the determinant
of its positive-weight subspace, with a sign according to dimension.

For a general linear cut, the positive part has the character of the
kernel of $x$ on $\operatorname{Hom}(M,V)$. To see the sign and the
dual, the positive subspace of the dual quotient in \eqref{geo:excess}
comes from dualizing the negative summand of $\mathfrak g/\mathfrak l$.
Each irreducible $\mathfrak{sl}_2$ string contributes its multiplicity
space once to its kernel and once to its cokernel. In particular the
positive excess character is
$\bigoplus_{e,f}(W_e\otimes T_f^*)^{\oplus\min(e,f)}$. Its determinant
therefore contributes exponent $F_e(b)$ on $\det W_e$ and $-F_e(a)$ on
$\det T_e$.

For the symplectic cut, the positive subspaces of $\mathfrak g/\mathfrak l$
are $\operatorname{Sym}^2 V$ of degree two and $V\otimes M$ of degree
one. The negative subspaces are their duals. The tensor-product kernel
contributes $F_e(b)$ on $\det W_e$ and $F_e(a)$ on $\det T_e$.
To evaluate the symmetric-square contribution, write $m_e=\dim W_e$.
The kernels in $\operatorname{Sym}^2 U_e$ and $\bigwedge^2 U_e$ have
dimensions $\lceil e/2\rceil$ and $\lfloor e/2\rfloor$, respectively,
by the Clebsch--Gordan formula with the transposition action. The
symmetric square of $U_e\otimes W_e$ contributes the former number
of copies of $\operatorname{Sym}^2W_e$ and the latter of
$\bigwedge^2W_e$ to the kernel. Their determinant exponent is
\[
 (m_e+1)\lceil e/2\rceil+(m_e-1)\lfloor e/2\rfloor
       =em_e+(e\bmod2).
\]
Terms with $f\ne e$ add $\sum_{f\ne e}m_f\min(e,f)$, giving total
$F_e(a)+(e\bmod2)$. A symplectic $T_e$ has trivial determinant.

Finally, for a connected classical group the largest central-degree
space in an irreducible bundle is the irreducible Levi representation
with the displayed initial and remaining coordinates. A highest weight
vector generates it using precisely the lowering roots of degree zero, since
all other lowering roots strictly decrease the degree. For full
orthogonal groups with positive-dimensional tail, an inner tail
reflection can serve as the chosen ambient reflection. In a stable
connected representation it acts on the same highest line, with the
same eigenvalue. In even dimension with a positive terminal coordinate
the ambient full representation restricts to the two associated
connected irreducibles. If the even-dimensional tail is nonzero, their
two maximal-degree pieces are the associated tail constituents, exchanged
by that reflection. Together they form one full irreducible. If the
tail is zero, only the positive-last constituent reaches the largest
degree, separated from the other by twice its last coordinate. For zero
terminal coordinate either full extension restricts to the same head
module when the tail is zero. In odd dimension the terminal reflection
acts on the zero-weight line of the defining representation, including
$\mathrm O_1$, giving the same eigenvalue convention. These arguments
also cover $\mathrm O_2$ by its two weights $k,-k$ for $k>0$.
The generic greatest coefficient is now one irreducible representation
times the determinant just calculated, up to sign. Its degree must be
$s$, since no larger degree occurs globally and the product bundle at degree
$s$ survived on $S$. Comparison of its multiplicity with $\pm r$ forces $r=1$,
hence strictness. Identifying the two irreducibles gives the displayed
formulas.
\end{proof}

\begin{lemma}[A width obstruction]\label{geo:width}
Let the symplectic index $\lambda$ correspond to the partition $p$
with nonnegative connected fibre coordinates $\nu_{e,i}$ at size $e$.
Suppose $D(a)$ is a submultiset of the rows of $p$. Write
$k=\sum_i a_i$ and let $a',p'$ denote the transpose partitions.
Then
\[
 \sum_{i=1}^k\lambda_i\ \ge
      \sum_e\sum_{i=1}^{m_e(a)}\nu_{e,i}
      +\sum_{j\ge1}a'_j(p'_j-a'_j)+\#\{i:a_i\equiv1\pmod2\},
\]
where $m_e(a)$ denotes the multiplicity of the row length $e$ in $a$.
In particular, if a row of length $e$ occurs at least twice, then
$\sum_{i=1}^e\lambda_i\ge \nu_{e,1}+F_e(p)-e+(e\bmod2)$.
\end{lemma}
\begin{proof}
Embed $(a,b)$ for $b=p\setminus D(a)$ in
$\mathrm{GL}_k\times\mathrm{Sp}_{2(n-k)}$. Its orbit lies on the open
ambient orbit, so the clean computation \eqref{geo:excess} applies
whether or not these are the local orbits of the first $k$ and last
$n-k$ coordinates of $\lambda$. The maximal degree of the ambient
fibre is the first sum on the right, since the head takes the first
$m_e(a)$ coordinates at each size as in Proposition~\ref{geo:face}.
Writing $P=\ker(x\mid\operatorname{Sym}^2 V)$ and
$J=\ker(x\mid V\otimes M)$, the highest Euler coefficient is a
nonzero line of degree $2\dim P+\dim J$. Clebsch--Gordan as above gives
\[
 2\dim P=\sum_j(a'_j)^2+\#\{i:a_i\equiv1\pmod2\},\qquad
 \dim J=\sum_ja'_j(p'_j-2a'_j).
\]
The two top coefficients have nonzero product, since one is a signed
line. By \eqref{geo:triangular} and \eqref{geo:transferformula}
the global transfer has degree at most $\lambda_1+\cdots+\lambda_k$.
The same bound holds on the open component, proving the inequality.
\end{proof}

\section{The signed type A diagram for the symplectic group}\label{c:section}

A Jordan block of even size in a symplectic representation has an orthogonal multiplicity space.  Changing a character of its component group can change the shape of the general linear input to the algorithm.  We give the two parameter rules, and then identify the resulting bijection geometrically.

Write $\gamma_A$ and $\gamma_C$ for the general linear and symplectic
correspondences in the dimensions specified by their inputs. In
Theorem~\ref{c:main} the groups are $\GL_{2n}$ and $\Sp_{2n}$.
We give the row-length rules in \S\ref{sec:fold} and work them in both directions in \S\ref{ex:both}. For $w_1\ge\cdots\ge w_n\ge0$ write
\[
 \iota(w)=(w_1,\ldots,w_n,-w_n,\ldots,-w_1).
\]
Opposition on $\GL_{2n}$ takes each multiplicity-space label to its
contragredient. Let $\Omega_A^{\rm sd}$ be the general linear pairs
fixed by this involution.

\begin{theorem}[The signed diagram]\label{c:main}
There is an explicit bijection $\mathcal F:\Omega_A^{\rm sd}\to
\Omega_{\Sp_{2n}}$ given by the row-length recurrence below. For every
$n\ge1$ and every dominant integral $w$,
\[
 \gamma_C^{-1}(w)=\mathcal F\bigl(\gamma_A^{-1}(\iota(w))\bigr).
\]
For every full symplectic pair $(\beta,V)$,
\[
 \gamma_C(\beta,V)=
 \iota^{-1}\!\bigl(\gamma_A(\mathcal F^{-1}(\beta,V))\bigr).
\]
Here $\iota^{-1}$ takes the largest $n$ entries. Both formulas use
one general linear diagram of $2n$ boxes.
\end{theorem}

\subsection{Partitions and full stabilizer labels}\label{c:labels}
A partition is written with positive parts in weakly decreasing order. We write $d^m$ for $m$ repeated parts of size $d$, $\ell(a)$ for the number of parts of $a$, and $|a|$ for their sum. For a coordinate list or an individual column, its length is its number of entries. The symbol $\rho_G$ denotes half the sum of the positive roots of $G$.
We write $a'$ for its transpose, $m_e(a)$ for the multiplicity of $e$,
$D(a)$ for the multiset union of two copies of $a$, and
\[
 F_e(a)=\sum_i\min(e,a_i)=\sum_{j=1}^{e}a'_j,\qquad F_0(a)=0.
\]
The symbol $\sqcup$ denotes multiset union, sorted when a partition or
a weight is required. A comparison of a list with a scalar means an
entrywise comparison. For partitions of the same total size, dominance
is the order given by the initial sums of parts. An unsubscripted $\gamma$ for a symplectic index denotes $\gamma_C$. We allow the empty
partition and the empty weight at rank zero in inductions.

A symplectic partition $\beta$ of $2n$ has even multiplicity $b_e$
at every odd size $e$. Fix an $\mathfrak{sl}_2$ triple through a point
of the orbit. The defining representation is a sum of strings of
length $e$ tensored with multiplicity spaces $M_e$. The invariant
form on a string is symmetric for odd $e$ and alternating for even
$e$, so the reductive part of the stabilizer is
\[
 H_\beta=\prod_{e\ {\rm odd},\ b_e>0}\Sp(M_e)
                 \times\prod_{e\ {\rm even},\ b_e>0}\Or(M_e).
\]
Here $\dim M_e=b_e$. The unipotent radical acts trivially on each
irreducible. Thus a bundle is a list of representations of the
displayed factors. At each size use a decreasing sequence $\nu_e$
of $\lfloor b_e/2\rfloor$ nonnegative integers. These are the
symplectic coordinates, or the orthogonal coordinates with the last
chosen nonnegative. At an even size there is also a bit
$\epsilon_e$ when $b_e$ is odd, or when $b_e$ is even with last
coordinate zero. Bit zero is the orthogonal extension occurring
on the highest line of the usual tensor representation indexed by
$\nu_e$. Tensoring with $\det M_e$ changes the bit by one.
Equivalently take a split basis of hyperbolic pairs. In odd dimension
reflect the middle line, fixing all pairs. In even dimension interchange
the innermost pair, fixing the others. On an extendible highest line
this acts by $(-1)^{\epsilon_e}$. In particular the bit for $\Or_1$
distinguishes the two characters of that group. When $b_e=2r$ and
$\nu_{e,r}>0$, induction from either associated $\mathrm{SO}_{2r}$
type gives the same irreducible of $\Or_{2r}$ and no bit is supplied.
In odd dimension the central sign of $-I$ is
$(-1)^{|\nu_e|+\epsilon_e}$.

\paragraph{The first rank.}
In $\Sp_2$ the regular orbit has weights $0$ and $1$, with the trivial
and nontrivial $\Or_1$ characters respectively. Its two signed
$\GL_2$ inputs are $(0,0)$ and $(1,-1)$. The first gives a single
general linear row of length two. The second gives two rows of length
one with label $(0,0)$. In the second case the fold replaces these two
rows by one length-two row and records the sign. For $w\ge2$ the
general linear shape is $(1,1)$ with label $(w-1,1-w)$.
Its fold is the zero orbit with $\Sp_2$-weight $w-2$. Thus even in
rank one both the vanishing of a row label and its size matter.

The geometric argument proceeds in two inductions.  Removing a strip of full height changes the Jordan partition in a prescribed way and, in the marked case, tensors the fibre by the determinant of the full kernel.  A missing coordinate then separates the problem into a strictly positive part and a residual part.  Induction at the smallest missing coordinate determines the ordinary orbit and its full label.  Induction on rank compares these operations with the signed diagram.

\subsection{Folding and unfolding the parameters}\label{sec:fold}

Write $x_e$ for the decreasing weight tuple of the general linear
multiplicity space of rows of length $e$, and $m_e$ for its length.
A labelled general linear orbit is \emph{self-dual} if
$x_e=-\operatorname{rev}(x_e)$ for every $e$. Cao
\cite[Theorem~4.2.2]{Cao} proves combinatorially that the type A
correspondence commutes with negation and reversal. Geometrically,
inverse transpose followed by conjugation by the reversing permutation
preserves the Springer resolution, takes its line bundle of
weight $\xi$ to the line bundle of weight $-\operatorname{rev}(\xi)$,
and preserves the perverse-coherent intermediate extension. On each
multiplicity space it dualizes the representation. Thus type A
Lusztig--Vogan restricts to a bijection between self-dual labelled
orbits and self-dual dominant weights. In even dimension $2n$ the
latter are precisely
\[
  w^\pm=(w_1,\ldots,w_n,-w_n,\ldots,-w_1),\qquad
  w_1\ge\cdots\ge w_n\ge0 .
\]
In particular a zero in $w$ occurs twice in $w^\pm$.

\subsubsection{From a dominant weight to a labelled orbit}
Compute $(a,x)=\gamma_A^{-1}(w^\pm)$. At a missing size use the empty
tuple and multiplicity zero. Put $\delta_0=0$ and define
\begin{align}
 A_e&=\sum_{d<e,\ d\ \mathrm{odd}}m_d,\nonumber\\
 \delta_e&=\begin{cases}
  1 & e\text{ odd and }(\delta_{e-1}=1\text{ or }0\in x_e),\\
  0 & e\text{ odd and neither condition holds},\\
  A_e\bmod 2 & e\text{ even},
 \end{cases} \label{fold:loss}\\
 b_e&=m_e-2\delta_e+\delta_{e-1}+\delta_{e+1}.
 \label{fold:multiplicity}
\end{align}
The partition $\beta$ has $b_e$ rows of length $e$. To get the tuple
$\nu_e$, take the strictly positive entries $x$ of $x_e$, in order,
and replace each by $x+\delta_e-(e\bmod2)$. Append copies of zero at
an odd size and copies of $\delta_e$ at an even size, until the tuple
has length $\lfloor b_e/2\rfloor$. At each even size carrying a
reflection bit the bit is
\begin{equation}
 \varepsilon_e=\left\lfloor\frac{A_e}{2}\right\rfloor+
       \sum_{\substack{f\le e\\f\ {\rm even}}}\delta_f m_f\pmod 2.
 \label{fold:bit}
\end{equation}
Absent factors contribute no entry to the output label. All deficits
vanish beyond the support of $a$, since the number of its odd rows is
even. It suffices to evaluate \eqref{fold:multiplicity} through the
largest part of $a$ plus one. Discrete summation against $\min(d,e)$
gives the useful width identity
\begin{equation}
 F_e(\beta)=F_e(a)-\delta_e . \label{fold:width}
\end{equation}
Indeed the second difference of $d\mapsto\min(d,e)$ is $-1$ at $e$
and zero elsewhere, with value zero at the left boundary.

\subsubsection{From a labelled orbit to its dominant weight}
Start with the multiplicities $b_e$ and the complete labels
$(\nu_e,\varepsilon_e)$ of a symplectic orbit. Call an even size
\emph{marked} in this subsection if a reflection bit is specified,
including a specified zero. Thus an $\mathrm{O}_1$ factor is marked
and an absent factor is unmarked. At each mark normalize the bit by
\begin{equation}
 p_e=\varepsilon_e-\sum_{\substack{d<e\\d\ {\rm odd}}} b_d/2
 \pmod 2,\qquad p_0=0.\label{fold:normalized}
\end{equation}
Use $0$ as a virtual initial mark. Between successive marks $f<e$ put
$\delta_j=p_e-p_f\pmod2$ at every odd $j$ with $f<j<e$. Above the
last mark put all odd $\delta_j=0$. At an unmarked even size set
$\delta_e$ to the common value of its two odd neighbours. At a marked
even size use
\begin{equation}
 \delta_e=\begin{cases}
 \delta_{e-1}\delta_{e+1}&b_e\text{ odd and }0\notin\nu_e,\\
 0&\text{otherwise}.
 \end{cases} \label{fold:evenreverse}
\end{equation}
The empty tuple at $\mathrm{O}_1$ satisfies $0\notin\nu_e$.
Recover $m_e=b_e+2\delta_e-\delta_{e-1}-\delta_{e+1}$. From the entries
$v$ of $\nu_e$ take the strictly positive values of
$v+(e\bmod2)-\delta_e$ in their given order. Complete them to a
self-dual list $x_e$ of length $m_e$ by inserting zeros and appending
the negative reverse of the positive list. Compute $\gamma_A(a,x)$ by
the ranking-free column recursion or batched row insertion, and take its largest $n$ entries.  This keeps half the zeros. This is the output in the orbit-to-weight direction. Theorem~\ref{cmp:identification} identifies it with $\gamma_C(\beta,\nu,\varepsilon)$.

\begin{proposition}\label{fold:inverse}
Folding and unfolding are mutually inverse between all self-dual
labelled general linear orbits of size $2n$ and all fully labelled
symplectic orbits of the same size.
\end{proposition}
\begin{proof}
For a fixed size $e$ write $l,t,r$ for
$\delta_{e-1},\delta_e,\delta_{e+1}$, and $c,z$ for the numbers of
positive entries and zeros in $x_e$. Thus $m_e=2c+z$. At an odd
size $r\equiv l+z\pmod2$. If $t=0$ then $l=z=r=0$ by
\eqref{fold:loss}, and the $c$ output coordinates are nonnegative.
If $t=1$, the number of padding slots is $(z-2+l+r)/2$.
When $l=0$, one has $z\ge1$ and $z+r\ge2$. When $l=1$, one has
$z+r\ge1$. Thus $b_e$ is even and the required padding exists.
At an even size with $t=1$ the right neighbour is one. The left
neighbour is also one: either $\delta_{e-2}=1$, or the odd multiplicity
$m_{e-1}$ changed the preceding even parity, in which case $x_{e-1}$
contains a zero. Hence $b_e=m_e$, and all output entries are positive.
At an even size with $t=0$ one has $b_e=m_e+l+r$. These computations
prove validity and dominance of every output tuple. Summing
\eqref{fold:multiplicity} against $e$ shows preservation of total size.

Now consider an output of the fold. At an unmarked even size one has
$l=t=r$. For $t=1$ this was just proved. For $t=0$ and $l+r>0$,
either $b_e$ is odd and needs a bit, or $b_e$ is even with
$b_e>2c$ and the padding supplies a zero. Both alternatives require
a mark. This reasoning includes $b_e=0$. At a marked size $t=1$
forces odd $b_e$ and a tuple without zeros. Conversely, for odd $b_e$
with no zero, $l=r=1$ and $t=0$ would give
$b_e=2c+z+2$, producing a padded zero. This proves
\eqref{fold:evenreverse} for every folded output.

Temporarily extend \eqref{fold:bit} and \eqref{fold:normalized} to
all even sizes by their right hand sides, whether or not a bit is
recorded there. Since $2\lfloor A_e/2\rfloor=A_e-\delta_e$,
\eqref{fold:multiplicity} at $e-1$ gives
\begin{align*}
 p_e-p_{e-2}
 &\equiv \frac{m_{e-1}-b_{e-1}-\delta_e+\delta_{e-2}}2
              +\delta_e m_e\\
 &=\delta_{e-1}+(m_e-1)\delta_e
  =\delta_{e-1}+(b_e-1)\delta_e\pmod2 .
\end{align*}
The last equality uses $b_e=m_e$ whenever $\delta_e=1$. This
increment is zero at every unmarked size and is $\delta_{e-1}$ at
every marked size. All odd deficits between consecutive marks agree,
since the triples across unmarked sizes are constant. The odd
deficits after the last mark vanish by finite support. This proves
the interval rule, including its first interval, and hence recovers
the entire sequence of deficits. Subtracting the coordinate shifts
recovers the signed tuples too.

For surjectivity start with an arbitrary target and form the deficits
by the reverse rules. At an odd size with $t=0$ the two neighbours
vanish, since an even deficit can be one only when both odd neighbours are
one. The recovered positive list consists of every $v+1$, with no
zeros needed. For $t=1$ let $u$ count the zeros in $\nu_e$. The
number of zeros in $x_e$ is $2u+2-l-r\ge0$ and is positive if
$l=0$. Its parity is $r-l$ modulo two. At an even size with $t=1$
one has $l=r=1$, $m_e=b_e$, and $\nu_e$ has no zero. Discarding the
zeros among the entries $v-1$ permits completion to a self-dual list.
At an even size with $t=0$ the required zero count is
\[
 (b_e\bmod2)+2\#\{v\in\nu_e:v=0\}-l-r .
\]
At an unmarked size $l=r=0$. A marked size with a zero can absorb
$l+r\le2$. A marked size without zeros has odd multiplicity and
$l+r\le1$ by \eqref{fold:evenreverse}. These are all cases, so every
$m_e$ and every zero count is feasible. The inverse differences
preserve total size. Starting from $\delta_0=0$, the odd zero test
and the change of parity of $A_e$ reproduce the chosen deficits on
refolding. To see that the shifts recover the original coordinates, observe that any discarded
zeros among $v-1$ at an active even size are restored as ones by
padding, and all other discarded entries return as their prescribed
padding. The increment formula recovers the normalized bits on every
mark by induction. This proves both assertions.
\end{proof}

\subsection{The sign on two eight-box examples}
For the minimal orbit of $\Sp_8$ the partition is $(2,1^6)$.  Take the trivial representation of the connected factor $\Sp_6$.  The size-two factor is $\Or_1$.  If its bit is zero, the normalized value in \eqref{fold:normalized} is $0-3=1\pmod 2$.  The odd deficit at one therefore equals one, and unfolding yields eight singleton rows with label zero.  If its bit is one, the normalized value is zero.  The size-two row remains, and the six singleton labels are $1,1,1,-1,-1,-1$.  Here $d_u$ in a labelled partition denotes a row of length $d$ and label $u$.  The two paths are
\[
\begin{array}{rclcl}
 \bigl((2,1^6),\mathbf1\bigr)&\longrightarrow&(1_0^8)
     &\longrightarrow&(7,5,3,1),\\
 \bigl((2,1^6),\det\bigr)&\longrightarrow&(2_0,1_1^3,1_{-1}^3)
     &\longrightarrow&(7,5,3,0).
\end{array}
\]
In each case the last arrow computes the general linear weight and keeps its largest four entries.

\begin{figure}[htbp]
\centering
\[
\begin{array}{cc}
 \text{trivial }\Or_1\text{ character}
   & \text{determinant character}\\[3pt]
 \lvdiagram{\lvrow{\lvcell0}\lvrow{\lvcell0}\lvrow{\lvcell0}\lvrow{\lvcell0}
            \lvrow{\lvcell0}\lvrow{\lvcell0}\lvrow{\lvcell0}\lvrow{\lvcell0}}
   &\lvdiagram{\lvrow{\lvcell1}\lvrow{\lvcell1}\lvrow{\lvcell1}
      \lvrow{\lvcell0\lvcell0}\lvrow{\lvcell{-1}}\lvrow{\lvcell{-1}}\lvrow{\lvcell{-1}}}
\end{array}
\]
\caption{The two raw general linear diagrams for the minimal orbit of
\(\Sp_8\) with trivial connected label.  On the left the first-column
shift is \((7,5,3,1,-1,-3,-5,-7)\).  On the right it is
\((6,4,2,0,-2,-4,-6)\) and the additional box contributes a second
zero.  Sorting gives the two signed weights.}\label{fig:c-min-eight}
\end{figure}

The mixed partition $(3,3,2)$ illustrates the same calculation with a nontrivial connected representation.  Use highest weight $1$ on the size-three $\Sp_2$ factor.  For the trivial and sign characters, respectively, on the size-two $\Or_1$ factor, the two computations are
\[
\begin{array}{rclcl}
 ((3,3,2),1,\mathbf1)&\longrightarrow&(3_2,3_{-2},2_0)
       &\longrightarrow&(3,2,2,0),\\
 ((3,3,2),1,\det)&\longrightarrow&(3_2,3_{-2},1_0^2)
       &\longrightarrow&(3,2,2,1).
\end{array}
\]
For instance the second general linear input has $x_1=(0,0)$, so $\delta_1=1$, $A_2=2$ and $\delta_2=0$.  Consequently $b_1=0$, $b_2=1$ and \eqref{fold:bit} returns the sign at two.  The positive member $2$ of $x_3$ becomes the required connected coordinate $1$.

\subsection{A sixteen-box example in both directions}\label{ex:both}
Take $w=(3,2,2,2,1,1,1,0)$ in rank eight. The signed multiset has
one copy of each of $3,-3$, three of each of $2,-2,1,-1$, and two
zeros. In Achar's first peel the consecutive interval from $3$ to
$-3$ supplies $3,1,-1,-3$. The next peel supplies $2,0,-2$ and
the third gives these same entries again. The successive columns,
with their row attachments indicated by their positions, give the
following physical diagram $Y$ and its centered diagram $X$. A dot
stands for a missing box. In a column of height $H$, subtract
$H+1-2i$ from the $i$th occupied entry from the top to obtain $X$.
\[
 Y=\begin{pmatrix}
 3&2&2&1&2&1\\1&0&0&\cdot&\cdot&\cdot\\
 -1&-2&-2&-2&-1&-1\\-3&\cdot&\cdot&\cdot&\cdot&\cdot
 \end{pmatrix},\qquad
 X=\begin{pmatrix}
 0&0&0&0&1&0\\0&0&0&\cdot&\cdot&\cdot\\
 0&0&0&-1&0&0\\0&\cdot&\cdot&\cdot&\cdot&\cdot
 \end{pmatrix}.
\]
Summing the rows of $X$ and grouping them by length gives
$x_6=(1,-1),\ x_3=(0),\ x_1=(0)$. The entire multiplicity calculation
is
\[
\begin{array}{c|rrrrrr}
 e&1&2&3&4&5&6\\\hline
 m_e&1&0&1&0&0&2\\
 \delta_e&1&1&1&0&0&0\\
 b_e&0&0&0&1&0&2
\end{array}.
\]
At size six the coordinate $1$ gives the two-dimensional irreducible
of $\mathrm O_2$ restricting to torus weights $1,-1$. There is no
bit there. At size four $A_4=2$ and $m_2=0$, so
$\varepsilon_4=1$. Thus $\gamma_C^{-1}(w)$ has orbit $(6,6,4)$,
the indicated degree-one representation on its $\mathrm O_2$ factor,
and the sign representation of its $\mathrm O_1$ factor.

Starting in the other direction, the only marked size is four.
There are no odd rows of $\beta$, so $p_4=1$. The interval from
zero to four gives $\delta_1=\delta_3=1$, and all higher odd
deficits vanish. The unmarked size two forces $\delta_2=1$.
At the mark the right neighbour vanishes, so $\delta_4=0$. The
unmarked size six also has deficit zero. Thus the reconstruction
places one zero label at each of sizes one and three and puts
$(1,-1)$ at size six. The general linear partition and its row labels are $(6,6,3,1)$ and $(1,-1,0,0)$.  Insert the length-one and length-three rows successively and then the two length-six rows as one batch.  For the intermediate weights the first two steps give
\[
   \varnothing\longmapsto(0)\longmapsto(1,0,0,-1).
\]
The last batch gives the signed list with positive entries $(3,2,2,2,1,1,1)$, their seven negatives and two zeros.  Keeping the largest eight entries returns $w$.  The complete physical column recursion is displayed in Appendix~\ref{c:extra}.

If the $\mathrm O_1$ character at size four is changed to trivial, then
$p_4=0$ and all deficits vanish. The general linear data are now
$x_6=(1,-1)$ and $x_4=(0)$. The physical rows from Rush are
$(2,2,2,2,2,1)$, $(0,0,0,0)$ and $(-2,-2,-2,-2,-1,-2)$.
The resulting symplectic weight is $(2,2,2,2,2,1,0,0)$. The same
partition and connected parameters have therefore produced two
weights, distinguished by the action of the component group.

\subsection{Cost of the signed reduction}
With labels given in the dominant order at each size, folding scans the row sizes once, maintaining the two running sums in \eqref{fold:loss} and \eqref{fold:bit}.  Both the number of size slots and the total number of coordinates are at most $2n+1$.  In unfolding, each interval between consecutive marks is traversed once; all other scans are again linear.  Missing sizes can be stored in an array indexed by integers from $0$ to $2n+2$.  The extra cost is $O(n)$ arithmetic operations and $O(n)$ words in either direction.  Combining it with batched insertion or the streamed type A inverse gives the same bounds for the two symplectic maps on ordered input.

\subsection{Full-height induction and the largest row count}
\label{height:section}

Fix $h\ge1$. We allow the empty index of rank zero, with empty partition and trivial
bundle. For a partition $p$ with at most $h$ rows define
\[
 p^{+h}=(p_1+2,\ldots,p_h+2),\qquad p_i=0\quad(i>\ell(p)).
\]
Put $d_h=(h-1,h-3,\ldots,1-h)$, the entries of $2\rho$ for
$\mathrm{GL}_h$. Write $Q_h=|d_h|$ and $Q_h^+=|d_h+\mathbf1|$,
where absolute values are taken entrywise and sorted. All unions of
indices in this section are sorted multiset unions.

\begin{lemma}[Alphabet bound]\label{height:alphabet}
If all entries of a symplectic index belong to $[0,h-1]$, its
ordinary orbit has at most $h$ rows.
\end{lemma}
\begin{proof}
For even $h$, group the entries into the alphabets
$\{0,1\},\{2,3\},\ldots,\{h-2,h-1\}$. Assign each nonempty group
to one general linear factor of a Levi subgroup. A general linear
word with one or two consecutive letters has a one-row orbit, since
a column of its distinguished diagram consists of values separated
by at least two. Its image in the ambient symplectic group has two
rows. Thus the partial-Levi lower bound of Proposition~\ref{geo:bounds}
gives a partition of at most
$h$ rows dominated by the required orbit. The sum of its first $h$
rows is already the total size. For odd $h$, pair
$\{1,2\},\ldots,\{h-2,h-1\}$ and leave all zeros in a symplectic
factor. In positive rank the zero index is the regular orbit with
trivial bundle. Indeed $A_0$ has no smaller dominant index and on the
regular orbit the Springer map is an isomorphism and its line bundle
is trivial. Thus the zeros contribute at most one further row. The
same argument covers $h=1$.
\end{proof}

\begin{theorem}[Unmarked strip]\label{height:strip}
Suppose $\lambda$ has entries in $[0,h-1]$ and
$\gamma^{-1}(\lambda)=(p,\tau)$. Then
$\gamma^{-1}(\lambda\cup Q_h)$ has orbit $p^{+h}$. Its representation
at size $a+2$, for each positive size $a$ of $p$, is the old
representation at $a$. A new factor at size two acts trivially.
\end{theorem}

\begin{proof}
Let $G'=\mathrm{Sp}_{2n+2h}$, where $n$ is the rank of $\lambda$, and
let $P$ stabilize an isotropic $h$-plane. Its Levi quotient is
$\mathrm{GL}_h\times G$, $G=\mathrm{Sp}_{2n}$. Write
$X=\overline{\mathcal O_p}_{\mathrm{red}}$ and let $\mathfrak u$
be the nilradical of $P$. Use the proper incidence map
\[
 \pi:Z=G'\mathbin{\times}^{P}
  \bigl(\mathfrak u+(\{0\}\times X)\bigr)
   \longrightarrow \mathcal N_{G'} .
\]
An incident plane $W$ is annihilated by $y$, and the endomorphism of
$W^\perp/W$ belongs to $X$ in an adapted frame. Pull the old
intermediate extension from $X$ to this incidence atlas along the
Levi projection, descend to $Z$, and take its derived direct image.
The realization of an orbit IC as a closed direct image from its
reduced closure is valid by \cite[Lemma~4.5 and
Proposition~4.11]{AB}. We use its ordinary Grothendieck class and
allow the common sign of a normalization shift.

\emph{Indices and supports.}
By Lemma~\ref{geo:point}, the general linear zero-orbit class of the trivial representation has
AJ expansion indexed, before taking dominant representatives, by
$\sigma\rho-\rho$ with coefficient $\operatorname{sgn}(\sigma)$,
up to a common sign. For the negative Borel the zero section has positive
conormal roots, giving the Koszul character
$\prod_{\alpha>0}(1-e^\alpha)$. Its pushforward gives the trivial
representation, since the flag variety has no higher structure-sheaf
cohomology. Weyl invariance carries the resulting index
$\rho-\sigma\rho$ to $\sigma^{-1}\rho-\rho$ with the same sign. The AJ induction identity concatenates them with the
old AJ expansion. Among these general linear terms only the reversing
permutation maximizes the squared norm, by strict rearrangement
applied to $\langle\sigma\rho,\rho\rangle$. Its folded index is
$Q_h$. The old expansion also has a unique norm maximum, so the
induced class contains the IC with index $\lambda\cup Q_h$ with
coefficient of absolute value one. Every raw term has maximum
coordinate at most $h-1$. Triangular AJ-to-IC conversion preserves
this bound, since lowering a dominant index cannot increase its
largest entry. Lemma~\ref{height:alphabet} puts the open orbit of
every individual IC occurring in the class in
\[
 V=\{y:\dim\ker y\le h\}.
\]
Restriction to $V$ is injective on their span. In fact, each simple
restricts to the intermediate extension of the same open-orbit
irreducible on $V$, and these simples remain distinct. They are
linearly independent by the finite-length simple basis
\cite[Theorem~4.2 and Corollaries~4.13--4.14]{AB}.

The Jordan-filtration upper bound of Proposition~\ref{geo:bounds} for the three blocks of an incident
matrix bounds its type above by $p^{+h}$ because the two end partitions
$(1^h)$ each add one to the first $h$ rows. Thus the class on $V$
is supported in $Y=V\cap\overline{\mathcal O_{p^{+h}}}_{\mathrm{red}}$,
with the reduced structure on $Y$.

\emph{The incidence map over $V$.}
A partition $a$ occurring in $Y$ has exactly $h$ nonzero rows.
Indeed it has at most $h$ by definition, and subtracting the dominance
bound on its first $h-1$ rows from the common total gives
$a_h\ge p_h+2$. In particular every Jordan block has length at
least two. Now $K=\ker y$ has dimension $h$ and lies in
$\operatorname{im}y=K^\perp$. Thus $K$ is isotropic and it is the only
possible incident $W$. Passage to $K^\perp/K$ removes the two ends
of every Jordan string and erases a string of length two. Subtracting
two from each of the first $h$ rows respects all the dominance
inequalities, so the quotient has type $b\preceq p$. Conversely
every symplectic partition $b\preceq p$ with at most $h$ rows occurs in this way, by
constructing the symplectic partition $b^{+h}$ in $Y$.

Constant rank makes $K$ a subbundle on $Y$ and gives a morphism
$y\mapsto(K,y)$ into the incidence variety. It lands in $Z$ by the
preceding quotient calculation and reducedness. The inverse image of
$V$ in $Z$ is reduced, since $Z$ has a smooth atlas which is a
product of $X$ with smooth varieties. Hence its projection factors
through the reduced $Y$, and the two morphisms, which are inverse on
closed points, are inverse as morphisms. In particular the
pushforward over $V$ is a closed direct image from $Y$.

\emph{Detection of the intermediate extension.}
Set $X_0=\{x\in X:\dim\ker x\le h\}$. The open part of
$G'\times(\mathfrak u+(\{0\}\times X))$ over $V$ maps smoothly and
surjectively both to $Y$ and to $X_0$. The first map is a
$P$-torsor, and the second is an open restriction of the product
projection. The construction of $b^{+h}$ proves its surjectivity.
The inverse images of the strata of type $b^{+h}$ and $b$ coincide.
The same atlas maps smoothly onto the respective quotient stacks.
Their normalized middle perversities agree on the atlas. To see
this, for a symplectic partition $b$ the centralizer dimension is
\[
 \tfrac12\left(\sum_j (b'_j)^2+\#\{i:b_i\text{ odd}\}\right).
\]
Indeed the Lie algebra is the symmetric square of the defining
module. In its nilpotent kernel a pair of distinct Jordan strings
of lengths $u,v$ contributes $\min(u,v)$ by Clebsch--Gordan, and a
single string of length $u$ contributes $\lceil u/2\rceil$ from
its symmetric square. Summing gives the displayed formula. Passing
from $b$ to $b^{+h}$ prefixes two columns of height $h$ and
preserves the number of odd parts. Thus centralizer dimensions
increase by $h^2$ on every stratum, and the corresponding
codimensions relative to the dense strata are identical.

The strict inequalities defining intermediate extension shift the
two perversities by one in opposite directions on the boundary.
These boundary modifications still agree after pullback because the
boundary strata correspond. The pullbacks of the old IC and of the
descended incidence complex agree on this atlas by construction.
Faithfully flat Gorenstein descent for both inequalities
\cite[Lemma~3.4 and Definition~3.7]{AB} and the characterization
of intermediate extension \cite[Theorem~4.2]{AB} identify the
complex on $Y$ with the intermediate extension of its dense bundle,
up to the common shift.

On a Jordan string of length $a+2$ the multiplicity space survives
unchanged in the quotient as the multiplicity space of length $a$.
The invariant forms on these spaces agree up to scalar. The new
strings of length two disappear. Thus the map on reductive
centralizers of the dense strata is the projection onto the old
factors, including their components. The resulting bundle is a
single irreducible pulled back from $\tau$. Its IC is the entire
class over $V$, hence globally by the preceding injectivity.
The distinguished AJ index computed above identifies it with the
asserted pair.
\end{proof}

\begin{theorem}[Detection of full height]\label{height:converse}
Suppose $0\le\lambda_i\le h-1$. Its ordinary orbit has exactly $h$
rows if and only if $Q_h$ is a submultiset of $\lambda$. If $k>0$
is the maximum number of disjoint copies of $Q_h$, the smallest
row has size $2k$ and its entire orthogonal representation is
trivial. Deleting the first $2k$ columns recovers the labelled orbit
of the residual index.
\end{theorem}

\begin{proof}
Sufficiency follows from Theorem~\ref{height:strip}. For necessity,
write the ordinary IC expansion in dominant AJ classes as
$\sum_\mu c_\mu A_\mu$ and associate the homogeneous polynomial
\[
 P(X)=\sum_\mu c_\mu\prod_{i=1}^n X_{\mu_i}
     \quad\text{in }\mathbb C[X_0,\ldots,X_{h-1}].
\]
For the grading of monomials by $\operatorname{wt}(X_j)=j^2$ its
highest term is a nonzero scalar times $\prod_i X_{\lambda_i}$.
Strict dominance between dominant indices strictly decreases the
squared norm. Assume the orbit has $h$ rows. Every point of the
support of the IC then has kernel dimension at least $h$.

\emph{A vanishing locus given by semisimple spectra.}
Choose $k$ distinct reciprocal pairs $z_v,z_v^{-1}$ away from
$\pm1$ and a subset $E\subseteq\{1,-1\}$. Whenever $2k+|E|<h$,
the polynomial $P$ vanishes identically on the substitutions
\begin{equation}\label{height:spectrum}
 X_j=\sum_{v=1}^k a_v(z_v^j+z_v^{-j})+\sum_{e\in E} b_e e^j .
\end{equation}
To check a coefficient of the amplitudes, let the exponents in its
degree-$n$ monomial be $m_v$ and $l_e$. Realize $z_v,z_v^{-1}$ as
eigenvalues of a semisimple $s$ on dual spaces of dimension $m_v$,
and $e$ on a symplectic space of dimension $2l_e$. Omit zero-size
blocks. The centralizer $L$ has corresponding factors
$\mathrm{GL}_{m_v}$ and $\mathrm{Sp}_{2l_e}$. The reduced fixed
nilcone is the product of their nilcones. Its regular product orbit
has two ambient Jordan strings for each general linear factor and
one for each symplectic factor. This orbit is disjoint from the IC
support even when $E$ contains both endpoints.

Apply the supported Koszul restriction of
Remark~\ref{geo:trace} and take the trace at $s$ on this regular
product orbit. This also covers the two symplectic factors when both
endpoints occur. The trace vanishes on the IC class by support, and
on $A_\mu$ it equals
$\sum_{w\in W_L\backslash W_G}(w\mu)(s)$. A left coset chooses the
positions of $\mu$ going into each block and independently chooses a
sign for each general linear position. All permutations within blocks
and the sign changes at symplectic positions are in $W_L$. This is
exactly the specified coefficient of $\prod_i X_{\mu_i}$ under
\eqref{height:spectrum}, also for repeated or zero coordinates.
Thus every coefficient of the specialized polynomial vanishes.

\emph{Divisors in moment coordinates.}
Let $t=z+z^{-1}$, and view $X_0,\ldots,X_{h-1}$ as coordinates of a
functional $L$ on polynomials in $t$ of degree at most $h-1$, by
setting $L((z^j+z^{-j})/2)=X_j$. These are basis polynomials of
successive degrees. We claim that
\[
 \Phi_h=\det(X_{|i-j|})_{0\le i,j<h}
 \qquad\text{divides }P .
\]
The Toeplitz matrix is the Gram matrix for the powers
$1,z,\ldots,z^{h-1}$, with pairing obtained by applying $L$ to
the inversion-invariant part of $f(z)g(z^{-1})$. Center the
exponents at zero. For $h=2s+1$ a basis of the even and odd
eigenspaces of inversion is given respectively by
$t^i$ ($0\le i\le s$) and $(z-z^{-1})t^i$ ($0\le i<s$).
For $h=2s$ use $(z^{1/2}\pm z^{-1/2})t^i$ ($0\le i<s$).
These spaces are orthogonal. Therefore up to a nonzero constant
$\Phi_h$ is the product of two Hankel determinants of the form
\[
 H_{r,w}=\det\bigl(L(w(t)t^{i+j})\bigr)_{0\le i,j<r},
 \qquad
 \begin{array}{c|cc}
 h &(r,w)&(r,w)\\ \hline
 2s+1 &(s+1,1)&(s,4-t^2)\\
 2s &(s,2+t)&(s,2-t).
 \end{array}
\]
The size-zero factor is one. For each positive size the moments
$y_i=L(wt^i)$, $0\le i\le 2r-2$, are independent linear
coordinates, since their defining polynomials are independent.
Their generic Hankel determinant $H_r$ is irreducible. For $r=1$
it is linear. For $r\ge2$ it is linear in $y_{2r-2}$ with leading
coefficient $H_{r-1}$. The coefficient of $y_{2r-3}^2$ in its
constant term is $-H_{r-2}$, with $H_0=1$. Since $H_{r-1}$ is
irreducible, depends only on moments through $y_{2r-4}$ and has
larger degree than $H_{r-2}$, it cannot divide the constant term.
Gauss's lemma gives irreducibility, also after adjoining the
complementary coordinates.

For any one factor, take functionals supported at $r-1$ free nodes
and at all the simple roots of $w$, with variable masses. The
modified moments for $wL$ now have a Hankel matrix of rank at most
$r-1$. The differential of this family at distinct nodes with
nonzero free masses consists of evaluations and first derivatives at
the free nodes and evaluations at the fixed roots. By Hermite
interpolation these are independent, their number being
$2(r-1)+\deg w=h-1$. The family is consequently dense in the
irreducible hypersurface $H_{r,w}=0$. Each free node lifts to a
reciprocal pair and the roots $\pm2$ lift to $z=\pm1$. After a
nonzero rescaling of the free masses this is a family in
\eqref{height:spectrum}. Therefore $H_{r,w}$ divides $P$.
For odd $h$ the two nonconstant factors have distinct degrees.
For even $h$ choose $s-1$ distinct free nodes in $(-2,2)$ and
the fixed endpoint $-2$, with positive masses. The factor for
$2+t$ vanishes, whereas the Gram determinant for $2-t$ is
nonzero by Vandermonde on all $s$ nodes. Thus the two factors
are relatively prime, proving the claim. At $h=1$ this argument
simply gives the factor $X_0$.

The weight of the term of $\Phi_h$ indexed by $\sigma$ is
$\sum_{i=0}^{h-1}(i-\sigma(i))^2$. Strict rearrangement gives
a unique maximum for the reversing permutation. Its monomial is
$\prod_{q\in Q_h}X_q$. Initial forms multiply, and so the greatest
monomial of $P$ is divisible by this one. This proves necessity.
After removing a maximum of $k$ strips the residual orbit has fewer
than $h$ rows, and restoring the strips by Theorem~\ref{height:strip}
proves the last assertions.
\end{proof}

\begin{theorem}[Determinant-marked strip]\label{height:marked}
For $\lambda$ as in Theorem~\ref{height:strip}, the index
$\lambda\cup Q_h^+$ also has orbit $p^{+h}$. Transfer $\tau$ along
the row shift as in that theorem, then tensor the factor at each
even row size by its determinant. This includes any new factor at
size two.
\end{theorem}
\begin{proof}
Repeat the incidence construction with the determinant line on
the inducing $h$-plane. Its general linear raw AJ terms are
$\mathbf1+\sigma\rho-\rho$. Their squared norms increase by the
same $h$ compared with the unmarked terms, since every
$\sigma\rho-\rho$ has coordinate sum zero. Hence the unique
norm-leading term has folded signature $Q_h^+$. The coordinates
in any such term belong to $[2-h,h]$, and $h$ can occur in at
most one position, since it requires pairing the two extreme
entries of $\rho$. Every old ambient coordinate has absolute value
at most $h-1$. Thus every raw dominant term $\xi$ satisfies
$\xi_1\le h$ and, when its rank is at least two,
$\xi_1+\xi_2\le2h-1$. Both inequalities survive triangular
conversion. The signed strip $d_{h+1}$ has extremes $h,-h$, so its
absolute multiset $Q_{h+1}$ cannot occur in any resulting IC index.
In rank one this exclusion is automatic. Lemma~\ref{height:alphabet}
at height $h+1$ and Theorem~\ref{height:converse} put every generic
orbit in $\dim\ker y\le h$. We can thus use the same injective
restriction, unique full kernel and strict intermediate-extension
argument as for the unmarked strip. Its sole change is tensoring by
the line $\det(\ker y)$, which preserves both perverse inequalities.
The kernel contains one copy of the multiplicity space for each
Jordan size. Its determinant is trivial on symplectic factors and
is the product of the determinants on all orthogonal factors.
A positive-last-coordinate irreducible of even orthogonal dimension
is induced from the two-element orbit of connected highest weights
and is unchanged up to isomorphism under determinant tensoring.
All extendible factors change sign, including $\mathrm O_1$.
The norm-leading index identifies the resulting full pair.
\end{proof}

\subsection{A square-zero calculation}\label{sq:section}
The two-column comparisons below need an independent calculation in the
orbit $(2^k,1^{2r})$. We first determine the complete ordinary
correspondence on its closure. The distinction between the two extensions
of an orthogonal highest weight enters the last letters of the calculation.

\subsubsection{The square-zero word}
Write $N=k+r$. Here $k$ is the rank of the square-zero endomorphism and $N$ is the rank of the symplectic group. The reductive centralizer is
$\mathrm O_k\times\mathrm{Sp}_{2r}$. Denote its labels by
$(\kappa,\epsilon)$ and $\nu$, respectively, as in \S\ref{c:labels}.
Put $p=\#\{i:\kappa_i>0\}$ and $h=k-2p$.
Only the positive coordinates of $\kappa$ enter the paired terms.
For $1\le i\le p$ and $1\le j\le r$ set
\[
 \begin{aligned}
  t_i&=\lceil\kappa_i/2\rceil,&s_i&=\lfloor\kappa_i/2\rfloor,
    & c_i&=k+1-2i,\\
  \beta_j&=\nu_j+r+1-j,& J_i&=\#\{j:\beta_j<t_i\},
    & f_j&=\#\{1\le i\le p:t_i\le\beta_j\}.
 \end{aligned}
\]
For $h>0$ define $b\in\{0,1\}$ by $b\equiv\epsilon+r\pmod2$ and let
$Q_h^{(b)}$ be the sorted absolute values of $2\rho_{\mathrm{GL}_h}+b\mathbf1$.
Thus $Q_h^{(0)}=Q_h$ and $Q_h^{(1)}=Q_h^+$. For $h=0$ the residual
list is empty and $b$ is immaterial. This convention also covers $k=0$.

\begin{proposition}\label{sq:parser}
The ordinary dominant weight $x$ of this pair is the decreasing sort of
\begin{equation}\label{sq:forward}
 \begin{split}
 &\{\nu_j+2(r+1-j)+h+2f_j:1\le j\le r\}\\
 &\quad\sqcup\bigsqcup_{i=1}^p\{t_i+c_i+J_i,\ s_i+c_i+J_i\}
       \sqcup Q_h^{(b)}.
 \end{split}
\end{equation}
For such an $x$, set $y_z=x_z+z-N$ for $1\le z\le N$.
Read a pair when the current letter is at least one and is followed
by a weakly larger letter. Otherwise read a singleton if the current
letter is at least two. The remainder is an alternating binary word.
If there are $p$ pairs and $h$ remaining letters, the number of
size-two Jordan rows is $2p+h$.
\end{proposition}

\noindent The proof is given in Appendix~\ref{c:extra-sq-parser}.

\subsubsection{Two gapped columns}
Call a list gapped if successive entries, in decreasing order, differ
by at least two. For a gapped positive list $A$, let $q(A)$ be the
largest $q$ such that $1,3,\ldots,2q-1$ all occur in $A$.
Set $q(\varnothing)=0$.

\begin{lemma}\label{sq:twocol}
A single gapped positive column of height $H$ has ordinary orbit
$(1^{2H})$ if its minimum is at least two, and $(2,1^{2H-2})$ if
its minimum is one. If $A,B$ are gapped positive columns with
$H=|A|>L=|B|$, the sorted union has square-zero orbit with $k$
size-two rows, where $k\le2L+1$. If $q(A)\le q(B)$, then $k\le2L$.
Deleting a final one from each column and subtracting two from their
remaining entries lowers $k$ by two whenever both final ones exist.
For every $m\ge1$, shifting both columns up by $m$ and adjoining
$Q_m$ increases the number of twos by exactly $m$.
\end{lemma}
\noindent The proof is given in Appendix~\ref{c:extra-sq-twocol}.

At a floor cutoff the two columns admit an even more explicit signed
packing. For odd $s\ge1$ let $P=(m+s,m+s-2,\ldots,m+1)$ and let
$P^-$ omit its largest entry. With $m\ge0$ and $d_0$ empty, the
following are identities of decreasing lists:
\[
 (P,d_m,-\operatorname{rev}P)=d_{m+s+1},\qquad
 (P,d_m,-\operatorname{rev}P^-)=d_{m+s}+\mathbf1.
\]
Indeed both sides have step two and the same extrema. For $m=0$
the join from $1$ to $-1$ has step two whenever both signs occur.
Thus the ordinary general-linear zero-orbit modules used with the
full and punctured ladders are respectively the trivial module and
the determinant, including the case in which $P^-$ is empty.

\begin{proposition}\label{sq:rectangle}
Let $m,h\ge1$ and $b\in\{0,1\}$. Form a low list $T$ from $m-1$
copies of $Q_h$ and one copy of $Q_h^{(b)}$. For a gapped column
$C=(C_1,\ldots,C_s)$ with minimum at least $h+2$, the ordinary
orbit at $C\sqcup T$ is $((2m)^h,1^{2s})$. Its orthogonal factor
has character $\det^{b+s}$, and its symplectic factor has coordinates
$C_j-h-2(s+1-j)$. When $C$ is empty only the orthogonal character
$\det^b$ remains.
\end{proposition}
\begin{proof}
The pure low pair has rectangle $((2m)^h)$ and character $\det^b$.
Indeed grow the empty orbit by $m-1$ unmarked strips of height $h$,
then one strip of parameter $b$, using the bounded full-height
Theorems~\ref{height:strip} and~\ref{height:marked}. The index prior to the last addition
has cap $h-1$. This use of full-height growth is independent of the
later gluing induction. This proves the result if $C$ is empty.
Otherwise put $\nu_j=C_j-h-2(s+1-j)$, which is dominant
and nonnegative by hypothesis. In \eqref{sq:forward} take $k=h$,
$\kappa=0$, $r=s$, $\epsilon\equiv b+s\pmod2$. The mixed square-zero
pair $((2^h,1^{2s}),\det^{b+s}\boxtimes V_\nu)$ then has index
$C\sqcup Q_h^{(b)}$. Use it as a symplectic center, and take a
trivial zero-orbit class on each of $m-1$ factors $\mathrm{GL}_h$.
The upper-support bound adds two to the first $h$ rows for each factor,
giving the asserted partition. For the lower bound, restrict to
$\mathrm{GL}_s\times\mathrm{Sp}_{2mh}$ using $C$ on the first factor
and $T$ on the second. Gaps imply that the $\mathrm{GL}_s$ orbit is
the point, and the low factor has the rectangle just computed. The
embedded product orbit has the required $2s$ extra singleton rows.
Thus both bounds agree. The strict highest-face calculation at this
cut subtracts $s+1+h$ from the size-one general-linear label
$C_j-(s+1-2j)$ and twists the orthogonal rectangle label by
$\det^{F_{2m}(1^s)}=\det^s$. This gives the displayed full pair.
\end{proof}

\subsection{The ordinary correspondence on strictly positive weights}
\label{sec:positive}

For a positive weakly decreasing list $w$, form its type $A$ diagram
on the entries of $w$ itself. Write $a$ for its shape, $m_e$ for
the number of rows of length $e$, and $\kappa^{(e)}$ for the
decreasing list of their labels. Put
\[
 R_e=\kappa^{(e)}-\bigl(F_e(a)+(e\bmod 2)\bigr)\mathbf1,
 \qquad
 S=\{e\text{ odd}:m_e>0,\ (R_e)_{m_e}=-1\}.
\]
In each physical column $C_j$, denote the number of entries by $h_j$.
For an entry $y$ in position $u$ from the top define its
\emph{allocation} to be
\[
 A(y)=y-1-2(h_j-u).
\]
Positivity and the gaps of at least two imply $A(y)\ge0$.
The type $A$ label of a row of length $e$ is the sum of its entries
after subtracting $h_j+1-2u$ from each physical entry. Since
$F_e(a)=\sum_{j\le e}h_j$, the coordinate of $R_e$ for this row
is $\sum A(y)-(e\bmod 2)$. Call a row with all allocations zero a
\emph{floor row}. Thus $S$ detects exactly the odd lengths with a floor
row. We continue to use $D(a)=a\sqcup a$, and use $\sqcup$ for
multiset union.

\begin{theorem}[Strictly positive weights]\label{pos:theorem}
The orbit at $w$ is obtained from $D(a)$ by replacing one pair
$(e,e)$ with $(e+1,e-1)$ at each $e\in S$, discarding a zero part.
Its connected tuple at an unsplit odd size is $R_e$. At a split odd
size, delete the last entry of $R_e$ and add one to every remaining
entry. At an even size, append zeros to $R_e$ to reach half the
orthogonal dimension, rounded down. Whenever the orthogonal factor
has a reflection bit, it is
\begin{equation}\label{pos:parity}
       \epsilon_e=\sum_{f<e,\ f\ {\rm odd}}m_f\pmod 2 .
\end{equation}
A size absent from $a$ has an empty initial tuple.
\end{theorem}

We prove Theorem~\ref{pos:theorem} together with
Proposition~\ref{glue:unmarked} below. In both problems we compare
the same pairs of columns. For a positive weight we can place the
columns on opposite sides of zero. In the presence of a strip, we
place the entries of the strip between them. We need two facts about
the columns before making this comparison.

\subsubsection{Optimal column packings and a cut through a floor row}

\begin{lemma}\label{pos:packing}
For an arbitrary integral list of shape $a$ in type $A$, the maximum
number of entries that can be packed in $j$ columns of internal
gaps at least two is $F_j(a)$. In the alternating peeling of
consecutive clumps, either end may be chosen on a clump of even length.
This freedom preserves the optimum at every prefix of the peeling.
\end{lemma}
\noindent The proof is given in Appendix~\ref{c:extra-pos-packing}.

\begin{lemma}\label{pos:cut}
A floor row of length $d$ is constant, say $s=2p+1$. Split the
coordinate list into $U$ of entries greater than $s$ and $L$ of entries
at most $s$. With $c,b$ their respective type $A$ shapes, one has
$a=c\sqcup b$. The diagram of $L$ consists of the physical rows of
the original diagram starting at or below the row beginning with $s$,
with their allocations unchanged. It has $p+1$ rows, every row has
length at least $d$, and some row has length exactly $d$.
\end{lemma}
\noindent The proof is given in Appendix~\ref{c:extra-pos-cut}.

\subsection{Gluing high coordinates above unmarked strips}
\label{sec:unmarked-gluing}

Fix a positive integer \(h\), a list \(\eta\) with entries in
\([0,h-1]\), and its ordinary symplectic pair \((\delta,\tau)\). Empty
lists have the empty pair. Assume \(\ell(\delta)<h\) and assume the
following orbit identity for this particular base and every high list \(U\):
\begin{equation}
 \operatorname{orb}_C(U\sqcup\eta)
      =D(\operatorname{shape}_A(U))\sqcup\delta,
       \qquad \min U\ge h+1 .
 \label{eq:glue-stability}
\end{equation}
Unions of weights and partitions denote decreasing multiset unions.
The uniformity in \(U\) includes every sublist that will occur below.
The hypothesis involves only the orbit. In the next stage of the
proof it will be established by induction on \(h\).

\begin{proposition}[Unmarked gluing]\label{glue:unmarked}
Let \(k\ge0\), \(M=2k\), and \(L=\eta\sqcup kQ_h\). Write
\((\alpha,\sigma)=\gamma_C^{-1}(L)\). For \(k>0\), \(\alpha\) is
\(\delta\) padded to \(h\) rows and increased by \(M\) in each row.
The old factors move with the rows, and the new size-\(M\) factor is
trivial. For \(k=0\), use \((\delta,\tau)\).
Let \(U\) have entries at least \(h+1\), and let \((a,\kappa)\)
be the ordinary type A pair of \(v=U-h\). Subtracting scalars
entrywise, set
\begin{align}
 R_e&=\kappa^{(e)}-F_e(a)-(e\bmod 2),&
 T_e&=R_e+he-F_e(\alpha).                              \label{eq:glue-RT}
\end{align}
Start with \(D(a)\sqcup\alpha\). For every odd \(e<M\) with a
nonempty \(R_e\) ending in \(-1\), replace one pair \((e,e)\) by
\((e+1,e-1)\), dropping a zero. This gives the ordinary orbit \(\beta\)
of \(U\sqcup L\).

At each split size, delete the last entry of \(T_e\) and increase every
remaining entry by one. At all other sizes use \(T_e\) itself. Concatenate
the resulting tuple with the connected coordinates of \(\sigma_e\),
and fill any extra orthogonal slots with zeros. Whenever an even factor
of \(\beta\) has a reflection bit, its bit is
\begin{equation}
  \epsilon_e(\sigma)+F_e(a)\pmod 2 .
  \label{eq:glue-bit}
\end{equation}
Here an absent old factor contributes zero. An old even-dimensional
orthogonal factor with positive last coordinate remains even-dimensional
with positive last coordinate, so its nonexistent bit is never required
by the formula.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{pos:theorem} and Proposition~\ref{glue:unmarked}]
For \(h>0\) the assertion on \(L\) follows by iterating
Theorem~\ref{height:strip}. The cap on its index remains \(h-1\).
When \(k=0\), the assumed equality \eqref{eq:glue-stability}
already gives the orbit formula.

For a strictly positive weight \(w\), set \(U=v=w\), \(h=0\),
and take \(\eta,L,\delta,\alpha\) empty. Choose an even integer
\(M=2k\) strictly larger than every row length of \(a\). Here
\(d_0=Q_0=\varnothing\), so the choice of \(M\) adds no entries.
The two conclusions
now agree. Indeed \(T_e=R_e\), every odd floor length is less
than \(M\), and for even \(e\) the parity of \(F_e(a)\) is the
number of shorter odd rows modulo two. We impose no stability
hypothesis at height zero. For \(k>0\) the orbit argument uses
\eqref{eq:glue-stability} only to handle the suffix beyond column
\(M\), which is empty at height zero.

We first determine the orbit for \(k>0\) and then identify the
bundle in all cases. An empty high list simply returns
\((\alpha,\sigma)\).

\smallskip\noindent\emph{The enclosure at each prefix.}
Let \(C_j\) be the \(j\)th Achar column on \(v\), let \(H_j=|C_j|\),
and extend the column sequence by empty columns. Translation by \(h\)
preserves the order, peeling, and attachment of the columns. Put
\[
 B=D(a)\sqcup\alpha,\qquad
 c_j=B'_j=2H_j+\alpha'_j,\qquad
 P_r(p)=\sum_{i=1}^r p_i=\sum_j\min(r,p'_j).
\]
The partial-Levi lower bound gives \(P_r(B)\le P_r(\beta)\) for every
\(r\), since \(U\) has type A shape \(a\). For upper bounds we use
parabolic induction as in Proposition~\ref{geo:bounds}. A zero-orbit
\(\mathrm{GL}_b\) block contributes two columns of height \(b\) to
the raw general linear upper partition. In fact the two diagonal
blocks of a self-dual flag each contribute \((1^b)\) to its rowwise
sum. A strictly decreasing signed list with gaps at least two is an
index on the zero orbit of its general linear group because subtracting
\(2\rho\) gives a dominant weight. This lets us assign two high
columns to opposite signs around an unmarked block. More precisely,
for two column numbers \(i,j\), form the single signed list
\[
     (C_i+h),\quad d_h,\quad -\operatorname{rev}(C_j+h).
\]
When \(h>0\) the middle list has extremities \(h-1\) and \(1-h\).
Every positive high entry is at least \(h+1\), so both joins have gaps
at least two. For \(h=0\) the positive and negative entries differ
by at least two across the single join.
The signed list is therefore a point-orbit index, and its absolute
values use exactly the two original columns and one copy of \(Q_h\).
Its upper contribution has two equal heights \(H_i+H_j+h\), the
average of \(2H_i+h\) and \(2H_j+h\). When both old heights are on
one side of \(r\), averaging preserves their total contribution to
\(P_r\). All assignments used below give the required ambient index
by the unique greatest-norm term in parabolic induction.

For \(1\le r\le c_M\) we necessarily have \(h>0\), since
\(c_M=0\) in the strictly positive case. Consecutively pair the first
\(M\) high columns around the \(k\) copies of \(d_h\). Both heights in every pair are
at least \(r\). The central symplectic group receives \(\eta\) and the
high entries from columns after \(M\). Removing an even number of
columns restarts Achar peeling with its original parity, so the
type A shape of this suffix has column heights \(H_{M+j}\). By
\eqref{eq:glue-stability} the actual central orbit has heights
\(2H_{M+j}+\delta'_j=c_{M+j}\). We have obtained an upper bound
equal to \(P_r(B)\).

Now take \(r>c_M\), so \(r>h\). Give each symbol of \(\eta\) and
each high symbol after column \(M\) a separate \(\mathrm{GL}_1\)
block. These contribute two boxes per symbol, precisely the total
mass \(\sum_{j>M}c_j\), all of which is counted at this prefix.
Pairing the first \(M\) columns consecutively around the \(d_h\)'s
now gives equality except possibly at a strict crossing
\begin{equation}
          2H_{d+1}+h=c_{d+1}<r<c_d=2H_d+h
                      \quad\text{at an odd }d<M.             \label{eq:glue-cross}
\end{equation}
At fixed \(r\) there is at most one such \(d\), by monotonicity.
Since \(H_d>H_{d+1}\), the integer \(d\) is a row size of \(a\).

To bound a crossing, choose any \(t\le d\). Give the three lists
\((C_t+h),(C_{d+1}+h),Q_h\) to a central symplectic group. Pair
the remaining \(d-1\) columns through \(d\) among themselves and
the remaining \(M-d-1\) columns after \(d+1\) among themselves,
using an unmarked block in every pair. This gives \(k-1\) pairs
outside the center, with empty blocks omitted. Every such pair lies entirely on one side
of \(r\) and therefore contributes its baseline prefix.
Write \(H=H_t\) and \(l=H_{d+1}\), with \(H>l\). By the
two-column square-zero calculation of Lemma~\ref{sq:twocol}, the
central orbit has \(K=h+k_0\) rows of length two, where \(k_0\)
is the number of twos for \(C_t\sqcup C_{d+1}\) and
\(k_0\le 2l+1\). For \(h=0\) we use the two columns directly,
without the shift in that lemma. The two column heights in this central orbit are
\(2(H+l+h)-K,K\). At the crossing their contribution is at most
\(r+K\le r+2l+h+1\). Their baseline was exactly \(r+2l+h\).
Consequently \(E(r)=P_r(\beta)-P_r(B)\) vanishes except inside the
blocks described by \eqref{eq:glue-cross}, where \(0\le E(r)\le1\).
On a block of equal row size \(d\), its first differences are the
weakly decreasing integers \(\beta_i-d\). Because \(E\) is zero
at both endpoints, a nonzero excursion has first difference \(+1\)
at the first row, \(-1\) at the last, and zero otherwise. Thus only
one pair at each such odd size can split, and every allowed
modification is of the asserted form.

\smallskip\noindent\emph{Which crossings split.}
For a positive gapped column \(C\) let \(q(C)\) be the length of its
bottom ladder \(1,3,\ldots,2q(C)-1\), with \(q(\varnothing)=0\).
If every \(C_t\) through \(d\) has a longer bottom ladder than
\(C_{d+1}\), then \(s=2q(C_{d+1})+1\) occurs at the floor in
every one of the first \(d\) columns. Here the floor condition means
that the centered allocation \(y-1-2\#\{\text{cells below }y\}\)
vanishes. These entries attach to each other. The even column \(d+1\)
contains neither \(s\) nor its potential child \(s-1\). Indeed the
ladder there stops before \(s\), and either \(s=1\) or the column
already contains \(s-2\). Hence a floor row ends at \(d\).
An odd row of length \(d\) is a floor row exactly when its residual
in \(R_d\) is \(-1\), since the residual is its sum of nonnegative
centered allocations minus one. In the absence of such a row choose
\(t\le d\) with \(q(C_t)\le q(C_{d+1})\). The sharper bound in
Lemma~\ref{sq:twocol} is \(k_0\le2l\), so the preceding construction
gives \(E(r)=0\) throughout this block. This excludes its split.

Conversely fix a floor row of odd length \(d<M\). Its entries are
constant, say \(s=2p+1\). Cut the list \(v\) into entries at most
\(s\) and entries greater than \(s\). Write \(b,c\) respectively
for their type A shapes. The floor-cut argument
of Lemma~\ref{pos:cut} yields \(p+1\) low rows, all reaching \(d\)
and at least one ending there, and
\(F_d(a)=F_d(b)+F_d(c)\). In particular, the low input has at least
\(d\) letters. Combine its actual translated entries with the same
\(L\), and let \(\beta_0\) be the resulting ordinary orbit. The
enclosure just proved applies to this input too. If it did not split at
\(d\), it would contain a pair \((d,d)\), and
\[
    F_d(\beta_0)=2F_d(b)+F_d(\alpha)
               =2d(p+1)+hd .
\]
Indeed every split at a different width leaves \(F_d\) unchanged.
The repeated-row inequality of Lemma~\ref{geo:width} requires the
sum of the largest \(d\) coordinates of this input to be at least
\(F_d(\beta_0)-d+1=d(s+h)+1\), whereas every coordinate is at most
\(s+h\). Thus the low orbit splits at \(d\).

Give the remaining high sector to a general linear factor. Partial-Levi
restriction supplies \(D(c)\sqcup\beta_0\preceq\beta\). For a
partition \(p'\) of fixed total mass the function
\[
  |p'|-F_d(p')=\max_{r\ge0}\{P_r(p')-rd\}
\]
is increasing in dominance order and additive under multiset union.
By the width additivity at the cut, its value on this lower bound
exceeds its value on \(B\) by one. Within the enclosure only the
split at \(d\) can increase it. This proves that precisely the
claimed pairs split, at all ranks, before determining any bundle.

\smallskip\noindent\emph{The generic character at a strict cut.}
We prove the label assertion by induction on the number of input
coordinates, for fixed \(\eta,h\) and all admissible \(k,U\).
At height zero we allow any even cutoff strictly beyond the last
occupied column. If \(k=0\), or if \(v\) has no floor row, the embedded orbit for
\(\mathrm{GL}(U)\times\mathrm{Sp}(L)\) is already the open orbit.
Here \(\mathrm{GL}(U)\) denotes the group of rank equal to the number
of entries in \(U\). The symplectic notation has the analogous rank
convention. Apply the strict-face formula of Proposition~\ref{geo:face}.
Translation adds \(he\) to each type A label of length \(e\).
The head exponent to subtract is
\(F_e(a)+(e\bmod2)+F_e(\alpha)\), so the leading connected
coordinates are \(T_e\). The tail gives the remaining coordinates
and its reflection is twisted by \(F_e(a)\). When the tail vanishes
at an even size the final head coordinate is positive. Indeed, for
even \(e\) every entry of \(R_e\) is positive in the absence of
floor rows, and in the case \(k=0\) we have
\(he-F_e(\delta)\ge e\). Every necessary bit has therefore
been recovered. For an empty tail the same strict-face statement
is read on the full Siegel Levi.

Suppose now that \(k>0\) and there are floor rows. Among the
physically lowest floor representatives of the different lengths take
one with largest first entry \(s\). If some entry of \(v\) is greater
than \(s\), split off those larger entries as the head, of shape \(c\).
The remaining entries have shape \(b\). The physical floor-cut lemma
gives \(a=c\sqcup b\), with every floor size represented in the
lower diagram and with unchanged centered allocations there.
The already proved orbit rule consequently gives
\(\beta=D(c)\sqcup\beta_b\), where \(\beta_b\) is the ordinary
orbit of that lower high list, translated by \(h\), together with
\(L\). Denote the common truncated split set by \(S\). For every
\(e\),
\[
     F_e(\beta_b)=2F_e(b)+F_e(\alpha)-\mathbf{1}_{e\in S}.
\]
In the unshifted type A comparison the head tuple is the first
\(m_e(c)\) entries of \(\kappa^{(e)}\), increased by \(F_e(b)\).
The low tuple is the remaining entries decreased by \(F_e(c)\).
Subtracting the symplectic head exponent from the translated head
tuple therefore gives
\[
 \begin{split}
  &\operatorname{first}_{m_e(c)}(\kappa^{(e)})+F_e(b)+he
      -F_e(c)-(e\bmod2)-F_e(\beta_b)\\
  &\hspace{3em}=\operatorname{first}_{m_e(c)}(T_e)+\mathbf{1}_{e\in S}.
 \end{split}
\]
For the smaller high list, the original residuals are likewise the
remaining entries of \(R_e\). Induction gives its entire bundle.
It contains the last residual to be deleted at a split and all
extra zero slots. The strict symplectic face appends its connected
coordinates and twists the even tail by \(F_e(c)\). For even \(e\),
\(F_e(c)\bmod 2\) is the number of odd rows of \(c\) shorter than
\(e\), counted with multiplicity. Adding the analogous count for
\(b\) gives \eqref{eq:glue-bit}.

For clarity, if the lower orbit has no factor at an even \(e\), an
incoming split or an old size-\(e\) factor would have put a row
there. Nor can an even floor endpoint of the bare high diagram
be lost, since the lower diagram contains a representative of
every floor size. Hence the head has positive last coordinate whenever
this entire tail is absent. A positive-last, even-dimensional old
orthogonal factor can occur only above \(M\) because below \(M\) there are
no old rows and at \(M\) the old factor is trivial. At \(e>M\)
no split can supply a new row and the parity of the multiplicity
is unchanged. Concatenation preserves its positive endpoint.
This accounts also for ties between the high and low coordinates,
since the strictness used for the highest face is at the input cut.

\smallskip\noindent\emph{The full-kernel case of the cutoff.}
It remains that \(s=\max v=2p+1\). Write \(d\) for the length of
the selected row. In each of the first \(d\) columns every cell is
on the complete floor ladder \(s,s-2,\ldots,1\). All \(p+1\)
physical rows reach \(d\). No other row can end at \(d\), for it
would be a lower floor representative of that same size. Thus \(d\)
is uniquely shortest. For \(d\ge2\) the first two columns are
identical complete ladders. For \(d=1\) the others all reach the
second column, and positivity and the gap-two condition force the
children of \(s-2,\ldots,1\) to retain their values. The second
column then omits exactly \(s\). It is empty for \(s=1\).
The translated first column, one \(d_h\), and the opposite translated
second column concatenate to
\[
  \begin{cases}
       d_g, &g=h+s+1,\quad d\ge2,\\
       d_g+1, &g=h+s,\quad d=1 .
  \end{cases}
\]
These are the two ladder identities preceding
Proposition~\ref{sq:rectangle}, including \(h=0\).
They give the point-orbit indices of the trivial
and determinant representations of \(\mathrm{GL}_g\), respectively.

After removing these two high columns and the one strip, let
\(\alpha^-\) be \(\alpha\) shortened by two in every row with zeros
discarded. The remaining low index is \(\eta\sqcup(k-1)Q_h\), with
precisely this orbit and the transported old label. Restarting the
high peeling gives its previous suffix with all lengths shortened by
two. Each surviving floor decision at size \(e\ge3\) is exactly the
old one at \(e\) translated to \(e-2\) because both removed columns had
zero centered allocations, and \(e<M\) is equivalent to
\(e-2<M-2\). A length-one row disappears with only its first
cell removed. It is unique when present and it
splits, since \(M\ge2\). In that event its contribution upstairs
is a size-two row. Thus the smaller orbit is obtained from
\(\beta\) by subtracting two
from each row and deleting zeros. Indeed, at positive height and
\(k=1\) the shorter rule is just \eqref{eq:glue-stability}. At
height zero every surviving length is strictly less than \(M-2\),
so the shorter positive weight again has a valid cutoff. If
\(M=2\) at height zero the shorter weight is empty.
The orbit \(\beta\) has exactly
\(g\) rows, all of length at least two. In fact there are \(h\) low rows
and twice \(p+1\) high rows, with one lost just for the split singleton.

Induce the indicated \(\mathrm{GL}_g\) point class times the actual
smaller symplectic IC class. Its unique leading AJ index is the
original input, and its support is bounded above by adding two to the
first \(g\) rows of the smaller orbit, padded with zeros. This upper
orbit is exactly \(\beta\). Over that orbit the incident isotropic
\(g\)-plane is killed by the operator \(x\), hence equals its
\(g\)-dimensional kernel. The Jordan strings of length at least two
give \(\ker x\subset\operatorname{im}x=(\ker x)^\perp\).
The regular kernel subbundle gives the inverse flag section over the
orbit. Its perpendicular quotient shortens every string by two.
Consequently the generic pushforward is the smaller irreducible
bundle pulled back along the projection on the surviving multiplicity
groups, tensored in the second case by \(\det(\ker x)\).
This is a single irreducible bundle. The ambient IC of the original
index occurs with nonzero coefficient by the leading term argument
and has this open orbit by the orbit calculation. On that orbit the
characters of distinct irreducibles are independent. Its bundle
must therefore be the one just computed.

Finally
\[
       F_e(\alpha)=2h+F_{e-2}(\alpha^-),\qquad e\ge2,
       \qquad F_0=0 .
\]
Thus the correction \(he-F_e(\alpha)\) is unchanged under simultaneous
shortening by two. The shorter induction uses the same \(h\) even for
\(k=1\). The zero centered allocations in the removed columns leave
the bare residual unchanged at surviving sizes. The size-two factor
that disappears has zero connected coordinates because its original high
values were all on the floor, and any low rows of length two came
from padding. The determinant of the kernel on each even factor is
its ordinary determinant, since each multiplicity space occurs once
in the kernel. The odd-size groups are symplectic and act with
determinant one. The count of odd halfrows shorter than \(e\) loses
exactly the singleton for \(d=1\), and loses none for \(d\ge2\).
This gives precisely the sign change just obtained, including at
the disappearing size two. The strict cut removes a nonempty high
sector. The full-kernel step removes at least the first high column,
even at height zero. Both reduce the input rank, completing the
induction.
\end{proof}

\begin{corollary}[Weights on the fundamental rays]\label{cor:c-rays}
Let \(\omega_j=(1^j,0^{n-j})\) be a fundamental weight of
\(\Sp_{2n}\). Write \(j=2a+b\) with \(b\in\{0,1\}\), and put
\(M=2(n-j)\). In the following partitions, sort the parts and
omit zeros.

The weight \(\omega_j\) belongs to the orbit \((2n-2a,2a)\).
Its bundle is trivial for \(b=0\). For \(b=1\) it is the sign
character on the larger row and trivial on the other factor.

For \(m\ge2\), the orbit of \(m\omega_j\) is
\[
 \begin{cases}
    (M,j+1,j-1),&m=2,\ b=1,\ j<M,\\
    (M,j,j),&\text{otherwise}.
 \end{cases}
\]
In the first case all connected coordinates vanish. In the second
case the sole connected coordinate, at size \(j\), is
\[
          j(m-1)-\min(j,M)-b .
\]
In both cases each required reflection bit at an even size \(e\)
equals \(b\,\mathbf1_{e>j}\).
\end{corollary}
\begin{proof}
For \(\omega_j\), begin with \(n-j\) copies of \(Q_1=(0)\).
If \(b=1\), adjoin \(Q_1^+=(1)\). Then adjoin \(a\) copies of
\(Q_2=(1,1)\). Theorems~\ref{height:strip} and~\ref{height:marked}
give the two row lengths and the sign.

For \(m\ge2\) take \(h=1\) and \(\eta=\varnothing\) in
Proposition~\ref{glue:unmarked}. The stability hypothesis follows
from Theorem~\ref{pos:theorem}, since a list with minimum at least
two has no floor rows. The \(n-j\) zeros give the low row of
length \(M\). The high list after subtracting one is constant,
so its type A diagram has one row of length \(j\) and sum
\(j(m-1)\). Thus \(R_j=j(m-2)-b\). The criterion \(R_j=-1\)
and \(j<M\) gives the first case. The formulas for \(T_j\) and
the reflection bits give the remaining assertions.
\end{proof}

For instance, the two threes for \((2,2,2,0)\) remain intact
because \(M=2\). For \((2,2,2,0,0)\) one has \(M=4\), so the
threes split. The two orbits are \((3,3,2)\) and \((4,4,2)\).
In the second orbit the new four joins the old four, and the
size-four factor carries the determinant character of \(\mathrm O_2\).

\subsection{The geometric induction at a missing coordinate}
\label{sec:induction}
For a multiset of nonnegative coordinates $V$ let $P(V)$ denote the
partition of its ordinary symplectic LV pair and $A(V)$ the partition
of its type~A pair. Unions of multisets of coordinates and of rows are
written $\sqcup$. Translating every entry by the same integer preserves
$A(V)$ and shifts a size-$e$ general linear row label by $e$ times
that integer. We use the empty partition and the trivial group in
rank zero. For $g\ge1$ consider the following property of a low
multiset $R$ with entries in $[0,g-1]$:
\begin{equation}
 \ell(P(R))<g,\qquad
 P(H\sqcup R)=D(A(H))\sqcup P(R)
 \label{ind:stability}
\end{equation}
The second assertion holds for every multiset \(H\) with entries at least
\(g+1\).  The universal quantifier permits different high lists in different
support estimates for the very same low representation.

\begin{lemma}[The marked join]\label{ind:marked}
Suppose $Q_g$ is not contained in $R$ and $R$ satisfies
\eqref{ind:stability}. Let
\[
 L= R\sqcup kQ_g\sqcup Q_g^+,\qquad M=2(k+1),\qquad k\ge0.
\]
Put $\alpha=P(L)$ and let $\sigma$ be its full bundle label.
Let $H$ have entries at least $g+1$. If $H$ is nonempty, suppose the
first column of the type~A diagram of $H-g$ omits~$1$. Then
\begin{equation}
 P(H\sqcup L)=D(A(H))\sqcup\alpha.          \label{ind:marked-orbit}
\end{equation}
Write $(a,\kappa)=\gamma_A^{-1}(H-g)$ for the high pair when $H$
is nonempty. At each size $e$, the initial connected coordinates are
the entries of
\begin{equation}
 \kappa^{(e)}-F_e(a)-(e\bmod2)+ge-F_e(\alpha).    \label{ind:marked-label}
\end{equation}
Append the connected coordinates of $\sigma$ at this size. Every
required orthogonal reflection bit is its low bit plus $F_e(a)$ modulo
two. The assertion with empty $H$ returns $(\alpha,\sigma)$.
\end{lemma}

\begin{proof}
Write $\delta=P(R)$. By $k$ applications of Theorem~\ref{height:strip} with the trivial line followed by one application of Theorem~\ref{height:marked} with the determinant line,
$\alpha$ is obtained by padding $\delta$ to $g$ rows and raising
each row by $M$. Indeed all the intermediate unmarked indices stay
in $[0,g-1]$. The low representation is transported from $R$ on
the old factors. The new factor, if one appears, starts with the trivial
representation. The last step tensors all even-size factors with
their determinant. This describes $\sigma$ even for a nontrivial
connected representation on $R$.

The partial-Levi lower bound applied to the general linear block
$H$ and the symplectic block $L$ gives the right side of
\eqref{ind:marked-orbit} as a lower bound in dominance. We establish
the converse bound at each row prefix $r$ separately. Let $C_i$ be
the physical columns of the diagram for $H-g$, translated back up by
$g$, and write $u_i=|C_i|$, padding with empty columns. Thus
$u_i=a_i'$. The decreasing column heights of the proposed ambient
partition are
\[
 c_i=2u_i+\alpha_i',\qquad
 \alpha_i'=g\ (i\le M),\qquad \alpha'_{M+i}=\delta_i'\ (i\ge1).
\]
Its first $r$ rows contain $\sum_i\min(r,c_i)$ boxes. Each support
upper bound below is obtained by ordinary parabolic induction. A
signed general linear block of $v$ letters with successive gaps at
least two has the zero orbit $(1^v)$. Its contribution to the
ambient rowwise addition bound consists of two columns of height $v$.

Suppose first that $r\le c_M$. Group the first $M$ high columns in
successive pairs. In the pair $C_1,C_2$ take the signed general linear
block with entries $C_1$, then $d_g+\mathbf1$, then the negatives of
$C_2$ in reverse order. Its unsigned signature accounts for one marked
strip. At the upper interface the least entry of $C_1$ is at least
$g+2$ and the largest middle entry is $g$. At the lower interface
the least middle entry is $2-g$ and the opposite high entries are
at most $-g-1$. Both interfaces have gaps at least two. For every
other pair use $d_g$, with extrema $g-1$ and $1-g$. Both gaps are
again at least two. For a pair $i,i+1$ the two upper-bound columns
have common height $g+u_i+u_{i+1}\ge c_{i+1}\ge r$. They contribute
$2r$, exactly the desired prefix. A vanished high column entails
no interface condition. In the remaining central symplectic factor
place $R$ and all high symbols surviving these $M$ peels. Because
$M$ is even, peeling the remaining symbols starts with the same
top-first orientation as the original suffix, and the remaining
column heights are $u_{M+i}$. All of its high entries still exceed
$g$. By \eqref{ind:stability} its canonical orbit has precisely
the desired suffix heights $2u_{M+i}+\delta_i'$. This gives
equality at $r$.

Now take $r>c_M$. Every target column after $M$ is shorter than $r$,
so putting each letter of $R$ and each post-$M$ high symbol in its
own $\mathrm{GL}_1$ block contributes exactly the total suffix mass
$|\delta|+2\sum_{i>M}u_i$. Let $d$ denote the number of indices
$i\le M$ with $c_i\ge r$. Then $0\le d<M$ and $r>g$. The desired
contribution from the first $M$ columns is
\begin{equation}
 dr+(M-d)g+2\sum_{d<i\le M}u_i .                 \label{ind:prefix}
\end{equation}
If $d$ is positive and even, pair the first $d$ columns as before,
putting the marked block in the first pair. They contribute $dr$.
Place each remaining $d_g$ in its own general linear block and
each remaining high symbol in a $\mathrm{GL}_1$. The scalar blocks
contribute $(M-d)g$, as $g<r$. The singleton blocks supply the last
sum. If $d=0$, also leave the marked block on its own. Its general
linear zero orbit has the same size as an unmarked block, so this
argument still gives \eqref{ind:prefix}.

If $d$ is odd, pair columns $2,3$ through $d-1,d$ over $(d-1)/2$
unmarked strips. They contribute $(d-1)r$. There remain
$(M-d+1)/2$ strips, one of them marked. Place them with $C_1$ in
the symplectic center. Before adding $C_1$ their orbit is a rectangle
of height $g$ and width $M-d+1$, with determinant at its
orthogonal factor, by successive unmarked growths followed by a marked one on the empty base.
Within $C_1$ the gaps are at least two and the smallest entry is
at least $g+2$. The rectangle-with-singletons calculation of Proposition~\ref{sq:rectangle} therefore
gives that same rectangle together with $2u_1$ singleton rows.
Its first column has height $g+2u_1=c_1\ge r$ and each of its
other $M-d$ columns has height $g<r$. Its contribution is
$r+(M-d)g$. Put the high letters in columns $d+1$ through $M$
in separate $\mathrm{GL}_1$ blocks. Adding their contribution gives
\eqref{ind:prefix}. This construction includes $d=1$, when there is
no pair of tall columns outside the center. Every prefix of the
upper bound now equals the corresponding prefix of the lower
partition, proving \eqref{ind:marked-orbit}.

It remains to identify the full character. At a cell $y$ of the
diagram for $H-g$, let $b$ be the number of cells below it in its
column. Its centered allocation $y-1-2b$ is nonnegative since the
column is positive and has gaps at least two. It is at least one in
the first column by the hypothesis. Each physical row starts in
that column, so every row sum $\kappa_i^{(e)}-F_e(a)$ is at least
one. The high index $H$ strictly exceeds every index in $L$ at the
cut. At the common orbit the strict highest-face formula~\ref{geo:face} attaches
the general linear head with its translated label
$\kappa^{(e)}+ge$, subtracts $F_e(a)+(e\bmod2)+F_e(\alpha)$,
and carries the low factor with its even determinant twist $F_e(a)$.
This gives \eqref{ind:marked-label}. The high entries precede the
low ones also when coordinates tie. As $\ell(\alpha)=g$, we have
$ge-F_e(\alpha)\ge0$. At an even size supported only on the high
side, the new orthogonal group has even multiplicity and strictly
positive last coordinate. The two associate connected highest weights
then give one induced full-group irreducible, with no reflection bit.
If the low even-dimensional orthogonal factor has positive last
coordinate, that coordinate remains last. In all other cases
requiring a bit there is an actual low orthogonal factor and a
reflection on its residual highest line. It supplies the original
bit twisted by $F_e(a)$, including when that factor is
$\mathrm O_1$. This completes the character calculation.
\end{proof}

\begin{theorem}[Stability of every residual index]\label{ind:stable}
Let $h\ge1$ and let all coordinates of $R$ lie in $[0,h-1]$.
If $R$ does not contain $Q_h$ with multiplicities, it satisfies
\eqref{ind:stability} with $g=h$. Its full ordinary pair can be
computed by the positive rule, the unmarked join, and
Lemma~\ref{ind:marked}, using only residual calls at strictly
smaller heights.
\end{theorem}

\begin{proof}
The strict row-count assertion is Theorem~\ref{height:converse}.
Write $U$ for an arbitrary multiset with entries at least $h+1$.
For the empty residual, the high word alone has no negative floor
in the positive rule because all its centered allocations are at least
one. Thus $P(U)=D(A(U))$, including empty $U$. This proves the
assertion at $h=1$, where $Q_1=(0)$ and the only residual is empty.

Induct on $h$. Once stability is proved at any lower height $j$,
the unmarked gluing proposition~\ref{glue:unmarked}, applied after extracting all copies
of $Q_j$ below the omitted letter $j$, gives the complete ordinary
pair at that cut with any high list above $j$. In particular we
may apply the lower-height rule twice with the same low list. We
give all three cases needed in the induction.

\emph{A positive residual.}
Theorem~\ref{pos:theorem} gives the pair on $R$. The omitted letter $h$ separates the high and low clumps of
$U\sqcup R$: each peel of the combined word is the disjoint union
of the peels in the two sectors, and the allowed equal or adjacent
row attachments cannot cross the gap. Hence its type~A halfshape is
$A(U)\sqcup A(R)$. The centered allocations in the physical rows of
$R$ are unchanged. A high cell above a column containing $q_i$ low
entries has centered allocation at least $h-2q_i$, because its
smallest possible high entry is $h+1$ and successive high entries
in that column differ by at least two. The gap-two packing of
$[1,h-1]$ has size at most $\lfloor h/2\rfloor$. For odd $h$ the
bound is positive. For even $h$ it is zero only in a column containing
the entire ladder $(h-1,h-3,\ldots,1)$. Two such columns would
place $Q_h$ in $R$. If present, the unique saturated column is the
first one, by decreasing column heights, and a low physical row ends
there. Every low cell of this ladder has zero centered allocation.
Thus that low singleton row is already a floor row. Any high row
whose allocations could all vanish must also be a singleton since
all later allocations are positive. The positive rule splits one
pair per odd size containing a floor row. Adding another floor
singleton therefore changes no split decision. The orbit is
$D(A(U))\sqcup P(R)$ as required.

\emph{A residual with zero and a smaller missing letter.}
Choose $1\le j<h$ absent from $R$, write $B$ for the part of $R$
strictly between $j$ and $h$, and $L$ for the part below $j$.
Extract $k$ copies of $Q_j$ from $L$, as many as possible. At
height $j$ apply the unmarked join both to $B\sqcup L$ and to
$U\sqcup B\sqcup L$. In the shifted high diagrams, the sectors
$U-j$ and $B-j$ are separated by the missing value $h-j$. The
same clump and attachment argument gives the additive high
halfshape $A(U)\sqcup A(B)$ and preserves all physical low allocations
in $B-j$. In a column with $q_i$ middle cells, every high
allocation is at least
\[
 h-j-2q_i\ge0,
 \qquad q_i\le\left\lceil (h-j-1)/2\right\rceil .
\]
If $k=0$ the height-$j$ rule permits no split. Otherwise any
new floor requires equality at the displayed bound in every one of
its cells. Equality can occur only when $h-j=2q$ is even and
the middle column has the full ladder
$E=(h-1,h-3,\ldots,j+1)$ of $q$ entries. Since
$Q_h=Q_j\sqcup E\sqcup E$ and $L$ contains $Q_j$, at most one
middle column is saturated. Once again it must be the first. A
middle row ends there and is a floor singleton in the $j$-shifted
diagram. Each cell of $E-j=(2q-1,\ldots,1)$ has zero centered
allocation. Thus any added floor row would be a singleton at a
size already split in the height-$j$ computation ($1<2k$).
The same split set occurs in both computations. Their orbits differ
by precisely $D(A(U))$. The smaller-height computation on $B\sqcup L$
also gives the full label at $R$.

\emph{A residual containing every letter from $0$ through $h-1$.}
The nonzero entries of $Q_h$ are two copies of each positive level
of the parity of $h-1$ up through $h-1$. Its possible zero is
already available. Some positive level of this parity consequently
occurs only once. Choose the least such level $j$. The part at most
$j$ contains the letters of $Q_j^+$, namely one $j$, two copies of each smaller
positive level of the same parity, and one zero if $j$ is even.
For $j=1$ this marked signature is $(1)$. Removing it exhausts
$j$. Remove the maximum number $k$ of unmarked $Q_j$'s as well.
The residual $R'$ is $Q_j$-free and bounded by $j-1$. Write $L$
for $R'\sqcup kQ_j\sqcup Q_j^+$ and $B$ for the entries above $j$ in
$R$. By induction $R'$ has the required height-$j$ stability and
its full label is known. Unmarked growth followed by one marked
growth determines the full label on $L$.

If $B$ is nonempty, its support is the entire interval
$[j+1,h-1]$. This interval has even length $h-1-j$. Its first
top-first Achar peel takes $h-1,h-3,\ldots,j+2$ and omits $j+1$,
independently of multiplicities. The omission still holds after
adjoining $U$, since $h$ separates the clumps. If $B$ is empty,
every nonempty external high word $U-j$ already has least entry at
least two. Lemma~\ref{ind:marked} therefore applies at height $j$,
first with head $B$, then with head $U\sqcup B$, over the same
marked low pair. The resulting partitions are respectively
\[
 D(A(B))\sqcup P(L),\qquad D(A(U\sqcup B))\sqcup P(L).
\]
The first computation gives the full pair on $R$. The second
gives $D(A(U))\sqcup P(R)$ by clump separation at $h$. This proves
the universal assertion without a restriction on the length or
magnitude of the external high list.
\end{proof}

For a general index containing zero, let $h$ be its first absent
positive value. A rank-$n$ input then has $h\le n$, since the $h$ different
values $0,1,\ldots,h-1$ already occur. Split the index at $h$, extract
all unmarked $Q_h$'s from the low part, and apply
Theorem~\ref{ind:stable} to the remaining residual.
The unmarked join reconstructs the full canonical pair. Every recursive
residual in the proof has smaller height, and the positive and empty
cases stop immediately. This gives an ordinary geometric
characterization against which the signed type~A diagram can be
compared on every dominant index.

\subsection{Identification with the ordinary correspondence}
\label{cmp:section}

Write $f(w)$ for the symplectic pair obtained by folding the ordinary
type A inverse at $\widehat w=(w,-\operatorname{rev}w)$.
The geometric induction has been established for the actual ordinary
correspondence. We compare its operations with $f$, keeping track of
the length and the entire ordered list of labels at each row size.
We use $\pi_e=e\bmod 2$, and include zero-dimensional general linear
groups and empty lists in intermediate calculations.

\subsubsection{Adding a full-height strip to the signed general linear diagram}

We first record why we can transport labels when computing a shape
by a choice of optimal columns other than the distinguished columns.
A column of $g$ entries with successive gaps at least two will be
called a legal column. Put
\[
 d_g=(g-1,g-3,\ldots,1-g),\qquad d_0=\varnothing .
\]
For a multiset $V$ write $A(V)$ for its ordinary general linear
inverse shape. Its width $F_i(A(V))$ is the largest occupancy of $i$
legal columns.

\begin{lemma}\label{cmp:kernel}
Suppose $V$ is the disjoint multiset union of $d_g$ and $V'$,
and $A(V)$ is obtained by adding one to each of the $g$ rows
of $A(V')$ padded with zeros. The general linear labels at $V$
are those at $V'$ transported with their rows. Rows arising from
padding have label zero.
\end{lemma}
\begin{proof}
Induce the ordinary zero-orbit class with trivial bundle on
$\mathrm{GL}_g$ times the IC at $V'$. Its unique maximal squared-norm
AJ index is $V$ with coefficient a unit up to sign. Indeed the
point class has AJ indices $\sigma\rho-\rho$, with unique maximum
norm at the reversing permutation, and the second factor has its
usual triangular expansion. Passing to the unordered union preserves
the sum of the squared norms. Consequently the ordinary IC at $V$
occurs in the induced class. The general linear Jordan filtration
upper bound adds one column of height $g$ to the smaller orbit,
so the orbit $A(V)$ is dense in the support of this class.
At $x$ in this orbit the parabolic flag must be a $g$-plane
annihilated by $x$. It equals $\ker x$, since the orbit has exactly
$g$ rows. The kernel is a regular subbundle over the orbit and
provides the inverse to the incidence projection there. The quotient
removes one box from each row. Its multiplicity maps identify each
surviving multiplicity space with the old one. A factor belonging
to a row which vanishes in the quotient acts trivially. Thus the
generic character of the pushforward is a single irreducible
up to sign, with exactly the asserted list. Distinct irreducible
characters on this open orbit are independent. Since the IC at
$V$ has nonzero coefficient and no larger orbit occurs, its label
must be this character.
\end{proof}

\begin{proposition}\label{cmp:height}
Suppose $0\leq\mu_i\leq h-1$ and $f(\mu)=(\beta,\tau)$. Adjoining
$Q_h=|d_h|$ or $Q_h^+=|d_h+1|$ to $\mu$ pads $\beta$ to $h$ rows
and adds two boxes to each row. The first operation transports
$\tau$, with trivial representation on the new padding factor.
The second operation additionally tensors each even-size factor
with its determinant.
\end{proposition}
\begin{proof}
Write $c=A(\widehat\mu)$ and let $t$ be the minimum multiplicity
of the $h$ entries of $d_h$ in $\widehat\mu$. In the interval
$[1-h,h-1]$, $d_h$ is the unique legal column of height $h$.
While all its entries are present, every consecutive clump has
endpoints of the parity of $h-1$. Thus the first $t$ distinguished
columns are precisely $d_h$. After their removal let $V$ be the
remaining multiset. Its shape has at most $h-1$ rows. Consequently
$c$ consists of $A(V)$ padded to $h$ rows and increased by $t$,
with zero rows discarded. Lemma~\ref{cmp:kernel}, applied successively,
shows that rows created in this operation carry label zero.
If $t>0$, at least one row of size $t$ has label zero, and all
rows of that size have label zero.

For an unmarked addition the signed weight acquires two copies of
$d_h$. The two new initial columns give the two-box shift on the
$h$ padded signed rows, with zero labels on padding. Denote these
reference general linear parameters by $c^*$ with their labels, and
their fold deficits by $\delta_e^*$. For $e=1,2$ the deficits are
zero. For every $e\geq3$ they are $\delta_{e-2}$ of the old diagram:
the counts of shorter odd rows, the odd zero tests, and all previously
active even contributions simply translate through two positions.
In particular, for $e>2$ both the positive-label transformation and
the reflection bit translate. The new folded multiplicity at size
two is
\[
 h-\ell(c)+\delta_1=h-\ell(\beta),
\]
since $F_1(\beta)=F_1(c)-\delta_1$. It carries the trivial
representation. This proves the first assertion, also when $t=0$.

For a marked addition the signed weight instead acquires
$d_{h+1}$ and $d_{h-1}$. Its column heights may be read by removing
in order
\[
 d_{h+1},\quad \underbrace{d_h,\ldots,d_h}_{t\text{ copies}},
 \quad d_{h-1},\quad\text{the columns of }V .
\]
To justify this order, the first ladder fills the whole available
interval at step two. After its removal $d_{h-1}$ has added
no multiplicity at the entries of $d_h$. The next $t$ full
columns are therefore possible, and no further one is possible.
The available column $d_{h-1}$ now has maximum size $h-1$.
On each clump it selects alternate entries, with the maximal number
of entries in that clump. At the two boundaries an even clump may
thus be peeled with the other orientation. The legal-column packing
lemma allows either maximum alternating orientation on an even
clump, simultaneously for all remaining column counts. Hence these
are the actual shape heights, successively, even when the indicated
column is not the distinguished peel. An empty $d_0$ is discarded.
Lemma~\ref{cmp:kernel} at each removal now gives the labels: the
same labelled $A(V)$ persists, and all new rows have zero labels.
In comparison with $c^*$ this amounts to replacing one zero-labelled
row of length $t+2$ by two zero-labelled rows of lengths $t+1$ and
$1$. Indeed the common nonzero tail is $A(V)$, of height at most
$h-1$. The bottom of the $h$ reference rows has no tail. The
replacement also covers $t=0$.

Write $c'$ and $\delta'_e$ for these marked general linear parameters
and their deficits. The change in the general linear width at $e$ is
\[
 F_e(c')-F_e(c^*)=
 \min(e,t+1)+1-\min(e,t+2)=\mathbf1_{1\leq e\leq t+1}.
\]
The deficits change by the same amount. Indeed the reference has no
row below $t+2$ and no deficit through $t+1$. For $t>0$ a singleton
has been added, so every even position $2\leq e\leq t+1$ has odd
shorter-row count, and every intervening odd position is active by
the singleton zero or its active left neighbor. If $t$ is even,
the other new row at $t+1$ is odd, so the even prefix parity is
restored from $t+2$ on. The removed row has even length. If $t$ is
odd, $t+2$ was an odd position with a zero label, hence with loss
one. Its new left neighbor is active, so it still has loss one even
when its last zero was removed. At larger positions the new singleton
and the removed odd row have cancelled in even prefix parity.
All later odd zero tests agree. For $t=0$ the two new singleton
zeros give $\delta'_1=1$ and $\delta'_2=0$ directly. The folded
width $F_e(c')-\delta'_e$ is therefore exactly the reference
folded width for every $e$.

All strictly positive general linear labels remain in place, above
the changed interval, and give the same connected coordinates.
For clarity, the only possible folded row at $e<t+2$ when $t>0$
is an even singleton multiplicity at $e=t+1$ with $t$ odd: at
these positions the reference general linear multiplicities vanish,
and its only possible contribution from the adjacent deficits is
$\delta^*_{t+2}=1$ when $t$ is odd. This factor is $\mathrm O(1)$
and has empty connected tuple. When $t=0$ the only new size with
positive multiplicity below or at two is size two, with zero
connected coordinates. Thus the changed padding has introduced no
connected weight.

It remains to calculate the even bits. Use the formal expression
$\lfloor A_e/2\rfloor+\sum_{j\leq e,\,j\ {\rm even}}\delta_jm_j$
even at sizes where a bit need not be specified. For even $t$, at
every even $e\geq t+2$ the two new shorter odd rows increase its
first term by one. The deleted even row at $t+2$ had zero deficit,
and the earlier active even positions have no rows. This also proves
the assertion at size two when $t=0$. For odd $t$, at every even
$e\geq t+3$ the new odd singleton replaces the old shorter row of
odd length $t+2$. The added even row of size $t+1$ has deficit one,
so the second term changes by one. At $e=t+1$ itself the smaller odd
count goes from zero to one, leaving its half rounded down zero,
and the new active even row again contributes one. This accounts
for the $\mathrm O(1)$ factor, including $t=1$. No earlier even
factor survives. Every required bit has therefore increased by one.
On an even-dimensional orthogonal factor with positive endpoint,
tensoring by determinant fixes the full irreducible. This proves
the stated rule on every factor.
\end{proof}

\subsubsection{Three general linear blocks}

Let $U$ be a nonempty high list and $L$ a low list, and put
$a=A(U)$, $c=A(\widehat L)$. Write $k^0_e$ for the size-$e$
general linear label of $\widehat L$. Suppose the three blocks
\[
                 U,\qquad \widehat L,\qquad -\operatorname{rev}U
\]
are strictly ordered across their cuts. Suppose also that the maximum
occupancy of $i$ legal columns is additive across these blocks for
each $i$. Thus the full signed shape is $D(a)\sqcup c$. Additivity
holds also for either adjacent pair of blocks because an optimal full
packing restricts to individual optimal packings, attaining their
separate upper bounds.

Let $\kappa(U)_e$ denote the size-$e$ general linear label for $U$.
The strict general linear face formula gives the ordered tuple in
the full diagram
\begin{equation}\label{cmp:X}
       X_e,\quad k^0_e,\quad -\operatorname{rev}X_e,
       \qquad X_e=\kappa(U)_e-F_e(a)-F_e(c).
\end{equation}
Here and below a scalar is subtracted from each component of a list.
Indeed, at a strict cut with upper and lower shapes $b,d$ whose
union is the ambient shape, the initial coordinates of the ambient
label are the upper label minus $F_e(d)$, and the remaining
coordinates are the lower label plus $F_e(b)$. Apply this first to
the middle and the negative block, then join the positive block.
If $L$ is empty, omit the first step.
The shift $-F_e(a)$ in the middle is cancelled by the opposite
shift $+F_e(a)$. On the high side the shifts add. These highest
weight lists are weakly decreasing across both cuts. In particular
all entries of $X_e$ are nonnegative, and if one is zero then the
self-dual middle tuple at $e$ is identically zero.

Write $(\alpha,\sigma)=f(L)$ and $\Delta_e$ for the deficits of its
signed shape $c$. The general linear multiplicity at $e$ increases
by twice the multiplicity of $e$ in $a$. Every even deficit is
therefore unchanged by the two outer blocks. The only possible
additional odd losses occur where a zero of $X_e$ is inserted at an
odd size with $\Delta_e=0$. For even $e$ the formal reflection bit
changes by
\begin{equation}\label{cmp:bit}
       \sum_{\substack{d<e\\ d\ {\rm odd}}} m_d(a)
       \equiv F_e(a)\pmod 2 .
\end{equation}
Indeed the shorter odd count increases by twice the displayed sum
and each active-even multiplicity changes by an even number.
A formal bit at a previously absent orthogonal factor need not
be zero in general. We check when it can become visible below.

If $U$ is strictly positive and $L$ is empty, the positive and
negative blocks have a gap of at least two. Each block's optimal
packings can be stacked and achieve the sum of their occupancies.
Formula~\eqref{cmp:X} gives the two blocks $\pm X_e$ with
$X_e=\kappa(U)_e-F_e(a)$. The even deficits are zero. An odd
deficit is one exactly when the last $X_e$ is zero. At that size
one pair $(e,e)$ is changed to $(e+1,e-1)$, with a zero part
discarded. The transformed positive entries, padding slots, and
bits~\eqref{cmp:bit} are precisely the connected coordinates
and bits of Theorem~\ref{pos:theorem}. Thus $f$ is the ordinary
inverse on the entire positive cone, including weights of minimum one.

\subsubsection{Comparison at the two cuts}

\begin{proposition}\label{cmp:joins}
The signed fold obeys both the ordinary join of
Proposition~\ref{glue:unmarked} and the join with one marked
strip of Lemma~\ref{ind:marked}, using the folded low
parameters as input to each join.
\end{proposition}
\begin{proof}
First suppose $U_i\geq h+1$ and $L_i\leq h-1$. Write
$L=R\sqcup kQ_h$, with $k$ maximal. A gap of at least two on both
sides of the signed middle guarantees the occupancy hypothesis of
\eqref{cmp:X}: concatenate the separate legal columns level by level.
The reverse bound follows by restricting an arbitrary packing.
Let $t$ be the number of initial $d_h$ columns in $\widehat L$.
Two such signed columns use exactly the entries contributed by one
unsigned $Q_h$. Conversely, two available $d_h$'s require two
copies of every positive magnitude in $Q_h$ and one unsigned zero
when $h$ is odd, since zeros double in $\widehat L$. It follows
that $t=2k$ or $2k+1$. Its shape $c$ satisfies
\begin{equation}\label{cmp:saturated}
 F_e(c)\leq he,\qquad F_e(c)=he\Longleftrightarrow e\leq t
 \qquad (e\geq1).
\end{equation}
Indeed the first $t$ columns have height $h$ and the next has height
strictly less than $h$. If $t>0$ there are no rows of length less
than $t$ and at least one row of length $t$, with zero label.

For $v=U-h$ let $\kappa_e$ be its size-$e$ label. Its shape is
still $a$, and translation gives $\kappa(U)_e=\kappa_e+he$.
Put $R_e=\kappa_e-F_e(a)-\pi_e$, with $R_e$ a tuple indexed by the
size-$e$ rows, distinct from the residual word $R$. Each entry of
$R_e+\pi_e$ is the sum over its row of the allocations
\[
 y-2(\text{number of entries below }y\text{ in its column})-1 .
\]
Each allocation is nonnegative since $v$ is positive and its
column gaps are at least two. In particular its sum is zero
exactly on a row consisting entirely of zero allocations.
Equations~\eqref{cmp:X} and \eqref{cmp:saturated} give
\begin{equation}\label{cmp:allocation}
 X_e=R_e+\pi_e+he-F_e(c).
\end{equation}
Thus a vanishing head entry can only occur on such a row with
$e\leq t$. At odd $e<t$ the low deficit is zero, by the absence
of any shorter low row or row at $e$. If $t$ is odd, the low
zero label at $t$ already makes $\Delta_t=1$. Consequently new
odd losses occur precisely at the odd $e<2k$ with last $R_e=-1$.
Since folding subtracts the deficit from $F_e$, each new loss
performs a single split $(e,e)\mapsto(e+1,e-1)$ relative to
$D(a)\sqcup\alpha$. This proves the required orbit formula even
when $k=0$.

At a size without a new deficit, the ordinary connected high
coordinates are
\begin{equation}\label{cmp:connected}
 X_e+\Delta_e-\pi_e=R_e+he-F_e(\alpha),
\end{equation}
by $F_e(\alpha)=F_e(c)-\Delta_e$. A zero entry of $X_e$ here
contributes the prescribed padding of $\Delta_e$ at an even size, and
zero at an odd size where the loss already equals one. The high
slots precede the old low tuple even in the zero case, by the
ordering in~\eqref{cmp:X}. At a newly split odd $e$ there are
no low rows of that size and $F_e(c)=he$. The fold discards one
of the zero high positions and adds one to the remaining entries
of $R_e$, which gives the stated rule also for repeated floor
rows. At an adjacent even size the extra slots carry zero, since
all even deficits through $2k$ are zero. This gives the entire
connected label, with the previously existing low slots retained.

For even $e\leq2k$ the formal low bit is zero because there are
no smaller low general linear rows and no active even size through
$e$. Above $2k$ an even size is necessarily above $t$. All its
high coordinates are positive and no new split can reach it.
A previously absent low factor there yields a head-only orthogonal
factor of even multiplicity with positive endpoint. A low factor
of even multiplicity with positive endpoint retains this property.
All remaining even factors requiring a bit had a genuine low bit.
Thus~\eqref{cmp:bit} gives the geometric parity correction on every
factor, including a newly visible one.

For the marked join let
$L=\mu\sqcup Q_h^+$, with $\mu_i\leq h-1$, and suppose that the
first distinguished column of $U-h$ omits $1$, as required in
Lemma~\ref{ind:marked}. Any unmarked $Q_h$ copies are
included in $\mu$. The low signed weight contains a unique $h$ and
a unique $-h$, both consumed by its first column $d_{h+1}$.
Although the high list can contain $h+1$, its first column uses
only values at least $h+2$. For each $i$ take the first $i$ high
columns, the first $i$ low columns, and the negatives of the same
high columns in reverse vertical order. They are individually
optimal packings, the last by symmetry. The first joined column
is legal across both ends of the middle. In all later columns the
middle has magnitudes at most $h-1$, so those joins are legal too.
Stacking therefore attains the sum of the three optimum occupancies
simultaneously for every $i$. Restriction gives the other inequality.
This proves the shape prerequisite for~\eqref{cmp:X}, even at the
adjacent numerical cut.

Let $t$ count the initial $d_h$ columns for $\widehat\mu$.
Proposition~\ref{cmp:height} and its two-row replacement give
$F_e(c)\leq he+1$ with equality possible only at $e\leq t+1$.
Throughout this interval $\Delta_e=1$. The first column of $U-h$
has minimum at least two, so its allocation on \emph{every} row
is at least one. All other allocations are nonnegative. By
\eqref{cmp:allocation}, $X_e\geq0$, and if $X_e$ has a zero then
$F_e(c)=he+1$ and $\Delta_e=1$. No odd deficit is newly created.
Thus the folded orbit is $D(a)\sqcup\alpha$. Formula~\eqref{cmp:connected}
gives the unsplit connected rule, including a padding one when
$e$ is even and a head entry vanishes. A head-only even factor
has positive endpoint in all cases, since a zero $X_e$ gives a
positive transformed coordinate there. No previously undetermined
bit becomes visible. A previously positive low endpoint stays
positive. Every required bit is its actual low bit with the
correction~\eqref{cmp:bit}. This completes the marked comparison.
\end{proof}

\begin{theorem}\label{cmp:identification}
For every $n$ and every dominant integral weight of
$\mathrm{Sp}_{2n}(\mathbb C)$ the signed fold computes the
ordinary Lusztig--Vogan inverse, including the irreducible
representation of the full reductive centralizer.
Its direct unfolding algorithm computes the ordinary forward map.
\end{theorem}
\begin{proof}
Induct on the number $n$ of coordinates. The empty list is the
rank-zero identity and the positive case was proved above. Given
a nonempty list containing zero, take its first missing positive
integer $h$ and write it as $U\sqcup L$, above and below $h$.
Write $L=R\sqcup kQ_h$ with $k$ maximal. If $U$ is nonempty,
the low rank is strictly smaller. The uniform stability result
of Theorem~\ref{ind:stable} makes the ordinary unmarked join
applicable, and Proposition~\ref{cmp:joins} identifies the folded
result. If $U$ is empty and $k>0$, remove one unmarked strip,
apply induction in smaller rank, and use
Proposition~\ref{cmp:height} and the geometric full-height
strip theorem~\ref{height:strip}.

It remains that the whole list is a $Q_h$-free multiset with
support $0,\ldots,h-1$. In the all-letters step of
Theorem~\ref{ind:stable} choose the deficient positive level $j$
of the parity of $h-1$. The part at most $j$ is $\mu\sqcup Q_j^+$
with $\max\mu\leq j-1$, allowing $\mu$ empty. When the upper
part is nonempty it has the clean first column of the marked join,
and its low part has strictly smaller rank. The marked assertion
of Proposition~\ref{cmp:joins} gives equality. When the upper
part is empty, remove the one marked strip, use the smaller rank,
and apply the marked clauses of the two full-height results.
All arguments in this induction compare full tuples and all bits.
Since folding and unfolding on the two parameter sets are mutual
inverses by Proposition~\ref{fold:inverse}, the direct unfolding computes the forward ordinary bijection. This proves Theorem~\ref{c:main}.
\end{proof}

\section{The special orthogonal groups}\label{sec:orthogonal}
Fix a complex orthogonal space $V$ of dimension $M$, with $M=2n+1$
in type B and $M=2n$ in type D.  Use coordinates on the diagonal torus
of $G=\SO(V)$ in which a dominant weight $w$ satisfies
\[
 w_1\ge\cdots\ge w_n\ge0\quad(\mathrm B),\qquad
 w_1\ge\cdots\ge w_{n-1}\ge |w_n|\quad(\mathrm D).
\]
All coordinates here are integers.  The algorithms use one general
linear calculation in each direction.  In the orbit-to-weight direction
its input comes from deleting a column after a symplectic unfolding
or, in one case in type D, from taking half the orthogonal rows.

\subsection{The stabilizer and its labels}
A nilpotent triple gives $V=\bigoplus_d S_d\otimes M_d$, where $S_d$ is the
irreducible $\mathfrak{sl}_2$-module of dimension $d$, and
$b_d=\dim M_d$ is the multiplicity of $d$ in the Jordan partition $p$.
The invariant form on $S_d$ is alternating for even $d$ and symmetric
for odd $d$.  The reductive quotient of the stabilizer is therefore
\[
 \prod_{d\ {\rm even}}\Sp(M_d)\ \times \ker\!\left(\prod_{d\ {\rm odd}}\mathrm O(M_d)
                \xrightarrow{\,\prod\det\,}\{1,-1\}\right).
\]
In particular even parts have even multiplicity.  Represent the connected
highest weights by decreasing nonnegative tuples $\nu_d$ of length
$\lfloor b_d/2\rfloor$, temporarily taking the absolute value of every
terminal orthogonal coordinate.  Call a present odd size \emph{marked}
if $b_d$ is odd or if $b_d$ is even and the last coordinate is zero.
At each mark record a bit in the highest-line convention of the type C
fold.  Complementing every bit gives the same representation, since
the product determinant restricts trivially.  Normalize the bit at the
largest mark to zero.

Indeed the ambient product of full orthogonal groups has index at most
two over the indicated determinant-one subgroup.  At a marked factor the
two representations extending a fixed connected highest weight are
interchanged by the determinant.  At an unmarked orthogonal factor the
two conjugate connected weights induce one irreducible of the full group.
Thus, in the presence of a mark, Clifford theory identifies exactly the
two tuples of bits related by simultaneous complementation.  With no mark
all multiplicities are even.  If odd sizes are present, the even-reflection
subgroup acts freely on their terminal signs, leaving two parity classes.
The full orthogonal orbit splits into two special orthogonal orbits
exactly when all parts are even.  Indeed a reflection on $M_d$ for
odd $d$ has determinant $-1$ on $V$, whereas all symplectic factors
and the unipotent radical have determinant one.  Thus in the absence
of marks one sign $\sigma$ completes the data.
Fix $V=U\oplus U^*$ in even dimension and let the positive torus
coordinates act on $U$.  The positive sign uses
$x\oplus(-x^{\mathsf t})$ for $x$ on $U$ and the connected constituent
with positive terminal signs in the coordinates from $U$.  The other
sign is obtained by the outer isometry reversing the final weight
coordinate.  These conventions also specify the two very-even orbits.

\begin{theorem}\label{orth:main}
The following procedures compute the ordinary correspondence for
$\SO_{2n+1}$ for $n\ge1$ and $\SO_{2n}$ for $n\ge2$, including
the representation of the full stabilizer in the labels above.
On ordered input they use
$O(n)$ integer operations and $O(n)$ storage with the numerical type A
algorithms.  The case $\SO_2$ is the character correspondence of a torus.
\end{theorem}

\begin{algorithm}[One type A calculation]\label{orth:algorithm}
In type B, or in type D with $w_n=0$, form
\[
 Z=\begin{cases}(w,-w^{\rm rev})& (\mathrm B),\\
 (w,-w^{\rm rev})\text{ with one central zero removed}&(\mathrm D).
 \end{cases}
\]
Let $(a,\kappa)$ be the labelled partition given by the type A inverse on $Z$.
Lengthen each row by one, retaining its label, and adjoin
\[
 r=1+\big((M-\ell(a))\bmod 2\big)
\]
zero-labelled singletons.  Apply the type C fold of
Section~\ref{sec:fold}.  Every resulting row has length at least two.
Shorten each by one, keeping the label at its new size, and normalize
the relative bits.  This yields $\gamma_G^{-1}(w)$.

Conversely, for an input with at least one mark, let $f$ be its
smallest marked size.  Complement all bits if necessary so that
\begin{equation}\label{orth:first-mark}
 \varepsilon_f\equiv 1+\sum_{\substack{d<f\\d\ {\rm even}}} b_d/2
                 \pmod2 .
\end{equation}
Lengthen each row by one and carry along its label, including this
choice of bits.  Apply the type C unfolding once.  Shorten each
general linear row by one and keep the surviving labels.  The type A
forward map on these $M-1$ boxes gives $Z$.  Read its first $n$ entries.

For type D with $w_n\ne0$, let $u=(w_1,\ldots,w_{n-1},|w_n|)$ and
$(a,\kappa)=\gamma_{\GL_n}^{-1}(u)$.  Repeat each row of $a$ twice.
Set $\sigma=\operatorname{sgn}(w_n)$, and for each size $d$ set
\begin{equation}\label{orth:shift}
 \nu_d=\kappa_d-\big(F_d(a)-(d\bmod2)\big)\mathbf1,
 \qquad F_d(a)=\sum_i\min(d,a_i).
\end{equation}
For an orthogonal input without a mark, halve each multiplicity,
reverse \eqref{orth:shift}, compute $u$ by the type A forward algorithm,
and multiply its final coordinate by $\sigma$.
\end{algorithm}

\begin{example}[A single orbit with four line bundles]\label{orth:four}
For $p=(5,3,1)$ in $\SO_9$, the stabilizer quotient is
$\{(s_5,s_3,s_1)\in\{\pm1\}^3:s_5s_3s_1=1\}$.
Take the bit at size five to be zero. Every general linear label
in the following table is zero.
\[
\begin{array}{c|c|c}
 (\varepsilon_3,\varepsilon_1)&\text{shortened general linear rows}
      &\gamma_{\SO_9}\\ \hline
 (0,0)&(5,3)&(1,1,1,0)\\
 (0,1)&(5,2,1)&(2,1,0,0)\\
 (1,0)&(4,3,1)&(2,1,1,0)\\
 (1,1)&(4,4)&(1,1,1,1)
\end{array}
\]
In the second row, $Z=(2,1,0,0,0,0,-1,-2)$.  The entire calculation
from its three general linear rows is
\[
 (5,2,1)\ \xrightarrow{+\text{ column}} (6,3,2,1)\ \xrightarrow{\text{C fold}} (6,4,2)\ \xrightarrow{-\text{ column}}\ (5,3,1).
\]
The bits after the fold are $(0,0,1)$ at sizes $(6,4,2)$.
Running backwards, the smallest mark is $1$, so
\eqref{orth:first-mark} requires $\varepsilon_1=1$.
Unfolding $(6,4,2)$ with these bits gives $(6,3,2,1)$.
Shortening recovers $(5,2,1)$ and hence $Z$.
\end{example}

\begin{example}[Three orthogonal sign calculations]\label{orth:signs}
For $w=(3,2,0,0)$ in $\SO_8$, Achar's shifted diagram for
$Z=(3,2,0,0,0,-2,-3)$ has rows
\[
\begin{array}{|r|r|r}
\cline{1-2}3&2&\multicolumn{1}{c}{}\\
\hline0&0&\multicolumn{1}{r|}{0}\\
\hline-2&-3&\multicolumn{1}{c}{}\\\cline{1-2}
\end{array}.
\]
The labelled rows are $3:0$, $2:(1,-1)$.  Increasing lengths and
adjoining two singletons gives $4:0$, $3:(1,-1)$, $1:(0,0)$.
These fold to $(4,3,3,2)$ with bits $(0,1)$ at sizes $(4,2)$.
Shortening gives $(3,2,2,1)$ with trivial $\Sp_2$ label and
relative bits $(0,1)$ at sizes $(3,1)$.

For the shape $(3,3)$ in $\SO_6$ the stabilizer quotient is $\SO_2$.
Its characters $z$ and $z^{-1}$ are two bundles on the same orbit.
The halfshape $(3)$ has general linear label $1+3-1=3$ in
\eqref{orth:shift}.  The two weights are $(1,1,1)$ and $(1,1,-1)$.
For $(4,4)$ in $\SO_8$, the trivial $\Sp_2$ label gives a general
linear row of length four and sum four.  The weights $(1,1,1,1)$
and $(1,1,1,-1)$ now belong to the trivial bundles on the two
different very-even orbits.
\end{example}

\subsection{Coherent theta transfer on the maximal-rank locus}
Let $E$ be symplectic of dimension $2R$, with $R\ge M$,
$W=\operatorname{Hom}(V,E)$, and $K=\mathrm O(V)$.  Write
$G'=\Sp(E)$, $H=2R-M$ and $l=R-n$.  Let $(k,g)\in K\times G'$
act by $T\mapsto gTk^{-1}$.  Adjoints relative to the two forms
give Gram maps
\[
 \phi(T)=T^*T=x\in\mathfrak{so}(V),\qquad
 \psi(T)=TT^*=y\in\mathfrak{sp}(E).
\]
For an equivariant coherent complex $F$ on the orthogonal nilcone
take its closed pushforward to the Lie algebra and put
\begin{equation}\label{orth:theta}
 \Theta(F)=\big(\psi_*\phi^* F\big)^G .
\end{equation}
We apply these operations to complexes with their nilpotent support and pass
to the supported Grothendieck groups by d\'evissage.  Retaining support
is essential because the class of the same closed pushforward in the
ordinary ambient group can vanish.  We forget dilation throughout this
calculation.  For this complex dual pair, Loke and Ma describe the
stable-range orbit correspondence, the stabilizer homomorphism and
the induced map on generic fibres
\cite[Tables~1--2, Proposition~4.1, Lemma~4.2 and Theorem~A.3]{LokeMa}.
We pass from $\SO(V)$ to $\mathrm O(V)$ by finite induction and
determine the effect on intermediate extensions.

\begin{lemma}\label{orth:maxrank}
The operation \eqref{orth:theta} gives ordinary coherent classes
supported on symplectic nilpotents of rank at most $M$.  Restrict the
transfer of a simple with orthogonal orbit $p$ to the open set of rank
at least $M$.  There it is, up to a common shift, the intermediate
extension of the induced $K$-bundle transported to the orbit with
parts $p_i+1$ and $H-\ell(p)$ additional ones.  The old multiplicity
representations occur one size higher.  The new size-one factor acts
trivially.
\end{lemma}
\begin{proof}
The simultaneous zero set of the $\binom M2$ skew Gram entries
parametrizes maps with isotropic image.  Each such map takes values in
an isotropic $M$-plane and is a limit of full-rank maps into that plane.  The
isotropic Grassmannian has dimension $M(2R-M)-\binom M2$.
Full-rank maps to its planes contribute $M^2$ more parameters and
determine their image uniquely.  The zero set has codimension
$\binom M2$, so the entries form a homogeneous regular sequence in
$\mathbb C[W]$.  Every alternating Gram matrix occurs, by embedding
the given possibly degenerate form into $E$.  Let $B$ be the polynomial
algebra in the Gram entries.  It is stable under $\GL(V)\times G'$,
since a change of basis on $V$ acts on alternating forms by congruence.
Choose equivariant homogeneous lifts of
$L=\mathbb C[W]/B_+\mathbb C[W]$.  Multiplication $B\otimes L\to
\mathbb C[W]$ is surjective by degree induction and bijective by
the regular-sequence Hilbert series.  This proves flatness of $\phi$.
The entries of $\psi$ are, up to a linear change, the pairings
of $2R$ covectors on $V$.  By polarization of the orthogonal
invariant tensors \cite[Theorem~3.1]{LehrerZhang}, they generate
$\mathbb C[W]^K$.  The algebra $\mathbb C[W]^G$ is finite over it,
and invariants of any finite equivariant module are finite over the
invariant algebra (apply finite generation to its square-zero extension).
Invariants are exact.  The identity $y^{j+1}=Tx^jT^*$ proves the
assertion about support, using d\'evissage for sheaves supported on
the reduced nilcone.

Let $W^\circ$ consist of injective $T$.  This is the inverse image
of the open rank-$M$ locus of the symmetric determinantal variety
$\psi(W)$.  There $\psi$ is the orthogonal frame bundle of its image
bundle, hence a $K$-torsor in the \'etale topology.  The map $\phi$
is onto on $W^\circ$ by the embedding of alternating forms above.
It is smooth since $T^*$ is surjective and the
skew part of $T^*\dot T$ ranges over the tangent space of the base.
Witt extension makes each fibre a single $G'$-orbit.  In
\eqref{orth:theta} one can equivalently induce $F$ from $G$ to $K$
and then take $K$-invariants.  After pullback to $W^\circ$, the latter
invariants are effective descent through $\psi$.

The inverse image of each nilpotent $K$-orbit in $W^\circ$ is
a single $K\times G'$-stratum and equals the inverse image of the
corresponding $G'$-stratum.  The relative dimensions of $\phi$ and
$\psi$ here are $2RM-\binom M2$ and $\binom M2$, respectively.  Thus
$\dim(G'\cdot y)-\dim(K\cdot x)=M(H+1)$ on every stratum.
Smooth maps are open and preserve reducedness under pullback of a
reduced closed subscheme.  Hence the two reduced orbit closures have
the same inverse image as schemes on $W^\circ$.

Normalize the middle perversity to zero on each dense orbit.
Its value on a boundary orbit is half the relative codimension,
so the two perversities agree on the common inverse image.
This remains true after adding or subtracting one on the boundary.
For the quotient stacks, membership in each half of these modified
$t$-structures can be checked on smooth surjective covers
\cite[Lemma~3.4 and Definition~3.7]{AB}.  The strict boundary
inequalities characterizing intermediate extension thus descend
through $\psi$, including at all smaller orbits still of rank $M$.
Closed pushforward from the reduced support gives the same extension
\cite[Theorem~4.2 and Lemma~4.5]{AB}.  With perversity
$-\dim(\mathcal O)/2$, the descended complex is the target
intermediate extension shifted by $[-M(H+1)/2]$.
For finite induction the same strict inequalities can be checked
after restriction to $G$, which gives the original IC and its
conjugate.  For a source fibre $L_x$, the induced bundle on $K\cdot x$
has fibre $\operatorname{Ind}_{G^x}^{K^x} L_x$.  At a very-even
partition $K^x=G^x$ and only one summand meets $x$.  Otherwise
$G^x$ has index two in $K^x$.  In either case this representation
factors through the reductive quotient and intermediate extension
is additive on its irreducible summands.

At $T\in W^\circ$, $\operatorname{rank}y^j=\operatorname{rank}x^{j-1}$
for $j\ge1$.  These ranks give the partition in the lemma.  For $g\in(G')^y$
there is a unique $k\in K^x$ with $gT=Tk$ by the frame property.  Every
$k\in K^x$ extends to such a $g$ by Witt extension on the embedded
space $T(V)$.  The pair $(k,g)$ fixes $T$, so $g$ acts on the descended
fibre by $k$.  The map $T^*$ identifies the primitive Jordan space
$\ker y^{d+1}/(\ker y^d+y\ker y^{d+2})$ with
$\ker x^d/(\ker x^{d-1}+x\ker x^{d+1})$.  Indeed $T^*y=xT^*$
respects the denominators, $y^{d+1}=Tx^dT^*$ gives surjectivity on
numerators, and the ranks give equal dimensions.
The primitive forms $\langle v,y^dw\rangle_E$ and
$(T^*v,x^{d-1}T^*w)_V$ agree up to a fixed scalar.  After rescaling,
the identification is an isometry, unique up to conjugation of the
full isometry factor.  In particular the reflection bits are preserved.
The new singleton factor acts trivially.
\end{proof}

\begin{lemma}\label{orth:extremal}
Let $J_H=(H,H-2,\ldots)_{>0}$.  The unique greatest-norm
Andersen--Jantzen index of $\Theta(A_\mu^G)$ is
\[
 \Psi_H(\mu)=\operatorname{sort}_{\downarrow}(|\mu|\sqcup J_H),
\]
and its coefficient is a unit.
\end{lemma}
\begin{proof}
In the ordinary character of $A_\mu^G$, the multiplicity of a
finite-dimensional irreducible $V_\lambda$ is $\dim V_\lambda[\mu]$
by torus induction \cite[\S1, equation~(1)]{AS}.
Such multiplicities detect finite
Andersen--Jantzen sums by ordinary highest-weight triangularity.
In torus coordinates $u_i$ for $G'$ and $y_a$ for $\GL(V)$,
the regular-sequence quotient $L$ in the proof above has character
\begin{equation}\label{orth:cauchy}
 \frac{\prod_{a<b}(1-y_a y_b)}
      {\prod_{i,a}(1-u_i y_a)(1-u_i^{-1}y_a)}
   =\sum_\tau \chi^{G'}_\tau(u)s_\tau(y).
\end{equation}
This is Sundaram's symplectic Cauchy identity
\cite[p.~209, equation~(1)]{Sundaram}, with $R-M$ of the $R$
auxiliary variables set to zero.  By the free decomposition over $B$,
the $V^{G'}_\tau$ multiplicity in $\Theta(A_\mu^G)$ is the Euler
characteristic of $(\mathbb S_\tau V\otimes R\Gamma(A_\mu^G))^G$,
where $\mathbb S_\tau$ is the Schur functor and we use a complex
representing $A_\mu^G$.  Since $V\simeq V^*$ as a $G$-module,
this is the coefficient of $x^\mu$ in
$s_\tau(x_1^{\pm1},\ldots,x_n^{\pm1},1^{M-2n})$.
Each such test is finite and vanishes for $\ell(\tau)>M$.

Now use $R$ auxiliary $y$'s in \eqref{orth:cauchy}, so that all $G'$
irreducibles are tested.  For $M=2n$, set $u=(x,z)$ and take the Haar
average of the invariant Laurent polynomial in $z$ over the compact
symplectic group of rank $l$, coefficient by coefficient in $y$.
The invariant polynomials on $R$ vectors are generated by alternating
pairings by polarization \cite[Theorem~4.8(1)]{LehrerZhangBrauer}.
They are algebraically independent since $R\le 2l$ and every
alternating $R\times R$ matrix occurs as a Gram matrix.
The resulting factor $\prod_{a<b}(1-y_a y_b)^{-1}$ cancels the numerator,
giving the ordinary Cauchy series on the $M$ torus eigenvalues.
For $M=2n+1$, set $u=(x,-z)$ and take the Haar average using the Weyl
measure of $\SO_{2l+1}$.  The denominator in the $z$ variables
contributes one factor $(1+y_a)/\det(1+y_a g)$ per auxiliary variable
for $g$ in the compact special orthogonal group.
The invariant polynomials here are generated by symmetric pairings
and volume determinants
\cite[Theorem~2.1, Example~4.1 and Corollary~4.2]{LehrerZhang}.
Since $R<2l+1$, the determinants vanish by alternation and every
symmetric Gram matrix occurs, so the pairings generate freely.
Replacing $y_a$ by $-y_a$ preserves their quadratic weights.
The uncancelled factor
\[
 \frac{\prod_{a<b}(1-y_a y_b)\prod_a(1+y_a)}
      {\prod_{a\le b}(1-y_a y_b)}=\prod_a(1-y_a)^{-1}
\]
supplies the final eigenvalue $1$.  In either parity comparison of Schur
coefficients gives the required multiplicity for each $\tau$.

For a Weyl-invariant Laurent polynomial, the terms of the first
alternant in the Weyl integration formula give identical constant
terms after a Weyl change of variables.  This cancels the normalizing
factor $1/|W_l|$, leaving the single denominator
$\sum_{t\in W_l}\det(t)e^{\rho-t\rho}$.  Here $\rho$ is for $C_l$
in even dimension, for $B_l$ in odd.  Substitution of $-z$ supplies the
additional sign $(-1)^{\sum_i(\rho-t\rho)_i}$ in odd dimension.
Writing $\eta_t=\rho-t\rho$ and taking the dominant representative
under signed permutations in $G'$, the resulting identity is
\[
 \Theta(A^G_\mu)=
 \sum_{t\in W_l}\det(t)\,(-1)^{(M\bmod 2)\sum_i(\eta_t)_i}
        A^{G'}_{\dom_{G'}(\mu,\eta_t)} .
\]
Indeed, the constant term selects residual weight $-\eta_t$, which
has the same dominant representative as $\eta_t$ under sign changes.
Strict dominance of $\rho$ makes $t=-1$ the unique norm maximizer,
giving $2\rho=J_H$.  Its coefficient is $(-1)^l$ for even $M$
and $1$ for odd $M$, since in the latter case $J_H$ has $l$ odd entries.
\end{proof}

\begin{corollary}\label{orth:theta-kernel}
For every $R\ge M$ the image of $\Theta$ is a direct summand
of the abelian group $G_0^{G'}(\mathcal N_{G'})$.  The kernel of
$\Theta$ is generated by $F-\omega^*F$, where $\omega$ is
conjugation by a fixed determinant-minus-one
isometry of $V$.
\end{corollary}
\begin{proof}
Conjugation fixes the dominant indices in B and reverses the last
coordinate in D.  The formula above identifies the two transferred
classes in each such pair.  Choose one representative $\mu$ per orbit
of this involution.  Their leading indices $\Psi_H(\mu)$ are distinct,
since deleting the fixed multiset $J_H$ recovers $|\mu|$.  Replace
each $A^{G'}_{\Psi_H(\mu)}$ in the target basis by $\Theta(A^G_\mu)$.
This still gives an integral basis by triangularity with unit diagonal
entries up to sign, since bounded norm permits only finitely many
dominant weights.  The assertions follow.
\end{proof}

Thus in type D the transfer loses exactly the distinction between
the two orientations.  Section~\ref{orth:siegel} recovers it from
the signed last coordinate.

\subsection{Removing the stable column}\label{orth:remove}
Take $H>\max(M,w_1)$ with $H\equiv M\pmod 2$.  In B or for $w_n=0$ in D,
the signed general linear list for the type C weight $\Psi_H(w)$ is
\[
                   Z\sqcup(H,H-2,\ldots,-H).
\]
In every run of consecutive occupied values, both endpoints have the
parity of $H$: each value off the displayed ladder is strictly between
its endpoints and is adjacent to two ladder entries.  Thus the first
Achar column is exactly this ladder.  Its $i$th entry $H+2-2i$ is its
own Levi shift, so every raw entry is zero.

Write $(a,\kappa)=\gamma_{\GL_{M-1}}^{-1}(Z)$.
The residual columns peel $Z$ starting from the other end.  Reversing
and negating interchanges both the two peel directions and the two
attachment rules.  Since column shifts reverse to their negatives,
the grouped labels are the dual of the labels for $-Z^{\rm rev}=Z$.
They agree with the ordinary labels of $Z$ since contragredient
equivariance of the type A correspondence makes these tuples self-dual
at each size.  At the second peel exactly one of $y,y+1$ lies on the ladder for
each chosen $y$, and distinct entries attach in order by
Algorithm~\ref{alg:achar-inverse}.  Hence the
general linear parameters for $\Psi_H(w)$ come from lengthening the
rows for $Z$, leaving their labels fixed, and adding $H+1-\ell(a)$
zero-labelled singletons.

In particular the first type C deficit is $\delta_1=1$ and the width
identity for $F_1$ shows that the folded partition has $H$ rows.
Its nilpotent rank is $2R-H=M$ and the singleton factor has zero
highest weight.  Finite triangularity now identifies the orthogonal
pair.  Indeed $\Theta(C_w^G)$ has the same unit coefficient up to sign
at $\Psi_H(w)$ as $\Theta(A_w^G)$, by Lemma~\ref{orth:extremal}: every
lower source index has strictly smaller norm and adds the same squared
ladder norm at most.  All simples in the expansion have rank at most
$M$ by the support bound.  Restriction to the open locus of rank at
least $M$ preserves the rank-$M$ simples as distinct nonzero classes
and annihilates the lower ranks.  Lemma~\ref{orth:maxrank}
therefore puts the simple indexed by $\Psi_H(w)$ among the constituents
of the induced orthogonal bundle on the lengthened orbit.  Its
restriction recovers the given orthogonal pair whenever a mark is
present.

We can now eliminate the auxiliary height.  Suppose the lifted
general linear diagram contains $s=H+1-\ell(a)$ zero-labelled
singletons.  For $s\ge3$ remove two of them.  All deficits in
\eqref{fold:loss} stay fixed, since the parity and the presence of
zero at size one are preserved.  The folded diagram loses two
trivial singletons.  Every defined bit changes by one, since in
\eqref{fold:bit} each $A_e$ decreases by two.  This common change
vanishes on restriction to $G$.  Repetition leaves precisely the
$r\in\{1,2\}$ singletons of Algorithm~\ref{orth:algorithm}.
Now $\delta_1=1$ and $\delta_2=r\bmod2$, so the folded singleton
multiplicity $r-2+\delta_2$ vanishes.  This cancellation is made
on row parameters after the large-height calculation.

In the reverse direction lengthen the orthogonal partition $p$ by
one box per row.  The resulting symplectic partition has multiplicities
$b'_1=0$, $b'_{j+1}=b_j$.  Let $e$ be its smallest marked even size.
In the inverse type C rule the first deficit is
\[
 \delta_1=\varepsilon_e+
       \sum_{j<e,\ j\ {\rm odd}} b'_j/2\pmod 2 .
\]
If there is no such mark the inverse rule gives $\delta_1=0$.  Thus
the data just obtained from $Z$ indeed have a mark, and for arbitrary
marked orthogonal input exactly one of the two extensions has
$\delta_1=1$.  Substituting $e=f+1$ gives \eqref{orth:first-mark}.
The general linear height is then $\ell(p)+1$, with
$2-\delta_2$ singletons, all labelled zero since the inverse shift
there is $1-\delta_1=0$.  Shortening leaves a self-dual pair of size
$M+\ell(p)-(\ell(p)+1)=M-1$.
In D that number is odd, so its self-dual weight has a middle zero.
Since $\ell(p)\equiv M\pmod2$, the number of discarded singletons
has the prescribed parity and lengthening restores exactly the
general linear parameters.
This proves both directions on the marked domain and accounts for
every weight in B and every $w$ with $w_n=0$ in D, once the complementary
domain is identified below.

\subsection{The two isotropic flags in even dimension}\label{orth:siegel}
Let $w_n>0$ and take $(a,\kappa)=\gamma_{\GL_n}^{-1}(w)$ with shifted
diagram $Y$.  All entries of $Y$ are positive.  We prove
\eqref{orth:shift} by first determining the orbit, then the stabilizer
character.  Write $h_i=a'_i$ for the column heights of $a$.

Construct the first isotropic flag with residual orthogonal group
$\SO_{2h_1}$ and with one general linear factor of rank $h_i+h_{i+1}$
per pair $(i,i+1)=(2,3),(4,5),\ldots$.  The second flag has no residual
orthogonal space and starts its pairs at $(1,2)$.  Use height zero
for a missing last column.  Complete either isotropic flag by its
perpendicular flag.  A residual $\SO_2$ is a torus and a maximal
isotropic flag is taken in one of its two components.

For each paired general linear factor take the first indicated column
of $Y$ followed by the reversed negatives of the second.  Successive
entries have gap at least two, including at the join.  Subtracting
$2\rho_{\GL}$ therefore gives a dominant point-bundle weight on that
factor.  On the residual orthogonal factor, take the first column of
$Y$ minus $(2h_1-2,2h_1-4,\ldots,0)$.  This is dominant since its
last entry is positive and the gaps in the column are at least two.
Parabolic induction of these point-bundle classes gives a class
supported on the image of the nilradical incidence variety.
Lemma~\ref{geo:point} gives a unique largest-norm Weyl term for
each factor, including $\SO_{2h_1}$.  Refinement of flags and
flat base change carry each local AJ class to the ambient AJ class
with the same torus weight, as in Proposition~\ref{geo:bounds}.
The combined top term has absolute coordinates given by the
entries of $Y$.  Its dominant index is therefore $w$ up to
the sign of the terminal coordinate.  Conjugating
a flag and its bundle by a determinant-minus-one isometry, if needed,
arranges the prescribed terminal sign independently in the two
constructions.  Hence both induced classes contain the simple $C_w$
in ordinary $K$-theory.

In the ambient general linear flag the block heights are $2h_1$ if
a central block occurs, and two copies of $h_i+h_{i+1}$ per pair.
For any operator lowering a flag with block heights $(c_i)$, the sum
of its largest $k$ Jordan parts is at most $\sum_i\min(k,c_i)$.
Indeed take the submodule spanned by the $k$ longest Jordan chains.
Each of its induced graded pieces is a subquotient of a module
generated by $k$ elements over the principal ideal domain $\mathbb C[x]$,
so it has at most $k$ generators.  The operator acts there by zero,
so its dimension is at most $\min(k,c_i)$.  The doubled partition
$a\sqcup a$ has column heights $2h_i$.  Replacing two such consecutive
heights by the block heights of a pair changes the bound by
\[
  2\min(k,h_i+h_{i+1})-\min(k,2h_i)-\min(k,2h_{i+1}).
\]
This is zero outside the open interval $(2h_{i+1},2h_i)$.  All the
intervals for adjacent drops have disjoint interiors and each pair
belongs to only one of the flags.  Consequently at every $k$ at
least one of the two upper bounds equals the $k$-part sum for
$a\sqcup a$.  Support of the induced classes bounds the partition of
$C_w$ above by $a\sqcup a$.

For the opposite inequality, restrict to the fixed Siegel Levi
$\GL(U)$ using the supported Koszul operation of
Lemma~\ref{geo:transfer}.  Here the cosets
$W_{\GL_n}\backslash W_{D_n}$ are the even-parity sign patterns.
For the scalar cocharacter on $U$ the greatest central degree for
$A_w$ is $s=\sum w_i$, reached only by the all-positive choice.
For a lower dominant $\xi<w$ the maximal signed sum is at most $s$.
Indeed if $\xi_n<0$, at least one sign must remain negative,
and the smallest magnitude is $|\xi_n|$.  Thus in either case
$\xi$ itself attains the maximum.  The cocharacter
$(1,\ldots,1)$ is dominant in D.  At equality, the coefficient of
$e_{n-1}+e_n$ in $w-\xi$ vanishes and the remaining simple roots
are general linear positive roots.  All maximizing choices have the
same sorted general linear weight, even at ties.  Thus at degree
$s$ the transferred $C_w$ contains the general linear simple
indexed by $w$ with unit coefficient up to sign.  Support preservation
puts $\widehat{x}=x\oplus(-x^{\mathsf t})$, where $x$ has type $a$
on $U$, in the orthogonal orbit closure.  The upper bound forces
equality of Jordan partitions.  The two very-even orbits of a fixed
partition have equal dimension, so neither lies in the closure of
the other.  Thus the orbit is that of $\widehat{x}$ in all cases.

It remains to read the open fibre.  The intersection of this orbit
with $\mathfrak{gl}(U)$ is the general linear orbit of $x$, since
the Jordan partition doubles under the embedding.  The intersection
is clean since decomposition by scalar degree gives
$[\mathfrak{so}(V),\widehat{x}]\cap\mathfrak{gl}(U)
 =[\mathfrak{gl}(U),x]$.
As in the highest-face calculation of Proposition~\ref{geo:face},
the generic restriction is the ambient bundle times the exterior
Euler class of the excess conormal
\[
   \left((\mathfrak g/\mathfrak l)/
               [\widehat{x},\mathfrak g/\mathfrak l]\right)^* .
\]
The positive-degree top coefficient of this Euler class is, up to sign,
$\det\ker(x:\bigwedge^2 U\to\bigwedge^2 U)$.  Indeed
$\mathfrak g/\mathfrak l=\bigwedge^2 U\oplus\bigwedge^2 U^*$
has degrees $2,-2$, paired by duality.  Write $U=\bigoplus_d
 S_d\otimes W_d$ and let $m_d=\dim W_d$.  At fixed $d$ the kernel
contains $\lceil d/2\rceil$ copies of $\bigwedge^2 W_d$ and
$\lfloor d/2\rfloor$ copies of $\operatorname{Sym}^2 W_d$, by the
Clebsch--Gordan decompositions of the symmetric and exterior squares of
$S_d$.  Their determinant exponent on $W_d$ is
\[
 \lceil d/2\rceil(m_d-1)+\lfloor d/2\rfloor(m_d+1)
                       =d m_d-(d\bmod2).
\]
Each $e\ne d$ adds $m_e\min(d,e)$, giving precisely the shift of
\eqref{orth:shift}.

Every general linear simple in the transfer has partition dominated
by $a$.  Indeed its double is dominated by $a\sqcup a$, and the
even prefix sums of a doubled partition are twice the corresponding
prefix sums of the original.  On the orbit of $x$ only simples of
shape $a$ survive, and their distinct irreducible fibres give linearly
independent classes.  The degree-$s$ coefficient therefore contains
$\kappa$ with a unit coefficient.  All higher degrees vanish.
Since the top Euler coefficient is a signed line, its product with the
greatest-degree part of the ambient bundle is nonzero.  This product
must occur at degree $s$ and contain $\kappa$ up to sign.
For each connected constituent of the
ambient bundle its greatest scalar-degree subspace is its general
linear Levi module of the signed highest weight.  Indeed the Levi
roots preserve degree, while lowering by any complementary positive
root strictly decreases it.  Hence the bundle contains the
connected constituent of weight $\nu_d$ in \eqref{orth:shift} for all $d$.

To check its signs, the bottom shifted entry of each column of $Y$
is at least one.  The unshifted bottom entry in a column of height $h$
is at least $h$, and all other raw entries are at least this large by
column dominance.  Thus every row sum $\kappa_i$ of length $d$ is at least
$\sum_{j\le d}h_j=F_d(a)$.  Every odd-size orthogonal terminal is
strictly positive in \eqref{orth:shift}.  The even-reflection group
acts freely on the sign choices, so the full irreducible is uniquely
determined by containing the positive constituent.  Conjugation by a
determinant-minus-one isometry negates the final dominant coordinate.
If an odd size occurs, take a reflection on just that multiplicity
space, extended along its odd string.  It centralizes $\widehat{x}$
and reverses exactly one terminal sign.  If all sizes are even,
the isometry interchanges the two orbits.
Naturality of Springer classes and intermediate extension
proves the corresponding assertion for $w_n<0$.

We have determined the actual inverse on all orthogonal weights.
Every type D weight with $w_n\ne0$ gives unmarked data.  On the remaining
weights the first deficit in the symplectic fold forces a mark, and
Lemma~\ref{orth:maxrank} then identifies a unique special orthogonal
restriction.  By bijectivity of ordinary LV these domains exhaust the
respective types of input pairs.  On unmarked pairs halving
multiplicities and recovering $\kappa$ reverses the formula just
proved, so its general linear output is automatically positive.
For complexity, the lifted parameter tables have at most $2M$ boxes,
the smallest mark selects the extension in one scan, and $F_d(a)$
for all relevant $d$ is obtained by prefix sums of
column heights.  This completes the proof of Theorem~\ref{orth:main}.

\section{Computing the correspondence from a root datum}\label{sec:universal}

The Jacobson--Morozov resolution of a nilpotent orbit closure restricts
to an isomorphism on its dense orbit.  A bundle lifted to this
resolution can therefore be recovered on that orbit.  In the other direction
the simple coherent class of a weight carries the unknown bundle on the
open orbit of its support.  Both observations lead to finite character
calculations.  The grading on the latter class will allow us to read the
trace on each component of the stabilizer.

Let $G$ be a simply connected simple complex group, $T$ a pinned maximal
torus, $X=X^*(T)$, $\Phi^+$ the positive roots, and $W$ the Weyl group.
Use the negative Borel for line bundles so that the global sections of a
dominant line on the flag variety have its stated highest weight.  Put
$r=\dim T$, $D=\dim\mathfrak g$, and let $\rho$ and $\rho^\vee$ be the
half-sums of positive roots and coroots.  The group $G\times\mathbb G_m$
acts on $\mathfrak g$ by $(g,v)x=v^{-2}\operatorname{Ad}(g)x$.
The same letter $v$ denotes the character of the second factor.

\begin{theorem}\label{thm:universal-lv}
On each simply connected simple root datum there are finite algorithms
for both directions of the ordinary Lusztig--Vogan correspondence.
The inverse returns a weighted Dynkin diagram and an integral virtual
character of its Dynkin Levi whose restriction to the full triple
centralizer is the irreducible fibre.  The forward algorithm accepts
this presentation.  Equivalently one may give affine equations for a
faithful matrix model with torus coordinates for the based root datum,
a triple with dominant characteristic, and the regular trace
function of the fibre representation on the entire triple centralizer,
all over $\overline{\mathbb Q}$ in an exact algebraic-number encoding.
Every complex isomorphism class of orbit and irreducible fibre admits
such a presentation.
\end{theorem}

We use Ostrik's canonical basis~\cite[\S2]{Ostrik} and
Bezrukavnikov's identification with coherent IC classes.  The forward
algorithm starts from Achar's supported extensions, as in Adams and
Vogan~\cite[Corollaries~8.2 and 8.4]{AdamsVogan}.  Vogan already
described elimination of leading terms belonging to smaller
orbits~\cite[slides 13--14, 19]{VoganLV}.  We construct the virtual
Levi lift from a trace and use a moment of the canonical column to
recognize the desired term without computing the correspondence on
the boundary first.

\subsection{A finite canonical column}
Write $e^\mu$ for a torus monomial and $E_\mu$ for the class of the
derived Springer pushforward of the pullback of the line of weight
$\mu$ to $T^*(G/B)$.  Set $q=v^2$.  For $\eta$ with
$\langle\eta,\alpha_i^\vee\rangle=-m<0$ and $\xi=s_i\eta$, the
rank-one Springer relation of Ostrik~\cite[proof of Lemma~2.2]{Ostrik}
gives
\begin{equation}\label{eq:char-straighten}
 E_\eta=
 \begin{cases}
    q E_\xi,&m=1,\\
    q E_\xi-E_{\xi-\alpha_i}+qE_{\eta+\alpha_i},&m\ge2 .
 \end{cases}
\end{equation}
At a dominant index $\lambda$ let $\delta_\lambda$ be the number of
positive roots pairing nontrivially with $\lambda$ via their coroots.
In the basis $B_\lambda=(-v)^{\delta_\lambda}E_\lambda$, the
semilinear bar involution is given by
\begin{equation}\label{eq:char-bar}
       \overline{B_\lambda}=(-v^{-1})^{\delta_\lambda} E_{w_0\lambda}.
\end{equation}
Indeed the bar is $v^{-2|\Phi^+|}$ times equivariant duality composed
with opposition~\cite[Lemma~2.5]{Ostrik}.  Proper duality on the
Springer resolution replaces the line by its dual and contributes the
equivariant canonical weight $v^{2|\Phi^+|}$.  The even dimension gives
positive Euler sign.  Opposition and dualization together send
$\lambda$ to $w_0\lambda$, which gives \eqref{eq:char-bar}.

\phantomsection\label{not:canonical-column}To compute the canonical column $C_\lambda$, start at $x=B_\lambda$.
Compute $\bar x-x$ by \eqref{eq:char-straighten} and
\eqref{eq:char-bar}.  While this difference is nonzero, choose a
maximal remaining weight $\mu$ in dominance order.  Let $h(v)$ be its
coefficient in the $B$ basis.  Add $h_{<0}(v)B_\mu$ to $x$, using the
strictly negative powers of $v$.  On exit record the coefficients of
$x=C_\lambda$ in the raw basis $E_\mu$.  Write $a_{\mu,\lambda}$ for
their values at $v=1$.

\begin{proof}[Justification]
Each straightening step stays in $(\eta+\mathbb Z\Phi)\cap
\operatorname{conv}(W\eta)$.  Its interior terms have smaller squared
norm and its reflected endpoint is one simple wall closer to the
dominant chamber.  Thus \eqref{eq:char-straighten} terminates.  To
reach the dominant point of the same norm from $w_0\lambda$, one
must take a reflected endpoint at each of $\delta_\lambda$ steps.
Consequently the coefficient of $B_\lambda$ in $\bar B_\lambda$ is
one and the remaining indices are strictly lower.  At a maximal
residual $\mu$, applying bar
to $\bar x-x$ changes its sign, so $h(v^{-1})=-h(v)$.  The prescribed
addition cancels $h$ and introduces terms only at strictly smaller
indices.  The dominance ideal is finite.  We therefore obtain the
unique bar-invariant element in
$B_\lambda+\sum_{\mu<\lambda}v^{-1}\mathbb Z[v^{-1}]B_\mu$,
the canonical element of Ostrik~\cite[Lemma~2.6]{Ostrik}.  In
particular $a_{\lambda,\lambda}=(-1)^{\delta_\lambda}$.
\end{proof}

\paragraph{Comparison with the graded simple.}
We spell out the normalization of Bezrukavnikov's identification
\cite[\S3.2, Remark~8]{BezTilting}, since the quantum group discussion
there assumes adjoint type.  Use the conventions of
Achar~\cite[\S\S1--3]{AcharNotes}, in which $\langle n\rangle$ acts by
$v^{-n}$.  Write $\widehat\Delta_\eta,\widehat\nabla_\eta,\mathsf L_\eta$
for the standard, costandard and simple exotic objects on the Springer
resolution, indexed by $\eta\in X$.  In the expansion of
$[\mathsf L_{w_0\lambda}]$ in shifted costandards, the coefficient of
$[\widehat\nabla_\eta\langle n\rangle]$ is
\[
 \sum_i(-1)^i\dim\operatorname{Ext}^i
   (\widehat\Delta_\eta\langle n\rangle,\mathsf L_{w_0\lambda}),
\]
by standard--costandard duality~\cite[Theorem~2.2]{AcharNotes}.
Bezrukavnikov's positivity lemma for semisimple groups
\cite[\S\S2.2--2.5, Lemma~9]{BezTilting}, in the form
\cite[(3.1)]{AcharNotes}, gives vanishing for $i>n$.  Thus $n\ge0$
for every nonzero coefficient.  For $n=0$ only the simple head of
$\widehat\Delta_{w_0\lambda}$ contributes, with coefficient one.

By \cite[(1.5) and Proposition~1.6]{AcharNotes}, Springer pushforward
sends $\mathsf L_{w_0\lambda}$ to the normalized simple $\IC_\lambda$
and sends $[\widehat\nabla_\eta]$ to
$v^{-d(\eta)}v^{\delta_\mu} E_\mu$, where $\mu=\dom(\eta)$ and
$d(\eta)$ is the least length taking $\eta$ to the antidominant chamber.
In particular $d(w_0\lambda)=0$.  Duality with respect to
$\mathcal O_{\mathcal N}$ and opposition each send $\IC_\lambda$
to $\IC_{-w_0\lambda}$~\cite[(3.9) and Proposition~4.1]{AcharHardesty}.
Their composite acts by \eqref{eq:char-bar}, by (3.6) and (4.4)
of the same reference.  Thus $(-1)^{\delta_\lambda}[\IC_\lambda]$
is bar-invariant and congruent to $B_\lambda$ modulo
$\sum_\mu v^{-1}\mathbb Z[v^{-1}]B_\mu$.  Uniqueness in
\cite[Lemma~2.6]{Ostrik} gives
$C_\lambda=(-1)^{\delta_\lambda}[\IC_\lambda]$.

\subsection{From a weight to an orbit and its full fibre}
Push $C_\lambda$ forward along the closed embedding of the nilcone in
$\mathfrak g$.  Equivariant homotopy invariance for $\mathfrak g$
identifies this class with a Laurent polynomial
$P(v,t)\in\mathbb Z[v,v^{-1}][X]^W$, its ambient numerator.  Compute
it linearly from the graded column using
\begin{equation}\label{eq:char-ambient}
 P_{E_\mu}(v,t)=(1-q)^r
   \sum_{w\in W}e^{w\mu}
   \prod_{\alpha\in\Phi^+}\frac{1-qe^{-w\alpha}}{1-e^{-w\alpha}}.
\end{equation}
For this formula take the Euler characteristic on the flag variety.
The conormal Koszul resolution for the cotangent subbundle of the
trivial $\mathfrak g$ bundle gives the Cartan factor and one factor
$1-qe^{-\alpha}$ for each positive root at the identity flag.
The equivariant flag Euler formula divides there by
$\prod_{\alpha>0}(1-e^{-\alpha})$ and sums over the fixed flags.
The expression is a virtual character.  One cancels its denominators
before specializing the torus variables.

\begin{algorithm}[Weight to bundle]\label{alg:char-inverse}
For the given dominant weight compute $P=P_{C_\lambda}$ and
$c=\operatorname{ord}_{v=1}P(v,1)$.  For each nilpotent weighted Dynkin
diagram use its dominant cocharacter $h:\mathbb G_m\to T$ and write
$\mathfrak g(j)$ for the weight-$j$ space.  Retain the diagrams with
$\dim\mathfrak g(0)+\dim\mathfrak g(1)=c$.  Among these return the
unique one for which the Laurent polynomial $P(v,h(v))$ is nonzero.
Let $a$ be its lowest nonzero degree and $\epsilon$ the sign of the
coefficient at $a$.  For $P(v,t)=\sum_{j,\mu}p_{j,\mu}v^je^\mu(t)$,
form
\begin{equation}\label{eq:char-fibre}
       S_a(t)=\epsilon
       \sum_{j+\langle\mu,h\rangle=a}p_{j,\mu}e^\mu(t).
\end{equation}
Choose a triple $(e,dh(1),f)$ with the computed diagram.  The output
on $G e$ is the restriction of $S_a$ from $L=Z_G(h)$ to
$H=Z_G(e,h,f)$.
\end{algorithm}

One can supply the list of diagrams or generate it.  Run through the
simple-root labels $0,1,2$, keeping those that yield a cocharacter of
$G$.  In the corresponding spaces $\mathfrak g(2),\mathfrak g(-2)$
test the polynomial equations $[e,f]=dh(1)$.  The two remaining
triple equations hold by construction.  Solvability is decidable by
elimination over the algebraic numbers.  To see why this enumeration
suffices, conjugate the characteristic of any triple to the dominant
chamber.  If a simple-root value exceeds $2$, no root of grade two
can use that simple root.  Then $e$ and $f$ lie in the derived Levi
on the other simple nodes, so their bracket has zero coefficient on
the omitted simple coroot.  A nonzero dominant characteristic in an
irreducible root system has strictly positive simple-coroot
coefficients, by positivity of the inverse Cartan matrix.  This rules
out the proposed value.  For a fixed characteristic all possible
raising elements have open orbits in the same irreducible
$\mathfrak g(2)$ by surjectivity of the raising operator from
$\mathfrak g(0)$, hence are $L$-conjugate.  Conversely the
Jacobson--Morozov conjugacy theorem gives one dominant characteristic
for each orbit.  This includes the zero triple, and in type D it
retains the fixed node numbering.

\begin{theorem}\label{thm:universal-inverse}
Algorithm~\ref{alg:char-inverse} computes $\gamma_G^{-1}(\lambda)$.
\end{theorem}
\begin{proof}
Let $\mathcal O$ denote the open orbit of the coherent simple.
Its Euler Hilbert series on the affine space is
$P(v,1)/(1-v^2)^D$.  The simple restricts to a bundle of positive rank
in one ordinary cohomological degree on $\mathcal O$.  The cohomology
in every other degree is supported in its boundary.  By the Hilbert
polynomial dimension theorem the leading pole contributed by that
bundle survives with a single sign.  Thus $c=D-\dim\mathcal O$.
On the other hand, each irreducible string in the adjoint
$\mathfrak{sl}_2$-module contributes one vector to $\ker(\operatorname{ad}e)$
and exactly one to $\mathfrak g(0)\oplus\mathfrak g(1)$.  This gives
the first filter in the algorithm.

At the point of a different orbit of that same dimension the derived
ambient fibre vanishes: that point lies outside
$\overline{\mathcal O}$.  Its class under the stabilizing one-parameter
group $(h(v),v)$ is consequently $P(v,h(v))=0$.
At $e\in\mathcal O$, remove the closed boundary.  On this ambient open
set the coherent intermediate extension is the shifted pushforward of
its bundle from the smooth closed orbit~\cite[Theorem~4.2 and
Proposition~4.11]{AB}.  The conormal
Koszul formula for the derived fibre at $e$ now gives, for $z\in H$,
\begin{equation}\label{eq:char-koszul}
 P(v,z h(v))=\sigma v^b\operatorname{tr}(\tau(z))
 \prod_{m\ge0}\det\!\left(1-v^{2+m}z\mid\mathfrak g^e[m]\right),
 \qquad \sigma\in\{1,-1\}.
\end{equation}
Indeed $v^{-2}\operatorname{Ad}(zh(v))$ fixes $e$.
The conormal annihilates $[\mathfrak g,e]$ and the invariant form
identifies it with $\mathfrak g^e$ with the additional dual-dilation
weight $2$.  Its $h$-weights $m$ are highest weights of the adjoint
strings, hence nonnegative.  The grading one-parameter group on the
fibre commutes with $H$ and acts by a scalar $v^b$ on the irreducible
module.  This proves the formula, with $\sigma$ the sign of the
cohomological degree.  At the identity the lowest coefficient is
$\sigma\dim\tau$, since the determinant product has constant term one.
Consequently the second filter succeeds exactly on $\mathcal O$ and
$(a,\epsilon)=(b,\sigma)$.
As a check, in the above normalization
\cite[\S3.3 and Theorem~4.5]{AcharHardesty} gives
$a=-k$ and $\epsilon=(-1)^{\delta_\lambda+k}$ for
$k=\tfrac12\operatorname{codim}_{\mathcal N}\mathcal O$.

Extract degree $a$ for every $z$ in \eqref{eq:char-koszul}, including
those at which $\operatorname{tr}\tau(z)=0$.  Every semisimple element
of $H$ is conjugate \emph{in $L$} to a point of $T$.  Such conjugacy
preserves the grading since $h$ is central in $L$.  The degree-$a$
extraction on $T$ is exactly \eqref{eq:char-fibre}; it is $W_L$-invariant.
Every element has the same trace as its semisimple part.  Characters
distinguish irreducibles even on a disconnected complex reductive group,
by orthogonality on a maximal compact subgroup meeting every component.
Finally $G^e=H\ltimes R_u(G^e)$, and its unipotent radical acts
trivially on an irreducible.  Thus the output specifies the entire
$G$-equivariant bundle.
\end{proof}

\subsection{From a bundle to a dominant weight}
For $e$ and $H$ as above, let $S\in R(L)$ have restriction equal to the
given irreducible $\tau\in R(H)$.  The existence and effective
construction of $S$ are proved in Appendix~\ref{sec:character-details}.
Put $\Phi_j=\{\alpha\in\Phi^+:\langle\alpha,h\rangle=j\}$ and write
$\mathcal F(e^\eta)=E_{\operatorname{dom}(\eta)}|_{v=1}$, extending
linearly on finite torus polynomials.  Thus $\mathcal F$ sends each
monomial separately to an ordinary basis vector.

The ordinary Andersen--Jantzen row associated with $S$ is
\begin{equation}\label{eq:char-row}
 R_S=\mathcal F\left(S\prod_{\alpha\in\Phi_0}(1-e^\alpha)
                        \prod_{\alpha\in\Phi_1}(1-e^{-\alpha})\right).
\end{equation}
The trivial Levi representation gives the row $R_{\mathbf1}$, whose
$G$-character is given by McGovern's formula~\cite[Theorem~3.1 and
Corollary~3.2]{McGovern}, \cite[\S4.4]{Ostrik}.  We first describe the
geometry of these rows, then show how to read the support dimension
directly from ordinary coefficients.

\begin{lemma}\label{lem:char-supported}
For any $S\in R(L)$ the row $R_S$ represents a class supported on
$\overline{Ge}$ with restriction $S|_H$ on $Ge$.
\end{lemma}
\begin{proof}
Take the positive parabolic $P_h$ with Lie algebra
$\bigoplus_{j\ge0}\mathfrak g(j)$.  The proper
Jacobson--Morozov resolution
\[
 G\times^{P_h}\mathfrak g(\ge2)\longrightarrow\overline{Ge}
\]
is an isomorphism above $Ge$~\cite[Corollary~8.2(1)]{AdamsVogan}.
Inflate $S$ from the Levi and push its virtual bundle to the cone.
We verify that the resulting class has row \eqref{eq:char-row}.
Pull to the bundle over $G/B^+$ with $B^+\subset P_h$.  Its flag
fibres have structure sheaf of Euler characteristic the trivial module
and no higher cohomology, so this refinement preserves the pushforward.
Inside its Springer bundle the quotient by $\mathfrak g(\ge2)$ has
weights $\Phi_0\sqcup\Phi_1$.  The Koszul class on the full flag
therefore has character
$S\prod_{\Phi_0\sqcup\Phi_1}(1-e^{-\alpha})$.  Conjugating the
positive Borel to the negative one permutes the line weights by $w_0$.
In the ordinary specialization \eqref{eq:char-straighten} gives
$E_\eta=E_{s_i\eta}$ by induction along the interior of a root string.
The pushforward is thus the fold $\mathcal F$ of this polynomial.  The
longest Levi element changes $\Phi_0$ to $-\Phi_0$ and permutes
$\Phi_1$, fixing $S$.  Applying it before folding yields precisely
\eqref{eq:char-row}.  Over $Ge$ the resolution is an isomorphism
and the inflated bundle restricts to $S|_H$.
\end{proof}

Fix a positive $W$-invariant quadratic form on $X\otimes\mathbb R$,
chosen rational for computations.  For an ordinary row
$B=\sum_\mu b_\mu E_\mu|_{v=1}$ define its moments by
\begin{equation}\label{eq:char-moment}
 M_j(B)=\sum_\mu b_\mu\|\mu\|^{2j},\qquad
 M_0(B)=\sum_\mu b_\mu .
\end{equation}
We write $M_j(C_\lambda)$ for the moment of the ordinary specialization,
whose coefficients are $a_{\mu,\lambda}$.  The next result gives an
alternative to the Hilbert series in Theorem~\ref{thm:universal-inverse}.

\begin{theorem}[First nonzero moment]\label{thm:char-moment}
Let $\gamma_G^{-1}(\lambda)=(\mathcal O,\mathcal E)$ and put
$k=\tfrac12\operatorname{codim}_{\mathcal N}\mathcal O$.
Then
\[
 \min\{j\ge0:M_j(C_\lambda)\ne0\}=k,\qquad
 |M_k(C_\lambda)|=c_{\mathcal O}\operatorname{rank}\mathcal E,
 \qquad c_{\mathcal O}=|M_k(R_{\mathbf1})|>0 ,
\]
where the row $R_{\mathbf1}$ is formed for $\mathcal O$.
\end{theorem}
\begin{proof}
For a Levi lift $S$ of the fibre, Proposition~\ref{prop:char-moment}
proves that $M_j(R_S)=0$ for $j<k$ and
$M_k(R_S)=(-1)^k c_{\mathcal O}\dim S$, with $c_{\mathcal O}>0$.
We pass from the row to the simple by induction on orbit dimension.
The subgroup of ordinary coherent classes supported on
$\overline{\mathcal O}$ has as a basis the simple classes
on its orbits, as explained in Section~\ref{geo:foundations}
using \cite[Proposition~4.11 and Corollaries~4.13--4.14]{AB}.  By
Lemma~\ref{lem:char-supported}, restriction to $\mathcal O$ gives
exactly $\mathcal E$.  Thus $R_S$ differs from $\pm C_\lambda|_{v=1}$
by a sum of simple classes on boundary orbits.  These have larger
codimension, so by induction their moments through order $k$ vanish.
At the origin the boundary is empty.  Now $\dim S$ equals the rank of
the fibre, giving both assertions.
\end{proof}

\begin{corollary}[The affine cell of a weight]\label{cor:char-affine}
In the extended affine Weyl group of the dual root datum, let
$w_\lambda$ have least length in $Wt_\lambda W$, where $t_\lambda$
is translation by $\lambda$. Lusztig's $a$-function satisfies
\[
      a(w_\lambda)=\min\{j\ge0:M_j(C_\lambda)\ne0\}.
\]
\end{corollary}
\begin{proof}
The two-sided cell of $w_\lambda$ corresponds to the orbit of
$\gamma_G^{-1}(\lambda)$ by Bezrukavnikov's compatibility
theorem~\cite[Remark~6]{BezFlags}, \cite[\S1.1]{AHR}.
Lusztig's formula~\cite[Theorem~4.8(c)]{LusztigCellsIV} identifies
the value of $a$ on this cell with the dimension of the Springer
fibre, which is half the codimension of the orbit in the nilpotent
cone~\cite[\S2.5.1]{BezFlags}.  Apply Theorem~\ref{thm:char-moment}.
\end{proof}

\begin{corollary}\label{cor:char-multiplicity}
Let $\mathcal A$ be a nonzero $G$-equivariant coherent sheaf on
$\mathcal N$ and put $2k=\operatorname{codim}_{\mathcal N}
\operatorname{supp}\mathcal A$.  Its first nonzero moment has order
$k$, and
\[
  (-1)^k M_k([\mathcal A])=
    \sum_{\mathcal O} c_{\mathcal O}
       \operatorname{length}_{\eta_{\mathcal O}}\mathcal A .
\]
Here $\mathcal O$ runs over the top-dimensional orbits of the support,
and $\eta_{\mathcal O}$ is the generic point of $\overline{\mathcal O}$.
\end{corollary}
\begin{proof}
Filter $\mathcal A$ by powers of the ideal of its reduced support.
On each top-dimensional orbit the successive quotients are
equivariant bundles whose ranks sum to the indicated generic length.
For each irreducible factor of these bundles choose a lift as in
Lemma~\ref{lem:char-lift} and subtract its supported row.
By localization on the reduced support, the difference is a class
on the complement of the top-dimensional orbits.  Its moments
through order $k$ vanish by Theorem~\ref{thm:char-moment}.
Proposition~\ref{prop:char-moment} gives the displayed sum and
vanishing in smaller degrees.  Every summand is positive.
\end{proof}

In particular one can combine coefficients on each sphere of fixed
squared norm before computing any moments of a simple column.  If $s$ nonzero sums remain,
then $k<s$ by invertibility of the Vandermonde matrix on the $s$
distinct squared norms.  In the forward direction the desired order
is known in advance, so just one moment per candidate suffices.

\begin{algorithm}[Bundle to weight]\label{alg:char-forward}
Start with $R_S$ and put $k=|\Phi_0|+\tfrac12|\Phi_1|$.
Choose a maximal index $\lambda$ in the residual row and divide its
coefficient by the unit $a_{\lambda,\lambda}$.  If the quotient is
$1$ or $-1$ and $M_k(C_\lambda)\ne0$, return $\lambda$.
Otherwise subtract the quotient times the entire ordinary column
$(a_{\mu,\lambda})_\mu$ and repeat.
\end{algorithm}

\begin{theorem}\label{thm:universal-forward}
Algorithm~\ref{alg:char-forward} terminates and computes
$\gamma_G(Ge,\tau)$ for every lift $S$.
\end{theorem}
\begin{proof}
The dimension count in Theorem~\ref{thm:universal-inverse} gives
$2k=\dim\mathcal N-\dim Ge$.  The proof of
Theorem~\ref{thm:char-moment} shows that exactly one constituent
of $R_S$ has nonzero moment of order $k$.  Its coefficient is a unit
and it has the required index.  Each pivot in the
algorithm is final because all off-diagonal entries of its column are
strictly lower.  Only finitely many indices occur below the finitely
many starting weights, so the algorithm reaches this constituent.
This completes the proof of Theorem~\ref{thm:universal-lv}.
\end{proof}

\begin{example}\label{ex:char-rank-one}
Both algorithms can be run by hand for the genuine central character
on the regular orbit of $\mathrm{SL}_2$~\cite[\S4.1]{Ostrik}.
Put $x=e^\omega$ for the
fundamental weight.  The simple column at $\omega$ is $-vE_\omega$:
indeed $E_{-\omega}=v^2E_\omega$.  Formula~\eqref{eq:char-ambient}
gives $P=-v(1-v^2)(x+x^{-1})$.  At $x=1$ its zero at $v=1$ is
simple, so the orbit has dimension two.  For its principal cocharacter
put $x=v$ and obtain $v^4-1$.  The lowest coefficient has sign $-1$
and degree zero.  Formula~\eqref{eq:char-fibre} gives $x^{-1}$,
whose restriction to $H=\{\pm I\}$ is the nontrivial character.
Conversely take $S=x^{-1}$ on the torus Levi.  The products in
\eqref{eq:char-row} are empty, so $R=E_\omega|_{v=1}$.  The first
pivot, indexed by $\omega$, has coefficient $-1$.  Here $k=0$ and
$M_0(C_\omega)=-1$, so we return $\omega$.
\end{example}

\begin{example}[A boundary pivot in $G_2$]\label{ex:char-moment}
Take the short-root orbit $\widetilde A_1$ and the two-dimensional
representation of its reductive stabilizer.  In the notation of
Section~\ref{sec:exceptional}, the short and long simple roots are
$\alpha,\beta$, respectively, and the Levi has simple root $\beta$.
Here $\Phi_1=\{\alpha,\alpha+\beta\}$, so $k=2$.  Lift the fibre by
$S=e^{\omega_2}+e^{\omega_2-\beta}$.  Writing $A_{ab}$ for the ordinary
class of $a\omega_1+b\omega_2$, we obtain
\[
 R_S=A_{21}-A_{11}-A_{30}+A_{01},
 \qquad R_{\mathbf1}=A_{11}-A_{20}-A_{01}+A_{00}.
\]
The first two pivot columns, specialized at $v=1$ by
\eqref{eq:char-straighten} and \eqref{eq:char-bar}, are
\begin{align*}
 C_{21}|_{v=1}&=A_{21}-A_{02}-A_{11}+A_{20}+A_{01}-A_{10},\\
 C_{02}|_{v=1}&=-A_{02}+A_{30}+A_{20}-A_{10}.
\end{align*}
With squared norm $2a^2+6ab+6b^2$, the first column has second moment
$26^2-24^2-14^2+8^2+6^2-2^2=0$.  Thus the largest index belongs
to the boundary.  Subtracting this column leaves $-C_{02}|_{v=1}$,
whose second moment is $192$, twice the value $96$ for $R_{\mathbf1}$.
The algorithm returns $2\omega_2$ and the ratio recovers the rank.
\end{example}

\section{Spinorial weights and triality}\label{sec:spin}

Write $p:\Spin_M\to\SO_M$ for the vector covering, with kernel
$\{1,-1\}$.  The differential identifies the nilpotent cones.
It carries a triple $(e,h,f)$ to the same triple in the vector
representation.  If $H$ denotes the full triple centralizer in
$\SO_M$, the triple centralizer in $\Spin_M$ is $\widetilde H=p^{-1}(H)$.
Indeed, each lift of an element centralizing the triple has the same
adjoint action.  Thus the nilpotent orbits, including the two orbits
of a very-even shape, have the labels of the special orthogonal group.
The input on an orbit is now a representation of $\widetilde H$.
Call it \emph{genuine} when $-1$ acts by $-1$.

For a genuine fibre the weight lies on the half-integral lattice.
Section~\ref{app:spin-fold} gives a single type A calculation on
$2n$ boxes for this entire lattice. To see what information its
labels must retain, we first compute a genuine fibre by the character
method of Section~\ref{sec:universal} and then describe the action
of the components of $\widetilde H$.

\begin{theorem}\label{thm:spin}
For $\Spin_{2n+1}$ and $\Spin_{2n}$ the character construction on the
simply connected weight lattice computes both directions of the
ordinary bijection, including all genuine bundles.  On the sector
where $-1$ acts trivially the special orthogonal diagram gives both
directions by inflation.  In Bourbaki Dynkin coordinates
$a=(a_1,\ldots,a_n)$ the genuine sector is given by
\[
  a_n\equiv1\pmod 2 \quad(B_n),\qquad
  a_{n-1}+a_n\equiv1\pmod 2\quad(D_n).
\]
\end{theorem}
\begin{proof}
For $B_n$, the last fundamental weight is
$(\varepsilon_1+\cdots+\varepsilon_n)/2$.  The others are integral
partial sums of the $\varepsilon_i$.  For $D_n$ the terminal
fundamental weights are
$(\varepsilon_1+\cdots+\varepsilon_{n-1}\mp\varepsilon_n)/2$.
In each series the vector-quotient lattice is $\mathbb Z^n$ in the
$\varepsilon_i$.  This gives the two congruences.

A homogeneous line on the flag variety has on the central kernel the
character of its weight, in our Springer convention.  Every weight
in the triangular expansion differs from it by an element of the
root lattice and so has the same character.  Restriction of the
simple to its open orbit gives that character on the fibre.  When
it is trivial, the entire equivariant structure descends through $p$.
This descent commutes with the Springer map and with intermediate
extension, giving the special orthogonal assertion. For either
character of the covering kernel, take the Dynkin Levi
$\widetilde L=Z_{\Spin_M}(h)$.
The orbit $\widetilde L/\widetilde H$ is open in $\mathfrak g(2)$.
Consequently the virtual-character input for the forward construction
exists in $R(\widetilde L)$, and the inverse returns its restriction
to all of $\widetilde H$.  Computing with the simply connected
lattice keeps the spinorial coset during straightening, restriction
and elimination.
\end{proof}

On orbit-to-weight input one may give the character as a virtual Levi
character, with two representatives identified by their restrictions
to $\widetilde H$.  If instead the input is a matrix representation,
use a faithful realization of the group in the character comparison.
For example, $\Spin_{2n+1}$ has its faithful spin representation.
In even dimension the sum of the two half-spin representations
is faithful in the simple range.  This choice permits the comparison
to distinguish $1$ from the central element $-1$.

\subsection{Compact labels and the size of a character}\label{sec:spin-encoding}
At the zero orbit the triple centralizer and its Dynkin Levi are both $G$.
Write $V_\nu$ for the irreducible fibre of highest weight $\nu$. Then
\[
              \gamma_G(0,V_\nu)=\nu+2\rho.
\]
Indeed the zero-section Koszul and Weyl-denominator calculation in
Lemma~\ref{geo:point} uses only the root system and applies to the Spin
weight lattice. Addition and subtraction of $2\rho$ give both directions
in $O(n)$ arithmetic operations on highest-weight labels in rank $n$.
At the regular orbit, each central character gives its minuscule
representative, with $0$ allowed for the trivial character. This is the
least dominant index in its root-lattice coset, so its ordinary canonical
class is its Springer class up to sign. The Springer map is an isomorphism
over the regular orbit, and the line there restricts to the specified
central character. For the genuine characters the representatives are
$\omega_n$ in type $B_n$ and $\omega_{n-1},\omega_n$ in type $D_n$.

These examples distinguish two natural specifications of the output. At
the origin take $V_\nu$ to be the spin representation in type $B_n$.
Its weights are the $2^n$ choices $(\pm\tfrac12,\ldots,\pm\tfrac12)$,
each with multiplicity one. A half-spin representation in type $D_n$
has the $2^{n-1}$ choices of one sign parity. Since restriction from the
Dynkin Levi is the identity at zero, an expanded torus character for the
output must actually list this many monomials. The linear bounds below
use highest weights and discrete stabilizer labels, and include the cost of
reading or writing those labels.

\begin{example}[A genuine rank-two fibre for $\Spin_7$]\label{ex:spin-seven}
Put $A_\mu$ for the raw graded Springer class in this example and
write $abc$ for $a\omega_1+b\omega_2+c\omega_3$ when the digits
are nonnegative.  The orbit of partition $(5,1,1)$ has weighted
Dynkin diagram $(2,2,0)$.  Its triple centralizer in $\SO_7$ is
\[
   \{(s,B)\in O_1\times O_2:s\det B=1\}\simeq O_2 .
\]
On the inverse image of this group, consider the restriction of the
Levi character
\[
          S=e^{-\omega_2+\omega_3}+e^{-\omega_3}.
\]
Its two weights differ by the Levi simple root $\alpha_3$.
The covering torus above $\SO_2$ acts with opposite nontrivial
characters, and an element above a reflection interchanges their
lines.  Thus the restriction is irreducible of dimension two, and
the kernel element $-1$ acts by $-1$.

There are no grade-one roots and the sole positive grade-zero root
is $\alpha_3$.  Fold $S(1-e^{\alpha_3})$ into ordinary dominant
Springer classes.  Since $\alpha_3=-\omega_2+2\omega_3$, the
two surviving exponents are $-\omega_3$ and
$-2\omega_2+3\omega_3$ with opposite signs.  Their dominant
representatives are $001$ and $101$, respectively.  The canonical
class at $101$ has raw expansion
\[
               v^8 A_{101}-v^2 A_{001}
\]
in the graded normalization of the character construction.  Its
ordinary specialization is the negative of the supported row.
It follows that $\gamma_{\Spin_7}((5,1,1),S|_{\widetilde H})
=\omega_1+\omega_3$.

For the inverse, the ambient numerator of this two-term class has
Hilbert vanishing order five.  The only orthogonal partition of
seven with this ambient codimension is $(5,1,1)$, as one also sees
from $\dim\mathfrak g(0)+\dim\mathfrak g(1)$.  The cocharacter
has simple-coroot coordinates $(4,6,3)$.  After substitution the
lowest degree is $-1$, its signed coefficient at the identity is
$-2$, and its coefficient on the Levi torus is $-S$.  The positive
rank convention recovers precisely the two weights above.
\end{example}

\subsection{Compact labels for genuine bundles in type \texorpdfstring{$B$}{B}}
\label{sec:spin-b-labels}

Let $V$ have dimension $2n+1$ and write the decomposition of its
nilpotent triple as $V=\bigoplus_d S_d\otimes M_d$, where
$\dim S_d=d$ and $m_d=\dim M_d$. Put $I=\{d\text{ odd}:m_d\text{
odd}\}$ and $k=|I|$. The identity $\sum d m_d=2n+1$ makes $k$ odd.
The full triple centralizer $H$ in $\SO(V)$ has a symplectic factor
on $M_d$ at each even size and orthogonal factors of product determinant
one at the odd sizes. Write $\widetilde H$ for its inverse image in
$\Spin(V)$ and $H_1=p^{-1}(H^\circ)$, where $p:\Spin(V)\to\SO(V)$
is the vector covering.

For the general classification by Clifford theory using the identity
component, see Achar, Hardesty and Riche~\cite[Theorem~2.16]{AHRdisc}.
We work directly with the normal subgroup $H_1$, which also contains
the covering kernel when the kernel lies outside $\widetilde H^\circ$.

\begin{proposition}\label{prop:spin-b-labels}
At a fixed orbit, the genuine irreducible $\widetilde H$-modules are
in bijection with one decreasing tuple of length $\lfloor m_d/2\rfloor$
for each present size $d$. For even $d$ the tuple consists of
nonnegative integers. For odd $d$ it consists of positive half-integers
in $\mathbb Z+\tfrac12$. In the restriction to $H_1$, each possible
choice of the terminal signs at the even-dimensional orthogonal
multiplicity spaces occurs with multiplicity $2^{(k-1)/2}$.
\end{proposition}

\begin{proof}
For odd $d$, an orthogonal basis of the symmetric space $S_d$
expresses the action on $S_d\otimes M_d$ as $d$ copies of the
defining orthogonal action on $M_d$. Multiplying the $d$ commuting
even Clifford lifts gives a homomorphism $\Spin(M_d)\to H_1$ taking
$-1$ to $(-1)^d=-1$. This applies to the double cover of a torus
when $m_d=2$ and to $\Spin_1=\mu_2$ when $m_d=1$. For even $d$,
the symplectic factor is simply connected, so its homomorphism to the
ambient special orthogonal group lifts uniquely. These commuting
maps together surject onto $H_1$: their projections give $H^\circ$
and their image contains the covering kernel. The relations between
the factors identify the covering signs of the spin factors.
Indeed an element mapping to the identity projects to the identity
on every $M_d$, so its only possible entries are central signs from
the spin factors with product one.

Consequently a genuine $H_1$-irreducible is specified by an ordinary
symplectic highest weight on each even size and a genuine spin highest
weight on each odd size. At an even-dimensional orthogonal factor the
last coordinate can have either sign and has absolute value at least
$1/2$. Reflection of that factor changes this sign. It can be combined
with $-I$ on any factor indexed by $I$ to preserve total determinant.
The sign choices therefore form one conjugacy class of $H_1$-types
for each tuple of absolute coordinates. Fix its all-positive member
$U$. Its stabilizer in the component quotient consists of the even
subsets of $I$, since each reflected even-dimensional factor would
change its nonzero terminal coordinate.

For $d\in I$, choose the Clifford volume element $c_d$ of
$S_d\otimes M_d$, with an orthonormal basis. It covers minus the
identity on that summand under the Pin covering. Distinct such
elements anticommute because both summands have odd dimension.
For an even subset $J\subset I$, the ordered product $c_J$ lies in
$\Spin(V)$, centralizes $H_1$ and lifts the component specified by
$J$. For even subsets $J,K$ its commutator with $c_K$ is
$(-1)^{|J\cap K|}$. On $U$ this is the scalar $(-1)^{|J\cap K|}$.
Thus the multiplicity space over $U$ is an irreducible module for
the twisted group algebra of the even subsets with this commutator
pairing. The dot product on the even-sum subspace of $\mathbb F_2^k$
is nondegenerate: its orthogonal complement in the full space is
spanned by the all-ones vector, which has odd sum. Hence only the
identity basis element is central in this algebra. It is semisimple
over $\mathbb C$, being the genuine summand of the group algebra of
the finite group generated by the $c_J$ and $-1$. Its dimension
$2^{k-1}$ now identifies it with a single matrix algebra of degree
$2^{(k-1)/2}$. There is precisely one choice of the multiplicity
module. Inducing from the stabilizer of $U$ to $\widetilde H$
gives the unique irreducible containing $U$: its distinct conjugate
$H_1$-isotypic summands are permuted transitively. Conversely every
genuine irreducible arises in this way.
\end{proof}

The compact fibre uses at most $n$ coordinates in total and the input
partition determines their multiplicities. For example, for
$(5,3,1)$ in $\Spin_9$ all the tuples are empty, and $k=3$ gives
one genuine fibre of dimension two.

\subsection{A compact diagram on the half-integral lattice}\label{app:spin-fold}

Put $s=1$ in type B, $s=0$ in type D, and $M=2n+s$.  A genuine
dominant weight $w$ has half-integral orthonormal coordinates, all in
$\mathbb Z+\tfrac12$.  Set $u_i=|w_i|$.  The extra datum in type D is the
central character of the fibre, encoded by
\[
             c=\sum_{i=1}^n(w_i-\tfrac12)\pmod 2 .
\]
For $n\ge2$ two genuine weights have the same central character
precisely when their difference is integral with even sum. Changing
the sign of $w_n$ exchanges the two characters. For a rank-one
residual factor $\Spin_2$ the group itself is a torus. There the
bit distinguishes the two characters of a given magnitude.

\paragraph{Compact genuine labels.}
On a partition $\beta$ write $b_d$ for the multiplicity of size $d$.  At
even $d$ take an ordinary dominant symplectic tuple $\nu_d$; at odd $d$
take a decreasing tuple of positive half-integers $\nu_d$ giving the
magnitudes of the connected highest weight.  Both tuples have length
$\lfloor b_d/2\rfloor$.  These magnitudes specify one genuine labelled
orbit in B.  In D, prescribing $c$ specifies one, including the orbit
itself for a very-even shape.

Proposition~\ref{prop:spin-b-labels} proves the assertion in B.  The
description there of the lifted connected factors, the action on
terminal signs, and the commutator pairing also applies in D.  Write
$I$ for the odd sizes of odd multiplicity and $J$ for the odd sizes
of positive even multiplicity.  In D, $|I|$ is even.  For nonempty
$I$ the even sign changes on $I$ fixing a constituent have commutator
pairing given by the dot product on the even-sum subspace of
$\mathbb F_2^{I}$.  Its radical is the line spanned by the all-ones
vector.  The center of the twisted group algebra therefore has basis
$1,c_I$, where $c_I$ is the product of the Clifford volumes indexed
by $I$.  Semisimplicity gives two simple modules, distinguished by
the two opposite square roots of the scalar $c_I^2$.
Multiplying $c_I$ by the volumes of the remaining
even-dimensional summands gives the ambient volume lifting $-I$.
Those latter volumes belong to the inverse image of the identity
component of the orthogonal triple centralizer, and their product has
fixed action on the chosen constituent.  Hence the two possibilities
have opposite ambient volume characters.

If $I$ is empty and $J$ nonempty, the allowed terminal sign changes
have even parity.  This leaves two orbits of constituents, with
trivial component stabilizer.  Reversing a single sign reverses the
action of the corresponding spin volume and hence of the ambient
volume.  Finally, if $I=J=\varnothing$, the partition is very even.
There is one genuine extension on each twin for the specified
symplectic tuples.  An orthogonal isometry interchanging the twins
reverses the ambient volume.  These cases prove the compact labelling
assertion and explain the use of the full central character in D.

When every odd size occurs at most once and all symplectic labels
vanish, the fibre factors through the component group. In this case
the description recovers the genuine local systems of
Sommers~\cite[\S3.2, Propositions~3.2--3.3 and the following
very-even case]{Sommers}. The argument above also allows nontrivial
representations of the connected factors.

Here is the conversion between the bit $c$ and the Siegel convention
when all $b_d$ are even. Choose a maximal isotropic half in each
multiplicity space. In the positive Siegel realization, take the
constituent with positive terminal coordinates at every odd size.
Its bit is
\[
       c_+\equiv\sum_{d,i}\nu_{d,i}-n/2\pmod 2 .
\]
Indeed a simultaneous half-turn of the multiplicity planes rotates
each of their positive coordinates through $\pi$ in each of $d$
copies. In the chosen ambient torus its lift therefore acts on
weight $w$ by $\exp(\pi i\sum_j w_j)$. On the indicated constituent
it acts by $\exp(\pi i\sum_{d,i}\nu_{d,i})$. The lift is central,
so equality of these scalars gives the formula. Changing one
terminal sign, or passing to the opposite very-even orbit, adds
one to the bit. Thus the comparison with $c_+$ takes a single
pass through the compact labels.

\paragraph{From the weight to the diagram.}
Apply Achar's inverse to the integral $2n$-tuple
\[
                 (u,-u^{\rm rev})-\tfrac12\mathbf1 .
\]
Write $m_d$ for its multiplicities.  Add $d/2$ to each row label of
length $d$, and call the resulting list $k_d$.  Duality and determinant
translation for $\GL_{2n}$ imply $k_d=-k_d^{\rm rev}$.  In particular,
at odd sizes $m_d$ is even and $k_d$ has no zero.  Set $\delta_0=0$,
take $\delta_j=s$ for large $j$, and put
\begin{align}
 \delta_j&=s+\sum_{\substack{d>j\\d\ {\rm even}}}m_d\pmod2
                   &&(j\ {\rm odd}),\nonumber\\
 \delta_j&=\delta_{j-1}\delta_{j+1}[0\notin k_j]
                   &&(j>0\ {\rm even}).\label{eq:spin-fold-deficit}
\end{align}
The partition and shifts are
\[
       b_d=m_d+2\delta_d-\delta_{d-1}-\delta_{d+1},
       \qquad t_d=(d\bmod2)-\delta_d .
\]
Take $x+t_d$ for every positive $x\in k_d$.  Pad the resulting tuple
to length $\lfloor b_d/2\rfloor$ by $\tfrac12$ at odd $d$, by zero at
even $d$.  This is $\nu_d$. Retain $c$ in D.

\paragraph{From the diagram to the weight.}
Use the following inversion of \eqref{eq:spin-fold-deficit}:
\[
 \delta_{2j}=\sum_{\substack{d<2j\\d\ {\rm odd}}} b_d \pmod 2,\qquad
 \delta_d=[\,\delta_{d-1}=1\ \text{or}\ \delta_{d+1}=1\
                   \text{or}\ \tfrac12\in\nu_d\,]\quad(d\ {\rm odd}).
\]
Set $m_d=b_d-2\delta_d+\delta_{d-1}+\delta_{d+1}$.
Put $y_d=\nu_d-t_d\mathbf1$. At odd $d$ take the first $m_d/2$
coordinates of $y_d$. At even $d$ take all strictly positive
coordinates of $y_d$. Adjoin their
negatives in reverse order, inserting central zeros to length $m_d$.
These are the lists $k_d$.  Subtract $d/2$ from each label and run
batched insertion.  Add $\tfrac12$ to its first $n$ output coordinates
to recover $u$; choose the terminal sign using $c$ in D.

\begin{proposition}\label{prop:spin-half-fold}
The two procedures are mutually inverse bijections between the genuine
dominant weights and the compact genuine labels in types B and D.  Each
uses $O(n)$ arithmetic operations and $O(n)$ words on ordered input.
\end{proposition}
\begin{proof}
At even $d$, $m_d$ and the sum of its two neighboring deficits have
the same parity.  An active even deficit forces both neighbors to one
and every label occurs in a nonzero pair.  In this case $b_d=m_d$ and
all the positive labels are shifted down by one.  At an inactive even
size the neighbors require deletion of zero, one or two zero labels.
For one, odd multiplicity provides a zero; for two, the even rule
requires a zero, and symmetry gives at least two.  Thus $b_d$ is
nonnegative and even.  Conversely, restoring positive labels and
padding with zeros reverses these operations.

At odd $d$, if $\delta_d=0$, both neighbors vanish.  Then $b_d=m_d$
and each magnitude is at least $3/2$.  If $\delta_d=1$, the size
gains $2-\delta_{d-1}-\delta_{d+1}$ rows, with one extra magnitude
$\tfrac12$ exactly when both neighbors vanish.  Since $m_d$ is even,
the parity of $b_d$ records the change between its two even neighbors.
Telescoping gives the stated inversion at all even positions.  The
odd deficit is now visible either from an active neighbor or from the
extra half.  This proves that all original deficits and labels return.

Conversely, for arbitrary compact labels, the even deficits agree with
the prescribed upper boundary since the number of odd parts has parity
$s$.  At an odd size with two inactive neighbors the multiplicity is
even.  A coordinate $\tfrac12$ there supplies precisely the slot to
delete when the odd deficit is active.  With active neighbors the
prescribed $m_d/2$ takes all slots at that size.  At an active even
size the reconstructed labels are all nonzero; at an inactive even
size with two active neighbors the reconstruction inserts at least two
zeros.  This recovers the original deficit tests and all magnitudes.
The relation between $m_d$ and $b_d$, summed with coefficient $d$,
increases the total number of boxes by $\delta_\infty-\delta_0=s$.
The output of batched insertion, after adding $\tfrac12$ throughout,
is self-dual by the symmetry of $k_d$ and the type A translation and
duality identities. The choice of the terminal sign is unique because
the two signs give opposite parities $c$.  The size scans visit $O(n)$
positions and all label lists have total length $O(n)$, so the linear
type A bounds apply in both directions.
\end{proof}

For instance, for $w=(3/2,1/2,1/2)$ in $\Spin_7$, the integral list
is $(1,0,0,-1,-1,-2)$.  It gives two rows, of lengths four and two,
both with centered label zero.  The deficits give $(5,1,1)$ with
magnitude $\tfrac12$ on its two-dimensional orthogonal multiplicity
space.  The corresponding fibre has rank two, as the independent
character calculation in Example~\ref{ex:spin-seven} shows.

Theorem~\ref{thm:spin-identity} identifies this diagram with ordinary
Lusztig--Vogan on the whole genuine lattice. Its proof in
Appendix~\ref{app:spin-families} compares the two-column change caused by
adjoining one copy of every half-integral level with induction along
an isotropic Grassmannian. A missing level gives a Levi restriction
that bounds the orbit from below and determines the fibre in case
of equality. The two maps are bijections, so any strict inequality
would generate an infinite increasing chain of partitions of
$2n+s$.

\subsection{Three eight-dimensional realizations}
For $\Spin_8$, the vector representation at node $1$ and the
half-spin representations at nodes $3,4$ are permuted by triality.
Each maps $\Spin_8$ onto a copy of $\SO_8$ with an order-two
central kernel $K_j$, $j\in\{1,3,4\}$.  The three $K_j$ are the
three lines in the center $(\mathbb Z/2)^2$.  A nontrivial central
character kills exactly one line, and the trivial character kills
all three.  This gives a special orthogonal diagram for every $\Spin_8$
weight and bundle, provided one records the chosen representation
when reading its Jordan partition and its two very-even orientations.

More explicitly, let $\sigma_j$ be the pinned automorphism swapping
nodes $1,j$ and let $a'=\sigma_j(a)$.  Choose $j$ with
$a'_3\equiv a'_4\pmod 2$, giving preference to $1$ whenever it is
available.  The $\SO_8$ weight for the inverse diagram is
\[
  \left(a'_1+a'_2+\tfrac12(a'_3+a'_4),\
        a'_2+\tfrac12(a'_3+a'_4),\
        \tfrac12(a'_3+a'_4),\ \tfrac12(a'_4-a'_3)\right).
\]
The answer consists of $j$ and the resulting orthogonal pair,
inflated through $p\circ\sigma_j$.  In the other direction, starting
in that quotient realization, apply the orthogonal forward map to
obtain $x=(x_1,x_2,x_3,x_4)$, then apply $\sigma_j$ to
$(x_1-x_2,x_2-x_3,x_3-x_4,x_3+x_4)$.  Correctness follows from
the descent in Theorem~\ref{thm:spin} and naturality under a pinned
isomorphism, which identifies the corresponding flag lines,
Springer maps and open-orbit bundles.

\begin{example}
Take $a=(0,0,1,0)$.  The vector quotient is unavailable and swapping
nodes $1,3$ gives $a'=(1,0,0,0)$.  Its integral orthogonal weight
is $(1,0,0,0)$.  The $\SO_8$ diagram gives the regular orbit $(7,1)$
in this realization, with the nontrivial centralizer character.
Indeed its reductive stabilizer is
$\{(s_7,s_1):s_7s_1=1\}\simeq\mu_2$, and the fibre has character
$(s_7,s_1)\mapsto s_1$.  Inflation and the inverse node permutation
therefore give the regular $\Spin_8$ bundle of central character
$[\omega_3]$.  The same computation in the node-$4$ realization
gives $[\omega_4]$.  At $a=(2,0,0,1)$ the node-$4$ realization
gives $x=(2,1,1,1)$ and hence partition $(4,4)$ with positive
Siegel orientation and highest weight $1$ on the multiplicity
space.  Here the diagram retains an orientation as well as a
quotient realization.
\end{example}

\section{Exceptional groups}\label{sec:exceptional}
Use Bourbaki numbering.  Thus $\omega_1$ is the highest weight of the
seven-dimensional representation of $G_2$.  We first give formulas for the
simply connected group.  The central descent theorem then selects the bundles
and weights for either adjoint quotient in the $E$ series.  The character
algorithm applies to every orbit and every irreducible bundle.  Some infinite
families admit considerably shorter calculations.

\subsection{Every weight of \texorpdfstring{$G_2$}{G2}}
Write $k=2u+r$, with $r\in\{0,1\}$. In the two one-parameter
families the input $k$ is the highest weight of the fibre for the
reductive stabilizer $\SL_2$. The symbols $\mathbf 1$, $V$ and $\varepsilon$ denote the
trivial, standard and sign representations of $S_3$.
\begin{equation}\label{eq:exc-g2}
\begin{array}{lll}
\toprule
\mathcal O & \text{fibre}&\gamma(\mathcal O,\text{fibre})\\ \midrule
0&(a,b)&(a+2,b+2)\\
A_1&k&(u+3-r,r)\\
\widetilde A_1&k&(1-r,u+1+r)\\
G_2(a_1)&\mathbf 1,\ V,\ \varepsilon &(1,0),\ (0,1),\ (2,0)\\
G_2&\mathbf 1&(0,0)\\ \bottomrule
\end{array}
\end{equation}
The lattice picture gives an inverse.  Its columns record the first Dynkin
label, and its rows the second.  Write $M,S,Z,R$ for the minimal, short-root,
zero and regular orbits, respectively.
\[
\begin{array}{c|ccccc}
 &0&1&2&3&\cdots\\\hline
\vdots&S&S&Z&Z&\cdots\\
2&S&S&Z&Z&\cdots\\
1&V&S&M&M&\cdots\\
0&R&\mathbf1&\varepsilon&M&\cdots
\end{array}
\]
In the $M$ strip invert by $r=b$, $u=a-3+r$.  In the $S$ strip invert by
$r=1-a$, $u=b-1-r$.  Together with subtraction of $(2,2)$ in $Z$, these
rules take a bounded number of arithmetic operations in both directions.
For example $(4,1)$ has $r=1,u=2$ on $A_1$, and therefore has fibre
of highest weight $5$.

The two infinite strips and the three subregular entries appear in
Achar's thesis~\cite[Table~B.3, p.~69]{AcharThesis}, with the coordinates
reversed. The formulas on $Z,M,S,R$ agree with Zhang's
Theorem~1.2(a--c,e)~\cite{ZhangG2}. On the subregular orbit our
assignment agrees with Ostrik~\cite[\S4.7]{Ostrik}, who also numbers
the fundamental weights in reverse order, and with the values of
Wong's map $\Psi$~\cite[p.~1093]{Wong}. Zhang's
Theorem~1.2(d)~\cite[p.~1139]{ZhangG2} interchanges $V$ and $\varepsilon$.
We give a derivation of the table in ordinary equivariant $K$-theory.

Write $\alpha,\beta$ for the short and long simple roots, of squared
lengths $2$ and $6$. If the supported row in \eqref{eq:char-row} has
a unique index of greatest norm, triangularity forces that index to
occur in the simple expansion. If it lies on no boundary orbit, it
is the answer for the given fibre. We apply this observation in
increasing order of orbit dimension. The origin gives the shift by
$2\rho$. On the minimal orbit, Theorem~\ref{thm:exc-minimal} below
gives $p=k+3$ and $X=(k+1)\omega_1/2$, since projection orthogonal
to the highest root leaves $(k+1)\alpha/2$. This gives the $M$ strip.

For $\widetilde A_1$ take a root vector of weight
$\delta=2\alpha+\beta=\omega_1$. The grading by $\delta^\vee$ has
$\Phi_0=\{\beta\}$, $\Phi_1=\{\alpha,\alpha+\beta\}$ and
$\Phi_2=\{\delta\}$. Thus the stabilizer in the Levi is the kernel
of $\delta$, the derived $\SL_2$ of root $\beta$.
In the orthogonal basis $\delta,\beta$ choose the Levi lift
$\eta=c\delta+k\beta/2$ with $c=r/2$. Its Dynkin labels
$(c-3k/2,k)$ are integral. Write $[x,y]=e^{x\delta+y\beta}$.
By Proposition~\ref{prop:char-compact} the polynomial to fold is
\begin{align*}
 e^\eta(1-e^\beta)&(1-e^{-\alpha})(1-e^{-\alpha-\beta})\\
 &=\sum_{x\in\{c,c-1\}}\bigl([x,k/2]-[x,k/2+1]\bigr)\\
 &\quad +[c-\tfrac12,(k+3)/2]-[c-\tfrac12,(k-1)/2].
\end{align*}
The exponent with $\beta$-coefficient $(k+3)/2$ has strictly
greatest norm. Indeed, its squared norm is at
least $6((k+3)/2)^2$, whereas the other five give at most
$2+6((k+2)/2)^2$. Move $\beta$ to $\omega_2$ and $-\delta$ to
$\alpha$ by the same Weyl element, using the reflection in $\alpha$
to choose the second sign. The dominant result is
$(u+3/2)\omega_2+\alpha/2$ for even $k$, and $(u+2)\omega_2$ for
odd $k$. Both have first label below two, excluding the two smaller
orbits. This proves the $S$ strip. For $k=1$ this choice of lift
reaches the answer $(0,2)$ in one step, avoiding the boundary pivot
of Example~\ref{ex:char-moment}.

The subregular grading has simple-root values $(0,2)$ and fundamental-weight
values $(2,4)$. Its Levi is $\GL_2$, with $\omega_1$ the highest
weight of the defining module $U$ and $\omega_2$ its determinant.
In these coordinates
the grade-two space is $\operatorname{Sym}^3 U\otimes\det(U)^{-1}$.
Indeed its four weights are $\beta+i\alpha$, $0\le i\le3$, for $\alpha$
short and $\beta$ long. A cubic with three distinct roots has stabilizer
$S_3$. Every permutation of its roots lifts uniquely since a scalar acts on
the twisted cubic by that scalar. The faithful two-dimensional module
$U$ restricts to $V$, since a sum of characters kills the three-cycles.
Its determinant restricts to $\varepsilon$. These are the lifts in
Sommers's table~\cite[\S2.2, p.~9]{Sommers}. Now $\Phi_0=\{\alpha\}$
and $\Phi_1$ is empty. Folding $e^\eta(1-e^\alpha)$ for the lifts
$0,\omega_1,\omega_2$ gives, respectively,
\[
 A_0-A_{\omega_1},\qquad
 A_{\omega_1}-A_{\omega_2},\qquad
 A_{\omega_2}-A_{2\omega_1}.
\]
In each difference the second weight has greater norm and lies
outside the three previously computed regions. This proves the
subregular row. Only the origin of the weight lattice remains for
the regular orbit.

The same rows explain the discrepancy. For the parabolic with Levi
root $\beta$, the cotangent moment map has image the subregular
closure by Richardson's theorem~\cite{Richardson} and dimension.
It is generically finite and hence finite \'etale over the open
orbit by equivariance in characteristic zero.
The flag refinement and Koszul calculation of
Lemma~\ref{lem:char-supported} give the row $A_0-A_{\omega_2}$
for the pushforward of its structure sheaf, since the only omitted
positive root is $\beta$. This is the sum of the first two rows
above. Restricting to the subregular orbit gives the permutation
representation $\mathbf1\oplus V$ on the generic fibre. The action
on the three sheets is transitive since the invariant space has
dimension one. The subgroup of $S_3$ fixing
a sheet thus has order two, whereas the proof of
\cite[Theorem~5.3, p.~1149]{ZhangG2} uses a subgroup of order three.
For the sixfold cover in \cite[proof of Theorem~5.5, p.~1150]{ZhangG2},
the regular representation contains $V$ with multiplicity two.

One can check the assignment directly on the graded fibres. Put
$e_{a,b}=E_{(a,b)}$ in the notation of Section~\ref{sec:universal}.
The three canonical classes computed by Ostrik~\cite[\S4.7]{Ostrik}
are, in the same order,
\[
 -v^5 e_{1,0}+v^{-1}e_{0,0},\qquad
 -v^5 e_{0,1}+v e_{1,0},\qquad
 -v^5 e_{2,0}+v^3e_{0,1}.
\]
These follow by rank-one straightening and bar invariance. The swap of
$x,y$ fixes the twisted cubic $xy(x-y)$ and gives a transposition,
conjugate in the Levi to $\operatorname{diag}(1,-1)$. For each $e_\mu$
apply the six Demazure operators with indices $1,2,1,2,1,2$ to
$e^\mu\prod_{\alpha>0}(1-v^2e^{-\alpha})$.  The omitted ambient Cartan
factor $(1-v^2)^2$ has constant coefficient one.  At the subregular
cocharacter replace $v^d e^{(a,b)}$ by $v^{d+2a+4b}$, inserting $(-1)^b$
for the transposition.  The lowest identity degree in all three expressions
is $-1$.  At this same degree their pairs of coefficients are, respectively,
$(1,1),(2,0),(1,-1)$.  At the regular cocharacter, substitution of
$v^{d+6a+10b}$ gives zero in all three cases.  The nonzero subregular
coefficient and vanishing on the only larger orbit identify the support.
The rank and transposition trace give exactly the three fibres of
\eqref{eq:exc-g2}.  In particular the zero trace for $V$ must be read in
the degree already determined at the identity.

\subsection{Projection from the highest root}
Let $\theta$ be the highest root.  In each exceptional type it is itself a
fundamental weight $\omega_j$.  The values of $j$ in the order
$G_2,F_4,E_6,E_7,E_8$ are $2,1,2,1,8$.  The parabolic $P_j$ stabilizing
the highest-root line has Levi $L$ with root system $\theta^\perp\cap\Phi$.
The full triple centralizer of a highest-root vector is
$H=\ker(\theta:L\to\mathbb C^\times)$.  Indeed the grading by
$\theta^\vee$ has a one-dimensional grade-two space on which $L$ acts by
$\theta$.  The character $\theta$ is primitive, so $H$ is connected:
it contains the derived group of $L$ and the kernel of the induced
character of the quotient torus is connected.  Restriction identifies its
dominant characters with the dominant Levi weights modulo $\mathbb Z\theta$.
Thus one can specify a bundle by the nonnegative labels away from $j$,
and extend them to a weight $\mu$ with $\mu_j=0$.

\begin{theorem}\label{thm:exc-minimal}
Put $p=\langle\mu+\rho,\theta^\vee\rangle$.  Define
\[
 X=\operatorname{dom}\bigl(\mu+\rho-\tfrac p2\theta\bigr).
\]
Then
\[
 \gamma(\mathcal O_{\min},\mu)=
 \begin{cases}X+\rho,&p\ \text{even},\\
 X+\rho-\alpha_i/2,&p\ \text{odd}.
 \end{cases}
\]
In the second case $i$ is the unique vanishing Dynkin label of $X$.
For each fixed type, both the formula and its inverse use a bounded
number of integer arithmetic operations, independently of the
magnitudes of the labels.
\end{theorem}

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(235,79)
  \put(17,11){\vector(1,0){184}}
  \put(30,5){\vector(0,1){59}}
  \put(30,11){\vector(2,1){106}}
  \put(136,63){\vector(0,-1){50}}
  \put(139,62){\makebox(0,0)[l]{$\mu+\rho$}}
  \put(138,38){\makebox(0,0)[l]{$-\tfrac p2\theta$}}
  \put(133,6){\makebox(0,0)[t]{$U$}}
  \put(207,12){\makebox(0,0)[l]{$\theta^\perp$}}
  \put(30,70){\makebox(0,0){$\theta$}}
\end{picture}
\caption{Project $\mu+\rho$ to $U$ along the highest root, in the plane
spanned by $\mu+\rho$ and $\theta$.  Moving $U$ into the dominant chamber
gives the weight $X$ of Theorem~\ref{thm:exc-minimal}.}
\end{figure}

\begin{proof}
Write $\rho_0$ for the half-sum of the positive roots of $L$.
For any integer $t$ the irreducible Levi module of highest weight
$\eta=\mu+t\theta$ restricts to the given $H$-module.  Use it in the
ordinary supported pushforward for the Dynkin grading.  Write
$\operatorname{fold}$ for the additive map $e^\xi\mapsto
A_{\operatorname{dom}\xi}$ to the ordinary Andersen--Jantzen basis.
The Levi highest-weight formula, Proposition~\ref{prop:char-compact}
applied to \eqref{eq:char-row}, gives the row
\[
 \operatorname{fold}\!\left(e^\eta
 \prod_{\alpha\in\Phi_0}(1-e^\alpha)
 \prod_{\alpha\in\Phi_1}(1-e^{-\alpha})\right).
\]
The positive roots are exhausted by the two sets in these products and the
root $\theta$ of degree two.  Reversing the grade-zero factors and applying
the Weyl denominator identity rewrites the expression inside the fold as
\begin{equation}\label{eq:exc-quot}
 \pm\, e^{\eta+2\rho_0-\rho}
    \frac{\sum_{u\in W}\det(u)e^{u\rho}}{1-e^{-\theta}} .
\end{equation}
This quotient is a finite Laurent polynomial.  Set $c\in\{0,1\}$ to be
the parity of $p$.  Take
$t=(c-2-\langle\mu,\theta^\vee\rangle+\langle\rho,\theta^\vee\rangle)/2$,
so that
$\langle\eta+2\rho_0-\rho,\theta^\vee\rangle=c-2$.
Here $t$ is integral by the definition of $c$, and
$\rho_0\perp\theta$. The projection
of $\eta+2\rho_0-\rho$ perpendicular to $\theta$ is the projection of
$\mu+\rho$. Indeed, $\alpha\mapsto -s_\theta\alpha=\theta-\alpha$
permutes the grade-one roots, so
$\rho-\rho_0=(\tfrac12+|\Phi_1|/4)\theta$.
Move this projection to $X$ and carry $\theta$ to $\beta$ by the same
Weyl element.  In \eqref{eq:exc-quot} pair $z=u\rho$ with $s_\beta z$,
taking $m=-\langle z,\beta^\vee\rangle>0$.
The quotient of $1-e^{m\beta}$ by $1-e^{-\beta}$ is
$-\sum_{k=1}^{m}e^{k\beta}$.  The surviving exponents are therefore
\begin{equation}\label{eq:exc-string}
 X+z+(c/2+k)\beta,\qquad 0\le k<m,
\end{equation}
with coefficient $\det u$ up to a common sign.

We determine precisely which of these exponents attain the greatest norm.
Write $b=c/2+k$.  Orthogonality of $X$ to $\beta$ gives
\[
 \|X+z+b\beta\|^2=\|X+z\|^2-b(m-b)\|\beta\|^2 .
\]
Also $\|X+z\|\le\|X+\rho\|$, with equality exactly when
$z\in W_X\rho$. The root system perpendicular to $X$ contains $\beta$
and has no root perpendicular to $\beta$. Indeed the pullback of such a root
would be a Levi root annihilating the strictly Levi-dominant
$\mu+\rho$. Hence this subsystem is irreducible and $\beta^\vee$
is regular in it. Choose its positive system so that $\beta^\vee$
is dominant. Every simple root then pairs with $\beta^\vee$ by at
least one, while every root pairs by at most two since $\beta$ is
long. The highest root therefore has height at most two, leaving only
$A_1$ and $A_2$, both consisting of long roots. If the subsystem is $A_2$,
another of its roots pairs with $\beta^\vee$ by $\pm1$ and has the
same length as $\beta$.  Pairing its coroot with the transported
$\mu+\rho=X+(p/2)\beta$ shows that $p$ is even.

For $c=0$, equality in both norm bounds requires $k=0$ and
$z\in W_X\rho$.  Every such exponent folds to $X+\rho$.  Its coefficient
up to sign is the signed count of those $u\in W_X$ with
$\langle u\rho,\beta^\vee\rangle<0$.  Conjugation under $W_X$ lets us
take $\beta$ simple, changing only the common sign.  There is one
admissible $u$ in $A_1$.  In $A_2$ their lengths are $1,2,3$.
The extremal coefficient thus has absolute value one.
For $c=1$ the fixed system is $A_1$.  Arrange $\beta=\alpha_i$.
The loss $b(m-b)\|\beta\|^2$ is at least
$(2m-1)\|\beta\|^2/4$.  The least possible loss $\|\beta\|^2/4$
and initial norm $\|X+\rho\|$ occur together only for
$z=s_i\rho$, $m=1$.  The resulting exponent
$X+\rho-\alpha_i/2$ has label zero at $i$ and positive labels elsewhere.
It is integral by \eqref{eq:exc-quot} and \eqref{eq:exc-string}.

The resolution is an isomorphism on the open minimal orbit, where its
class is the prescribed fibre.  All other possible coherent simples in
the supported row belong to the origin.  Their leading weights are
$\nu+2\rho$ with $\nu$ dominant.  The unique greatest-norm index just
found has a coordinate one or zero.  Triangularity of the coherent simple
basis implies that this index occurs among the simple constituents:
at a maximal norm the change of basis is diagonal with unit entries.
It belongs to the open orbit and identifies its fibre.
\end{proof}

The proof yields an image test involving only the walls of the
dominant chamber. It also gives the same formula in the classical
types, including the component character in type $C$. Liang and
Zhang~\cite{LiangZhang} studied the induced representations attached
to bundles on the classical minimal orbits.
In a simply laced system we count every root as long.

\begin{corollary}[Minimal orbits in all types]\label{cor:minimal-all}
Let $G$ be simply connected and simple, $L=Z_G(\theta^\vee)$, and
take for $\mu$ any $L$-dominant weight representing the fibre modulo
$\mathbb Z\theta$. Theorem~\ref{thm:exc-minimal} holds with this
convention. A dominant weight $w$ belongs to the minimal nonzero
orbit precisely in the following two cases.
\begin{enumerate}
\item The smallest label of $w$ is one, attained at a single long
node or at two adjacent long nodes. Put $X=w-\rho$ and $c=0$.
\item A long node $i$ has $w_i=0$, and $X=w-\rho+\alpha_i/2$ has
strictly positive labels away from $i$. Put $c=1$.
\end{enumerate}
Carry a long simple root perpendicular to $X$ to $\theta$ by a Weyl
element, carrying $X$ along with it. Make the result $L$-dominant
using $W_L$, and denote it by $U$. The inverse is
\[
                 \mu\equiv U-\rho+\tfrac c2\theta
                          \pmod{\mathbb Z\theta}.
\]
With the usual ordered coordinates, the image test and both maps
take $O(\operatorname{rank}G)$ arithmetic operations.
\end{corollary}
\begin{proof}
For every simple type $\theta$ is the only root of grade two, by
the length bound on its pairing with $\theta^\vee$. The triple
centralizer $H=\ker(\theta:L\to\mathbb C^\times)$ contains $[L,L]$.
Since $L=Z(L)^\circ[L,L]$, the group $H$ is generated by $[L,L]$
and $H\cap Z(L)^\circ$. Thus a Levi irreducible stays irreducible
on $H$. Its highest weight restricts to $T\cap H$, whose character
group is $X^*(T)/\mathbb Z\theta$. Conversely each highest weight
on $T\cap H$ lifts to a weight of $T$ with the same labels on the
Levi simple coroots, hence to an $L$-dominant weight. This describes
all the fibres, including when $H$ is disconnected.

The proof by Weyl strings above now applies verbatim. Changing the lift
by $\theta$ adds two to $p$ and preserves the projection. The two
possibilities for the subsystem perpendicular to $X$ give the stated
necessary conditions, since in the odd case the vanishing node is long.

Conversely, in either case the subsystem perpendicular to $X$ has type
$A_1$ or $A_2$, with all roots long. All choices of its simple root
are conjugate under $W_X$, and no root in it is perpendicular to the
chosen root. Consequently $U$ is strictly $L$-dominant. The displayed
representative for $\mu$ is integral. In the odd case the transported
half-root in $X$ and the added $\theta/2$ sum to $\theta$.
It follows that $\mu$ is $L$-dominant, that
$\langle\mu+\rho,\theta^\vee\rangle=c$, and that its projection is
$U$. The forward formula gives $w$.

The wall test scans the Dynkin labels once. In the exceptional types
each chamber reduction uses at most $|\Phi^+|$ simple reflections,
and the inverse reads off $U_i-1$ away from node $j$. In types $B$
and $D$ projection along $e_1+e_2$ replaces two coordinates by
opposites. One inserts their common magnitude into the ordered list
of remaining magnitudes, or removes two equal magnitudes in reverse.
In type $D$ the parity of sign changes determines the final sign
when no entry is zero. Proposition~\ref{prop:spin-minimal} spells out
these coordinate operations, including the case of a threefold tie.

For $\SL_N$ use coordinates modulo the constant vector. In a lift
$\mu$ the sum $\mu_1+\mu_N$ labels the length-two row and
$\mu_2,\ldots,\mu_{N-1}$ label the singletons, up to the common
determinant twist. Put $a=\mu+\rho$.
Projection replaces $a_1,a_N$ by two copies of their
mean, since $\theta=e_1-e_N$. Insert these in the already ordered
interior list $a_2,\ldots,a_{N-1}$. Conversely, move the pair of
equal entries at the chosen wall of $X$ to the ends, leaving the
interior in order. This gives $U$.

For $\Sp_{2n}$ one has $\theta=2e_1$. Write
$\mu=(b,t_1,\ldots,t_{n-1})$, where $b\in\{0,1\}$ specifies the
character of $\Or_1$ and $t$ the highest weight of $\Sp_{2n-2}$.
Projection deletes the first coordinate of $\mu+\rho$ and places
a zero last after sorting. Hence
\[
             w_i=t_i+2(n-i)+1\quad(i<n),\qquad
             w_n=1-((n+b)\bmod 2).
\]
This also gives the inverse by subtraction and a parity test.
In particular it recovers both signs in the $\Sp_8$ example of
Section~\ref{c:section}.
\end{proof}

\begin{example}
For $E_8$, take $(2,3,4,5,6,7,8)$ at the seven nodes other than node
eight.  The projection and reflection proceed as follows:
\[
\begin{array}{rcl}
 \mu+\rho&=&(3,4,5,6,7,8,9,1),\\
 p&=&170,\\
 2X=\operatorname{dom}(2\mu+2\rho-170\omega_8)
    &=&(16,6,12,0,2,12,10,6),\\
 \gamma(\mathcal O_{\min},\mu)&=&(9,4,7,1,2,7,6,4).
\end{array}
\]
The coordinate one at node four recovers the reflecting wall in the
inverse.  Other examples, each with labels $1,2,\ldots,
\operatorname{rank}(G)-1$ in order off the omitted node, are
$(2,1,3,4)$ in $F_4$, $(6,3,5,1,1,4)$ in $E_6$ and
$(7,4,6,0,2,5,3)$ in $E_7$.  The last input uses the odd branch.
\end{example}

\subsection{Computing individual character values}
For a finite component group a few traces often suffice to identify
the fibre. In this situation one can avoid expanding the ambient
character into torus monomials. Start with the graded column
$C_\lambda=\sum_{\mu,d}c_{\mu,d}v^dE_\mu$. The first nonzero
moment in Theorem~\ref{thm:char-moment} gives the orbit dimension.
Among diagrams of that dimension there is exactly one with
$P(2,h(2))\ne0$. Indeed, on the correct orbit every conormal factor
in \eqref{eq:char-koszul} at the identity is a nonzero power of
$1-2^{2+m}$, and the other diagrams give zero identically.

Now let $z$ have finite order in the triple centralizer $H$, and set
\[
 D_z=\prod_{m\ge0}\det(1-2^{2+m}z\mid\mathfrak g^e[m]).
\]
All eigenvalues of $z$ are roots of unity, so $D_z\ne0$. The raising
map from $\mathfrak g(m)$ onto $\mathfrak g(m+2)$ has kernel
$\mathfrak g^e[m]$ for $m\ge0$. Thus $D_z$ can be computed by taking
ratios of determinants on the two graded spaces, directly from the
roots after conjugating $z$ into $T$ in the Dynkin Levi. Equation
\eqref{eq:char-koszul} gives
\[
 \frac{\operatorname{tr}(\tau(z))}{\dim\tau}
   =\frac{P(2,zh(2))}{P(2,h(2))}\,\frac{D_1}{D_z}.
\]
The sign and grading shift cancel. The moment theorem gives
$\dim\tau$. For the subregular orbit of $G_2$ and a transposition
$z$, one gets $D_1=(-15)^3(-63)$ and $D_z=(-15)^2(17)(65)$.
In the order of \eqref{eq:exc-g2} the three pairs
$(P(2,h(2)),P(2,zh(2)))$ are
$(D_1/2,D_z/2)$, $(D_1,0)$, and $(D_1/2,-D_z/2)$.

To evaluate at a possibly singular torus point $x=zh(2)$, put
$r=\operatorname{rank}G$ and take $t=x\exp(s\,2\rho^\vee)$ formally. Write
$\Delta(t)=e^\rho(t)\prod_{\alpha>0}(1-e^{-\alpha}(t))$ and
$m=\#\{\alpha>0:e^\alpha(x)=1\}$. The denominator $\Delta(t)$ has
order exactly $m$ in $s$, since $\rho^\vee$ is regular. Clear the
denominators in \eqref{eq:char-ambient} by Weyl alternation to obtain
\[
 P(2,x)=
 \frac{(-3)^r}{[s^m]\Delta(t)}
 [s^m]\sum_{w\in W}\det(w)
 \prod_{\alpha>0}(1-4e^{-w\alpha}(t))
 \sum_{\mu,d}c_{\mu,d}\,2^d e^{w(\mu+\rho)}(t).
\]
Only Taylor coefficients through degree $m$ are needed. For fixed
type and fixed torsion points the products can be prepared once.
If the graded column has $S$ nonzero terms with degrees and weight
coordinates bounded in absolute value by $M$, repeated squaring
then costs $O_G(S\log(M+2))$ arithmetic operations in a fixed
cyclotomic field per evaluation. This bound starts with the column
already computed and includes a factor of $|W|$ in its constant.

\subsection{Subregular characters and components}
For the simply connected $E$ groups the subregular triple centralizer
is the center.  Its characters, represented by minuscule weights
including zero, have the following indices in the indicated order:
\[
\begin{array}{c|ccc}
 G&\multicolumn{3}{c}{\text{representatives }\mu\quad\longmapsto\quad
             \text{subregular indices}}\\\hline
 E_6&(0,\omega_1,\omega_6)&\longmapsto&(\omega_2,\omega_5,\omega_3)\\
 E_7&(0,\omega_7)&\longmapsto&(\omega_1,\omega_2)\\
 E_8&(0)&\longmapsto&(\omega_8)
\end{array}
\]
Indeed the subregular diagram in each case has a zero at node four
and twos elsewhere. The derived Dynkin Levi has type $A_1$.
Each of the three neighbors $j$ of node four contributes a copy of
the standard $\SL_2$-module in grade two, with roots $\alpha_j$
and $\alpha_j+\alpha_4$.
Each remaining node other than four contributes a line.
In the open orbit the three standard components define distinct
points of the projective line, and every line component is nonzero.
The projective action of a stabilizer element
therefore fixes three distinct points, so the element is central in
the Levi. It fixes every simple-root space and hence belongs to $Z(G)$.
Conversely $Z(G)$ fixes the triple.

We use Ostrik's rank-one calculation~\cite[\S4.6]{Ostrik} with a
central character twist. Each listed $\mu$ is perpendicular to
$\alpha_i$ for $i=4$, so it defines a line on the Dynkin resolution
with the indicated central character.
The one-dimensional Koszul factor for the omitted root, after folding,
gives $A_\mu-A_{\operatorname{dom}(\mu+\alpha_i)}$ up to sign.
The two indices differ in squared norm by two with roots of square
length two.  In their lattice coset all squared-norm differences are
even integers; its unique dominant representative of least norm is
$\mu$.  All indices in the triangular conversion lie below the larger
of these weights, and the smaller one belongs to the regular orbit.
The new index therefore belongs to the subregular bundle.  Computing the
dominant representative gives the displayed list.  In the adjoint
group only the zero central character is admitted.

A full fibre computation is more informative when two bundles have
the same dimension.  For $F_4(a_3)$ the triple centralizer is $S_4$.
At characteristic $h=(0,2,0,0)$ the ambient codimension is $12$.
One can evaluate the lowest generic character on the two torus elements
with fundamental-weight values $(+,-,-,-)$ and $(+,+,-,+)$.  They give
the transposition and double-transposition traces, respectively:
\begin{equation}\label{eq:exc-f4}
\begin{array}{c|rrr|l}
\text{Specht label}&\dim& \chi(12)&\chi((12)(34))&\gamma\\\hline
(4)       &1& 1& 1&\omega_2\\
(3,1)     &3& 1&-1&\omega_1+\omega_3\\
(2,2)     &2& 0& 2&\omega_1+2\omega_4\\
(2,1,1)   &3&-1&-1&\omega_2+\omega_4\\
(1^4)     &1&-1& 1&2\omega_3
\end{array}
\end{equation}
The five indices agree with Wong's $\Psi$-values~\cite[p.~1094]{Wong}.
Here the $-$ entry on the first involution in the unique nontrivial
one-dimensional character identifies the odd involution.  Appendix~\ref{app:exc-finite}
specifies root representatives and a character calculation reproducing
the table.  The sign twist of the three-dimensional representation
reverses its transposition trace.  Thus the same calculation separates
the two rank-three fibres.

\subsection{A short test on even orbits}
Suppose that $h$ is even, $I=[P:Q]$ is the index of the root lattice in
the weight lattice, short roots have squared length two, and
$m=|\Phi_L^+|$. For the moments of Theorem~\ref{thm:char-moment}
choose the integral quadratic form $\mu\mapsto I\|\mu\|^2$.
Given a dominant Levi weight
$\eta$, put $\lambda=\operatorname{dom}(\eta+2\rho_L)$.
The compact supported row for its representation $V_\eta^L$ is
\[
 B_\eta=\sum_{u\in W_L}\det(u)
     A_{\operatorname{dom}(\eta+\rho_L-u\rho_L)}.
\]
Its greatest norm occurs only for the longest Levi Weyl element, since
$\eta+\rho_L$ is Levi regular.  Thus $C_\lambda$ occurs with coefficient
$\pm1$.  The exponential generating function for the moments of $B_\eta$ is
\[
 e^{t I(\|\eta+\rho_L\|^2+\|\rho_L\|^2)}
 \prod_{\alpha\in\Phi_L^+}\bigl(-2\sinh(t I(\eta+\rho_L,\alpha))\bigr)
\]
by the Weyl denominator identity.  Its first nonzero derivative is of
order $m$, and its absolute value is
\[
 c_L\dim V_\eta^L,\qquad
 c_L=m!\prod_{\alpha\in\Phi_L^+}2I(\rho_L,\alpha).
\]
Taking $\eta=0$ identifies $c_L$ with the constant $c_{Ge}$ of
Theorem~\ref{thm:char-moment}. Thus on every simple with dense orbit
$Ge$, the absolute moment of order $m$ is $c_L$ times its fibre rank.

This yields a fast certificate: if $|M_m(C_\lambda)|=c_L\dim V_\eta^L$,
then the orbit of $C_\lambda$ is $Ge$ for the triple $(e,h,f)$, and the full
fibre is $V_\eta^L|_H$.  Indeed the nonzero moment puts $C_\lambda$ on
the open orbit.  Its multiplicity one and its rank exhaust the actual
semisimple restriction of $V_\eta^L$.  In a weight-to-bundle computation
one can try small Levi weights on the even diagrams of the measured
codimension, checking $\operatorname{dom}(\eta+2\rho_L)=\lambda$ before
evaluating this certificate.  For $E_8(a_4)$ the diagram $20020202$
has grade-zero Levi of type $A_1^4$, so $m=4$ and $c_L=4!\,2^4=384$.
The Levi character $\eta=\omega_8$ gives $\lambda=\omega_1+\omega_8$
and $|M_4(C_\lambda)|=384$. This recovers the sign of $S_2$, whose
lift is listed in \cite[\S2.2, p.~8]{Sommers}. The index agrees
with Wong's $\Psi$-value~\cite[p.~1098]{Wong}.
The graded inverse of Theorem~\ref{thm:universal-inverse} decides every
remaining case.

\section{The group and its character lattice}\label{sec:forms}

Let $G$ be a connected complex reductive group.  Fix a maximal torus
$T$ and a choice of positive roots.  The ordinary nilpotent cone is the
zero fibre of the adjoint quotient.  Its projection on the Lie algebra of
the connected center is zero.  Thus the cone of a torus is a point, and
the central torus of $G$ acts trivially on every nilpotent orbit.  Its
character on an irreducible equivariant bundle is nevertheless part of the input.

\subsection{A central quotient}
Achar, Hardesty, and Riche~\cite[Lemma~2.3, Remark~2.5, and \S4.1]{AHR}
use a separable central isogeny to reduce to the case in which the derived
subgroup is simply connected. We describe how an arbitrary central isogeny
over $\mathbb C$ affects both sides of the Lusztig--Vogan bijection.
Let $p:\widetilde G\longrightarrow G$ be a central isogeny of connected
reductive groups, with kernel $K$.  Use the inverse image
$\widetilde T=p^{-1}(T)$ as maximal torus and transport the positive roots
by $p$.  The pullback of the character lattice has image
\begin{equation}\label{eq:forms-lattice}
       p^*X^*(T)=\{\widetilde\lambda\in X^*(\widetilde T):
                                 \widetilde\lambda|_K=1\}.
\end{equation}

\begin{theorem}[Central descent]\label{thm:central-descent}
The differential of $p$ identifies the orbit sets.  The $\widetilde
G$-equivariant bundles which descend to $G$ are precisely those on
whose fibres $K$ acts trivially.  If $(\mathcal O,\mathcal E)$ is a
$G$-pair, then
\[
      \gamma_{\widetilde G}(\mathcal O,p^*\mathcal E)
                       =p^*\gamma_G(\mathcal O,\mathcal E).
\]
More generally, the character of any central subgroup acting on the
fibre of an irreducible equivariant bundle is the restriction of its
LV weight to that subgroup.
\end{theorem}
\begin{proof}
The adjoint action factors through the common adjoint group, and the
differential identifies the two Lie algebras.  In particular
$\widetilde G^x=p^{-1}(G^x)$ for every point of the cone.  A
representation of this preimage factors through $G^x$ exactly when
$K$ is trivial on it.  This argument uses the entire stabilizer.

For an equivariant coherent sheaf on the cone the finite diagonalizable
group $K$ acts fibrewise over the identity of the base.  Its
character decomposition is an exact direct sum decomposition, and the
trivial summand is equivalent to the category for $G$ because an equivariant
structure on which $K$ is trivial factors uniquely through the quotient.
The same statement holds on the flag variety and on its cotangent bundle.
The equivalence commutes with proper Springer pushforward and identifies
the equivariant line of a character $\lambda$ with the line of
$p^*\lambda$.  The orbit inclusions and their stalk and costalk
conditions are preserved, so the equivalence also identifies an
intermediate extension with the intermediate extension of the inflated
bundle.  It respects both bases defining the ordinary correspondence.

For the final assertion, all weights in a triangular expansion have
the same restriction to the center since their differences belong to
the root lattice.  The center acts on a Springer class of index $\lambda$
by $\lambda|_{Z(G)}$ in our highest-weight convention.  The
decomposition into central characters therefore puts its corresponding
simple in this same summand.  Restriction to the open orbit identifies
the central character of the fibre.
\end{proof}

\subsection{Products and tori}
\begin{lemma}\label{lem:forms-product}
The bijection on a direct product is the direct product of the
bijections.  On a torus $T_0$ it carries the equivariant line of
character $\eta$ on the zero orbit to $\eta\in X^*(T_0)$.
\end{lemma}
\begin{proof}
On a torus the flag variety, cotangent bundle and cone are points.
Each Springer line is already the irreducible sheaf on that point.
For two factors, the nilpotent cone, orbits, stabilizers and Springer
resolutions are products.  To identify the irreducible fibres, recall
that the unipotent radicals act trivially.  Restriction to one
reductive factor splits into isotypic summands preserved by the
other.  Irreducibility leaves a single outer tensor product $V\otimes W$ and the
other factor acts irreducibly on $W$.  This also applies to reductive
stabilizers with finite component group.

The Springer pushforward of two exterior-product lines is the
exterior product of their pushforwards by K\"unneth.  For orbit
intermediate extensions, the middle perversities on a product stratum
add since codimensions add, and the derived stalks and costalks
on that stratum are exterior products.
On a boundary stratum at least one factor satisfies the strict
boundary inequalities.  The external product therefore has the
required strict conditions there and the prescribed irreducible
bundle in the prescribed shift on the dense orbit.  Uniqueness of
intermediate extension proves the claim on simples. Finally, multiplying
the two expansions in \eqref{geo:triangular} gives the pair of leading
indices with coefficient $\pm1$ and only lower terms in the product
dominance order. Induction
gives the assertion for any finite product.
\end{proof}

\begin{theorem}[Ordinary LV for a connected reductive group]\label{thm:all-forms}
Choose a presentation
\[
       p:\ T_0\times\prod_{i=1}^r G_i^{\mathrm{sc}}
                  \longrightarrow G,\qquad K=\ker p,
\]
where $T_0$ is a torus, the $G_i^{\mathrm{sc}}$ are simply connected
groups with simple Lie algebra, and $K$ is finite central. Let $\eta\in X^*(T_0)$,
let $(\mathcal O_i,\tau_i)$ be the labelled orbits of the simple
factors, and put $\lambda_i=\gamma_{G_i^{\mathrm{sc}}}
(\mathcal O_i,\tau_i)$.  The admissible inputs for $G$ are exactly
the tuples satisfying
\begin{equation}\label{eq:forms-kernel}
     \eta(k_0)\prod_{i=1}^r \chi_{\tau_i}(k_i)=1
       \qquad\text{for every } (k_0,k_1,\ldots,k_r)\in K,
\end{equation}
where $\chi_{\tau_i}$ is the scalar central character.  For such
an input the LV weight of $G$ is the unique weight with pullback
$(\eta,\lambda_1,\ldots,\lambda_r)$.  Starting from a dominant
weight of $G$, pull back, apply each simple-factor inverse, and
descend the outer tensor product of the resulting fibres with
the torus character $\eta$.  Both procedures terminate for every
input.
\end{theorem}
\begin{proof}
Take $T_0=Z(G)^\circ$ and take the simply connected cover of the
derived group.  The multiplication map from these groups to $G$
has surjective differential, since the Lie algebra is the sum of
its center and its derived algebra.  Its image is therefore an open
subgroup and hence all of $G$.  Its differential is an isomorphism,
so the kernel is finite and hence central, since conjugation by a
connected group acts trivially on a finite normal subgroup.  The
simply connected cover of the derived group splits according to the
connected components of its Dynkin diagram \cite[17.23 and 19.64]{MilneRG}.

On the cover, Lemma~\ref{lem:forms-product} identifies the pair and
its weight factor by factor.  The action of a central tuple on the
outer tensor product is multiplication by the left side of
\eqref{eq:forms-kernel}.  By Theorem~\ref{thm:central-descent}, the
same expression is the restriction of the product weight.  Thus
\eqref{eq:forms-lattice} is precisely the descent test for the pair.
There are finitely many simple factors and each of their algorithms
terminates.  When $r=0$ this argument includes a torus and, in
dimension zero, the trivial group.
\end{proof}

Here is the lattice test using a based root datum.  Relative to
maximal tori of the chosen isogeny write
$\widetilde X=X^*(T_0)\oplus\bigoplus_i P_i$, where $P_i$ is the
full weight lattice of factor $i$, and write $X=p^*X^*(T)\subset
\widetilde X$.  Restriction to $K$ identifies
$X^*(K)=\widetilde X/X$.  In bases of these lattices put the
inclusion into Smith normal form $\operatorname{diag}(b_1,\dots,b_s)$.
A weight tuple with transformed coordinates $y_j$ descends precisely
when $b_j\mid y_j$ for every $j$.  On bundle input one may instead
test generators of $K$ directly by \eqref{eq:forms-kernel}.

One can also start with the exact trace of the fibre on the full
triple centralizer. Give the matrix models and the isogeny over
$\overline{\mathbb Q}$, using the encoding of
Theorem~\ref{thm:universal-lv}. Pull back the trace and divide by its
value at the identity. By Lemma~\ref{lem:forms-product}, restriction
to $T_0$ now gives $\eta$, and restriction to the $i$th triple
centralizer gives $\operatorname{tr}(\tau_i)/\dim\tau_i$.
Enumerate dominant weights of the $i$th factor by increasing norm
and run Algorithm~\ref{alg:char-inverse}. On the specified orbit
use the given triple and compare normalized traces on every component as in
Lemma~\ref{lem:char-lift}. The bijection ensures a match, unique by
linear independence of irreducible characters. This conversion is
unnecessary on factor input.

\begin{example}[Descent across two factors]\label{ex:SO4}
Let $G=\SO_4=(\SL_2\times\SL_2)/\langle(-I,-I)\rangle$.
Write $m_1,m_2$ for the two dominant Dynkin labels.  They descend
exactly when $m_1+m_2$ is even.  A regular nilpotent of $\SL_2$ has
reductive stabilizer $\mu_2$ whose nontrivial character corresponds
to $\omega_1$, by the one-row type A calculation below.  The two
nontrivial characters therefore give a single bundle on the product
regular orbit of $\SO_4$ with pullback weight $(\omega_1,\omega_1)$.
The central character of each factor is essential to this example.
\end{example}

\subsection{The determinant and the central forms of type A}
Let $G_q=\SL_n/\mu_q$ for $q\mid n$.  Thus $G_1=\SL_n$ and
$G_n=\mathrm{PGL}_n=\mathrm{PSL}_n$.  A labelled $\GL_n$-orbit
has a row partition $\alpha=(d_1,\ldots,d_r)$ and labels
$\nu=(\nu_1,\ldots,\nu_r)$ in dominant order at each common length.
Use an integral decreasing tuple $\lambda$ for a $\GL_n$ weight.

\begin{theorem}\label{thm:special-linear}
The weights and the orbit labels for $G_q$ are given by
\[
\begin{array}{ll}
 \lambda\sim\lambda+c(1,\ldots,1), & q\mid\sum_j\lambda_j,\\
 (\alpha,\nu)\sim(\alpha,\nu+c\alpha), & q\mid\sum_i\nu_i,
 \qquad c\in\mathbb Z.
\end{array}
\]
Either direction of $\gamma_{G_q}$ is computed by the corresponding
$\GL_n$ algorithm on any representative, followed by taking its
class.  A canonical representative has total degree in $[0,n-1]$.
\end{theorem}
\begin{proof}
Write
\[
  \GL_n=(\SL_n\times\mathbb G_m)/
         \{(\zeta I,\zeta^{-1}):\zeta^n=1\}.
\]
Fix an integer $a$.  Giving the second factor character $t^a$ extends
each $\SL_n$-equivariant sheaf of central character $\zeta^a$ to a
$\GL_n$-equivariant sheaf of scalar degree $a$.  Restriction gives
the inverse equivalence, on the cone and on each individual orbit.
Theorems~\ref{thm:central-descent} and \ref{thm:all-forms} show
that these equivalences preserve the ordinary labelling.  The choices
$a$ and $a+nc$ differ by tensoring with $\det^c$.  The degree of
the weight $\lambda$ is $\sum_j\lambda_j$.

On the orbit write $m_d$ for the multiplicity of the row length $d$.
The reductive triple centralizer for $\GL_n$ is
$H=\prod_d\GL_{m_d}$.  Its determinant on the original $n$-space is
\[
             D((A_d)_d)=\prod_d\det(A_d)^d .
\]
The special linear triple centralizer is $H_1=\ker D$.  Twisting the
$H$-representation by $D^c$ adds $cd$ to each label of a length-$d$
row.  Its scalar degree is $\sum_i\nu_i$, since a scalar acts once
on each multiplicity space.  The sector equivalence just proved
shows that all irreducibles of the full $H_1$ occur by restriction
and that these twists are exactly the ambiguity.  Quotienting further
by $\mu_q$ gives the stated divisibility condition.  Both totals
change by $nc$, so Euclidean division gives the unique representative
in the stated interval.  For the adjoint form this recovers the usual
degree-zero description \cite[\S5]{AcharHardesty}.
\end{proof}

Both totals agree for corresponding $\GL_n$ inputs, since the
column shifts sum to zero.  To compute a canonical forward lift, put
$c=-\lfloor\sum_i\nu_i/n\rfloor$ and run $\gamma_{\GL_n}$ on
$(\alpha,\nu+c\alpha)$.  In reverse subtract
$\lfloor\sum_j\lambda_j/n\rfloor$ from every weight coordinate
before applying the $\GL_n$ inverse.  The added work is linear in
the number of coordinates.

For $\SL_n$, Achar and Sommers~\cite[\S2, Proposition~2.2]{AS}
describe the component characters and compute their corresponding
weights, including the regular case and the two lines in the next
example. To see these characters in the row labels, put
$g=\gcd\{d:m_d>0\}$. The
character $D_0=\prod_d\det(A_d)^{d/g}$ has connected kernel because
the exponents are primitive on the quotient torus of $H$ by its
connected derived subgroup.  Then $D_0$ identifies $\pi_0(H_1)$
with $\mu_g$. Its powers $D_0^j$, $0\le j<g$, give the row labels
$\nu_i=jd_i/g$. On $\zeta I$ the character $D_0$ is $\zeta^{n/g}$. Passing to
$H_1/\mu_q$ therefore gives
\[
        |\pi_0(H_1/\mu_q)|
          =g\,\frac{\gcd(q,n/g)}{q}
          =\gcd(g,n/q).
\]
For a regular orbit the group is $\mu_n$ before descent, and its
character $\zeta\mapsto\zeta^r$, $0\le r<n$, corresponds to
$\omega_r$ with $\omega_0=0$.  Indeed the single general linear row
of sum $r$ yields $r$ ones and $n-r$ zeros in the dominant list.

\begin{example}[Two special linear fibres on $(2,2)$]
For $\SL_4$ the reductive stabilizer is
$\{A\in\GL_2:\det(A)^2=1\}$.  The trivial and determinant lines have
the same restriction to its identity component.  Their labels and
canonical dominant lifts are
\[
\begin{array}{c|c|c}
\text{fibre}&(\nu_1,\nu_2)&\lambda\\ \hline
\mathbf 1&(0,0)&(1,1,-1,-1)\\
\det&(1,1)&(2,1,0,-1).
\end{array}
\]
Both occur on $\SL_4/\mu_2$.  On $\mathrm{PGL}_4$ the trivial line
occurs and the other row fails the degree-zero congruence.
\end{example}

\begin{example}[Return to the eight boxes]
The pair $(\alpha,\nu)=((3,2,2,1),(15,8,8,4))$ and its weight
$(7,7,6,5,4,3,2,1)$ both have degree $35$.  Twisting by
$\det^{-4}$ gives the canonical lifts
\[
 \gamma_{\SL_8}\big((3,2,2,1),[(3,0,0,0)]\big)
         =[(3,3,2,1,0,-1,-2,-3)].
\]
The central character is $\zeta^3$, faithful on $\mu_8$.
\end{example}

\subsection{Selecting a simple factor calculation}
For a semisimple factor let $P$ and $Q$ denote its weight and root
lattices.  The isogeny forms correspond to the intermediate
lattices $Q\subseteq X\subseteq P$, or equivalently to subgroups
of the center of its simply connected cover
\cite[21.10 and 21.13]{MilneRG}. The following table
lists the marked possibilities for an irreducible factor.  The
subscript $n$ in the middle two classical series is the rank.
\[
\begin{array}{c|c|l}
\text{type}& Z(G^{\mathrm{sc}})&\text{forms}\\ \hline
A_{n-1}&\mu_n&\SL_n/\mu_q,\ q\mid n\\
B_n&\mu_2&\Spin_{2n+1},\ \SO_{2n+1}\\
C_n&\mu_2&\Sp_{2n},\ \mathrm{PSp}_{2n}\\
D_n,\ n\ {\rm odd}&\mu_4&\Spin_{2n},\ \SO_{2n},\ \mathrm{PSO}_{2n}\\
D_n,\ n\ {\rm even}&\mu_2^2&\Spin_{2n},\ \SO_{2n},\
       \mathrm{PSO}_{2n},\ \mathrm{HSpin}_{2n}^{\pm}\\
E_6,\ E_7&\mu_3,\ \mu_2&\text{simply connected and adjoint in each type}\\
G_2,\ F_4,\ E_8&1&\text{one form in each type}.
\end{array}
\]
In even rank $D_n$, each half-spin quotient uses the kernel of one
of the two half-spin representations.  The two lattices are distinct
in a pinned root datum, although the terminal-node automorphism
interchanges them.  For $D_4$ triality also permutes the vector
quotient with these two.  At small ranks use
$\Spin_3\simeq\SL_2$, $\Sp_2\simeq\SL_2$,
$\Spin_5\simeq\Sp_4$, $\Spin_4\simeq\SL_2\times\SL_2$ and
$\Spin_6\simeq\SL_4$, transporting weights and fibres by the
chosen root-datum isomorphism.  The group $\SO_2$ is a torus.

For a classical group of total rank $n$ both directions take $O(n)$
arithmetic operations on admissible ordered compact input in factor
coordinates. Indeed a factor of rank $r$ uses a numerical type A
calculation on at most $2r$ boxes and $O(r)$ further operations,
including in the half-integral case of Theorem~\ref{thm:spin-identity}.
The ranks add, and the torus
coordinates pass through. On this input the output already satisfies
\eqref{eq:forms-kernel} by central descent. For an arbitrary lattice
presentation one must also account for any change of basis and, if
admissibility needs to be checked, the joint test on the kernel.
For an exceptional factor the closed formulas apply on their specified
families, and the full character algorithm applies on every orbit.

\begin{corollary}[Classical weights given by multiplicities]
\label{cor:forms-multiplicities}
For a simple classical factor write $b_d$ for the multiplicity of
the Jordan size $d$ in the defining representation (the vector
representation of the cover in orthogonal type), and $h=\sum_d b_d$.
Represent the weight by its distinct ordered orthonormal coordinates
and their multiplicities, using an integral general linear lift in
type A. There are $\Theta(h)$ distinct coordinates. In this format
either direction takes
\[
       O\left(h+\sum_{d:\,b_d>0} b_d\log(h/b_d)\right)
\]
arithmetic operations and $O(h)$ words. For a product or central
quotient on admissible factor inputs use $h_i=\sum_d b_{i,d}$ for
factor $i$ and add its bound to those of the other factors. The
central torus adds one operation and one word per coordinate.
\end{corollary}
\begin{proof}
Use Corollary~\ref{cor:a-compressed} for the numerical type A
calculation. In type A the determinant correction uses the sum of
the distinct coordinates weighted by their multiplicities. Symmetric
completion, deletion of one central zero, translation by a half and
the terminal sign change in the other types all operate directly on
ordered lists of values and counts. The numbers of distinct values
before and after these operations differ by at most a constant factor.

For the type C and genuine Spin diagrams one can skip unoccupied
Jordan sizes. Indeed, if a size $d>1$ and both neighbours are absent
from the input, the three deficits there are equal, so the output
multiplicity vanishes. In the type C fold the even deficits are
prefix parities and an empty odd size copies its left neighbour.
In the reverse direction the odd deficits are constant between marks,
and an empty even size copies its neighbours. For Spin the same
argument uses suffix parities at odd sizes in the fold and prefix
parities at even sizes in the inverse. In either Spin recurrence the
intervening empty sizes copy that common parity. Always test size
$1$ separately, since $\delta_0=0$ can differ from the first run
of deficits. Thus it suffices to merge the ordered list of occupied
sizes with its translates by $\pm1,\pm2$ and the initial sizes
$1,2,3$. Compute the parities, the intervals between marks and the
reflection bits by scans of these lists. The given order of the
labels, reversal and insertion of central zeros give the required
order at every output size. The cost is linear in the number of rows.
The marked
orthogonal calculation in Algorithm~\ref{orth:algorithm} also shifts
the sizes by one and uses at most two auxiliary singletons. In the
unmarked case, prefix counts and sums give every $F_d(a)$ in one
scan of the halfshape.

To compare the bounds, let $m_d$ be the multiplicities after a fold
or its inverse. Assign each occupied output size $d$ to the same
input size $j=d$ if possible, otherwise to an occupied neighbour.
For an isolated new singleton use any occupied input size.
Then $m_d\le3b_j$ since $m_d\le b_d+2$. Each $j$ receives at most
four assignments, so $H=\sum_d m_d\le12h$, and the reverse
comparison also holds. Since $x\log(12eh/x)$ increases on $(0,12h]$,
with $e$ the base of natural logarithms, we have
\[
      m_d\log(eH/m_d)\le 3b_j\log(4eh/b_j).
\]
Summing proves the asserted cost. Doubling or halving all
multiplicities, shifting the sizes or adjoining at most two
singletons also preserves the bound up to a constant factor.
The comparison of row counts and Corollary~\ref{cor:a-compressed}
give the assertion about distinct coordinates.
\end{proof}

\subsection{The half-spin quotients}
Let $n\ge4$ be even. For $s=0,1$ write $K_s$ for the kernel of the
half-spin representation of $\Spin_{2n}$ with highest weight
$\omega_{n-s}$. The two elements of $P/Q$ trivial on $K_s$ are $0$
and $[\omega_{n-s}]$, since this representation has central image
$\{\pm1\}$. Thus a dominant weight $w$ descends to $\Spin_{2n}/K_s$
precisely under the corresponding parity condition below.
\[
 \begin{array}{ll}
 w\in\mathbb Z^n,&\sum_i w_i\equiv0\pmod2,\\
 w\in(\mathbb Z+\tfrac12)^n,&
       \sum_i(w_i-\tfrac12)\equiv s\pmod2.
 \end{array}
\]
Indeed $Q$ consists of the integral tuples of even sum.
For a genuine fibre the second test simply requires the bit
$c$ of Section~\ref{app:spin-fold} to equal $s$.

\begin{corollary}\label{cor:half-spin-twins}
On the two orbits of shape $(n,n)$ fix a genuine fibre of connected
highest weight $a\ge0$ on $\Sp_2$. Write $a+n/2=nq+r$, $0\le r<n$.
Exactly one of the two fibres descends to $\Spin_{2n}/K_s$.
Its orbit has Siegel sign $(-1)^{r+s}$, and its weight has
absolute coordinates
\[
    \bigl((q+\tfrac32)^r,(q+\tfrac12)^{n-r}\bigr)
\]
with the same sign on the last coordinate. Here exponents denote
multiplicities. Conversely, among genuine weights of this quotient
the two orbits together are characterized by
$w_1-|w_n|\le1$ and $\sum_i|w_i|\ge n$.
The connected label is $a=\sum_i|w_i|-n$.
\end{corollary}
\begin{proof}
Subtracting $\tfrac12$ from the absolute coordinates gives $r$ copies
of $q+1$ and $n-r$ copies of $q$. Achar's inverse puts these
consecutive levels in one row. If $q=0$ then $r\ge n/2$, so the
alternating choice starting at $1$ exhausts the zeros before two
successive zeros can occur. Thus Theorem~\ref{thm:spin-d-separated}
applies in all cases. Its row formula gives
$(nq+r)+n/2-n=a$, and the last sign selects the twin. The
positive list has central bit $r\bmod2$, which changes on reversal
of the last sign. This gives the stated descent. Conversely, the
two inequalities force the displayed list by Euclidean division
of $\sum_i(|w_i|-\tfrac12)$ by $n$.
\end{proof}

\subsection{Similitudes}
Write $J=\Sp_{2n}$ or $\SO_{2n}$.  Multiplication by scalar
matrices induces the presentations
\[
 \mathrm{GSp}_{2n}\ \text{or}\ \mathrm{GSO}_{2n}
       =(\mathbb G_m\times J)/\langle(-1,-I)\rangle .
\]
Indeed one takes a square root of the multiplier to obtain a scalar
factor, and the two choices differ by the displayed kernel.
In the orthogonal case use the connected similitude group, so
the remaining isometry has determinant one.
If $k$ is the scalar degree, the pair $(k,\lambda)$ is admissible
exactly when $\lambda(-I)=(-1)^k$.  In the integral coordinates
of the diagrams this is
\[
                      \sum_{j=1}^n\lambda_j\equiv k\pmod 2 .
\]
Keep $k$ in both directions.  The similitude character itself has
degree two.  For $\mathrm{PSp}_{2n}$ or $\mathrm{PSO}_{2n}$ take
the even sum and omit the scalar degree.

One can test the same condition on the bundle before running the
diagram.  Suppose the size-$d$ multiplicity space has dimension
$m_d$ and highest-weight magnitudes $u_{d,j}$.  Use the reflection
bit $\epsilon_d$ in the orthogonal-factor convention of the diagram,
and put it equal to zero when no bit is specified.  Then the parity
of $-I$ on the full fibre is
\[
         \sum_{d,j}u_{d,j}
          +\sum_{\text{orthogonal multiplicity factors }d}
             m_d\epsilon_d\pmod 2 .
\]
In even orthogonal dimension and in symplectic dimension, $-I$ sits
in the standard maximal torus, giving the sum of the coordinates.
In odd orthogonal dimension the remaining one-dimensional line
supplies its reflection as well, giving $\epsilon_d$.  For an
orthogonal ambient space of even dimension the number of odd sizes
with odd multiplicity is even.  The formula thus respects the
simultaneous determinant change in the $\SO$ parametrization.

Finally $\mathrm{GSpin}_M=(\mathbb G_m\times\Spin_M)/
\langle(-1,-1)\rangle$ for $M\ge3$, with the second $-1$ in the
kernel of the vector covering.  In scalar degree $k$ use the Spin
sector of character $(-1)^k$ on that element.  The connected
similitudes in odd orthogonal dimension have the direct product
presentation $\mathbb G_m\times\SO_{2n+1}$, since $-I$ has
determinant $-1$ there.  All of these prescriptions retain each
central torus coordinate that parametrizes an equivariant bundle.

\subsection{Transport to positive characteristic}\label{sec:forms-modular}
The comparison theorem of Achar, Hardesty, and Riche
\cite[Theorem~1.3]{AHR} transports the calculation over $\mathbb C$
to pretty good characteristic. Achar and Hardesty already noted
this consequence for $\GL_N$ in \cite[end of \S5]{AcharHardesty}.
Fix the root datum $(X,\Phi,X^\vee,\Phi^\vee)$ of $G$ and a
\emph{pretty good} prime $p$. Thus $p$ is good for $\Phi$ and
neither $X/\mathbb Z\Phi$ nor $X^\vee/\mathbb Z\Phi^\vee$ has
$p$-torsion. Let $G_p$ be the split group of this root datum over
$\overline{\mathbb F}_p$. Denote by $\beta_p$ the identification of
orbit--bundle pairs in \cite[(1.3) and Proposition~6.1(3)--(4)]{AHR}.
It matches orbits by their Bala--Carter labels. On stabilizer
representations it matches a characteristic-zero irreducible with
the simple head of the corresponding standard module in
characteristic $p$.

\begin{corollary}\label{cor:forms-modular}
With the weights identified by the based root datum, one has
\[
        \gamma_{G_p}^{-1}(\lambda)
               =\beta_p\bigl(\gamma_G^{-1}(\lambda)\bigr).
\]
For $\GL_N$ in every characteristic the partition and integer
labels of Sections~\ref{sec:a-columns}--\ref{sec:fast-a}
give the modular bijection in both directions.
\end{corollary}
\begin{proof}
Use the split group over the Witt vectors of $\overline{\mathbb F}_p$
and identify the algebraic closure of their fraction field with
$\mathbb C$. Both are algebraically closed fields of characteristic
zero and transcendence degree the cardinality of the continuum.
The identity is then \cite[Theorem~1.3]{AHR}.
For $\GL_N$ both lattice quotients are torsion free, and every
prime is good. The Jordan matrix with ones on its strings gives
a balanced nilpotent section, since its shape and centralizer
dimension are constant. Changes of basis among the strings give
the same split reductive quotient $\prod_d\GL_{m_d}$ in both
fibres. An integral Weyl module for this product gives the prescribed
irreducible in characteristic zero and a Weyl module with the same
highest weight in characteristic $p$. Its simple head thus retains
every row label.
\end{proof}

In particular the eight-box calculation in the Overview works also
in characteristic two. For general $G_p$ the formulas use the
labels identified by $\beta_p$. The cost of converting another
presentation of a modular representation into those labels is
separate from the arithmetic bounds over $\mathbb C$.

\appendix
\section{The distinguished diagram and its horizontal attachments}
\label{app:distinguished}

The numerical recursion assigns an integer to each named row.  A weight
diagram makes an additional choice.  Among boxes with equal unshifted
entries it specifies which boxes have a neighbour to their right.
This choice matters even for the input $((2,1),(0,0))$.  Both first
entries are zero.  Their shifted entries are $1,-1$, and the second
column consists of $0$.  Achar's horizontal condition attaches $0$ to
$1$ \cite[\S6]{Achar}. We use the diagram recursion of
\cite[\S\S4.1--4.2]{Rush}. Rush's Theorems~5.10 and 5.15 give
the horizontal attachments and distinguishedness in the sense of
his Definitions~5.2--5.3. We give a new proof by bounding all
entries of each recursive call at once.

\subsection{The two diagram recursions}
Allow arbitrary positive row lengths $d_i$ and integral labels $v_i$.
The physical order of diagram rows may differ from the input order.
Write $h_j=\#\{i:d_i\geq j\}$.  If a box has position $p$ among the
occupied boxes of its column $j$, counted downwards, put
\[
             (EX)_{p}^{j}=X_{p}^{j}+h_j+1-2p .
\]
Superscripts here denote columns and subscripts denote ranks within a
column.  Below, a pair of subscripts $Y_{ij}$ denotes a box in
physical row $i$ and column $j$.

First consider a top-down (ceiling) call with $\ell$ rows.  For
$i\notin J$ set $m_{it}=\min(d_i,d_t)$ and
\begin{align}
 N_i(J)&=v_i-\sum_{t\in J}m_{it}
                +\sum_{t\notin J\cup\{i\}}m_{it}, \nonumber\\
 q_i(J)&=\left\lceil N_i(J)/d_i\right\rceil+2|J|-\ell+1 .
 \label{eq:diag-proposal}
\end{align}
Starting with $J=\varnothing$, select a remaining row with greatest
$q_i(J)$, favouring greater length, then greater label, then earlier
input index at ties.  Append $i$ to the traversal and add it to $J$.
The raw entry assigned to that row is the running minimum of the
proposals selected so far.  List the assigned entries down the first
column.  An interval of consecutive equal raw entries is called a
\emph{plateau}.  To perform the bottom-up (floor) call, reverse the
input indices, negate all labels, apply the ceiling rule, then reverse
the resulting vertical order and negate the entries.
This gives the floor and running-maximum conventions of \cite[\S4.2]{Rush}.

For either starting convention, let $I$ be a plateau of raw value $h$.
Write $A$ and $C$ for the sets of input rows assigned to plateaux
strictly above and below $I$, respectively.  Remove each first box.
The surviving inputs in $I$ have lengths $D_i=d_i-1>0$ and corrected
labels
\begin{equation}\label{eq:diag-child}
 w_i=v_i-h-\sum_{t\in A}\min(D_i,d_t-1)
                  +\sum_{t\in C}\min(D_i,d_t-1).
\end{equation}
Call the opposite recursion on this list, in its current physical
order.  Insert the successive physical rows of its output into the
successive slots in $I$ that had surviving inputs.  In particular,
the recursive call can permute the survivors.  Place its shifted
diagram in those slots with its columns advanced by one.  Equivalently,
in each raw child column add the number of boxes of the same column
in upper children and subtract the number in lower children before
attaching.  A child's local rank increases by the former number upon
attachment, so the definition of $E$ gives these two equivalent rules.
The procedure ends on the empty input.

The output is a pair $(X,Y)$ with $Y=EX$.  Its multiset of pairs
consisting of a row length and its raw sum is $\{(d_i,v_i)\}_i$.
Indeed, if a child row has length $D_i$ and label $w_i$, summing the
translations of its raw entries gives
$\sum_{t\in A}\min(D_i,d_t-1)-\sum_{t\in C}\min(D_i,d_t-1)$.
Together with its parent entry $h$ this restores $v_i$ by
\eqref{eq:diag-child}.  The singleton case follows also from the
threshold lemma below, which gives $v_i$ for the entry of a row of length one.  Induction gives
the assertion even when the physical positions of two child rows have
been permuted.

\subsection{Thresholds for the two traversals}
Write $(x)_+=\max(x,0)$.  Extend the following function to every
subset $S$, including those containing $i$, by setting
\[
 H_i(S)=v_i+\sum_t(2\mathbf1_{t\in S}-1)(d_i-d_t)_+ .
\]
For $i\notin J$, the identity $d_i-m_{it}=(d_i-d_t)_+$ gives
$q_i(J)=\lceil H_i(J)/d_i\rceil$.  Consequently the adjusted
proposal for each row is weakly increasing as $J$ grows.

\begin{lemma}\label{lem:diagram-signed-threshold}
If $x_i$ is the raw first entry assigned to input row $i$ and
$S_t=\{i:x_i\ge t\}$, then
\[
 i\in S_t\quad\Longleftrightarrow\quad
 H_i(S_t)\ge T_{d_i}^{e}(t),\qquad
 T_d^-(t)=d(t-1)+1,\qquad T_d^+(t)=dt.
\]
Here $e=-$ means ceiling and $e=+$ means floor.  For fixed $t$ these
equivalences determine $S_t$ uniquely.
\end{lemma}
\begin{proof}
In a ceiling traversal, stop immediately before the first running
minimum below $t$, or at the end if none occurs.  The rows already
selected qualified when chosen and still qualify by monotonicity.
Every remaining row falls short because even the greatest proposal
falls short.  This gives the ceiling inequality, including the empty
and full initial segments.  For the floor call apply this result with
labels $-v$ and threshold $1-t$, then take the complement.  Integral
numerators turn the strict complementary inequality into
$H_i(S_t)\ge d_it$.  Only membership of rows strictly shorter than
$i$ enters $H_i$, so processing lengths in increasing order proves
uniqueness.  The entries can be computed on a finite interval.  Indeed,
if $B_i=\sum_j(d_i-d_j)_+$, every possible $H_i(S)$ lies between
$v_i-B_i$ and $v_i+B_i$.  Thresholds below
$\min_i\lfloor(v_i-B_i)/d_i\rfloor$ admit all rows and those above
$\max_i\lceil(v_i+B_i)/d_i\rceil$ admit none.
\end{proof}

\subsection{Separation and attachment}
An entry $y$ of a shifted column is \emph{$E$-raisable} if it is
topmost or the gap to its predecessor exceeds two.  It is
\emph{$E$-lowerable} if it is bottommost or the gap to its successor
exceeds two.  In a ceiling-rooted diagram $(X,Y)$ the four strong
distinguishedness conditions are as follows.
\begin{enumerate}
\item Consecutive boxes in a row satisfy
      $Y_{i,j+1}-Y_{ij}\in\{0,(-1)^j\}$.
\item For $j<j'$ of the same parity, a later increase of at least
      one precludes raisability of $Y_{ij}$ when $j$ is odd, and a
      later decrease of at least one precludes lowerability of $Y_{ij}$
      when $j$ is even.
\item For any $j<j'$, a later increase of at least two precludes
      raisability, and a later decrease of at least two precludes
      lowerability, of $Y_{ij}$.
\item Consecutive occupied boxes in a column decrease by at least two.
\end{enumerate}
In the floor-rooted convention reverse the parities in conditions
(1) and (2).  Negating the entries and reversing vertical order
interchanges these two sets of conditions.  The stronger gap in (4)
ensures agreement of the two shifts in Rush's and Achar's conventions
\cite[Remark~5.4]{Rush}.

\begin{theorem}\label{thm:strong-distinguished}
The diagram recursion satisfies the strong distinguishedness conditions
in its starting convention.  All shifted entries lie in $[L,U]$, where,
for nonempty input,
\[
 L=\min_i\left\lfloor\frac{v_i-\sum_{t\ne i}m_{it}}{d_i}\right\rfloor,
 \qquad
 U=\max_i\left\lceil\frac{v_i+\sum_{t\ne i}m_{it}}{d_i}\right\rceil .
\]
\end{theorem}
\begin{proof}
Induct on the total number of boxes, proving the bounds and the four
conditions together for both signs.  The empty diagram starts the
induction.  It suffices to do the ceiling step since reflection takes $L$
to $-U$ and interchanges the signs of the recursive calls.

\smallskip\noindent\emph{Bounds for a child.}
Fix a plateau $I$ as above.  Its top and bottom shifted entries are
\[
 T=h+\ell-1-2|A|,\qquad B=T-2(|I|-1).
\]
Write $m'_{it}=m_{it}-1$.  Substitution into \eqref{eq:diag-child}
gives the two numerator identities
\begin{align*}
 w_i+\sum_{t\in I\setminus\{i\}}m'_{it}&=N_i(A)-T,\\
 w_i-\sum_{t\in I\setminus\{i\}}m'_{it}
       &=N_i((A\cup I)\setminus\{i\})-B.
\end{align*}
At the first row of the plateau the greatest adjusted proposal is
exactly $h$, since at a strict drop the proposal resets the running minimum.
Hence $N_i(A)\le d_iT$ for every row of $I$.  When $i$ is chosen its
proposal is at least $h$.  Monotonicity of its adjusted proposal up to
$(A\cup I)\setminus\{i\}$ gives
$N_i((A\cup I)\setminus\{i\})\ge d_i(B-1)+1$.
The upper and lower child numerators are therefore at most $D_iT$ and
at least $D_i(B-1)$, respectively.  An expired row contributes zero
to each primed sum.  The induction hypothesis puts every shifted box
of this child in $[B-1,T]$.

The first shifted entry in the whole diagram is $U$.  To check the
lower endpoint, after $p$ rows have been chosen take a shortest
remaining row $i$.  The $\ell-p-1$ other remaining rows have overlap
$d_i$ with it.  Thus $\lceil N_i(J)/d_i\rceil\ge L+2(\ell-p-1)$.
The chosen row has at least this candidate, so every selected proposal
is at least $L+\ell-1$.  Subtracting $\ell-1$ from their running
minimum bounds the last shifted box of the first column below by $L$.
The only interval $[B-1,T]$ which might reach below $L$ belongs to
the bottom plateau with $B=L$.  There $A\cup I$ contains every row.
Its lower numerator is
$v_i-\sum_{t\ne i}m_{it}-B\ge d_iL-B=D_iL$, which restores the
endpoint for every surviving row.

\smallskip\noindent\emph{The attachment at the first edge.}
Put $m=\#\{i\in I:d_i=1\}$ and $s=|I|-m$.  If $s=0$ there is no
attachment.  Otherwise put
\[
 g=h-|A|+|C|,\qquad
 b_i=v_i-d_i h+\sum_{t\in A}(d_i-d_t)_+
                    -\sum_{t\in C}(d_i-d_t)_+ .
\]
In a traversal confined to $I$ with labels $b_i$, the adjusted
proposals are the old proposals minus $h$.  Their starting maximum
is zero and every row chosen in $I$ qualifies with proposal at
least zero.  At the first strict drop all proposals from rows in lower
plateaux are below $h$, and earlier they are weakly smaller, so the
selection order inside $I$ is preserved.  For a singleton the normalized
proposal is constant, hence zero.  The ranking takes every eligible
survivor before taking the next singleton, by its greater-length
tie rule.  The corrected child label of a survivor equals $b_i+D_i g$
by \eqref{eq:diag-child}.

For $0\le k\le m$ let $S_k$ be the survivors already selected when
exactly $k$ singletons have been placed and all currently eligible
survivors have been taken.  For a survivor $i$ its normalized
eligibility at this point is equivalent to
\begin{equation}\label{eq:diag-survivors}
 i\in S_k\quad\Longleftrightarrow\quad
 b_i+\sum_{\substack{t\in I\\ d_t>1}}
       (2\mathbf1_{t\in S_k}-1)(d_i-d_t)_+
                   \ \ge\ D_i(m-2k-1).
\end{equation}
Indeed the singleton contribution is $(2k-m)D_i$, and
$\lceil a/d_i\rceil\ge0$ is equivalent to $a\ge-D_i$.
Placed survivors remain eligible by monotonicity.  Remaining survivors
are ineligible by the definition of $S_k$.

Let $f_i$ be the first-column entry assigned to this survivor by the
normalized floor call on $(D_i,b_i)_{i\in I,\ d_i>1}$.  By
Lemma~\ref{lem:diagram-signed-threshold}, \eqref{eq:diag-survivors}
is exactly its threshold at $m-2k-1$.  Thus
\[
             S_k=\{i:f_i\ge m-2k-1\}.
\]
Also $f_i\le m$.  At the start of the normalized plateau every score
is nonpositive.  Therefore
$b_i-\sum_{t\in I,\ d_t>1}(d_i-d_t)_+\le mD_i$, which makes the
empty set the unique solution of the floor test at $m+1$.
With $S_{-1}=\varnothing$, the members of $S_k\setminus S_{k-1}$ have
values in $\{m-2k,m-2k-1\}$.  These pairs of levels decrease strictly
as $k$ increases.

Write $f_{[j]}$ for the $j$th largest child entry.  If $k$ singletons
precede the $j$th survivor slot in the parent plateau, the slot has
rank $j+k$ within $I$.  The floor call puts exactly the right number
of entries in each of the disjoint level pairs, so $f_{[j]}$ belongs
to the pair for this $k$.  Translating each input label by $D_i g$
translates the child column by $g$.  The two shifted entries on this
horizontal edge are consequently
\[
 g+m+s+1-2(j+k),\qquad g+f_{[j]}+s+1-2j .
\]
Their difference, parent minus child, is zero or one.  This proves (1)
at the first edge, including the case of a plateau containing no
singletons.

\smallskip\noindent\emph{The remaining conditions.}
The top shifted entry of the next plateau is at most $B-3$.  The
preceding child bound therefore separates the shifted columns
of consecutive nonempty children by at least two, allowing any
intervening empty children.  Within a child (4) holds by induction.
For (2) starting at the first column, a later increase of one or more
rules out the top of the plateau, since its branch is bounded by $T$.
The entry immediately above is then precisely two larger.  The same
argument applies to an increase of at least two in (3).  A later
decrease of at least two rules out the bottom, by the lower bound
$B-1$, and the next entry is precisely two smaller.  For pairs of boxes
strictly to the right of the first column, conditions (1)--(3) hold
by the opposite-sign induction hypothesis, since passing to a child shifts
the column parity by one.  Every child occupies a consecutive interval
in each of its columns, so every witness to nonraisability or
nonlowerability inside a child remains a witness after attachment.
\end{proof}

\begin{example}\label{ex:diag-endpoints}
For $d=(2,3)$, $v=(0,-2)$, the first plateau has raw entries $(0,0)$.
Its child is a floor call and has an empty upper subbranch.  The
completed right diagram has rows $(1,1)$ and $(-1,-2,-1)$.  The bound
above treats the entire interval occupied by a child in each column.
It therefore applies when the first grandchild is empty and also when
a grandchild has several first-column values.  These are the cases
required in the extremal induction in \cite[Lemmas 5.13--5.14]{Rush}.
\end{example}

\section{Alternating ceilings and floors recover the diagram columns}
\label{app:alternation}

Rush's thesis \cite[\S2.3, Theorem 4.2.5]{RushThesis} alternates
ceilings and floors and passes a strict weak order on the surviving
rows to its next call.  The algorithm below uses exactly the same
alternation and residual row labels.  Its only input at each step is
the current family of lengths and labels.

\begin{theorem}\label{thm:alternating-columns}
Start with $(a_i,v_i)=(\alpha_i,\nu_i)$.  In odd columns take the named
ceiling entries, and in even columns the named floor entries of
Lemma~\ref{lem:diagram-signed-threshold}.  Emit the list of these
entries $x_i$ in decreasing order.  Discard unit rows and replace each
remaining $(a_i,v_i)$ by $(a_i-1,v_i-x_i)$.  The emitted columns are
exactly $h(X)$, the successive dominant Levi weights of the raw
diagram $X$ in the ceiling-rooted diagram recursion.  The shifted
columns also determine every physical attachment of $(X,EX)$.
\end{theorem}
\begin{proof}
Fix a level in the diagram recursion tree, with its nonempty active
branches listed from top to bottom.  Transport \emph{input names}
down this tree by the row to which a local call assigned an entry.
Physical attachment is a separate permutation of survivor slots.
For a branch $B$ let $P_B,Q_B$ be the active input rows in branches
above and below $B$.  Put $\delta_B=|P_B|-|Q_B|$.  We will keep the
following invariant, with $v_i$ the residual label in the single
recursion and $w_i$ the local label in the tree.
\begin{equation}\label{eq:diag-invariant}
 w_i=v_i-\sum_{j\in P_B}\min(a_i,a_j)
                       +\sum_{j\in Q_B}\min(a_i,a_j),\qquad i\in B .
\end{equation}
It holds at the root.  If $u_i$ is the local raw entry in $B$,
attachment translates it to $x_i=u_i+\delta_B$.  Indeed, each
exterior row contributes once, at the ancestor where its branch and
$B$ separate.  Condition (4) of Theorem~\ref{thm:strong-distinguished}, together
with the column-rank shift, implies that the globally translated raw
column decreases weakly in physical order.

Fix an integer $t$ and put $S=\{i:x_i\ge t\}$. Apply the signed
threshold in $B$ at $t-\delta_B$.  Substitution of
\eqref{eq:diag-invariant} and
$T_a^e(t-\delta)=T_a^e(t)-a\delta$ gives
\[
 i\in S \quad\Longleftrightarrow\quad
 H_i\bigl(P_B\cup(S\cap B)\bigr)\ge T_{a_i}^e(t),
\]
where $H_i$ now uses all active residual lengths $a_j$ and global labels
$v_i$.  Each row in an upper branch supplies
$a_i-\min(a_i,a_j)=(a_i-a_j)_+$ in this calculation and each lower
one supplies its negative.  If $i\in S$, every row of $P_B$ is in $S$
by global decreasingness.  Enlarging the displayed argument to $S$
preserves the inequality.  If $i\notin S$, no row of $Q_B$ is in $S$.
Shrinking the argument to $S$ preserves the strict reverse inequality.
This proves both implications of the global threshold, and triangular
uniqueness proves that each $x_i$ is the entry of the single recursion.

For a surviving $i$ in a child $D$ of $B$, put $a'_i=a_i-1$.
Its new local label is $w_i-u_i$ plus the sibling corrections of
\eqref{eq:diag-child}.  Substituting \eqref{eq:diag-invariant} and
$u_i=x_i-\delta_B$ and using
$\min(a_i,a_j)=1+\min(a_i-1,a_j-1)$ gives
\[
 v_i-x_i-\sum_{j\in P_D}\min(a'_i,a'_j)
                 +\sum_{j\in Q_D}\min(a'_i,a'_j).
\]
This propagates the invariant.  Rows which expire at this step have
$a'_j=0$ and make no contribution to the sums indexed by $P_D,Q_D$.
Induction now gives equality of all columns.

Finally form $Y_p^j=x^j_{[p]}+h_j+1-2p$ from the sorted emissions.
For $y$ in column $j+1$, its parent entry belongs to
$\{y,y-(-1)^j\}$ by condition (1).  Condition (4) allows at most
one such parent, and the comparison just proved supplies its existence.
Attach each box to this parent and undo $E$.  This recovers the two
physical diagrams.
\end{proof}

\paragraph{Verification of Achar's inverse.}
The alternating recursion minimizes $Q$ of \eqref{eq:a-energy}.
Indeed the ceiling first column extends to a minimizing array by
Proposition~\ref{prop:a-alloc}. Negating all labels and entries
preserves $Q$, so the same holds for the floor first column.
One may reorder equal-length rows together with their labels.
Once a first column is fixed, any minimizing residual array can be
used, by additivity over columns. Induction proves the assertion.
The physical diagram has the prescribed row sums by
\eqref{eq:diag-child} and weakly decreasing raw columns by condition
(4). Hence its columns are admissible by the extremal-vector argument
in Proposition~\ref{prop:a-alloc}. By Theorem~\ref{thm:a-lv} its
shifted entries sort to $\gamma_{\GL_N}(\alpha,\nu)$.

To recover these columns from that multiset, consider a ceiling call.
For a plateau with shifted endpoints $T,B$, its first column contains
$T,T-2,\ldots,B$, and the entire child lies in $[B-1,T]$ by the
proof of Theorem~\ref{thm:strong-distinguished}. The next plateau
starts at most at $B-3$, so no consecutive run crosses this boundary.
Within $[B-1,T]$ only values of parity opposite to $T$ can be missing.
Thus each run starts at its largest value with the parity of $T$,
and taking alternate values from there recovers exactly the first
column, one copy of each. Reflection gives the rule from the smaller
end for a floor call. The remaining children stay separated, so
induction recovers every column. The unique attachments just proved
complete the verification of Algorithm~\ref{alg:achar-inverse}.

\begin{remark}[The inherited order]\label{rem:diagram-inherited}
One can retain the original thesis ranking within the same proof.
The classes of its strict weak order are the nonempty branches ordered
by the histories of their previous columns.  At the root there is one
class.  In the next traversal, upper classes are processed first for
ceilings and lower classes first for floors.  Across such complete
classes the exterior terms in the unadjusted candidate numerator
are precisely the corrections in \eqref{eq:diag-invariant}.  Hence
the candidates within a class coincide with the local ones, and the
position correction translates the adjusted candidates by $\delta_B$.
The label tie rule is preserved because the exterior correction is
the same at equal lengths.  The first local entry across a class
boundary already satisfies the global running-minimum or
running-maximum clamp, by decreasingness of the translated column.
Inside the class the clamp commutes with translation.  Consequently
the emitted entries refine classes in their existing physical order.
Restriction to survivors gives the classes for the next column.
In particular, when $d=(2,1)$ and $v=(0,100)$, the first raw column
is $(100,1)$ and the first class vanishes.  The survivor belongs to
the original second class, and its final raw entry is $-1$.
\end{remark}

\begin{example}[Two rounding conventions on eight boxes]
For $(3,2,2,1),(15,8,8,4)$, removing the common first column leaves
$(2,1,1),(11,4,4)$.  The two singletons take $4$.  At $t=5$ the
long row has threshold numerator $11-1-1=9$, meeting the ceiling
threshold $2(5-1)+1=9$ and falling short of the floor threshold $10$.
At $t=4$ its numerator becomes $13$, so the floor entry is $4$.
The all-ceiling columns are $(4,4,4,4)\mid(5,4,4)\mid(6)$.
The alternating columns are $(4,4,4,4)\mid(4,4,4)\mid(7)$, giving
\[
 X=\lvdiagram{\lvrow{\lvcell4\lvcell4\lvcell7}\lvrow{\lvcell4\lvcell4}
               \lvrow{\lvcell4\lvcell4}\lvrow{\lvcell4}},
 \qquad
 EX=\lvdiagram{\lvrow{\lvcell7\lvcell6\lvcell7}\lvrow{\lvcell5\lvcell4}
               \lvrow{\lvcell3\lvcell2}\lvrow{\lvcell1}}.
\]
Both sets of Levi columns have shifted dominant weight
$(7,7,6,5,4,3,2,1)$.  Already a single row of length three and sum two
has column lists $1\mid1\mid0$ and $1\mid0\mid1$, respectively.
\end{example}

\begin{example}[The child in the eleven-box example]
For the shared example of Achar and Rush
\cite[Appendix A]{AcharThesis} \cite[Examples 3.0.8 and 4.1.1--3]{RushThesis},
the parent column consists of five $4$'s.  In physical order its
survivor slots are $1,2,4$.  Their child has shifted rows
\[
             \lvdiagram{\lvrow{\lvcell7}\lvrow{\lvcell5\lvcell6}
                          \lvrow{\lvcell2\lvcell3\lvcell3}}.
\]
The parent shifted entries are $8,6,4,2,0$.  The entries $7,5,2$ of
the child attach to $8,6,2$, respectively.  Thus the two singletons
end at $4$ and $0$.  In the assembled diagram the raw rows, in
physical order, are $(4,5),(4,5,5),(4),(4,4,4,3),(4)$.  Reading raw
row sums in decreasing order of row length recovers $(15,14,9,4,4)$.
Here the order-free recursion emits
\[
       (4,4,4,4,4)\mid(5,5,4)\mid(5,4)\mid(3).
\]
\end{example}

\section{Earlier constructions in type A}\label{app:type-a-history}

There are three different objects one might wish to retain from a computation
of $\gamma_{\GL_N}(\alpha,\nu)$.  The dominant weight is a sorted list, a Levi
weight has a specified division into columns, and a weight diagram remembers
which cells in consecutive columns are attached.  The comparisons in this
appendix specify the object recovered in each case.  Achar's forward
normalization and Rush's ranked column recursion begin at the orbit end.
The multiple-partition bijection of Jacob and Mathieu runs in either
direction after a change of coordinates.

\subsection{Achar's normalization}\label{sec:hist-dist}

For a raw diagram $X$ let $\kappa(X)$ record the row sums, sorted within
each row length.  Achar's algorithm $\mathrm{Dist}$ starts from any $X$
of the desired shape and row sums.  In the proof of Theorem~8.8
of~\cite{Achar}, Achar suggests placing the entire sum in the first box
of each row. He uses this seed in the eleven-box computation in
\cite[Appendix~A, p.~63]{AcharThesis}.
His released routine \texttt{GBundleToDiagram} uses exactly
this choice before \texttt{LVInv} calls \texttt{MakeDistinguished}
\cite[sections~3--4]{AcharGAP}. We use Achar's convention $Y=EX$
on an arbitrary seed \cite[\S4]{Achar}. Add $h+1-2p$ to an entry of
a column of height $h$, where $p$ is its decreasing rank in that column,
with vertical order breaking ties from top to bottom.  Keep each result
in its original cell.  On the weakly decreasing columns of the
distinguished output this rank is the physical position and the two
conventions for $E$ agree.  At each stage search for an admissible move.
An $A$ move transfers one unit from column $s$ to column $r$ in each of a
specified sequence of rows.  The reverse move transfers the unit back.
The $B$ and $C$ moves exchange rows subject to conditions on their
common prefix and on the lengths of the intervening rows.
Each move preserves the shape and the row sums by length.
Achar's Propositions~7.5--7.8 give conditions under which a move
strictly decreases a six-tuple of integers in lexicographic order
\cite[\S7]{Achar}. The corrigendum amends Proposition~7.8 and adds
Proposition~7.9, which permits a $C$ move at an adjacent inversion
in the first raw column when $q_4=0$ \cite[\S\S2.4--2.5]{AcharCorr}.
Recompute the tests after each move. Once the diagram is distinguished,
read the entries of $EX$ in decreasing order.

Two details matter when implementing this description. The summary
in Table~3 allows a transfer excluded by the descent tests
(Remark~\ref{rem:achar-table}). The released search
\texttt{FindMoveXY}~\cite[section~3]{AcharGAP} can stop before the diagram is
distinguished (Example~\ref{ex:balanced-dist-block}).
Proposition~\ref{prop:grouped-dist} gives a search that finds a
decreasing move whenever one is needed. Achar's uniqueness theorem
identifies the resulting diagram. His procedure in the other
direction, $\mathrm{WtD}$, constructs the distinguished shifted diagram
from its entries by alternating column extractions and attachments.
Thus the streamed inverse in the body implements a different part of
Achar's construction from the forward move search
\cite[Theorems 6.5, 8.8 and 8.10]{Achar}.

Example~\ref{ex:history-achar-seed} in the complexity appendix gives
the exact move count on a two-box row. The same appendix treats the
dependence on the initial diagram and the choice of balanced rows.
Achar already proved that in a distinguished rectangular type A
diagram each row is balanced \cite[Lemma~6.3.7, p.~60]{AcharThesis}.
Indeed, when all rows have length $d$, the shorter-row sum in
\eqref{eq:a-crossing} vanishes at every stage. A row of sum $dq+r$,
$0\le r<d$, then receives $r$ copies of $q+1$ and $d-r$ copies of
$q$ in the all-ceiling recursion. For general shapes the distinguished
rows can be unbalanced. The length-three row of the distinguished
diagram for Example~\ref{ex:a-first} is $(4,4,7)$.

\subsection{Rush's ranked recursion and its outputs}\label{sec:hist-rush}

Write the current named rows as $(d_i,v_i)$, $1\leq i\leq h$.  Put
$m_{ij}=\min(d_i,d_j)$.  For a set $J$ of rows already placed, define
\[
 c_i(J)=
 \left\lceil\frac{v_i-\sum_{j\in J}m_{ij}
                  +\sum_{j\notin J\cup\{i\}}m_{ij}}{d_i}\right\rceil,
 \qquad q_i(J)=c_i(J)+2|J|-h+1 .
\]
Starting with $J=\varnothing$ and previous entry $+\infty$, take a
remaining row maximizing $(c_i(J),d_i,v_i)$ in lexicographic order,
breaking a final tie by smallest original index.  Assign it the lesser
of $q_i(J)$ and the previous entry, make that assigned value the new
previous entry, and adjoin $i$ to $J$.  Once all $h$ rows have been
placed, their assigned entries $x_i$ in placement order give the next
dominant Levi column.  Delete one cell from every row, replace each
survivor by $(d_i-1,v_i-x_i)$, and repeat.  This is the integer-sequences
algorithm of Rush \cite[\S2.2]{Rush}.

\begin{proposition}\label{prop:hist-threshold}
The ranking-free ceiling rule gives the same value on every named row,
at every column, as the posted ranked recursion.
\end{proposition}
\begin{proof}
Adding the position correction inside the ceiling gives
\[
 q_i(J)=\left\lceil\frac{v_i+
     \sum_{d_j<d_i}(d_i-d_j)(2\mathbf1_{j\in J}-1)}{d_i}\right\rceil .
\]
The expression remains meaningful for $i\in J$ and is nondecreasing as
$J$ grows.  For $t\in\mathbb Z$ let $S$ be the initial segment of the
ranking whose assigned values are at least $t$.  Every placed row met
the threshold when chosen, and therefore meets it at $J=S$.  If a row
remains after $S$, the first subsequent assignment falls below $t$:
the previous value was at least $t$ (initially $+\infty$), so even the
maximum current proposal is below $t$.  This proves
\[
 i\in S\quad\Longleftrightarrow\quad
 v_i+\sum_{d_j<d_i}(d_i-d_j)(2\mathbf1_{j\in S}-1)
              \ \geq\ d_i(t-1)+1 .
\]
Membership is determined in order of strictly increasing row length.
These are exactly the tests in the ranking-free rule.  All thresholds
agree, so each named entry agrees, and deletion gives identical residual
instances.  Induction supplies the later columns.
\end{proof}

The thesis version carries a strict weak order on surviving rows
\cite[\S\S2.2--2.3]{RushThesis}.  On an odd column it uses the
ceiling rule within the current maximal class.  On an even column it
starts from the bottom, uses floors with the reversed comparison, and
selects from the current minimal class.  At each position it clamps the
entry against its previously placed neighbour to keep the column
decreasing.  After deletion, it refines the induced order by the strict
order of the assigned column values when the refinement is a strict weak
order.  Alternation was already part of this construction.  The
order-removal theorem in this paper proves that alternation by itself
recovers the distinguished diagram's Levi columns.  The all-ceiling
rule and the alternating rule can select different minimizing lifts.

\begin{example}\label{ex:history-columns}
For the shared eleven-box example \cite[Example~2.8]{Rush}
\cite[Example~2.4.3]{RushThesis} the two lifts are
\[
\begin{array}{c|cccc}
 &\GL_5&\GL_3&\GL_2&\GL_1\\ \hline
\text{posted ceilings}&(4,4,4,4,4)&(5,5,5)&(5,4)&(2)\\
\text{thesis alternation}&(4,4,4,4,4)&(5,5,4)&(5,4)&(3).
\end{array}
\]
After shifting each column by its own $2\rho$ and sorting, both yield
$(8,7,6,6,5,4,3,3,2,2,0)$.  In the eight-box example the corresponding
last two columns are $(5,4,4)\mid(6)$ and $(4,4,4)\mid(7)$.
\end{example}

The operation counts for the original ranking, cached numerators, and
one candidate per distinct length are derived in
\S\ref{sec:published-forward-costs}.

\subsection{Two exchanges determine the ranked column}\label{sec:two-exchanges}

What feature of a minimum forces the ceiling and its running clamp?
Consider integral allocations $z=(z_{ij})$ in the named rows, with
row sums $v_i$.  As in \eqref{eq:a-energy}, $Q(z)$ is the sum of the
squared norms of the sorted columns after adding their respective
$2\rho$.  Among allocations minimizing $Q$, maximize the sum of the
first-column entries.

\begin{proposition}\label{prop:two-exchanges}
Every such allocation has the same first entry in each named row.
The ranked recursion computes those entries with any tie rule for
maximal candidate ceilings.
\end{proposition}
\begin{proof}
Let $h_j$ be the height of column $j$ and put $w_{ij}=z_{ij}+h_j-1$.
We may suppose that all $w_{ij}$ in the minimizing allocations are
positive.  Indeed the sublevel sets of $Q$ are finite, and shifting
every box by a common integer adds a constant to $Q$ for the specified
row sums.  This translates both optimal first columns and candidate
ceilings by the same integer.

For each column $j$, regard row $i$ as occupying levels
$1,\ldots,w_{ij}$.  Write $A_{j,t}$ for the occupants of level $t$.
The sorted entries of the shifted column are $w_{(p)j}-2(p-1)$ at
positions $p=1,\dots,h_j$.  On expanding the squares the cross term
is $-4$ times the sum of $\min(w_{ij},w_{kj})$ over pairs of rows in
that column.  Thus, up to a constant, $Q$ is the sum over slots $(j,t)$
of the costs
\[
    (2t-1)|A_{j,t}|-4\binom{|A_{j,t}|}{2}.
\]
A transfer between two slots can leave gaps in the occupied levels.
Compact each row to an initial segment within each column.  This
weakly decreases the sum of its level costs and weakly increases the
overlap of each pair of rows, since two initial segments realize the
largest possible intersection.  A transfer followed by compaction
therefore gives an allocation of at most the trial cost.

Choose an extremal allocation as in the statement.  Suppose $J$ consists
of $p$ rows already placed at the top of its first column in descending
height.  Set $p_j=\#\{k\in J:d_k\ge j\}$, and let $H$ be the greatest
remaining height $w_{i1}$.  If $K$ is the set of remaining rows at $H$,
the row-sum identity
\begin{equation}\label{eq:exchange-score}
 c_i(J)=\left\lceil
       \frac{1}{d_i}\sum_{j=1}^{d_i}(w_{ij}-2p_j)
                    \right\rceil
\end{equation}
follows by counting the common columns of $i$ and each other row.

\emph{An upper bound from a move into the first column.}
Consider a remaining row $i$ of height $u=w_{i1}$ such that all the rows
in $J$ are strictly higher.  Fix $1<j\le d_i$ and take the slots
$x=(1,u+1)$, $y=(j,w_{ij})$.  Move from $y$ to $x$ the entire
nonempty set $B=A_y\setminus A_x$, which contains $i$.  Write
$D=A_x\setminus A_y$.  All transferred rows reach column one.
The change of trial cost is
\[
       2|B|(u+1-w_{ij}-2|D|).
\]
It is strictly positive: a negative change contradicts minimality, and
a zero change adds $|B|$ to the first-column sum of a minimizer after
compaction.  Each placed row too short for column $j$ belongs to $D$.
Integrality now gives $w_{ij}\le u-2(p-p_j)$.  This also holds with
equality at $j=1$.  By \eqref{eq:exchange-score}, $c_i(J)+2p\le u$.
In particular every row strictly below $H$ has score strictly below $H$.

\emph{A lower bound witnessed by a shortest row at $H$.}
Choose $k\in K$ of minimal length.  Now $x=(1,H)$ has occupants
$J\cup K$.  For $1<j\le d_k$ take $y=(j,w_{kj}+1)$.  Of the rows
occupying $x$ alone, move all those that reach column $j$ to $y$.
Their set $B$ contains $k$.  Exactly $p-p_j$ occupants of $x$ are
too short, because every row of $K$ reaches $j$.  With
$U=A_y\setminus A_x$, the change of trial cost is
\[
       2|B|\bigl(w_{kj}+1-H+2(p-p_j-|U|)\bigr)\ \geq\ 0
\]
by minimality and compaction.  Hence
$w_{kj}\ge H-1-2(p-p_j)$.  The bound is strict in the first column,
where $w_{k1}=H$.  Averaging and rounding upwards in
\eqref{eq:exchange-score} gives $c_k(J)+2p\ge H$.  This last rounding
is the reason a shortest row at the current height suffices as witness.

Every maximizer $i$ of $c_i(J)$ therefore belongs to $K$.  If $J$ is
empty or its last height is greater than $H$, the upper bound applies
to $i$ as well and gives $c_i(J)+2p=H$.  If the last height is $H$,
the score is at least $H$.  In both cases the next height is the
smaller of the previous height and $c_i(J)+2p$, taking the initial
previous height to be $+\infty$.  Subtracting $h_1-1$ gives precisely
the raw proposal $q_i(J)$ with its running clamp.  Induction places an
entire extremal first column.  Fixing any single tie rule computes it
from the row data alone, so every extremal allocation agrees row by
row.  Applying any other tie rule to one such allocation yields those
same entries.
\end{proof}

\subsection{The Jacob--Mathieu multiple partition}\label{app:jm}

Jacob and Mathieu \cite[Theorem~1, (4)--(5) and \S3]{JacobMathieu} give a bijection
between partitions with adjacent-frequency bounds and multiple partitions,
whose parts are clusters with specified charges.  In their notation take
$k=i=N+1$ and restrict to total charge $N$.  Then every partition into
$N$ positive parts meets the input frequency bounds.  Write
$W_{d,1},\ldots,W_{d,m_d}$ for their cluster weights of charge $d$ in
decreasing order.  At equal charge consecutive weights differ by at
least $2d$, and the smallest is at least $d+2d\sum_{e>d}m_e$.

\begin{theorem}\label{thm:jm-coordinates}
Suppose $\lambda$ has $N$ positive coordinates and put
$(\alpha,\nu)=\gamma_{\GL_N}^{-1}(\lambda)$.  Let $m_d$ be the
multiplicity of $d$ in $\alpha$, and index its labels $\nu_{d,h}$ in
decreasing order.  Set $G_d=\sum_{e>d}m_e$ and $U_d=\sum_{e<d}e m_e$.
The Jacob--Mathieu partition associated to $\lambda$ has $m_d$ clusters
of charge $d$, with weights
\begin{equation}\label{eq:jm-coordinates}
 W_{d,h}=\nu_{d,h}+d(G_d+m_d+1-2h)-U_d .
\end{equation}
\end{theorem}
\begin{proof}
With multiplicities $f_v$, let $d=\max_t(f_t+f_{t+1})$.
Corollary~\ref{cor:a-compressed} selects disjoint clumps of $d$ parts
on consecutive levels $t,t+1$, choosing the higher clump whenever
neighbouring choices overlap. For a clump of sum $s=dt+f_{t+1}$
the label is $s+B-A$, where $A$ and $B$ count all parts strictly
below and above it in the list at the start of the pass.
We use the higher clump consistently. The local interchange relating
the two resolutions of an overlap appears in
\cite[(9)--(10) and \S3]{JacobMathieu}.

Their extraction treats each unmarked part as a charge-one cluster.
Moving a marked $d$-cluster to the right across such a part adds two
to the crossed part and subtracts two from the cluster.  The order
of equally charged clusters is preserved.  If a loose part has $a$
of the $m_d$ marked clumps above it, these crossings increase it by
$2a$.  The LV removals of those same clumps change it by
$a-(m_d-a)=2a-m_d$.  It follows inductively that at the start of a
charge-$d$ pass the Jacob--Mathieu list is the LV list translated
uniformly upwards by $G_d$.  Both procedures therefore select the
same clumps and give the same lengths.  For $d=1$ the surviving
singletons are already in the required order.

Consider the $h$th marked clump in this pass.  Let $S$ be its sum
in the Jacob--Mathieu list at the start of the pass and let $a,b$ count
the loose parts below and above it.  Freeing it from the loose parts
gives $W_{d,h}=S-2a$. At the start of the LV pass its sum is
$s=S-dG_d$, with $B=b+d(h-1)$ and $A=a+d(m_d-h)$. Insert these
values into $s+B-A$ and use $a+b=U_d$ to obtain
\eqref{eq:jm-coordinates}.  Subtracting successive instances of the
formula shows that the spacing $W_{d,h}-W_{d,h+1}\geq2d$ is precisely
the ordering $\nu_{d,h}\geq\nu_{d,h+1}$.
\end{proof}

Conversely, given the orbit and its labels, form the $W_{d,h}$ and
suppose first that the cluster lower bounds hold. Treat the charge-one block as the
initial list.  Insert higher charge blocks by increasing charge, in
decreasing weight order within each block.  A charge-$d$ cluster moving
one place left past a singleton gains two units and the singleton loses
two.  At the insertion position unfold its current weight $du+r$,
$0\leq r<d$, into $r$ entries $u+1$ and $d-r$ entries $u$. Use the
first position encountered from the right that gives a partition
with adjacent-frequency bound $d$, the two tests in
\cite[\S3, (11)]{JacobMathieu}.

The tests determine the resulting partition, although two positions
can work. For example, take the singleton $3$ and the charge-two
cluster of weight $3$. Appending $(2,1)$ works, as does crossing
the singleton and unfolding $5$ into $(3,2)$ ahead of the new
singleton $1$. Both give $(3,2,1)$.

To verify the rule, just before inserting $W_{d,h}$ put
$C=G_d+m_d+1-h$ and $S=U_d+d(h-1)$. These count the remaining
clusters, including the present one, and the parts already inserted.
The current list is the LV weight of the rows already inserted,
translated up by $C$. This holds initially by
\eqref{eq:jm-coordinates} at charge one, since its column has shift
$(m_1-1,m_1-3,\ldots,1-m_1)$. Write $\nu=\nu_{d,h}$. Then
\[
 W_{d,h}=\nu+d(C-1)-S .
\]
Use $A_t,n_t,R_t$ for the untranslated LV weight as in
Proposition~\ref{prop:a-insert}. Crossing its last $A_t$ parts gives
\[
 W_{d,h}+2A_t=d(t+C-1)+c,\qquad c=n_t+\nu-R_t .
\]
For $R_t\le\nu<R_{t+1}$ this yields exactly the LV insertion
translated up by $C-1$. All adjacent sums are at most $d$ by
\eqref{eq:a-missing}. All parts stay positive. Indeed the cluster
spacing and lower bound give $\nu\ge S+dC\ge R_C$, hence $t\ge C$.
Starting with the empty list, each LV insertion therefore leaves
every entry at least $C$, since each old entry was at least $C+1$.
The same induction applies to the initial charge-one rows.

Conversely, subtract $C-1$ from a trial output and denote the
unfolded entries by $d-c$ copies of $t$ and $c$ copies of $t+1$.
These two levels are full. By order and the frequency bound, all
crossed parts now lie below $t$, and all uncrossed parts above
$t+1$. Thus exactly $A_t$ parts were crossed. The bounds on the
two neighbouring pairs give $n_t\le c\le d-n_{t+1}$, equivalently
$R_t\le\nu\le R_{t+1}$. At equality $\nu=R_{t+1}$, the cuts at
$t$ and $t+1$ give identical multiplicities
$(n_{t+1},d-n_{t+1},n_{t+1})$ on $t,t+1,t+2$ and agree elsewhere.
Repeating across a string of equal endpoints proves independence
of the position. The final translation is zero.

For arbitrary integral $\lambda$ choose $c$ with $\lambda_N+c\geq1$.
Adding $c$ to every weight coordinate adds $dc$ to each length-$d$ row
sum.  This follows from tensoring by $\det^c$, or by translating every
raw box by $c$.  Formula~\eqref{eq:jm-coordinates} translates each
charge-$d$ cluster by $dc$.  From the bundle end one may choose $c$
before insertion so that the translated smallest cluster at each
nonempty charge meets its lower bound $d+2dG_d$.  After insertion,
subtract $c$ from each part.  Thus the change of coordinates works in
both directions on the entire integral lattice.

\begin{example}\label{ex:jm-original}
The partition $(8,8,7,7,5,3,3,2,2,1,1)$ in
\cite[\S3]{JacobMathieu} first gives the charge-four weights $24,6$.
The remaining list $(7,5,5)$ yields charge-two weight $10$ and singleton
$7$.  Here is the entire coordinate change:
\[
\begin{array}{c|rr|l|l}
d&G_d&U_d& (W_{d,h})_h&(\nu_{d,h})_h\\ \hline
4&0&3&(24,6)&(23,13)\\
2&2&1&(10)&(7)\\
1&3&0&(7)&(4).
\end{array}
\]
The orbit has shape $(4,4,2,1)$.  For the Achar--Rush eleven-box
example, first add one to each ambient coordinate.  The orbit then
has row labels $(19,17,11,5,5)$.  The cluster blocks in order of
increasing charge are $(9,7)$, $(13)$, $(16)$ and $(12)$.
\end{example}

\paragraph{Cost of elementary cluster exchanges.}
With $N$ explicit parts, each charge pass can identify its clumps in
$O(N)$ operations by scanning the current list.  There are at most
$N$ passes.  Each cluster crosses at most $N$ singletons, and there
are at most $N$ clusters.  Thus extraction by individual interchanges
takes $O(N^2)$ integer operations.  For insertion of a cluster of
charge $d$ there are at most $N+1$ positions to try.  At a trial
position, the internal order and frequency constraints already hold
on each side of the block: all parts on the crossed side have been
translated uniformly.  Checking at most $d$ neighbours at either end
suffices to test the new block and the inequalities $p_j-p_{j+d}\ge2$
across the joins.  Iterating across successive positions with a
mutable list takes $O(dN)$ time.  Since the charges sum to $N$, this
gives the same $O(N^2)$ total with $O(N)$ working space.

For a matching worst case take $r$ distinct high values, each occurring
twice, followed by $r$ distinct lower singletons.  Choose successive
values separated by more than $4r+2$.  Every high pair makes a
charge-two cluster which crosses each of the $r$ singletons.
Reversing the exchanges gives the same $r^2$ lower bound for insertion
on this family, where $N=3r$.  The linear batched procedure in the body
computes the same weight by aggregating the effects of the crossings.

\subsection{The affine matrix-ball construction}\label{app:matrix-ball}

Xi \cite[Theorem~5.2.6 and \S5.3, especially pp.~46--47]{Xi}
parametrized the intersection of a left cell with its inverse by
dominant weights of the reductive centralizer. His inverse construction
increases one coordinate at a time for nonnegative parameters and
uses a translation for general parameters. In the terminology of
Kim and Pylyavskyy this is the \emph{anti-canonical} left cell.
They identify Xi's parameters with the stream altitudes reversed
within blocks of equal lengths \cite[Theorem~4.2]{KPAMBC}.

The affine Robinson--Schensted correspondence of Chmutov, Pylyavskyy
and Yudovina \cite[\S\S3--5]{CPY} assigns two tabloids and a vector
of integers to an extended affine permutation.  Kim and Pylyavskyy
\cite[Theorem~8.1 and Examples~8.2--8.3]{KPAMBC} identify its
restriction to the minimal
representatives of finite symmetric-group double cosets with the
ordinary Lusztig--Vogan correspondence for $\GL_N$.  In their direction
convention this restriction computes $\gamma^{-1}$ and uses the
\emph{canonical} left cell. We recall the conversion in both directions.
We then give a direct proof of the comparison by identifying a single
matrix-ball step with a row deletion.

An extended affine permutation is a bijection $w:\mathbb Z\to\mathbb Z$
with $w(i+N)=w(i)+N$.  Store its window $[w(1),\ldots,w(N)]$.
The tabloid $T_\alpha$ of a partition $\alpha$ of $N$ is obtained by
entering $1,\ldots,N$ from left to right across each row, starting
with the bottom row and proceeding upwards.  Denote by $R_\alpha$
the involution on row labels which reverses each block of equal
row lengths.  Write $\Phi$ for forward affine matrix-ball construction
and $\Psi$ for its inverse on admissible triples.

\begin{enumerate}
\item From a dominant list $\lambda_1\ge\cdots\ge\lambda_N$, sort the
numbers $i+N\lambda_i$ into increasing order to obtain the window $w$.
Write $\Phi(w)=(T_\alpha,T_\alpha,z)$.
Return $(\alpha,R_\alpha z)$.
\item From $(\alpha,\nu)$ form $w=\Psi(T_\alpha,T_\alpha,R_\alpha\nu)$.
For each residue $i\in\{1,\ldots,N\}$ let $y_i$ be the unique entry of
its window congruent to $i$ modulo $N$.  Return
$\lambda_i=(y_i-i)/N$, in residue order from $1$ to $N$.
\end{enumerate}
Indeed, right multiplication by a finite permutation sorts the translation
window.  The resulting representative has both its window and its
inverse window increasing.  For the second assertion let $p_i$ be the
position of $i+N\lambda_i$ in the sorted window.  Then
$w^{-1}(i)=p_i-N\lambda_i$ increases with $i$: a strict drop in
$\lambda$ suffices since $1\le p_i\le N$, and on a constant block the
$p_i$ increase.  Thus $w$ is the minimal double-coset representative.
The canonical-cell lemma applied on each side gives identical
tabloids $T_\alpha$ \cite[Lemma~3.1 and \S8]{KPAMBC}.
The calculation below also recovers these tabloids directly and
explains the reversal of the altitude vector. The conversion to the
sorted window costs $O(N)$ on ordered input. Visit the constant
blocks of $\lambda$ in reverse order, reading each block in its
original order.

\begin{example}\label{ex:ambc-four}
Let $\lambda=(2,1,-1,-2)$.  The translation window is
$[9,6,-1,-4]$, giving $w=[-4,-1,6,9]$.  The following rows give
the calculation on a fundamental domain.  A dot denotes a missing
entry of a partial permutation.  The first stream has balls at
$(3,0),(4,3)$, the second at $(1,2),(2,5)$.
\[
\begin{array}{c|c|c|r}
  \text{current window}&\text{stream window}&\text{next window}
                    &\text{altitude}\\ \hline
  [-4,-1,6,9]&[\,\cdot,\cdot,0,3\,]&[\,2,5,\cdot,\cdot\,]&-1\\
  {[\,2,5,\cdot,\cdot\,]}&[\,2,5,\cdot,\cdot\,]&\varnothing&1
\end{array}
\]
The two rows of $T_{(2,2)}$ are $\{3,4\}$ and $\{1,2\}$, from
top to bottom.  Reversing the two altitudes yields the label
$(1,-1)$ on the orbit $(2,2)$.  Conversely, the two backward
steps recover the displayed window.  Its entries in residue order
are $9,6,-1,-4$, giving back $\lambda$.  For the eleven-box
example the sorted window is
$[11,31,32,40,41,50,60,69,70,79,89]$.  Its successive stream
densities are $(4,3,2,1,1)$ and its altitudes $(15,14,9,4,4)$.
\end{example}

\paragraph{The two numberings on canonical tabloids.}
We use the conventions for streams, numberings
and zigzags in \cite[\S2.3]{KPAMBC}, following \cite[\S\S3--4]{CPY}.

\begin{proposition}\label{prop:ambc-canonical}
The forward matrix-ball step on the sorted window uses the deletion
and label formulas of Corollary~\ref{cor:a-surj} with the \emph{least}
maximizing \(t\). The deleted length and label are the density and
altitude of the first stream.
On the canonical triples above, the affine matrix-ball construction
in either direction takes \(O(Nh)\) arithmetic operations and \(O(N)\)
words, where \(h\) is the number of rows of \(\alpha\).
\end{proposition}
\begin{proof}
We show by induction that at a stage with \(m>0\) balls per period
the occupied row and column residues are both \(1,\ldots,m\), and
the window and inverse window both increase. Write the balls as
\[
             (i,y_i),\qquad y_i=N\beta_i+\pi_i,\qquad 1\le i\le m,
\]
together with their translates by \((N,N)\). Thus \(y_i\) in order
of \(i\) and \(i-N\beta_i\) in order of \(\pi_i\) increase strictly.
We checked this for \(m=N\) above, where the \(\beta_i\) are the
coordinates of \(\lambda\) in reverse order. The \(\beta_i\) increase weakly,
and each constant block uses consecutive residues in increasing
order, with the residue blocks in reverse order.

A stream in the partial permutation is a periodic chain strictly
increasing on both axes. Its density is the number of its balls
per period. Let \(D\) be the greatest density. Since the window
increases, \(D\) is the largest number of \(y_i\)'s in an interval
of width strictly less than \(N\). Such an interval contains balls
from at most two consecutive \(\beta\)-levels, and any two consecutive
levels fit, by reversal of the residue blocks. With \(f_t\) the
multiplicity of \(t\) in \(\beta\), we obtain
\[
                         D=\max_t(f_t+f_{t+1}).
\]
The same interval bound holds for the inverse window by symmetry.

For any \(d\ge D\), set
\[
                  A_i=i,\qquad B_i=\pi_i+d\beta_i .
\]
Extend both arrays to all balls by adding \(d\) under translation
by \((N,N)\). Both increase strictly along every strictly southeast
step. For \(A\), consider a step from \((i,y_i)\) to
\((j+kN,y_j+kN)\). If \(j>i\), then \(k\ge0\) suffices.
Otherwise \(k\ge1\) and the \(i-j+1\) ordinates from \(y_j\)
through \(y_i\) lie in \([y_j,y_j+kN)\), so \(i-j+1\le kD\).
Thus \(j+kd>i\). Applying the same argument to the inverse window
gives the assertion for \(B\), since the ball with column \(\pi_i\)
has number \(\pi_i\) there.

\emph{Forward numbering.}
Take \(d=D\) and the least \(t\) attaining \(f_t+f_{t+1}=d\).
Let \(L,U\) count the entries strictly below and strictly above
these two levels. The indices \(L+1,\ldots,L+d\) form the first
interval of \(d\) consecutive indices whose ordinates span less
than \(N\). This interval gives the southwest channel.
Indeed, any other channel is another such interval, say with last
index \(b\). For a chosen ball of index \(i\) preceding that interval,
\(y_b-y_i\ge N\) by maximality of \(d\). Thus the ball
\((b-N,y_b-N)\) of the other channel is weakly northeast of it.
The remaining chosen balls belong to both channels. This is the
southwest criterion.

Number the chosen channel by \(A\). On it \(B_i-A_i\) is constant,
since \(B\) also increases strictly and gains exactly \(d\) in a
period of \(d\) channel balls. On level \(t\) the column residues
start at \(U+f_{t+1}+1\), and on level \(t+1\) at \(U+1\), whenever
the level is occupied. Thus the constant and the channel numbering are
\[
       z=dt+f_{t+1}+U-L,\qquad u_i=\min(A_i,B_i-z).
\]
Indeed the path definition takes the least strictly increasing
integer numbering extending the given channel numbers, with increment
\(d\) per period. Equivalently, each path starting on the channel
gives a lower bound equal to the starting number plus its length,
and the numbering takes their maximum. The displayed minimum is
such an extension.
At every index after the channel, consecutive steps in the increasing
window force the lower bound \(A_i\). Every index before the channel
has column residue larger than those on the channel. Consecutive
steps in the inverse window force the lower bound \(B_i-z\) there.
This proves the formula.

\emph{The retained corners.}
List the balls with a common number in decreasing row order, hence
in increasing column order. The forward zigzag pairs the last row
with the first column to make a stream ball. Each other row takes
the column of the next ball in the list.
For \(L<i\le m-d\), the balls
\((i,y_i)\) and \((i+d-N,y_{i+d}-N)\) are consecutive in such a
list. Indeed \(u_j=j\) from the channel onwards, and the numbers
in the window increase strictly, so no other ball of this number
in either period can intervene. Thus row \(i\)
retains ordinate \(y_{i+d}-N\). This lowers by one the levels above
the selected pair.

For \(1\le i\le L\) use the same argument in the inverse window.
Its numbers at column residues \(\pi_i\) on and after the channel
are \(\pi_i-z\). Here \(\pi_i>U+d\), so the consecutive columns
in the equal-number group are \(\pi_i\) and \(\pi_i-d+N\).
The corner on the row of the first ball takes the column of the
second. Translating back to row \(i\), its new ordinate is therefore
\((\pi_i-d)+N(\beta_i+1)\). This raises by one the levels below
the selected pair.

These are all \(m-d\) retained balls. Their row and column residues
are \(1,\ldots,m-d\), and their levels increase weakly with the
residue blocks still reversed, proving the induction. The stream
uses the last \(d\) residues on both axes. Its altitude is the sum
over its representatives of the differences
\(\lfloor(y-1)/N\rfloor-\lfloor(x-1)/N\rfloor\). These differences
are invariant under period translation, and the zigzags preserve
their total since they only reassign columns. The altitude is
therefore the sum lost from the window, \(dt+f_{t+1}+U-L=z\).

Consequently the two tabloids are \(T_\alpha\). Negating the levels
takes the least maximizing \(t\) to the greatest maximizing
\(-t-1\), negates the deleted label and commutes with deletion.
Thus the stream altitudes, negated in extraction order, are the
labels of \(\gamma^{-1}(\lambda^\vee)\) in dominant order by
Corollary~\ref{cor:a-compressed}. By the duality in
\S\ref{ta:symmetry}, the partition is that of
\(\gamma^{-1}(\lambda)\), and the altitudes themselves are its
labels reversed within each equal length. This proves the comparison.
The reverse comparison follows by inversion, step by step
\cite[Theorem~5.1 and Proposition~5.2]{CPY}. In particular every
intermediate window in the backward calculation also has the two
increasing orders used above.

\emph{Backward numbering.}
Suppose the incoming stream has density \(d\ge D\) and altitude \(z\).
Write \(p_j=m+j\) for \(1\le j\le d\), extending by
\(p_{j+d}=p_j+N\). Its ball numbered \(j\) is
\((p_j,p_{j+z})\). The greatest stream number strictly northwest
of ball \(i\) is \(U_i=\min(0,d\beta_i-z)\), since both sets of
stream residues lie above \(m\). The backward numbering is
\[
                      u_i=\min(A_i-m,B_i-m-z).
\]
The decrement rule gives the greatest strictly increasing integer
numbering below the bounds \(U_i\), since each decrement of a violating
number preserves every feasible lower numbering. The displayed
minimum is feasible. Conversely, in the increasing window the bound
\(0\) at the last ball forces \(u_i\le i-m\). In the inverse window,
where the numbers are \(u_i-d\beta_i\), the bound \(-z\) at the last
ball forces \(u_i-d\beta_i\le\pi_i-m-z\). This proves maximality.
An empty partial permutation requires no numbering.

\emph{Cost.}
Translate each ball to give it a number in \([0,d-1]\) and group by
this number. Processing \(i\) in increasing order already lists
the balls \((x_1,y_1),\ldots,(x_k,y_k)\) in each group in decreasing
row order. Indeed successive original numbers in the same residue
class increase by at least \(d\), so their translations differ by
at least one whole period. In the backward step let \((a,b)\) be
the stream ball of this number.
Emit \((x_1,b)\), \((x_{i+1},y_i)\) for \(1\le i<k\), and \((a,y_k)\).
An empty backward group emits \((a,b)\) alone. Translate each emitted
ball back to the fundamental window, storing it by row.

A scan of the constant blocks finds the first maximizing interval.
All remaining steps, including numbering, grouping and reading the
corners, use \(O(m+d)\) operations and words. There is one step per
row, proving the bound. On shape \((1^N)\) this implementation
visits \(1+\cdots+N\) balls.
\end{proof}

\section{Complexity of the type A algorithms}\label{app:fast-a-costs}

We measure the input by the number $N$ of boxes and the bit lengths of
the labels. The partition is given in weakly decreasing order, together
with one binary integer label for each row in highest-weight order
within each common length. The inverse takes an explicitly written
weakly decreasing integral weight. Count integer comparison, addition,
subtraction, multiplication, Euclidean division and access to an indexed
word at unit cost. Thus linear work means linear in $N$ in this model.
If lengths are written in binary, $N$ can be exponential in the input
length. Corollary~\ref{cor:a-compressed} treats multiplicities.
Our separate bit bounds charge for the binary operands, including
reading or writing a word, on a random-access machine.

Table~\ref{tab:all-a-costs} gives our analysis of the indicated
implementations on these inputs. Write
$p=(\alpha,\nu)$ for the labelled orbit and $\lambda=\gamma_{\GL_N}(p)$.
The three ranking implementations can retain the entries assigned
to the named rows in the same space. In the affine matrix-ball construction the
two canonical tabloids and the altitude vector encode $p$.

\begin{table}[htbp]
\caption{Worst-case costs for explicit type A data.  Space is in integer
words.}\label{tab:all-a-costs}
\centering\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.35\linewidth}>{\raggedright\arraybackslash}p{.25\linewidth}p{.25\linewidth}l@{}}
\toprule
Procedure & Output & Work & Space\\
\midrule
Achar, descent tests (\S\ref{sec:hist-dist})
 & terminal diagram & $O(P(N,R))$ moves & $O(N)$\\
Grouped normalization from balanced rows
 & distinguished $X$, $\lambda$ & $O(N^5)$ & $O(N)$\\
Rush, literal ranking (\S\ref{sec:hist-rush})
 & Levi columns, $\lambda$ & $\Theta(N^3)$ & $O(N)$\\
\hspace{.7em}cached numerators
 & Levi columns, $\lambda$ & $\Theta(N^2)$ & $O(N)$\\
\hspace{.7em}one head per length
 & Levi columns, $\lambda$ & $\Theta(N^{3/2})$ & $O(N)$\\
Jacob--Mathieu, individual exchanges (\S\ref{app:jm})
 & $p$ or $\lambda$ via clusters & $\Theta(N^2)$ & $O(N)$\\
Affine matrix-ball construction (\S\ref{app:matrix-ball})
 & $p$ or $\lambda$ via a window & $\Theta(N^2)$ & $O(N)$\\
\midrule
Ranking-free ceilings
 & named entries, Levi columns, $\lambda$ & $O(N\log(N+1))$ & $O(N)$\\
Batched row insertion
 & $\lambda$ & $\Theta(N)$ & $O(N)$\\
Achar, $\mathrm{WtD}$ by slot scans
 & $X$, $EX$, $p$ & $\Theta(N)$ & $O(N)$\\
\bottomrule
\end{tabular}
\end{table}

The first entry counts moves under the descent tests specified in
Remark~\ref{rem:achar-table}, including the released search, with
$R=\max(1,\lceil\|EX_{\rm init}\|\rceil)$ and $P(N,R)=N^2R(R+N)$.
The distinction between stopping and reaching a distinguished diagram
matters here (Example~\ref{ex:balanced-dist-block}).
All other work entries count arithmetic operations. Proposition~\ref{prop:balanced-dist}
bounds the number of descent moves from balanced rows, and
Corollary~\ref{cor:grouped-time} includes the work of finding and
performing each move. Achar's $\mathrm{WtD}$ runs in the inverse
direction, from the dominant weight to the diagram. Its column scans
give a linear-time implementation (\S\ref{sec:inverse-cost}).
The Jacob--Mathieu entry uses the conversion from cluster weights to
bundle labels in Theorem~\ref{thm:jm-coordinates}. The matrix-ball
bound exploits the canonical tabloids in the identification of Kim
and Pylyavskyy \cite{KPAMBC}. With $h$ rows the implementation of
Proposition~\ref{prop:ambc-canonical} takes $O(Nh)$ operations.
The linear lower bounds refer to writing an explicit weight or the
full diagrams.

\subsection{The published forward algorithms of Achar and Rush}\label{sec:published-forward-costs}

Achar's Theorem~8.10 states the forward prescription for any starting
diagram with the prescribed row lengths and sums \cite{Achar}.
The proof of his Theorem~8.8
suggests putting each sum in the first column and zeros in all remaining
boxes. In the January 2016 revision of \texttt{equivkthy.g},
\texttt{LVInv} calls \texttt{GBundleToDiagram} for this initialization
and then \texttt{MakeDistinguished} for the search
\cite[sections 3--4]{AcharGAP}. Each transfer moves one unit between
two columns of each selected row.

\begin{remark}[Unit gaps in the move table]\label{rem:achar-table}
The parity restriction in \cite[Proposition~7.6]{Achar} matters.
The first row of Table~3 as reprinted in
\cite[\S2.6]{AcharCorr}, read literally, allows $A$ on the
already distinguished single row $(1,0)$, with $s=1$ and $r=2$.
The squared norm $q_1$ stays at one, while the even-column
sum $q_2$ increases from zero to one.
We spell out the tests covered by our move bounds. Within the initial
columns satisfying $p_3,p_4$, use Propositions~7.5--7.6 and their
reverse versions. The first two searches of \texttt{FindMoveXY}
likewise require the selected rows to be consecutive in both columns
among occupied cells, with the last donor lowerable and the first
recipient raisable. Each shifted donor must exceed its recipient
by at least two, except that one suffices for $A$ between even
columns or $A^{-1}$ between odd columns.

At the first column $r$ failing $p_3$ or $p_4$, the code tests
rows with a horizontal defect one at a time. For $A$ it requires a
lowerable raw entry at $s<r$ and a recipient first in its raw tie at $r$.
For $A^{-1}$ it requires a raisable entry at $s$ and the last copy
at $r$. The gap must again be at least two, except that one suffices
for a transfer from an even to an odd column. These tests differ
slightly from \cite[Proposition~7.7]{Achar}. For example, the code
omits the separate directional comparison with column $r-1$.
Equation~(19) there uses only the tie and endpoint conditions for
the norm change. It also covers the even-to-even unit gap of
Proposition~7.7(c), for which $\Delta q_3=s-r<0$.
We include the reverse cases throughout.
For exchanges we use \cite[Proposition~7.8]{Achar} as corrected
and extended in \cite[\S\S2.4--2.5]{AcharCorr}, and treat the
code's intervening rows explicitly below.
\end{remark}

\begin{example}[One row with a binary label]\label{ex:history-achar-seed}
For one row of length two and label $2M$ with $M>0$, the starting diagram is
$(2M,0)$ and the distinguished diagram is $(M,M)$. After $j$ moves
the row is $(2M-j,j)$. Thus the released routine takes exactly $M$
moves. Setting $M=2^m$ gives $2^m$ moves on $m+O(1)$ input bits with
$N=2$. The balanced seed $(M,M)$ terminates immediately on this input.

One can also let the rank grow. Take one row of length $N\ge2$ and
sum $N2^N$. Its distinguished filling is the constant row with entry
$2^N$: it has the prescribed sum and satisfies the distinguished
conditions (all columns have height one). On a single row the
released search always finds a move if needed. A first horizontal
defect permits a transfer between its neighboring columns, while
if all neighboring differences are allowed, any violation of $p_1$
or $p_2$ is detected by the first two searches. From the released seed,
at least $(N-1)2^N$ units must leave the first box. On a single row
there are no row exchanges, and a transfer changes the first entry
by at most one. This gives an exponential lower bound in $N$ with
a label of only $N+\lfloor\log_2N\rfloor+1$ binary digits.
\end{example}

For an arbitrary seed the number of moves admits an upper bound in
terms of its numerical size. Put $R=\max(1,\lceil\|EX_{\rm init}\|\rceil)$
and write $Y=EX$ for the current shifted diagram. Throughout the
search $|Y_{ir}|\leq R$, since $q_1=\|Y\|^2$ never increases.
We recall the quantities in Table~2 of \cite{Achar} with the
corrections of \cite[\S2.3]{AcharCorr}. The next two are
\[
 q_2=\sum_{i,\,r\ {\rm even}} Y_{ir},
 \qquad q_3=\sum_{i,r}(-1)^{r+1}rY_{ir}.
\]
Let $-q_4$ be the length of the initial segment of columns satisfying
both the horizontal condition $p_3$ and the vertical condition $p_4$.
At $r=1-q_4$, the quantity $q_5$ sums the distances of
$Y_{ir}-Y_{i,r-1}$ from the interval with endpoints $0,(-1)^{r+1}$.
Take this sum to be zero at $r=1$ or on an empty column. Finally,
$q_6$ counts each raw inversion there twice, weighted by its size.
The proof of Corollary~\ref{cor:grouped-time} derives the bound
$O(P(N,R))$ using two integer potentials. A search may test one
candidate at a time, storing the diagram, its shifts and a single
tuple of at most $N$ row indices.

\paragraph{Rush's 2017 ranking rule.}
Rush's recursion \cite{RushThesis,Rush} assigns the entries of a
column by ranking the remaining rows. The formulas are given in
\S\ref{sec:hist-rush}. Consider one column of height $h$ and $k$ distinct remaining lengths.
Literal reevaluation of both overlap sums for every candidate at every
placement takes $O(h^3)$ operations.  Keeping a numerator for each row
reduces this to $O(h^2)$: placing $j$ changes every remaining overlap
numerator by $-2\min(d_i,d_j)$.  The bounds for these two straightforward
implementations are respectively $\Theta(N^3)$ and $\Theta(N^2)$ in the
worst case.  For the upper bounds use $\sum h=N$.  For the matching
costs take $N$ rows of length one and evaluate the indicated loops.

There is a better way to implement the original ranking itself.  Among
rows of the same length the maximum is at the head of the list ordered
by decreasing residual label.  All rows of that length receive the same
additive numerator correction as $J$ changes.  Initialize these
corrections from prefix counts and sums of lengths, scan at most $k$
heads to choose each row and update the $k$ corrections.  Equal-length
residual labels stay ordered after a column: their first entries are
nondecreasing functions of their label, increasing by at most one when
that label increases by one.  This follows directly from the triangular
threshold in Proposition~\ref{prop:hist-threshold}, since the integer
threshold increases by at least one at each level for a fixed length.
Consequently the work per column is $O(hk)$ on the usual ordered input.
Every initial partition of $N$ with $k$ distinct lengths has
$1+\cdots+k\leq N$, and deletion creates no new distinct-length classes.
Thus the complete head scan costs $O(N^{3/2})$ operations.  On the
staircase $(r,r-1,\ldots,1)$, a column with $h$ surviving rows starts
with $h$ distinct lengths.  The scan visits at least
$h+(h-1)+\cdots+1$ heads.  Summing through all heights gives
$\Theta(r^3)=\Theta(N^{3/2})$ for this implementation. A final
comparison sort of all shifted entries takes $O(N\log(N+1))$
operations and fits each of the three bounds.

All three bounds are independent of the label magnitudes. For binary
labels, let $B=\max_i|\nu_i|$ on the input, $L=\lceil\log_2(N+2)\rceil$,
and $b=L+\lceil\log_2(B+2)\rceil$. Proposition~\ref{prop:hist-threshold}
identifies each assigned entry with the ranking-free entry. The residual
labels are consequently bounded in magnitude by $B+N(N+1)$
(\S\ref{sec:type-a-word-sizes}). In a ranking numerator the absolute
overlap correction is at most $\sum_j\min(d_i,d_j)\le N$.
Thus the literal computation uses $O(b)$-bit words. Even charging
$O(bL)$ bit operations for division by a row length gives
$O(N^3 bL)$ bit operations and $O(Nb)$ bits of working space.
This is polynomial in the number of explicit boxes and the bit lengths
of the labels.

\subsection{A balanced modification of Achar's normalization}

A row of length $d$ and label $v$ is \emph{balanced} if its entries are
$\lfloor v/d\rfloor$ or $\lceil v/d\rceil$ and sum to $v$.
Euclidean division supplies such a row in $O(d)$ operations, for
positive or negative $v$.

\begin{proposition}\label{prop:balanced-dist}
On a row-balanced input with $N$ boxes the tuple
\[
          (q_1,q_2,q_3,q_4,I_{1-q_4},q_5)
\]
admits at most $O(N^{13})$ steps of strict lexicographic descent by
row exchanges and transfers preserving the row sums. Here $I_r$ counts
inversions of the raw entries in column $r$, ignoring empty cells.
The moves in Remark~\ref{rem:achar-table} and those of the released
\texttt{MakeDistinguished} routine all decrease this tuple.
\end{proposition}

\begin{proof}
Track each row through the row exchanges.  Its length $d_i$, sum
$v_i$, and mean $u_i=v_i/d_i$ are fixed.  Write $U$ for the real array
with constant row $u_i$ and put $D=\|X-U\|_2$.  Apply the column
energy identity \eqref{eq:a-energy} to both arrays.  Subtracting the
raw square sums contributes exactly $D^2$, since the deviations sum
to zero on every row.  The change in a term $|x_{ij}-x_{kj}|$ is at
most $|x_{ij}-u_i|+|x_{kj}-u_k|$.  Each cell occurs in at most
$N-1$ such pairs, so
\[
  \big|q_1(X)-Q(U)-D^2\big|\le 2(N-1)\sqrt N\,D .
\]
The number $Q(U)$ is invariant under whole-row exchanges.  At the
initial diagram $D_0\le\sqrt N$.  Since $q_1$ never increases,
$D^2-D_0^2\le 2(N-1)\sqrt N(D+D_0)$, whence
$D\le D_0+2(N-1)\sqrt N$.  Thus $D=O(N^{3/2})$ and the sum of the
absolute cell deviations is $O(N^2)$ throughout the run.

It follows that the integer $q_1$ ranges over an interval of length
$O(N^3)$ around the fixed baseline $Q(U)$.  The column shifts in $E$
sum to zero in each column.  Hence subtracting the corresponding
column sums of $U$ from $q_2$ and $q_3$ leaves intervals of lengths
$O(N^2)$ and $O(N^3)$ respectively: the coefficients in these sums
have magnitude at most $1$ and $N$.  The fourth coordinate $q_4$
records a column index and has $O(N)$ possible values.  At the first
defective column $r=1-q_4$, the terms of $q_5$ compare neighboring
entries of $EX$ in the same row.  Their row means cancel, and each
column shift has magnitude at most $N-1$.  Summing over rows gives
$0\le q_5=O(N^2)$, including the corrected convention $q_5=0$ at $r=1$.

The original $q_6$ weights inversions by the differences of their
entries, which may be arbitrarily large. We count each pair whose
upper raw entry is strictly smaller than the lower just once, setting
$I_r=0$ for an empty column.
An $A$ transfer or its reverse decreases the first three coordinates
lexicographically. Indeed, when the norm is unchanged, moving $m$
units between columns changes $q_2$ for opposite parities and $q_3$
for equal parities. The admissible directions give a decrease
\cite[Propositions~7.5--7.7]{Achar}. Row exchanges preserve these three
coordinates and the verified prefix of columns.  If $q_4$ stays fixed,
a $C$ exchange corrects an adjacent inversion among the occupied
cells of column $r$, decreasing $I_r$ by one.  A $B$ exchange or its
reverse passes an occupied cell across a row ending at $r-1$.  It
preserves the order of the occupied $r$-cells and strictly decreases
$q_5$ when $q_4$ stays fixed \cite[Proposition~7.8]{Achar}.
At $r=1$ the exchange is the adjacent swap of
\cite[Proposition~7.9]{AcharCorr}. In the released routine the $B$
search takes the neighboring occupied $(r-1)$-cell. Its $C$ search
takes the next occupied $r$-cell. For $r>1$ the preceding $B$ tests
rule out an intervening row of length $r-1$ in such a $C$ exchange.
Indeed, let $i<j$ be the inverted pair with equal prefixes and put
$c=r-1$. Every intervening row reaching $c$ has the same prefix,
by weak decrease. Row $i$ has a horizontal defect. If $Y_{ir}<Y_{ic}$,
the first intervening row reaching $c$ permits $B$. Otherwise
$Y_{jr}>Y_{ir}>Y_{ic}>Y_{jc}$, so row $j$ has a defect and the
last such intervening row permits $B^{-1}$.

Multiplying the six range bounds, including $O(N^2)$ for $I_r$,
gives $O(N^{13})$ moves. The proof requires no computation with
rational means. In the released \texttt{FindMoveXY}, a starting row
and two columns determine each trial transfer. The search follows at
most $N$ successive rows, and finding the next occupied cell costs at
most $N$ comparisons. The remaining tests and recomputation of $EX$
also fit within $O(N^5)$ operations per iteration, including the
final search.  A cell has magnitude at most $\max_i|v_i|+O(N^{3/2})$,
so the operations also have polynomial bit cost on explicit boxes
and binary labels.
\end{proof}

\begin{example}\label{ex:balanced-dist-block}
Give the partition $(2,2,1,1)$ labels $(2,2,0,0)$. Balancing forces
both long rows to be $(1,1)$ and both singletons to be $(0)$.
In shape order the shifted rows are $(4,2),(2,0),(-1),(-3)$, so
the first defect occurs in column two. The released code tests a
single row at that column. The tied entries in column one prevent
lowering the upper entry alone, and the tied entries in column two
prevent raising the lower entry alone. No row exchange qualifies.
Thus \texttt{MakeDistinguished} stops with the input diagram,
whose sorted shifted entries are $(4,2,2,0,-1,-3)$.
Any other initial row order first sorts the ones above the zeros
by adjacent exchanges in column one.

Transferring one unit on \emph{both} long rows gives
$(0,2),(0,2),(0),(0)$.  The shifted rows are now
$(3,3),(1,1),(-1),(-3)$, constant along each row and decreasing
down each column.  They are distinguished and give the correct weight
$(3,3,1,1,-1,-3)$.  Achar's weight-to-bundle routine recovers the
original labelled partition from this weight. On the first-column
seed the shifted long rows are $(5,1),(3,-1)$. The same two ties
block the search immediately, so the released \texttt{LVInv} returns
$(5,3,1,-1,-1,-3)$. In both seeds the verified prefix has length
one, excluding the multirow searches of \texttt{FindMoveXY}
\cite[section 3]{AcharGAP}. The proof of
\cite[Proposition~8.5]{Achar} already considers a whole block of
tied rows at the defective column. The corresponding transfer test
in \cite[Table~3]{AcharCorr} specifies $m=1$. The following
argument verifies the descent for a whole block directly.
\end{example}

\begin{proposition}[A grouped normalization]\label{prop:grouped-dist}
Test exchanges of adjacent rows and the following transfers in either
direction. For $s<r$, select an interval in the list of rows occupying
column $r$ and transfer one unit between columns $s,r$ in each selected
row. Stop if the diagram is distinguished. Otherwise take any candidate
that strictly decreases $(q_1,q_2,q_3,q_4,I_{1-q_4},q_5)$
lexicographically. Such a candidate always exists. From a balanced seed
this algorithm produces the distinguished diagram in polynomial time.
\end{proposition}

\begin{proof}
Write $Y=EX$. We use Achar's properties $p_1,\ldots,p_4$
\cite[\S5]{Achar}. In a column satisfying $p_4$ the raw entries decrease weakly,
and adjacent shifted entries differ by at least two, with equality precisely
at a raw tie. A raw entry is lowerable when it is last in its column or
strictly greater than its column-successor. Raisability is the reverse
condition at its predecessor.

To exhibit a decreasing candidate, take the first column $r$ where any property fails. We can orient all
transfer arguments towards increasing the entries in column $r$.
For the other orientation negate the entries and reverse the row order.
This operation commutes with $E$, including its tie rule. In this proof
call the odd columns high and the even columns low in the original
orientation; exchange these names in the reversed orientation.
The $p_3$ rule allows the change in a row on entering a high column
to be $0,1$, and on entering a low column to be $0,-1$.
The $p_1$ rule forbids a raisable earlier high entry strictly below
a later high entry, and a lowerable earlier low entry strictly above
a later low entry. The $p_2$ rule gives the corresponding prohibitions
at a difference of at least two regardless of parity. These statements
hold in either orientation.

In a column, the norm cost of raising $k$ copies of a raw value is
computed by raising the top $k$ copies of its tie in the sorted column;
for lowering use the bottom $k$. Indeed these choices keep the column
sorted, and its squared shifted norm depends only on its multiset.
Choices at distinct raw values can be made simultaneously. Thus if
the $m$ effective donor values in $Y$, listed increasingly, exceed
the corresponding receiving values by at least $D$, then
$\Delta q_1\le-2m(D-1)$. At $D=1$ a transfer from a low column to
a high column decreases $q_2$ in the original coordinates. A transfer
between two low columns from the earlier to the later preserves $q_2$
and decreases $q_3$. These statements follow from the definitions also
in the reversed orientation, where the actual transfer runs backwards.

Suppose columns through $r$ satisfy $p_3,p_4$. A failure of $p_2$
or $p_1$ gives, in one orientation, a lowerable entry $X_{js}$ with
$D=Y_{js}-Y_{jr}\ge2$, or $D\ge1$ with both columns low. Select the
tie in raw column $r$ from its top down to $j$. The $m$ receiving
values, in increasing order, are $Y_{jr}+2k$ for $0\le k<m$.
The selected source entries have raw value at least $X_{js}$. Since
$j$ ends its tie in column $s$, even the bottom copies used for the
norm calculation have shifted values at least $Y_{js}$. They are
mutually spaced by at least two. The norm estimate therefore applies.

Suppose instead that $p_3$ or $p_4$ fails at $r$. At $r=1$ swap
an adjacent inversion. At $r>1$ put $c=r-1$. If $p_3(r)$ holds,
the gap of at least two between any two entries in column $c$ can
shrink by at most one at $r$, so $p_4(r)$ also holds. Thus there
is a horizontal defect. Choose a row of largest local $q_5$ defect
and orient so that $D=Y_{ic}-Y_{ir}>0$. Replace $i$ by the
topmost row with its raw $r$-value. Its signed deficit cannot decrease:
in column $c$ the intervening tied $r$-rows contribute at least two
each to the vertical gap, and in column $r$ they contribute exactly
two. By maximality the defect stays the same. Let $i,\ldots,j$ be the
maximal physically consecutive block from $i$ agreeing in its
first $r$ raw entries. Throughout it $Y_{kc}-Y_{kr}=D$.
If $X_{jc}$ is lowerable, transfer from $c$ on this whole block.
The receivers are the top copies of their tie and the donors the
bottom copies of theirs. If $D=1$, a defect requires $r$ high,
so $c$ is low.

Otherwise let $v$ be the column-successor of $j$ at $c$, with equal
raw value. As long as the two rows tie, trace them to the left.
Two such consecutive entries have shifted gap two. In the preceding
column their gap belongs to $\{1,2,3\}$ by $p_3$, so spacing and
$p_4$ exclude an intervening entry. At the first column $s$ with
unequal raw values their shifted gap is therefore three. The source
$X_{js}$ is lowerable and $X_{vs}$ raisable. By $p_2$ in row $v$,
$Y_{vs}\ge Y_{vc}-1$, hence $Y_{js}\ge Y_{jc}$. If $D=1$ and
$s$ is high, $r$ is high and $c$ low. Here $s\le r-2$, and
$p_1$ at the high columns $s,r-2$ gives $Y_{vs}\ge Y_{v,r-2}$
(equality if $s=r-2$). The low-column rule gives
$Y_{v,r-2}\ge Y_{vc}$; hence $Y_{js}>Y_{jc}$. Transfer from $s$
on the entire block. Its donor and receiver ties again have the
required endpoints, and every unit gap that remains has favorable
parity.

If no such $s$ exists, $j,v$ agree through column $c$ and are
physically adjacent by the same spacing argument at column one.
If $v$ lacks an $r$-entry, exchange these rows. This shifts the
previous-column value of the occupied $r$-cell down by two in our
orientation. Its forbidden deficit moves closer to the allowed
two values, so $q_5$ drops or the verified prefix grows. The order
of the occupied $r$-entries stays fixed. If $v$ has an $r$-entry,
it cannot have smaller raw value than $j$ there: their shifted gap
would be at least three, and the defect at $v$ would exceed the
maximum. Equality contradicts the end of the block. Exchange the
inverted pair. Earlier columns are unchanged, and, if $q_4$ does
not drop, $I_r$ drops by one. All these exchanges preserve the first
three measures.

Each candidate preserves the row sums on the tracked rows. There
are $O(N^2)$ candidates, since for heights $h_r$ the number of
intervals with a choice of source column is at most
$\sum_r (r-1)h_r^2\le N\sum_r h_r=N^2$ in each direction.
Each test takes polynomial time, and the
range argument of Proposition~\ref{prop:balanced-dist} bounds the
number of successful tests by $O(N^{13})$ from balanced input.
Uniqueness of the distinguished diagram in its $\kappa$-fibre
\cite[Proposition~5.8]{Achar} gives the claimed output.
Each transfer uses at most $N$ elementary one-row transfers. Descent
is tested after the complete group.
\end{proof}

\begin{corollary}\label{cor:grouped-time}
Starting from balanced rows, there is a choice of moves in grouped
normalization that computes the forward map in $O(N^5)$ arithmetic
operations and $O(N)$ working
words.  With $b=\lceil\log_2(2+\max_i|v_i|)\rceil+
\lceil\log_2(N+2)\rceil$, it uses $O(N^5 b)$ bit operations in the
bit-cost convention of this appendix. The $O(N^5)$ bound on the
\emph{number of moves} also holds for the tests of
Remark~\ref{rem:achar-table} and the released routine on balanced input.
\end{corollary}

\begin{proof}
We give priority to adjacent exchanges. At the first column $r$
failing $p_3$ or $p_4$, consider physically adjacent rows with the
same raw prefix of length $r-1$. Exchange an inverted pair in column
$r$ (move $C$), or pass an occupied $r$-cell across a row ending at
$r-1$ if this decreases its horizontal defect (move $B$ or its
reverse). These are decreasing moves by the proof of
Proposition~\ref{prop:grouped-dist}. Repeat until no such exchange is
available, advancing $r$ whenever both properties hold. Then scan for
the first failure of \emph{any} property. If there is one, the proof
of that proposition supplies a transfer, since each exchange it
could prescribe was just tested. After transferring, start over.

We first bound the total number of units transferred. Set
\[
                   H=(4N+2)q_1+(2N+1)q_2+q_3.
\]
For a transfer on $m$ rows, $|\Delta q_2|\le m$ and
$|\Delta q_3|\le 2Nm$. When every effective donor exceeds its
recipient by at least two, $\Delta q_1\le-2m$, so $H$ decreases
by at least $m$. If any gap is one, $q_1$ cannot increase and the
prescribed parities give either
$\Delta q_2=-m$, or $\Delta q_2=0$ and $\Delta q_3\le-2m$.
Again $H$ decreases by at least $m$. Row exchanges
preserve it. The centered ranges of $q_1,q_2,q_3$ from
Proposition~\ref{prop:balanced-dist} show that $H$ lies in an
interval of length $O(N^4)$ throughout. Thus $\sum m=O(N^4)$ over
all transfers.

To count exchanges across the entire run, compare each pair of
raw rows up to the end of the shorter. If the upper row is smaller
at their first difference, charge the pair the length of the shorter
row. Otherwise charge zero. Let $J$ be the sum of
these charges, and let $W$ sum the horizontal defects of $Y=EX$
in \emph{all} columns. Both are $O(N^2)$. Indeed, each row pairs
with rows of total length at most $N$. Each horizontal defect is
bounded by the two absolute deviations from the row mean plus the
absolute column shifts, so the bound on $W$ follows from
Proposition~\ref{prop:balanced-dist}.

Every exchange decreases $9J+W$. For $B$ or its reverse, the shorter
row is a prefix, and only the defect at the crossing changes in the
sum $W$. A $C$ exchange removes a charge $d$ from $J$, where $d$
is the shorter length. Following each cell with its row, its shifted
value changes by at most two, and only where the two rows tie.
Thus at most $d$ horizontal differences per row change, each by at
most four. The increase in $W$ is at most $8d$.

A transfer of $m$ units increases $9J+W$ by at most $O(mN)$.
Only pairs involving a changed row can affect $J$, with total charge
at most $mN$ before or after the move. In each affected column a
changed entry moves at most $N$ ranks and an unchanged one at most
$m$, so the sum of the absolute changes in $Y$ is $O(mN)$. Each
cell enters at most two horizontal differences. This proves the
claim for $W$ as well, and bounds the total number of exchanges by
$O(N^2+N\sum m)=O(N^5)$.

The same count applies to the descent tests of
Remark~\ref{rem:achar-table} and the released code. Their transfers
have precisely the gap and parity bounds used for $H$, by equations
(16) and (19) of \cite{Achar}. Their exchanges can skip shorter
rows. Each skipped row ends before $r$ and is a prefix of both
exchanged rows, by weak decrease in the preceding columns. Thus the
skipped rows contribute no change to $J$. All entries before $r$
remain fixed in physical positions. For $B$ the crossing still
decreases $W$. For $C$, the contribution to $W$ at $r$ cannot grow.
Indeed, two inverted shifted entries are put in decreasing order
against the decreasing entries at $r-1$, which can only lower the
sum of the two distances of the differences from the allowed interval,
by convexity. At $r=1$ this contribution is zero. Beyond $r$ the
exchanged rows are column-consecutive whenever both are present,
so the same $8d$ bound applies.

For an arbitrary seed, $q_1\le R^2$, $|q_2|\le NR$ and
$|q_3|\le N^2R$. Thus $|H|=O(NR^2+N^2R)$ and the initial
$9J+W$ is $O(N^2+NR)$. Summing the changes in the two potentials
gives the $O(N^2R(R+N))$ move bound in Table~\ref{tab:all-a-costs}.

It remains to avoid scanning the whole diagram after every exchange.
Between transfers we can perform $k$ exchanges in $O(N+k)$ operations.
Keep the cells of each column sorted by raw value. For each tie
store its starting rank, with a pointer to this record at every
member. A scan in physical order assigns consecutive ranks within
each tie. These ranks give the shifted values of the column.

Process columns from left to right. At column $r>1$ keep the list
of rows reaching $r-1$ in physical order, marking each run of
physically consecutive rows that agree through $r-1$. For $r=1$
use all rows in a single run. Only neighbors in a run can exchange.
Keep a doubly linked list of eligible neighboring pairs, with
pointers from their positions. Each swap
requires retesting only the swapped pair and its two outside
neighbors. For $r>1$ the shifted entries at $r-1$ stay at their physical
positions, since the prefixes agree. Those at $r$ follow their rows,
since the two raw entries differ or one is missing. Thus all updates
take constant time. When the list is exhausted, test $p_3,p_4$ at
$r$. If both hold, filter out rows ending at $r-1$ and subdivide
the runs at the resulting gaps and at differences of the raw
$r$-entries. Later columns receive their ranks only when reached.
The scans cost $O(N)$ in total, since each list has the height of
the preceding column, with the first column counted twice.

After this pass a full scan gives $Y=EX$ and the raisability and
lowerability flags from the physical column neighbors. For each row
record the least earlier $Y$ at a raisable entry and the greatest
earlier $Y$ at a lowerable entry, with their column indices.
Keep also the corresponding least odd and greatest even values.
These four running extrema test $p_1,p_2$ and supply witnesses in
constant time per cell. The tests of $p_3,p_4$ use neighboring cells.
At the first failing column, finding the extreme member of a tie,
its block, and a donor uses $O(N)$ more operations. In particular
each comparison with the initial $r$ entries of a row is charged
to that row's cells, and the search back through a pair of rows
visits each of their columns at most once.

The initial sort costs $O(N\log(N+1))$.
After a transfer, split each affected sorted column into changed and
unchanged subsequences. The changed entries all receive the same
increment, so merging the two sorted subsequences restores the order
in linear time, including rebuilding the tie records. Thus the
$O(N^4)$ transfers and the intervening passes cost $O(N^5)$
operations on $O(N)$ words. The stopping test and sorting the output
weight fit the total bound.
The potentials only enter the analysis. The search uses comparisons,
additions and subtractions on $O(b)$-bit words, including the indices.
Initial Euclidean divisions by lengths at most
$N$ cost $O(Nb\log(N+1))$ bit operations and are absorbed in the
stated bound.
\end{proof}

\begin{example}[Quartic lower bound for the released rank computation]
\label{ex:balanced-quartic}
Take $(2^k,1^k)$ in decreasing shape order, with $k$ even and every
label zero. Achar's published seed and the balanced seed coincide.
Every raw entry is zero, so \eqref{eq:a-energy} shows that any transfer
would increase $q_1$. If a two-box row is the $i$th such row and has
$t$ singleton rows above it, its shifted entries are
$2k+1-2(i+t)$ and $k+1-2i$. Their difference is $k-2t$.
The second-column condition $p_3$ requires this even integer to
belong to $\{0,1\}$. Thus every long row must finish with exactly
$k/2$ singletons above it. Initially each has zero. An adjacent row
exchange changes this count for just one long row by one. Each descent
exchange moves its count towards $k/2$: the occupied entries of both
raw columns stay sorted, and $q_5$ is the sum of the distances of
$k-2t$ from $\{0,1\}$. Hence exactly $k^2/2$ exchanges are made.

In Achar's released \texttt{EDiagram}, each first-column entry is
compared with all $2k$ entries to count the strictly smaller ones.
\texttt{MakeDistinguished} calls this routine after each exchange
\cite{AcharGAP}. These counts alone take at least
$(2k)^2(k^2/2)=2k^4$ comparisons, giving $\Omega(N^4)$ work with
$N=3k$, even on zero labels. This lower bound also applies to the
balanced modification if it retains that rank computation. With the
exchange list of Corollary~\ref{cor:grouped-time}, the same run
takes $\Theta(N^2)$ operations.
\end{example}

More generally, on two-column shapes the rule of
Corollary~\ref{cor:grouped-time}
uses $O(N^2)$ moves if each two-box row of sum $v$ starts at
$(\lceil v/2\rceil,\lfloor v/2\rfloor)$. To see this, let there be
$a$ long rows and $b$ singletons. Both entries of the long rows are
initially ordered by their labels. Sorting the first column by
adjacent exchanges costs $O(N^2)$ moves and preserves that order.
Thereafter both columns stay sorted. A transfer at the second column
acts on a block of identical long rows at the appropriate ends of
their ties in both columns, so it preserves both orders. The other
possible move passes a long row across an adjacent singleton with the
same first entry. Indeed $p_1$ has no same-parity pair to test, and
$p_3$ implies $p_2$ in width two.

For a long row $(x,v-x)$ with $t$ singletons above it, the shifted
first entry minus the second is $g=2x-v+b-2t$. Let $W$ be the sum
of the distances of these gaps from $\{0,1\}$. Initially after sorting,
$W\le a(b+1)$. Each move changes $g$ by two towards the allowed
interval on every affected long row and preserves all other gaps.
Thus at most $a(b+1)$ further moves occur. Together with
Example~\ref{ex:balanced-quartic} this gives a sharp quadratic
worst-case move count in width two.

Even on zero labels, the quartic comparison lower bound for Achar's
released code exceeds the cubic worst-case cost of Rush's literal
ranking. For the balanced modification with an exchange list, we have
an $O(N^5)$ upper bound on arithmetic operations and an $\Omega(N^2)$
lower bound on individual moves. These estimates leave open whether
its worst-case running time is supercubic. The quadratic move lower
bound already separates this modification from linear-time batched insertion.

\subsection{A single tree search for a named column entry}
In a column, write \(d_i\) for the current row lengths, \(\nu_i\) for
the residual labels and \(x_i\) for the sought first entries.  Process
the distinct lengths \(d\) in increasing order.  At length \(d\) the
ranking-free test for row \(i\) takes the smallest integer \(u\) such that
\[
  d u-\nu_i+
     \sum_{k:d_k<d}(d-d_k)\bigl(2\mathbf 1_{x_k\le u}-1\bigr)
  \ \ge\ 0.
\]
For the keys \(x_k\) of all shorter rows maintain an ordered balanced
tree.  Store the multiplicity and sum of lengths at each key and in
each subtree.  The quantity
\(W(A)=d\,\#A-\sum_{k\in A}d_k\) is then available in constant time
for a subtree or a key, even as \(d\) changes.  Initialize \(P=0\),
\(b=+\infty\), \(W=W(\text{whole tree})\).  At a key \(z\) put
\[
 Q=P+W(\text{left subtree})+W(\text{copies of }z).
\]
If \(dz-\nu_i+2Q-W\ge0\), store \(b=z\) and descend left.
Otherwise put \(P=Q\) and descend right.  At a null child return
\[
                \min\!\left(b,\left\lceil
                         \frac{\nu_i+W-2P}{d}\right\rceil\right).
\]
Indeed the failing keys precede the true crossing, \(b\) is the first
passing key when one exists, and between them the sum of prefix weights
is constant and equal to \(P\).  The ceiling supplies the affine crossing
in this gap.  Taking the minimum with \(b\) also handles a crossing
caused by the jump at \(b\).

Only after computing all rows of this length are their entries inserted.
Restart the tree at the next column.  There are \(N\) searches and
insertions, and each completed column can be comparison-sorted in
time \(O(h_j\log(h_j+1))\), where \(h_j\) is its height.  Thus the
named entries, sorted Levi columns and final dominant rearrangement
are available in \(O(N\log(N+1))\) operations and \(O(N)\) words.

\subsection{A batch of rank cuts}
Maintain the positive records \((q,b_q)\) of
Algorithm~\ref{alg:batch} in an AVL tree ordered by \(q\).  Each node
stores the mass \(\sum b_q\) of its subtree, its AVL height, and a pending
integer translation of all its keys.  Translating a whole subtree adds
to its root's pending translation.  Propagate it to the children when
inspecting or rotating that node.  Splitting at one key and joining
ordered AVL trees of total size \(H\) take \(O(1+\log(H+1))\)
operations. For AVL join with a pivot, split, and concatenation
without a pivot, respectively, see \cite[Lemma~3 and
Theorems~7--8]{Blelloch}. Pushing a translation before changing
child pointers and recomputing the mass and height afterwards
add constant work at each visited node.

Here is a search for the level of a label \(u\).  Carry the mass \(C\)
of the keys strictly to the left of the current subtree.  At its root
\(q\), compute \(R(q)\) by \eqref{eq:batch-origin} using \(C\) and
the left-subtree mass.  Descend left if \(u<R(q)\).  If
\(u\ge R(q)+d-b_q\), add the left mass and \(b_q\) to \(C\) and descend
right.  Otherwise return \(q\) and \(R(q)\).  At a null child the
remaining gap has constant prefix mass \(C\), so return
\[
        q=1+\left\lfloor\frac{u-S+C}{d}\right\rfloor,\qquad
        R(q)=d(q-1)+S-C .
\]
No search through individual integer coordinates between records is
required.

To update an old tree of \(H\) records by \(m\) sorted labels, visit
its median \emph{label} first.  Find the level \(q\) just described and
split the old tree into the portions at, strictly before and strictly
after \(q\).  With two binary searches find the interval of labels in
\([R(q),R(q)+d-b_q)\).  This is the whole group of \(s\) cuts at \(q\).
Use its offsets in order to build the window
\eqref{eq:batch-even}--\eqref{eq:batch-odd} as a balanced tree
from sorted records in \(O(s)\) operations.  Recurse on the two
remaining intervals of labels and their old subtrees.  Save each
subtree's old external prefix mass before updating either side, and
pass on the number of labels strictly to its left in the full batch.
At a subtree with no cuts, apply the single translation
\(2g-m\), with \(g\) this last number.  Join the results in order.
This procedure implements the simultaneous old-rank rule, also when
several identical labels fall on a previously unrecorded level.

A touched level with \(s\ge1\) cuts creates at most \(2s+1\le3s\)
positive records.  An untouched record contributes at most one record.
The median-label recursion has at most \(2^j\) active subproblems at
depth \(j\), and depth at most \(1+\log_2 m\).  At one depth, the
old subtrees and label intervals are disjoint and have total size at most
\(H+m\); their output subtrees have size \(O(H+m)\).  Concavity of
the logarithm bounds the sum of the search, binary search, split and
join costs at that depth by
\[
 O\left(2^j\left[1+\log\!\left(1+(H+m)/2^j\right)\right]\right).
\]
The window construction over all depths costs \(O(m)\).  Summing the
last display upwards from depth \(\lfloor\log_2 m\rfloor\), and using
\(\sum_{i\ge0}(i+1)2^{-i}<\infty\), gives the batch bound
\begin{equation}\label{eq:batch-cost}
                     O\bigl(m[1+\log(1+H/m)]\bigr).
\end{equation}
Use index intervals into the label array and destructive splits and
joins.  At any time the old records, replacement records and
recursion stack occupy \(O(H+m)\) words.

Let \(h=\sum_d m_d\) be the number of rows, where \(m_d\) counts the
rows of length \(d\).  At every batch \(H\le3h\).  Set
\(p_d=m_d/h\) for occupied lengths.  The log-sum inequality applied
to \(q_d=2^{-d}\), with \(\sum_{d\ge1}q_d=1\), yields
\[
       \sum_{d:m_d>0}p_d\log_2(1/p_d)
              \ \le\ \sum_d dp_d=\frac{N}{h}.
\]
Summing \eqref{eq:batch-cost} over the occupied \(d\)'s therefore
costs \(O(h+N)=O(N)\).  A final traversal of the records and \(N\)
writes give a decreasing output in the same bound.  Counting writes
gives the matching lower bound.  Even computing just the parity of
the total requires \(N\) input probes in the worst case: on the zero
orbit put \(\nu_i=2(N-i)+\epsilon_i\), with independent
\(\epsilon_i\in\{0,1\}\).  All such inputs are dominant, and the sum
of the column shifts is zero.

\subsection{Streaming the inverse}\label{sec:inverse-cost}
From the sorted input store the original distinct values in ordered
slots with their multiplicities.  Record which neighboring slots
differ by one.  Maintain a linked list of active slots.  Two active
slots lie consecutively in the same current run precisely when their
original indices are consecutive and their original edge was flagged.
Removing a value can never create a new run edge across its slot.

During one column, traverse the active slots run by run, marking the
selected values from the appropriate end and decrementing their counts.
Use a second pass, or save the run endpoint before modifying the active
list, to remove its zero counts.  A run of \(\ell\) distinct values
contributes \(\lceil\ell/2\rceil\) boxes.  Hence a complete peel visits
at most \(2h_j\) slots in each pass.  Store at each selected slot its
row index and column number.  On the next peel the matching predecessor
is either that slot or its originally flagged neighbor, as prescribed
by Algorithm~\ref{alg:achar-inverse}.  Read predecessor marks from the
previous column before writing current marks, using two buffers with
column timestamps.  This works even when the predecessor slot has
become inactive.  Each box now takes constant time to attach, unshift
and add to its row sum.  Traverse the original physical rows once and
append each label to the bucket for its final length.  Scanning the
length buckets in descending order yields the labelled partition.
All costs sum to \(O(N)\), since \(\sum h_j=N\), with \(O(N)\)
storage.  Writing both physical diagrams gives the matching lower bound.

\subsection{Size of the integers}\label{sec:type-a-word-sizes}
Let \(B\) bound the absolute input labels or weight coordinates, and
write \(L=\lceil\log_2(N+2)\rceil\),
\(b=L+\lceil\log_2(B+2)\rceil\).  Every stored count or subtree mass
in a forward batch is at most \(2N\), since \(\sum_q b_q=2S\).
Formula \eqref{eq:batch-origin} at a cut bounds its level in absolute
value by \(B+2N+2\).  Later translations add at most the total number
of remaining rows.  The products by row lengths, ranks, counts and
indices consequently all have \(O(b)\) bits. In the ranking-free rule,
the absolute correction to \(du-\nu_i\) is at most \(dN\).
Applying this bound at \(x_i-1\) and \(x_i\) gives
\(|x_i-\nu_i/d|\le N+1\) in each recursive call. Thus
\(|\nu_i-x_i|\le|\nu_i|+N+1\), so even the coarse bound
\(B+N(N+1)\) for every residual label suffices.  In the inverse every
row sum contains at most \(N\) terms of magnitude at most \(B+N\).
Elementary arithmetic with these explicitly bounded words gives
\(O(NbL)\) bit operations for batched insertion, \(O(Nb)\) for the
slot implementation of the inverse, and \(O(N\log(N+1)bL)\)
for the ranking-free recursion,
charging \(O(bL)\) for multiplication or division by a row length.
All three procedures use \(O(Nb)\) bits.  Already on \((1^N)\) with
zero labels, a fixed positive fraction of the output coordinates have
magnitude proportional to \(N\).  Their explicit binary output requires
\(\Omega(N\log(N+1))\) bits.

For the two compressed procedures in Corollary~\ref{cor:a-compressed},
multiply the arithmetic bound there by \(O(bL)\) for a bit bound,
with \(O(hb)\) bits of storage. Over all deletions each surviving
value moves by at most \(h\) in total, the masses are at most \(2N\),
and the label formula multiplies a key by a length at most \(N\).

\section{Local calculations for the classical diagrams}\label{c:extra}
\subsection{The sixteen-box column recursion}
In the example of \S\ref{ex:both}, Rush starts with row lengths $(6,6,3,1)$ and
labels $(1,-1,0,0)$. For clarity, the complete tree of column
calculations is displayed below. The order numbers refer to the
input rows of the indicated node, counted from one. The last column
contains the physical entries after adding the type A column shift.
{\small
\[
\begin{array}{c|c|c|c|c|c}
 \text{column}&\text{lengths}&\text{labels}&\text{order}&\mu&
          \text{entries}\\\hline
 1&(6,6,3,1)&(1,-1,0,0)&(3,1,2,4)&(0,0,0,0)&(3,1,-1,-3)\\
 2&(2,5,5)&(0,1,-1)&(1,2,3)&(0,0,0)&(2,0,-2)\\
 3&(1,4,4)&(0,1,-1)&(2,1,3)&(0,0,0)&(2,0,-2)\\
 4&(3,3)&(1,-1)&(1,2)&(0,-1)&(1,-2)\\
 5&(2)&(3)&(1)&(2)&(2)\\
 5&(2)&(-2)&(1)&(-1)&(-1)\\
 6&(1)&(1)&(1)&(1)&(1)\\
 6&(1)&(-1)&(1)&(-1)&(-1)
\end{array}
\]}
For instance, the two unequal entries of $\mu$ in column four split
the remaining rows into separate branches of length two. The other
branch contributes $+2$ to the upper child's label and $-2$ to the
lower child's, giving $1-0+2=3$ and $-1-(-1)-2=-2$. Reading the
physical entries gives the diagram $Y$ in \S\ref{ex:both}. Sorting them and keeping the largest
eight returns $(3,2,2,2,1,1,1,0)$.

\subsection{The square-zero formula}\label{c:extra-sq-parser}
\begin{proof}[Proof of Proposition~\ref{sq:parser}]
We give the geometric calculation of the index since the parser must
detect the ordinary orbit before we can use it in a dominance comparison.
Let $P$ stabilize an isotropic $k$-plane and $L=\mathrm{GL}_k\times
\mathrm{Sp}_{2r}$. Write $E$ and $W$ for the defining representations
of its factors, with the positive conormal convention. The Dynkin
characteristic has $k$ ones and $r$ zeros on the dominant coordinates.
In the cotangent bundle of $G/P$ retain only the degree-two part of the
nilradical. This vector subbundle maps to the square-zero orbit closure.
Over a rank-$k$ square-zero map $u$ the incident plane is necessarily
$\operatorname{im}u$, an isotropic plane with
$(\operatorname{im}u)^\perp=\ker u$. It varies regularly on that open
stratum. On its reductive stabilizer the plane and the perpendicular
quotient carry the defining orthogonal and symplectic representations.
The dual of the omitted degree-one normal space has weights
$e_i\pm e_{k+j}$, hence character $E\otimes W$.

For a Levi module $M$, the ordinary pushforward of its bundle from the
subbundle consequently has generic character $M|_{\mathrm O_k\times
\mathrm{Sp}_{2r}}$. Its AJ class is obtained by applying the linear
operation $e^\xi\mapsto A_{\xi^+}$ to
\begin{equation}\label{sq:koszul}
 \operatorname{ch}(M)\prod_{\alpha\in\Phi_L^+}(1-e^\alpha)
                  \operatorname{ch}\Lambda_{-1}(E\otimes W).
\end{equation}
Indeed the regular vector-subbundle inclusion contributes the alternating
exterior power of its conormal. For an irreducible remaining Levi module
of highest weight $\eta$, the cotangent pushforward is ordinary
induction of its zero-orbit class, whose AJ terms are
$\eta+\rho_L-v\rho_L$, $v\in W_L$, with coefficients $(-1)^{\ell(v)}$.
One can also pull the subbundle to the full flag variety. There one
inserts the Euler factor of the Levi nilradical directions and pushes
the degree-zero dominant line bundle down the relative flag. The result
is the stated Levi module by Borel--Weil. The Weyl numerator for
$\operatorname{ch}V_\eta\prod(1-e^\alpha)$ and ordinary Weyl
invariance of the AJ class give precisely the preceding alternating
terms. This proves \eqref{sq:koszul} with the indicated choice of
conormal weights. Reversing the choice of the isotropic plane replaces
the $\mathrm{GL}_k$ factor by its dual. Its restriction to $\mathrm O_k$
is unchanged.

Choose the decreasing $\mathrm{GL}_k$ highest weight $\alpha$ formed from
\[
       (t_i,-s_i)_{1\le i\le p}\quad\hbox{and}\quad b^h,
       \qquad \mu=\alpha-r\mathbf1,
\]
and use $M=V_\mu\boxtimes V_\nu$. The orthogonal torus pairs the $i$th
and $(k+1-i)$th coordinates, so the highest line has orthogonal weight
$\kappa$. Before the shift its inner reflection acts by $(-1)^b$ when
$h>0$. Indeed the middle $h$ entries are constant, so the middle
$\mathrm{GL}_h$ acts on this line by $\det^b$. The shift twists by
$\det^{-r}$ and gives exactly $\epsilon$. Coincident entries at either
end of the constant interval have the prescribed same value.
For $d=\lfloor k/2\rfloor$ the cocharacter
$(d,\ldots,1,[0],-1,\ldots,-d)$ is regular for $\mathrm{GL}_k$.
Its maximum is a single line of degree $H(\kappa)=\sum_i(d+1-i)\kappa_i$.
The corresponding full orthogonal constituent occurs once, including
when it has two associated connected types. Every other constituent
has smaller $H$. When $d=0$ there is just the specified character.

To find the largest AJ term, use King's symplectic character identity
\cite{King} in the form of \cite[Eq.~(1.4)]{NPS}. For
$\lambda\subseteq(k^r)$ put $\lambda^\dagger_a=r-\lambda'_{k+1-a}$.
Evaluating the $\mathrm{Sp}_{2r}$ character at the negative of its
torus argument contributes the sign $(-1)^{|\lambda|}$ and gives
\begin{equation}\label{sq:cauchy}
 \Lambda_{-1}(E\otimes W)=\det(E)^r
 \sum_{\lambda\subseteq(k^r)}(-1)^{|\lambda|}
  \big(V^{\mathrm{Sp}_{2k}}_{\lambda^\dagger}|_{\mathrm{GL}_k}\big)
       \boxtimes V^{\mathrm{Sp}_{2r}}_\lambda.
\end{equation}
For a direct verification take $X_i=x_i+x_i^{-1}$ and $Z_j=z_j+z_j^{-1}$.
After extracting $\prod x_i^r$ from the left side, the product is
$\prod_{i,j}(X_i-Z_j)$. Set $P_m(z+z^{-1})=(z^{m+1}-z^{-m-1})/(z-z^{-1})$.
These polynomials are monic of degree $m$. The combined Vandermonde
on $(X_1,\ldots,X_k,Z_1,\ldots,Z_r)$ is the determinant of the columns
$P_{k+r-1},\ldots,P_0$. Expand along the last $r$ rows and divide by
the two individual Vandermondes. The selected degrees on the $Z$ rows
are $\lambda_j+r-j$ in decreasing order. Their complement on the $X$
rows is $\lambda^\dagger_a+k-a$. This follows by following the vertical
and horizontal steps of the partition in its rectangle. The minors
divided by their Vandermondes are the type $C$ Weyl characters, and
moving the selected columns from their positions for the empty partition
changes the sign by $(-1)^{|\lambda|}$. This proves \eqref{sq:cauchy}.

Put $B=\operatorname{sortabs}(\alpha+2\rho_{\mathrm{GL}_k})$ and
$A_j=\nu_j+2(r+1-j)$. A bound for the squared norm in the $\lambda$
summand of \eqref{sq:cauchy} after applying \eqref{sq:koszul} is
\[
   E(\lambda)=\sum_{a=1}^k(B_a+\lambda^\dagger_a)^2
                    +\sum_{j=1}^r(A_j+\lambda_j)^2.
\]
In each Levi irreducible the longest Weyl term in the numerator uniquely
maximizes norm, by strict rearrangement against $\eta+\rho_L$.
In a tensor product the Cartan component occurs once and its
$2\rho_L$-shifted norm strictly exceeds those of the other constituents.
The weights of $V_{\lambda^\dagger}^{\mathrm{Sp}_{2k}}$ lie in its signed
Weyl polytope. Maximizing against $\alpha+2\rho_{\mathrm{GL}_k}$ on
this polytope and using signed rearrangement gives the displayed bound.

For an addable box $(j,c)$ direct subtraction gives
\[
    E(\lambda\cup\{(j,c)\})-E(\lambda)
                   =2(\beta_j+c-B_{k+1-c}).
\]
The list $B$ has successive pairs $(t_i+c_i,s_i+c_i)$ in the order
of $i$, then the terminal block $Q_h^{(b)}$. Successive pairs have
positive exterior gap $s_i-t_{i+1}+2\ge1$, and all their entries
exceed the terminal entries. For $1\le c\le h$ the ascending
terminal entry $B_{k+1-c}$ is at most $c$, so all relevant rewards
are strictly positive. In the next pairs of columns, read from the
smallest entries of $B$ upward, the rewards at $c=c_i,c_i+1$ are
$2(\beta_j-s_i)$ and $2(\beta_j+1-t_i)$. For $\kappa_i$ even, the
unique maximizing choice of the initial segment of the two boxes is
both if $\beta_j\ge t_i$ and neither otherwise. For $\kappa_i$ odd the
same is true except at $\beta_j=t_i-1$, when both rewards vanish.
The order of the thresholds and the strict decrease of the $\beta_j$
make the simultaneous optimum a partition. In particular an optimum
is $\lambda^0_j=h+2f_j$, choosing no boxes in the odd zero-reward
blocks. The two dual entries on pair $i$ are then $J_i$ and all
remaining dual entries are zero. The extremal sorted term is
\eqref{sq:forward}.

For every maximizing diagram the rearrangement has a unique extremal
weight. Equal absolute values of $\alpha+2\rho_{\mathrm{GL}_k}$ occur
only within an even positive pair or the residual block. The two dual
entries of the former are identical since the columns are always
chosen together. All residual dual entries are zero. Thus ties give
the same signed vector. This vector is a multiplicity-one extremal
weight and is $\mathrm{GL}_k$-highest, since it maximizes the linear
functional $\alpha+2\rho_{\mathrm{GL}_k}$, strictly dominant for
$\mathrm{GL}_k$. Strict convexity rules out interior weights attaining
that maximum of the shifted norm. All other possible uncertainties
are the odd zero-reward blocks. For a block of $q$ copies of
$\kappa_u=2t-1$ with critical row $\beta_j=t-1$, put
$D=t+c_u+J_u-2q$. Before adding any of its boxes the affected
symplectic coordinate and $q$ positive pairs have multiset
$D,D+1,\ldots,D+2q$. Indeed the pairs give the entries from $D+1$
through $D+2q$ in decreasing order and $J_u=r+1-j$ at this row.
Adding an initial segment of $l$ boxes changes $D$ to $D+l$ and
lowers the $l$ smallest positive-pair entries by one, preserving this
multiset. Each such diagram has multiplicity one with the common
longest-Weyl sign times $(-1)^{|\lambda|}$. The $2q+1$ possible
initial segments have total relative sign $\sum_{l=0}^{2q}(-1)^l=1$.
Different critical groups occupy different rows and disjoint column
intervals. Upper rows already contain all the groups required by lower
rows. Their sign sums therefore multiply. The unique surviving
maximal-norm AJ index is \eqref{sq:forward}, with unit coefficient.

It remains to identify that index among the IC terms of the supported
pushforward. Merge the $\beta_j$ and $t_i$ lists in decreasing order,
placing a core singleton before a pair at equality, and append $Q_h^{(b)}$.
This orders the entries in \eqref{sq:forward}: direct substitution gives
successive exterior gaps at least two between cores, $\beta_j-t_i+2$
from core to pair, $s_i+1-\beta_j$ from pair to core, and
$s_i-t_{i+1}+2$ between adjacent pairs. In their respective positions
all gaps are positive. The staircase transform changes pair $i$, whose
first position is $r-J_i+2i-1$, to $(t_i,s_i+1)$, and changes core $j$
to $\beta_j+1$. Sorting the absolute progression shows that the
terminal block transforms to $(b,1-b,b,\dots)$ of length $h$.
A core is followed only by a smaller transformed letter. The first
letter of a pair is positive and its second is equal to it or one
larger. A residual begins with zero or with a one followed by zero
or the end. This proves the stated unique parsing. It recovers
$\kappa_i$ as the sum of pair $i$ minus one and $\nu_j$ as its core
letter minus $r+2-j$. The zeros in $\kappa$, and $\epsilon$ when
present, are recovered from $h$ and $b$. Thus the expression is
injective across all proposed square-zero pairs.

Induct in the fixed group first on $k$, starting at the zero orbit,
and at each $k$ on $H(\kappa)$. The only boundary strata have smaller
rank. Generic restriction gives the desired type with multiplicity
one and only smaller-height companions. By induction and the unique
parse, every boundary type and every companion has a canonical index
different from \eqref{sq:forward}. AJ triangularity ensures that
the maximal-norm indices of a class coincide in its AJ and IC bases:
at that norm each index can arise only from its own top term. Thus
the unique surviving maximum found above belongs to the desired
open-orbit constituent. This proves the proposition.
\end{proof}

\subsection{Two columns with internal gaps}\label{c:extra-sq-twocol}
\begin{proof}[Proof of Lemma~\ref{sq:twocol}]
The one-column assertion for clean minimum follows from the zero-orbit
shift. For minimum one, take $k=1$, $r=H-1$, $b=1$ and
$\nu_j=A_j-1-2(H-j)$ in \eqref{sq:forward}. These coordinates are
nonnegative and dominant by the gap condition. This includes $H=1$.
For the empty list use the zero-rank convention.

The signed concatenation of $A$ and $-B$ has gaps at least two and
therefore is a zero-orbit index for $\mathrm{GL}_{H+L}$ because subtracting
$2\rho_{\mathrm{GL}_{H+L}}$ leaves a dominant label. Ordinary induction
from this Siegel factor bounds the orbit of $A\sqcup B$ by $(2^{H+L})$.
Alternatively use $A$ as a symplectic central factor and $B$ as a
zero-orbit $\mathrm{GL}_L$ factor. The ambient rowwise upper bound is
the orbit of $A$ plus two in its first $L$ rows. The sum of its first
$s$ parts is at most $s+1+2L$. If $k\ge2L+2$, the first $s=2L+2$
parts have sum $2s>s+1+2L$. This is impossible. If $A$ has minimum
at least two, its contribution to the first $s$ parts is at most $s$.
Choosing $s=2L+1$ then excludes $k\ge2L+1$.

If both columns end in one, the two final transformed letters are
$(0,1)$. A zero cannot start a positive pair, finish one or be read
as a core. Thus these letters belong to the terminal binary word
in Proposition~\ref{sq:parser}. Deleting them and shifting the
remaining entries down by two leaves the preceding transformed letters
unchanged. No remaining singleton can acquire a new follower, and a
residual single one immediately preceding the deleted suffix is still
read as a residual. The new union is again square-zero by signed
concatenation. Its parse has the same positive pairs and core letters
and two fewer residual letters. Iterating $q(A)$ times when
$q(A)\le q(B)$ leaves a clean first column (or an empty one) and a
second column of height $L-q(A)$. The clean bound after deletion gives
$k\le 2q(A)+2(L-q(A))$.

Finally the signed concatenation $A+m,\ d_m,\ -\operatorname{rev}(B+m)$
with the first column in decreasing order is gapped, so its absolute
union is again square-zero. Here negative lists are written in decreasing
order and $d_m=2\rho_{\mathrm{GL}_m}$. The shifted high entries
come first in the unsigned order. Their transformed word is
unchanged and the new terminal letters from $Q_m$ are $0,1,0,\dots$.
Any old nonempty binary tail ended in one since the old weight was
positive. Hence it extends alternately. A former last singleton of
value at least two cannot pair with the appended zero. The rank
formula from Proposition~\ref{sq:parser} increases by $m$.
\end{proof}

\subsection{Maximal packing by legal columns}\label{c:extra-pos-packing}
\begin{proof}[Proof of Lemma~\ref{pos:packing}]
For multiplicities $M_i$, a choice of $x_i$ copies of each value can be
packed precisely when $0\le x_i\le\min(M_i,j)$ and $x_i+x_{i+1}\le j$.
Indeed at each value choose $x_i$ distinct colors from the $j-x_{i-1}$
colors unused at the preceding value. A color is one gapped column.
On each interval of consecutive occupied sites, scan from an end chosen
in the alternating peel. A maximizer of $\sum x_i$ can be obtained by
taking successively $x_i=\min(M_i,j-x_{i-1})$ in scan order,
starting with previous count zero. Increasing the first unfixed count
to this bound forces a decrease of at most the same amount in the
following count and relaxes all later constraints. Iteration proves
optimality. The greedy solution has a positive count at every selected
site because after a positive selected count the unselected count is at most
$j-1$, and the next selected site has positive multiplicity. Subtract
one at every selected site. Each internal edge loses exactly one, and
each unselected end has a selected neighbor, so the remaining counts
satisfy all $(j-1)$-color bounds against the remaining multiplicities.
Conversely any packing of that remainder in $j-1$ columns extends by
the chosen column. Iterate and use that the actual Achar columns have
lengths $h_1,h_2,\ldots$, whose first $j$ sum is $F_j(a)$.
\end{proof}

\subsection{Removing a floor row}\label{c:extra-pos-cut}
\begin{proof}[Proof of Lemma~\ref{pos:cut}]
Every floor entry is odd, and successive entries of a row differ by at
most one, so they are all $s$. In each of the first $d$ columns the
part through $s$ is precisely the ladder $1,3,\ldots,s$. At the next
step neither $s$ nor its allowable child is selected. The possible
child distinct from $s$ is $s-1$ on an even step and $s+1$ on an odd
step. If $s$ remained, alternation from the bottom on an even step, or
from the top on an odd step, would select $s$ or that child. Thus all
$d$ copies of $s$ have been consumed.

Restricted to $L$, the first $d$ peels select the same lower ladder
because all its odd sites remain occupied before each peel and every
clump of the truncated interval has odd endpoints. For $U$, restriction
of a top-first peel still gives a maximum alternating selection. On a
bottom-first step the only cut clump can begin at $s+1$, with selected
upper offsets $2,4,\ldots$ above $s$. Its length must be even. If its
length were odd, deleting these occurrences would keep its initial
segment at $s+1$ odd in length because its first exhausted offset is even,
or the old odd segment remains. The following top-first step would
select $s+1$. Before termination this conflicts with selecting $s$.
Immediately after termination $s+1$ would attach to the preceding $s$.
Consequently every restricted upper peel is maximal, with the
orientations allowed in Lemma~\ref{pos:packing}. After step $d$ the
missing site $s$ separates the two ranges, and both restricted peels
proceed independently. Applying the lemma to each prefix gives
$F_j(a)=F_j(c)+F_j(b)$ for every $j$, proving the shape assertion.
The low selections are exactly their own oriented selections even on
the cut clumps. Through column $d$ the lower ladder attaches to itself.
At the next step a low entry cannot come from an upper row (the
preceding upper entries were at least $s+2$), and no upper child
continues the terminating $s$. Later attachments cannot cross the
missing value. This proves the assertion about physical rows and the
unchanged number of entries below each low cell.
\end{proof}

The branching minimization for rectangular orbits and the exterior-degree correction on a mixed orbit are given in Appendix~\ref{app:branching}, Proposition~\ref{prop:app-even-rectangle} and formula~\eqref{eq:app-sp4-aj}.

\section{Folding the full orthogonal weight diagram}\label{app:orth-direct}
The transfer proof in Section~\ref{sec:orthogonal} computes the type A
inverse on $M-1$ letters when the orthogonal input has a mark.  There is
also a rule on the $M$ eigenvalue coordinates of the defining
representation.  It exhibits all the relative bits directly.

Set $u=(w_1,\ldots,w_{n-1},|w_n|)$.  Apply the type A inverse to
the full weight $X=(u,0,-u^{\rm rev})$ in B, $X=(u,-u^{\rm rev})$ in D.
Write $a$ for its row lengths, $k_d$ for the self-dual tuple of row
labels at length $d$, and $m_d=|k_d|$.  In this appendix $F_d(X)$
denotes the sum of the first $d$ column heights of this type A shape.

Put \(\delta_0=0\) and first compute the odd corrections, then the even
ones.  They vanish above the largest general linear part.
\[
\delta_j=\sum_{d>j,\ d\ {\rm even}}m_d \pmod2\qquad(j\ {\rm odd}),
\qquad
\delta_j=\delta_{j-1}\delta_{j+1}[0\notin k_j]\qquad(j>0\ {\rm even}).
\]
Here brackets denote an indicator.  We call a position $j$ active
when $\delta_j=1$ and inactive otherwise.

Define \(b_d=m_d+2\delta_d-\delta_{d-1}-\delta_{d+1}\).
The orthogonal partition \(\beta\) has \(b_d\) copies of \(d\).
Equivalently \(F_d(\beta)=F_d(a)+\delta_d\), by taking second differences
and using the two boundary conditions. At each size put
\(t_d=(d\bmod2)-\delta_d\). Retain \(x+t_d\) for every strictly positive
\(x\) in \(k_d\) and pad to \(\lfloor b_d/2\rfloor\) coordinates with
\(\max(0,t_d)\), in decreasing order. Call this tuple \(\nu_d\).

A \emph{marked} size is an odd size at which the connected
representation extends to the full orthogonal factor.
Thus \(b_d\) is odd or \(\nu_d\) ends in zero at a positive even \(b_d\).
Reflection signs are highest-line signs. A determinant twist on all the
orthogonal factors is trivial upon restriction to their determinant-one
subgroup. Thus only relative bits at marked sizes are parameters. Set the
largest mark's bit to zero. For consecutive marks \(f<e\) put

\[
\epsilon_f+\epsilon_e
=1+\delta_{f+1}+\sum_{f<d<e,\ d\ {\rm even}} b_d/2\pmod2 .
\]

With no marks, the sign of \(w_n\) gives the orientation. For a very-even
partition it selects the SO orbit. Otherwise it selects the parity of
connected orthogonal highest-weight signs.

\paragraph{Admissibility.}

At even \(d\), the two odd neighbors differ modulo two by \(m_d\).
Hence \(b_d\) is even. If \(\delta_d=1\), both neighbors are one, \(b_d=m_d\),
all entries of \(k_d\) are nonzero, and its positive half shifts down by one.
If \(\delta_d=0\), put \(s=\delta_{d-1}+\delta_{d+1}\). We need \(s\) zero
positions in \(k_d\) to delete. For \(s=1\) its odd cardinality supplies one.
For \(s=2\) it has even cardinality and contains a zero by the defining
rule, so it has at least two. For \(s=0\) none are needed.

At odd \(d\), if \(\delta_d=0\), both neighbors are zero, \(b_d=m_d\),
and the entire nonnegative half shifts up by one, including paired zeros.
If \(\delta_d=1\), then \(b_d\ge m_d\), so every positive coordinate fits
and the padding is zero. These observations establish nonnegativity, valid
highest weights and the even-part condition. Total box count is unchanged
by the finite second difference since \(\delta_0=0\).

\subsection{Reconstructing the GL pair}

Given legal SO data, find its marks. Between consecutive marks \(f<e\), put
every even \(\delta_j\) equal to
\(1+\epsilon_f+\epsilon_e+\sum_{f<d<e,\ d\ {\rm even}}b_d/2\bmod2\).
The value is zero outside these intervals. For every odd \(d\), set

\[
\delta_d=[\,\delta_{d-1}=1\ \text{or}\ \delta_{d+1}=1\
                       \text{or}\ 0\in\nu_d\,].
\]

Recover \(m_d=b_d-2\delta_d+\delta_{d-1}+\delta_{d+1}\). Keep the
strictly positive values among \(\nu_{d,i}-t_d\). Adjoin their negatives and
pad with zero to \(m_d\) labels. The multiplicity table may extend to
\(\beta_1+1\). Apply the type A forward algorithm to this GL pair. Its
dominant weight is self-dual. Keep its top \(n\) coordinates, using the
supplied orientation in D when one exists.

\paragraph{Recovering the corrections and the labels.}

Start with GL data and fold. At every unmarked odd position, including
absent sizes, the three neighboring values of \(\delta\) coincide. For an
inactive odd position this follows from the even rule. For an active odd
position the output has even multiplicity and no zero coordinate. Writing
\(c=\#\{x\in k_d:x>0\}\) gives
\(2c=b_d=m_d+2-\delta_{d-1}-\delta_{d+1}\), so both neighbors are one.
It follows that even corrections are constant between marks. Starting with
\(\delta_0=0\) and ending above the diagram with value zero proves the two
outer intervals have value zero. The relative-bit formula then restores
every even correction. At any odd position, an active even neighbor or
an output zero coordinate forces \(\delta_d=1\). If neither neighbor is
active and \(\delta_d=1\), the multiplicity gain of two gives a zero
coordinate. This proves the odd rule in the reconstruction. Positive GL
coordinates are recovered by reversing the shifts. For even \(d\) with
\(\delta_d=1\) there was no padding and a shifted zero recovers a GL one.
In every other case padding contributes no positive entry after inversion.
Thus this composition restores all GL multiplicities and labels.

Now start with arbitrary legal SO data. An unmarked odd position has equal
even neighbors and no zero coordinate, hence all three corrections agree.
At odd \(d\) with \(\delta_d=0\), \(m_d=b_d\) and a positive endpoint
(or an empty tuple) permits the shift down by one. At an active odd \(d\)
with a zero coordinate, \(b_d-2\) already permits two copies of each
strictly positive coordinate. With an empty tuple or positive endpoint and
\(\delta_d=1\), an unmarked size has \(m_d=b_d\).  A marked size has odd
\(b_d\) and at least one active even neighbor, so \(m_d\ge b_d-1\).
All odd multiplicities have enough slots.

At an active even \(d\), its odd neighbors are one by construction, and
\(m_d=b_d\) with no zero GL labels after shifting up. At an inactive even
size \(m_d=b_d+\delta_{d-1}+\delta_{d+1}\). Enough slots exist.  If both
odd neighbors are one at least two zeros are inserted. Consequently the
GL test for \(\delta_d\) restores each even value once the odd ones are
known. For the odd ones, the reconstructed \(m_d\) at even \(d\) is
congruent to \(\delta_{d-1}+\delta_{d+1}\) modulo two. Telescoping from
the top gives precisely the required upper-tail parity. The folded
multiplicities, coordinates and normalized bits are therefore restored.

\paragraph{Orientation.}
With no marks all corrections vanish, by the interval argument above.
For $w_n\ne0$ in D, a gap of at least two separates the positive
and negative entries of $X$.  Neither a run nor an attachment in
Algorithm~\ref{alg:achar-inverse} crosses the gap.  The two diagrams
have the same shape $c$ by duality.  Joining two columns of height
$c'_j$ increases the shift on the upper half by $c'_j$ and decreases
it on the lower half by the same amount.  This subtracts $F_d(c)$
from the original label $\kappa_i$ of every positive-sector row of
length $d$.  By the positivity argument in
Section~\ref{orth:siegel}, $\kappa_i\ge F_d(c)$.  The full general
linear labels are the paired values $\pm(\kappa_i-F_d(c))$, all
multiplicities are even, and the displayed rule gives exactly
\eqref{orth:shift}.  For the remaining inputs we prove agreement with
the compressed algorithm by adjoining one zero.

\subsection{Adding a zero to a self-dual input}
\begin{lemma}\label{orth:central-zero}

Let \(Z\) be a finite self-dual multiset of integral weights for the
general linear group. Write \((a,k)\) for its ordinary inverse
Lusztig--Vogan pair. At each row length the multiset of labels is invariant
under negation, by equivariance under the inverse-transpose automorphism.
The following operation computes the pair at \(Z\sqcup\{0\}\).

\begin{enumerate} \item Let \(t\) be the largest row length carrying a zero label. Move one
  such row from length \(t\) to length \(t+1\), leaving its label zero.
  If no zero label occurs, put \(t=0\) and insert one singleton with
  label zero.
\item On every \emph{original} row of length greater than \(t\), change the
  label \(v\) to \(v-\operatorname{sgn}(v)\). Keep all remaining labels.
  Sort within each length.

\end{enumerate}
\end{lemma}
\begin{proof}

We use the marginal-price description of the numerical type A forward
algorithm. At each width \(d\), events form a bi-infinite nondecreasing
sequence of integer prices indexed by their endpoint ranks \(k\).
Processing one row of label \(v\) subtracts one from the prices at
ranks \(k\le v\) and adds one at the other ranks. Write \(C_v\) for
this operation. It preserves rank order. All cuts at the same width
commute, since their price changes add pointwise at each rank.
To increase the width, merge with a fresh strand \(I\) carrying one
event at every integer price. For the final width let \(b_L\) be the
width minus the number of events of price \(L\). If \(c_L\) is the
output multiplicity of the weight coordinate \(L\), then
\(b_L=c_L+c_{L-1}\). Adding an unused final strand preserves all deficits.
This is \eqref{eq:a-missing} in the proof of Proposition~\ref{prop:a-insert}.

After processing a self-dual multiset of labels at each width, the
endpoint cost $D$ including the processed penalties satisfies
\(D(-k)=D(k)\).  Indeed the functions $k^2$, $2|k|$ and
\(2|k-v|+2|k+v|\) are even, and infimal convolution with the
square preserves this symmetry. Since the price at
rank \(k\) is \((D(k)-D(k-1)+1)/2\), the prices at ranks \(k\) and
\(1-k\) sum to one. Monotonicity and integrality imply that the
rank-zero cut separates exactly the nonpositive prices from the
positive ones. It subtracts one on the former and adds one on the
latter. This description also applies to a merge of two symmetric
sequences with their natural endpoint-rank normalization.

For \(t>0\), process width \(t\) through all the common cuts, leaving
aside the zero cut on the row to be moved. Call the resulting symmetric
sequence \(F\). At width \(t+1\), before processing the other rows
there, the old and new sequences respectively have price multisets

\[
       C_0(F)\sqcup I,\qquad
       C_0(F\sqcup I)=C_0(F)\sqcup C_0(I).
\]

The new sequence has one fewer event at price zero and one fewer at
price one. All other price multiplicities agree. For \(t=0\), the same
statement holds at width one by comparing \(I\) with \(C_0(I)\)
before processing the original rows.

We now carry that difference through all remaining widths. The two
extra old events may be designated ranks zero and one, respectively,
since the sequence is symmetric and tied prices are interchangeable
in this count. After deleting them, an old rank \(k\le-1\) becomes
\(k+1\), and an old rank \(k\ge2\) becomes \(k-1\). All original
labels at this width occur in pairs \(-v,v\) with \(v\ge1\), by
maximality of \(t\). Each extra old event receives \(+1\) from the
cut at \(-v\) and \(-1\) from the cut at \(v\). Its net change is
zero. At every other old rank the two changes agree exactly with the
changes at the corresponding new rank from the cuts
\(-(v-1),v-1\). This includes \(v=1\), giving two new cuts at zero.
After the batch the same two price multiplicities differ. A common
fresh strand preserves this statement.  Both batches are self-dual,
so the two rank lists are again centered between ranks zero and one.
The two extra events may therefore be assigned these ranks after
each merge.

At the end, the deficits have increased by one at precisely prices
zero and one. The finite multiplicities determined by
\(b_L=c_L+c_{L-1}\) have therefore increased by one at the single
coordinate \(L=0\). The new pair has forward image \(Z\sqcup\{0\}\),
as claimed.

\end{proof}

\subsection{Comparison with the shortened diagram}
In type B or in type D with $w_n=0$, write $Z=X\setminus\{0\}$, deleting one central zero.
Write $k_d$ and $m_d$ for the GL labels and multiplicity at size $d$
in the type A inverse of $Z$. Let $t$ be the largest size with a zero label,
or zero when there is none. Adding the central zero increases one
zero-labelled row of size $t$ to size $t+1$, introducing a singleton
when $t=0$. Every existing label at size greater than $t$ moves one
toward zero. All other labels stay in place. This is Lemma~\ref{orth:central-zero}.

\paragraph{Partition and coordinates.}

Let $D_e$ be the symplectic correction at size $e+1$ in
Algorithm~\ref{orth:algorithm}. We have $D_0=1$. The lifted GL labels
at size $e+1$ come from size $e$ of $Z$ for $e>0$, and the singleton
GL tuple has $r=1+((M-\sum_d m_d)\bmod2)$ zeros.
Substitution in the symplectic rule gives
\[
 D_e=\sum_{d>e,\ d\ {\rm even}}m_d \pmod 2
       \quad(e\ {\rm odd}), \qquad
 D_e=\max(D_{e-1},D_{e+1},[0\in k_e])
       \quad(e>0\ {\rm even}).
\]
For the first formula, the singleton count has parity
$M-1-\sum m_d\equiv\sum_{d\ {\rm even}}m_d$. For the second,
$D_{e-1}$ and $D_{e+1}$ can differ only if $m_e$ is odd, in which
case the self-dual tuple $k_e$ contains a zero.
After deleting the first column of height $r-1+\sum_d m_d$ from the symplectic
partition, the resulting orthogonal partition $\beta$ satisfies
\[
 F_e(\beta)=F_e(Z)+1-D_e,\qquad
 F_e(Z)=\sum_d m_d\min(d,e).
\]

Write $\eta_e$ for the correction of the direct orthogonal diagram
on $X$. Then
\[
 \eta_e=1-D_e\quad(1\le e\le t), \qquad
 \eta_e=D_e=0\quad(e>t).
\]
Indeed all $Z$ multiplicities above $t$ are even and all their labels
are nonzero. The single new row at $t+1$ cannot change a higher odd
tail parity, and an even correction there has an inactive upper
neighbor. For odd $e\le t$ the even tail parity toggles because exactly
one of $t,t+1$ is even and the changed even multiplicity occurs above
$e$. For even $e<t$ the direct rule is
$(1-D_{e-1})(1-D_{e+1})[0\notin k_e]=1-D_e$.
At even $e=t>0$ the original zero gives $D_t=1$ and the inactive
upper neighbor gives $\eta_t=0$. Since
$F_e(X)=F_e(Z)+[e>t]$, these identities give
$F_e(X)+\eta_e=F_e(\beta)$ for every $e$.

Put $s_e=e\bmod2$. A positive entry $x$ of $k_e$ contributes
$x+s_e-1+D_e$ in the theta calculation.
For $e\le t$ the direct rule uses the same entry and shift, and its
padding $\max(0,s_e-\eta_e)$ is the theta padding (zero for even $e$,
$D_e$ for odd $e$). For $e>t$ the central-zero lemma first changes
$x$ to $x-1$.  The direct correction is zero, giving the same result.
An original $x=1$ which becomes zero contributes the direct padding
$s_e$, again exactly the theta value. To check a possible new padding
slot above $t$, all original multiplicities there are even.
At $e=t+1$ the multiplicity is $m_e+D_t$, so the number of
connected coordinates is unchanged.  At larger sizes the multiplicity is the
original $m_e$. Hence the connected highest weights agree everywhere.

\newpage
\paragraph{Relative reflection signs.}

Let $b_d$ be the common folded multiplicities, and let $f<e$ be
consecutive marked odd sizes. No mark lies above $t+1$: at such a
size the multiplicity is unchanged and even, and all odd-size
coordinates are strictly positive. The direct correction $\eta$
is constant throughout the open interval $(f,e)$, including the
unmarked odd positions, by the inversion argument above. Hence $D$
also has a constant value there, say $u=1-\eta_{f+1}$.

Let $A_{j+1}=r+\sum_{d<j,\,d\ {\rm even}}m_d$ for
odd $j$. Its parity is $D_j$. At the two lifted even sizes the C
formula gives the relative bit
\[
 Q=\frac{\sum_{f<d<e,\,d\ {\rm even}}m_d-D_e+D_f}{2}
   +\sum_{f<j\le e,\,j\ {\rm odd}}D_jm_j\pmod 2.
\]
Indeed the first summand is
$\lfloor A_{e+1}/2\rfloor-\lfloor A_{f+1}/2\rfloor$.  The second
is the change in the C cumulative sum at active even sizes.
Taking second differences of the width equation gives
$b_d=m_d-2D_d+D_{d-1}+D_{d+1}$. Substitution therefore yields
\[
 Q+\sum_{f<d<e,\,d\ {\rm even}} b_d/2
 =D_e(1+m_e)+
   \sum_{f<j<e,\,j\ {\rm odd}}D_j(1+m_j)+
   \sum_{f<d<e,\,d\ {\rm even}}D_d \pmod 2.
\]
At the mark $e$, $D_e(1+m_e)=0$ modulo two: an active lifted even
size has its original GL multiplicity and a positive endpoint when
that multiplicity is even, so it can be marked only at odd multiplicity.
At every interior odd $j$, the three corrections agree, hence
$m_j=b_j$ is even since $j$ is unmarked. Each interior position thus
contributes $u$. There are $e-f-1$ such positions, an odd number.
We obtain $Q=1+\eta_{f+1}+\sum_{f<d<e,\,d\ {\rm even}}b_d/2$ modulo
two, precisely the relative-bit rule of the direct diagram.

These relative bits determine the restriction to the determinant-one
subgroup.  Together with the equality of the connected highest weights
and the orientation calculation on $w_n\ne0$, this identifies both
directions of the full-diagram rule with Theorem~\ref{orth:main}.

\section{Branching minima, even orbits and the degree-one correction}\label{app:branching}

For symplectic rectangles of even multiplicity, Achar gave a reduction to
type A assuming his Claim~2.3.1 and restricting to fibres determined by
their highest weights \cite[Theorem~6.3.8, pp.~58--61]{AcharThesis}.
We identify the full branching minimum for rectangles of even row length,
including both orthogonal extensions when present, and for two equal odd
rows. We compare Rush's two rules for even orbits with the geometric
bijection and compute the degree-one correction on the minimal orbit of
$\Sp_4$.

\subsection{The orthogonal representation selected by a rectangular lift}

Consider the orbit $(2s)^m$ in $\Sp_{2sm}$, where the notation means $m$ parts equal to $2s$.  Its Dynkin Levi is $L=\GL_m^s$ and its triple centralizer is the diagonal $H=\mathrm O_m$.  Indeed each positive eigenspace of the Dynkin characteristic on the defining module is one copy of the multiplicity space.  Put $d=\lfloor m/2\rfloor$, let $\nu_1\ge\cdots\ge\nu_d\ge0$ be the magnitudes of an orthogonal highest weight, and let $k$ be the number of its positive entries.  Write $\epsilon=0,1$ for the reflection exponent on the highest line whenever this bit is specified.  For $m$ even and $\nu_d>0$ put $\epsilon=0$ in the formulas below.  In that case the two terminal signs on $\SO_m$ induce one irreducible on $H$.

For $p\ge1$ and $x=pq+t$, $0\le t<p$, set
\[
 \phi_p(x)=(p-t)q^2+t(q+1)^2 .
\]
This is the minimum of $\sum_{i=1}^p x_i^2$ for integers summing to $x$.  A unit transfer between two entries differing by at least two proves the assertion and describes all its minimizers.

\begin{proposition}\label{prop:app-even-rectangle}
Write $r_i=m+1-2i$ and $2\rho=(m-1,m-3,\ldots,1-m)$. For the irreducible $H$-representation $\tau$ labelled by $(\nu,\epsilon)$, the minimum of
\[
  \sum_{j=1}^s\|\mu^{(j)}+2\rho\|^2,\qquad
  \operatorname{Hom}_H\!\left(\tau,\bigotimes_{j=1}^s
               V_{\mu^{(j)}}\big|_H\right)\ne0 ,
\]
over dominant integral $\GL_m$ weights is
\[
 s\|2\rho\|^2+\sum_{i=1}^d\bigl(\phi_{2s}(\nu_i)+2r_i\nu_i\bigr)
       +\epsilon(m-2k).
\]
An attaining lift is obtained by the unspooling in Rush's thesis
\cite[\S7.3.2]{RushThesis}, followed by balanced allocation across the $s$ factors.
\end{proposition}

\begin{proof}
First fix a diagonal $\GL_m$ constituent of highest weight $u$.  If $\mu$ is dominant and $v$ is any weight of $V_\mu$, put
\[
 f(v)=\sum_i v_i^2+
       2\sum_{i<l}|v_i-v_l|+\|2\rho\|^2 .
\]
This is a convex symmetric function, and $v$ lies in the convex hull of the Weyl orbit of $\mu$.  Hence $f(v)\le f(\mu)=\|\mu+2\rho\|^2$.  Since $u$ occurs as a tensor weight, write it as a sum of factor weights.  Minimum sum of squares in each row and the triangle inequality in each pair of rows show that the cost is at least
\[
 g_s(u)=\sum_i\phi_s(u_i)+2\sum_{i<l}(u_i-u_l)+s\|2\rho\|^2.
\]
To attain equality, write $u_i=sq_i+t_i$ and allocate $q_i+1$ in its first $t_i$ columns and $q_i$ thereafter.  Each column is dominant: its entry at a fixed column index is a nondecreasing function of $u_i$.  Thus the tensor product contains its Cartan constituent $V_u$, all pairwise differences have constant sign, and its cost is $g_s(u)$.  By semisimplicity we may now minimize $g_s(u)$ over diagonal constituents containing $\tau$.

Put $p_i=u_i-u_{m+1-i}$ for $1\le i\le d$ and $D_0=0$.  If $\tau$ occurs then $D_j=\sum_{i\le j}(p_i-\nu_i)\ge0$ for $1\le j\le d$.  In fact the maximum of the sum of the first $j$ restricted torus coordinates on the ambient weight polytope is the sum of the largest $j$ coordinates of $u$ minus the sum of its smallest $j$.  The weight $\nu$ occurs on that torus.  Since $\phi_s$ is even, the bound for paired entries is
\[
 \phi_s(u_i)+\phi_s(u_{m+1-i})\ \ge\ \phi_{2s}(p_i).
\]
For $t\ge0$, both $\phi_{2s}(t)$ and $\phi_{2s}(t)-t$ are increasing in the weak sense and discretely convex.  For clarity, prefix dominance for decreasing sequences gives the corresponding convex-sum inequality by writing a convex increasing function as a constant plus a nonnegative linear combination of $t$ and the hinges $(t-j)_+$.  The sum of the latter over a sequence $p$ is $\max_a(\sum_{i\le a}p_i-aj)$.  The linear term $2\sum_{i<l}(u_i-u_l)=2\sum_i r_ip_i$ is bounded below at $p=\nu$ by summation by parts.  This proves the bound apart from the last summand.

Suppose $\epsilon=1$.  Write $z=d-k$ and $\delta=m-2d$.  If $d>0$ and $D_d>0$, and $z>0$, then $D_j\ge1$ for $k<j\le d$: either $p_{k+1}>0$ or all entries of $p$ after $k$ are zero.  In the first case $D_j$ increases at $k+1$ and never decreases afterwards, and in the second it is constant there.  The excess in the linear term is at least $4(z-1)+2(1+\delta)$ since $r_j-r_{j+1}=2$.  The convex-sum bound for $\phi_{2s}-t$ gives a further excess of at least $D_d$.  Together these exceed $2z+\delta=m-2k$.  If $D_d>0$ and $z=0$, a sign is specified only when $\delta=1$, and already $2r_dD_d\ge4$.

If $D_d=0$, then $p_i=0$ for $i>k$.  With $l$ the number of positive $p_i$, the middle $m-2l$ entries of $u$ are equal to an integer $b$.  This block is nonempty in the signed case.  Write $V_{u-b\mathbf1}$ as the Cartan constituent of a tensor product of the Schur modules on the positive entries and the dual Schur module on the negated negative entries in reverse order.  Upon restriction to $H$, the defining module is self-dual, so this product embeds in its tensor power of degree $\sum_i|u_i-b|=\sum_i p_i=\sum_i\nu_i$.  On the weight-$\nu$ space every factor must be one of the positive hyperbolic basis vectors with index at most $k$: their total torus exponent has already reached the tensor degree.  The reflection defining the bit fixes every such vector.  (For odd $m$ it negates the middle line, and for even $m$ it interchanges the innermost pair.)  Twisting back by $\det^b$ forces $b$ odd.  The middle entries then cost at least $(m-2l)\phi_s(b)\ge m-2k$ in addition to the paired lower bound.  For $m=1$ the same assertion just says that the least cost of an odd sum is one.

To attain the bound, take the positive entries $\nu_i$ to the pairs
$(\lceil\nu_i/2\rceil,-\lfloor\nu_i/2\rfloor)$ and put $\epsilon$ in all $m-2k$ remaining places.  Sort the result to form $u$.  In a split basis $e_1,\ldots,e_d,[v],f_d,\ldots,f_1$ the opposite-coordinate differences of $u$ are exactly $\nu_i$.  The ambient highest line gives the orthogonal connected highest weight.  In odd dimension its middle exponent is $\epsilon$.  In even dimension with $\nu_d=0$, the middle $\GL_2$ acts on that line by $\det^\epsilon$.  These give the required reflection eigenvalue, while for even dimension and $\nu_d>0$ the reflected highest weight gives the other connected constituent of the unique full orthogonal module.  Balancing across the $s$ factors gives the claimed lift: if $a=\lceil t/2\rceil$ and $b=-\lfloor t/2\rfloor$, then $\phi_s(a)+\phi_s(b)=\phi_{2s}(t)$ since all $2s$ signed entries differ by at most one.
\end{proof}

The numerical conditions on auxiliary entries in Rush's thesis
\cite[pp.~126--127]{RushThesis} alone do not imply the asserted branching.
On $(2^3)$ the triple centralizer is $\mathrm O_3$. For the determinant
label the auxiliary entries $(0,0,1)$ give the required difference zero
and an odd remaining entry. Sorting gives the $\GL_3$ highest weight
$(1,0,0)$, whose restriction is the three-dimensional defining irreducible
and contains no determinant line. The unspooling algorithm itself
\cite[pp.~127--128]{RushThesis} gives $(1,1,1)$ in this example.
This weight attains the minimum in Proposition~\ref{prop:app-even-rectangle}
and has shifted absolute coordinates $(3,1,1)$.

\begin{corollary}\label{cor:branching-rectangle}
Every minimizing lift in Proposition~\ref{prop:app-even-rectangle}
has the same sorted absolute coordinates after the column shifts.
They form the Lusztig--Vogan weight of $((2s)^m,\tau)$.
\end{corollary}
\begin{proof}
Put $p=2s$, $z=m-2k$ and $R_a=(a-1,a-3,\ldots,1-a)$, with
$R_0$ empty.  Write $B_p(u)$ for the decreasing balanced list of
$p$ integers of sum $u$.
We claim that the answer consists of the lists
\[
 r_i\mathbf1+B_p(\nu_i)\quad(1\le i\le k)
\]
together with the absolute values of $R_z+\epsilon\mathbf1$ and
$s-1$ further copies of $|R_z|$, all sorted together.

First consider equality in the preceding proof.  Strict convexity of
$f$ forces each chosen factor weight to be a permutation of its
highest weight.  Equality in the pairwise triangle inequalities
then orders every column as in $u$, with ties for equal row sums.
Hence the chosen weights are the highest weights themselves.
Summation by parts with the strictly decreasing positive $r_i$
forces all $D_j$ of the preceding proof to vanish, so $p_i=\nu_i$.
For each positive pair, equality in the bound by $\phi_p(\nu_i)$
forces the $s$ upper entries and the negatives of the $s$ lower
entries to form the balanced multiset $B_p(\nu_i)$ before shifting.
The middle $z$ rows are constant within each
column.  Equality forces them all to vanish for $\epsilon=0$.
For $\epsilon=1$ precisely one column has middle entries $1$ or $-1$
and the others have zero.  Either sign gives the same absolute values
after shifting.  This proves the claim about minimizers.

To compute the geometric answer, unfold as in Section~\ref{sec:fold}.
For $\epsilon=0$ the general linear input has $m$ rows of length $p$
with sums $\pm\nu_i$ for $i\le k$ and $z$ zeros.
Balance each row in decreasing order.  This minimizes
\eqref{eq:a-energy} since row squares are minimal and all pairwise
triangle bounds are equalities.  The shifts give the claimed list
upon taking the upper half.

For $\epsilon=1$, unfolding replaces one zero row by two zero-sum
rows of lengths $1$ and $p-1$.  Their column heights are
$t=(2,1,\ldots,1,0)$, with $p-2$ ones.  Fill these two rows and
every remaining zero row with zeros.  For a positive full-row sum
$u$ use
\[
                 x=B_p(u)+\mathbf1-t
\]
and for $-u$ use $-x$.  This $x$ is nonnegative because the first
balanced entry is positive.  For any competing full row $y$ of
nonzero sum $a$ write $\sigma=\operatorname{sgn}(a)$.
Let $w$ range over the two shorter rows and write $\ell(w)$ for
their respective lengths.  The following part of the energy
\eqref{eq:a-energy} has a lower bound independent of the filling.
\[
 \sum_j y_j^2+2\sum_w\sum_{j\le\ell(w)}|y_j-w_j|
 \ \ge\ \|y+\sigma t\|^2-\|t\|^2
 \ \ge\ \phi_p(|a|+p)-\|t\|^2 .
\]
The first inequality uses $|y_j-w_j|\ge\sigma(y_j-w_j)$ and the
two zero sums.  Our filling attains both bounds, as well as the
triangle bounds between full rows.  All remaining terms are zero.
In both fillings, order the zero entries between the positive and
negative rows, respecting the order of the full rows even at ties.
The column highest lines then give a highest line for the full-row
factor with the prescribed sums.  The shorter rows have weight zero,
and when $p=2$ their common $\GL_2$ acts trivially on that line.
Thus both minimizing arrays are admissible and give the type A
weight by Theorem~\ref{thm:a-lv} and Proposition~\ref{prop:a-alloc}.

For $\epsilon=1$ the shift of positive row $i$ in column $j$ is $r_i-1+t_j$,
giving the claimed positive list.  The middle zeros now contribute
$R_{z+1},R_{z-1}$ and $p-2$ copies of $R_z$.  The first two lists
together are $R_z+\mathbf1$ and $R_z-\mathbf1$ as a multiset.
Taking the upper half therefore gives exactly the claimed absolute
values, as required by Theorem~\ref{c:main}.
\end{proof}

On a rectangle the type A step in Rush's conjectural rule
\cite[\S7.3.2]{RushThesis} balances each unspooled row, giving the
lift in Proposition~\ref{prop:app-even-rectangle}. When two lengths
occur, the shorter rows can force a longer row to be unbalanced.

\begin{example}[A nonrectangular counterexample]\label{ex:thesis-unspooling}
Consider the orbit of shape $(4,4,2,2)$ in $\Sp_{12}$.
Its reductive stabilizer is $\Or_2\times\Or_2$, with the first factor
acting on the multiplicity space of the length-four blocks. Take the
fibre $D_2\boxtimes\det$, where $D_2$ is the irreducible $\Or_2$-module
with $\SO_2$-weights $2,-2$.

Rush's rule halves the row lengths and unspools the two labels to give
row sums $(1,-1,1,1)$ on $(2,2,1,1)$. The first column is $(1,1,1,1)$,
leaving $(0,-2)$ for the second. Thus the row of sum $-1$ receives
$(1,-2)$. The shifted columns are $(4,2,0,-2)$ and $(1,-3)$.
Sorting their absolute values gives the conjectural weight
$(4,3,2,2,1,0)$.

In the unfolding of Section~\ref{sec:fold}, only size $2$ is marked.
The determinant character gives $p_2=1$, so the only nonzero deficit
is $\delta_1=1$. Thus the general linear input is
\[
  (a,x)=\bigl((4,4,2,1,1),(2,-2,0,0,0)\bigr).
\]
Algorithm~\ref{alg:a-columns} gives columns $(0,0,0,0,0)$, $(0,0,0)$,
$(1,-1)$, and $(1,-1)$. By Theorem~\ref{c:main} the six largest
entries after the column shifts give
\[
  \gamma_{\Sp_{12}}\bigl((4,4,2,2),D_2\boxtimes\det\bigr)
       =(4,2,2,2,2,0).
\]
\end{example}

\subsection{An odd rectangle with two rows}

Let $N=2r+1$ and let $e$ on $\Sp_{2N}$ have partition $(N,N)$.  The same $\mathfrak{sl}_2$ weight-space decomposition gives $H=\Sp_2$ embedded diagonally in $L=\Sp_2\times\GL_2^r$.  For a highest weight $\nu=Nq+t$ of $H$, $0\le t<N$, every minimum of the full branching norm has sorted shifted absolute values
\[
 ((q+2)^{t+1},(q+1)^{2r-t}).
\]
Indeed, write $k$ for the $\Sp_2$ label and $(a_i,b_i)$ for the $\GL_2$ labels.  The largest possible tensor highest weight is $k+\sum_i(a_i-b_i)\ge\nu$.  The sum of the shifted absolute coordinates is at least
\[
 k+2+\sum_i |(a_i+1)-(b_i-1)|\ \ge\ \nu+N+1 .
\]
Among vectors of nonnegative integers of a prescribed sum the least sum of squares is attained by balancing, and its value strictly increases with that prescribed sum.  The displayed multiset balances the lower bound.  To obtain it, choose $k=q$ and integers $c_i\in\{0,1,2\}$ summing to $t$.  Put $a_i=q+\lceil c_i/2\rceil$ and $b_i=-q-\lfloor c_i/2\rfloor$.  The tensor has $\nu$ as its Cartan highest weight and realizes the multiset.  This proves the assertion, including $r=0$.

Here too the output is the Lusztig--Vogan weight.  Unfolding gives two
general linear rows of length $N$ with sums $\nu+1$ and $-\nu-1$.
Use $B_N(\nu+1)$ and its negative.  The two rows are balanced and
weakly ordered in each column, so the same energy and highest-line
argument applies.  The upper half after the column shifts is
$B_N(\nu+1)+\mathbf1$, the multiset above.

\newpage
\subsection{Rush's rule for odd Jordan blocks}\label{sec:odd-rush}

Consider a nilpotent orbit for $\Sp_{2n}$ whose Jordan blocks all
have odd size. Each size occurs with even multiplicity. Keep one block
from each pair to obtain a partition $a=(a_1,\ldots,a_m)$ of $n$.
The original partition is $a\sqcup a$. The bundle gives one
highest-weight coordinate $\nu_i$ per pair. These coordinates are
nonnegative and weakly decreasing within each block of equal lengths.

For a list of row lengths $d$ put $K_i(d)=F_{d_i}(d)=\sum_j\min(d_i,d_j)$.
Rush's construction starts by forming the labels
\[
                 w_i=\nu_i+1+K_i(a).
\]
He uses these labels to compute the central column. In fact, a single
type A calculation with these same labels gives the entire weight.

\begin{theorem}[Odd Jordan blocks]\label{thm:odd-rush}
For every such partition and every irreducible equivariant bundle,
\[
       \gamma_{\Sp_{2n}}(a\sqcup a,\nu)=\gamma_{\GL_n}(a,w).
\]
Let $\mu$ be the Levi weight returned by Rush's rule
\cite[\S7.3.1, pp.~123--125]{RushThesis}. Adding $2\rho_L$ for the
Dynkin Levi $L$ and sorting the absolute values gives this same weight.
The last call on p.~125 leaves the initial sign unspecified. Either
choice gives the same dominant weight.
\end{theorem}

The columns themselves can depend on the sign. For $(5,5)$ with
$\nu=(1)$ the central entry is $0$. The remaining two rows have
length two and labels $1,0$. Starting with ceilings gives columns
$(1,0)$ and $(0,0)$, while starting with floors gives them in
reverse order. Both calculations give $(2,2,1,1,1)$ after the shifts
and passage to the dominant representative.

\paragraph{Identifying the geometric weight.}
By Theorem~\ref{thm:strong-distinguished} and
Appendix~\ref{app:alternation}, the smallest coordinate of
$\gamma_{\GL_n}(a,w)$ is at least
\[
 \min_i\left\lfloor\frac{w_i-\sum_{j\ne i}\min(a_i,a_j)}{a_i}\right\rfloor
 =\min_i\left\lfloor\frac{\nu_i+1+a_i}{a_i}\right\rfloor\ge1 .
\]
We can therefore apply Theorem~\ref{pos:theorem}. The type A inverse
recovers $(a,w)$. At each occupied length $e$, subtracting $F_e(a)+1$
recovers precisely the corresponding block of $\nu$. No coordinate
is $-1$, so no pair splits. This proves the first assertion.

\begin{example}\label{ex:odd-rush}
For $\Sp_{18}$ take $a\sqcup a=(5,5,3,3,1,1)$ and $\nu=(3,1,2)$.
Then $a=(5,3,1)$, $K(a)=(9,7,3)$ and $w=(13,9,6)$.
Algorithm~\ref{alg:a-columns} gives the shifted columns
\[
       (8,4,2),\quad (4,2),\quad (3,1),\quad (2),\quad (2).
\]
Sorting gives $(8,4,4,3,2,2,2,2,1)$. We will recover these same
coordinates from the thesis recursion.
\end{example}

Write $a_i=2b_i+1$. Deleting the first column of $a$ leaves lengths
$2b_i$. For each $b_i>0$, Rush uses two rows of length $b_i$, one
with a nonnegative label and the other with a nonpositive label.
In the first calculation we separate the odd and even insertion ranks.
In the second we separate the positive and negative weight coordinates.

Rush also prescribes an order on the remaining rows. We will recover
this order by adjoining a single column, so that the results of
Appendix~\ref{app:alternation} apply.

\newpage
\subsubsection{Two identities for type A}\label{sec:odd-identities}
Write $\Gamma(d,v)$ for the multiset of coordinates of the type A
weight with lengths $d$ and labels $v$, ordering the labels within
equal lengths when necessary. Rounding is coordinatewise.

\begin{lemma}[Doubling the lengths]\label{lem:odd-double}
For arbitrary integral labels $v$,
\[
 \Gamma(2d,v)=\Gamma(d,\lceil v/2\rceil)\sqcup\Gamma(d,\lfloor v/2\rfloor).
\]
\end{lemma}
\begin{proof}
Separate the odd and even ranks in the insertion rule. At width $D$
let $R(t)$ be the last rank strictly below level $t$. With $S$ boxes
inserted and $n_j$ coordinates equal to $j$, \eqref{eq:batch-origin} gives
\[
 R(t)=D(t-1)+S-\sum_{j<t}(n_{j-1}+n_j).
\]
Inserting a row of label $v_i$ lowers the level of each rank at most
$v_i$ by one and raises the others by one
(Proposition~\ref{prop:batch}). Hence the new last rank below $t$ is
\[
             R'(t)=\max\{R(t-1),\min(v_i,R(t+1))\}.
\]
Indeed a rank $s\le v_i$ ends below $t$ precisely when $s\le R(t+1)$,
and a rank $s>v_i$ does so precisely when $s\le R(t-1)$.

In the calculation with doubled lengths, the ranks $2s-1$ and $2s$
below $t$ have respective last indices $\lceil R(t)/2\rceil$ and
$\lfloor R(t)/2\rfloor$. Both roundings commute with the maximum
and minimum. Increasing the width by $2k$ adds $2k(t-1)$ to $R(t)$,
hence $k(t-1)$ to both indices. Starting with no rows, these are
therefore the rank functions of the two calculations on the right.
Their sum is $R$. Taking differences gives additivity of the adjacent
sums $n_{t-1}+n_t=D-R(t+1)+R(t)$, hence of the multiplicities
themselves by finite support.
\end{proof}

\begin{lemma}[Separating the signs]\label{lem:odd-signs}
For $p,q\ge0$ and $K=K(d)$,
\[
 \Gamma(d\sqcup d,p\sqcup(-q))
    =\Gamma(d,p+K)\sqcup\bigl(-\Gamma(d,q+K)\bigr).
\]
Both multisets on the right are strictly positive before negation.
\end{lemma}
\begin{proof}
Positivity follows from Theorem~\ref{thm:strong-distinguished}.
Use Algorithm~\ref{alg:a-columns} throughout. Let $h$ be the number
of rows in $d$ and write the first raw columns on $(d,p+K)$ and
$(d,-q-K)$ as $x+h\mathbf1$ and $y-h\mathbf1$, in input order.
Put $c_{ij}=(d_i-d_j)_+$. Since $K_i=hd_i-\sum_j c_{ij}$,
Lemma~\ref{lem:diagram-signed-threshold} gives
\begin{align*}
 x_i\ge t &\iff p_i-2\sum_{x_j<t}c_{ij}\ge d_i(t-1)+1,\\
 y_i\ge t &\iff -q_i+2\sum_{y_j\ge t}c_{ij}\ge d_i(t-1)+1.
\end{align*}
Induction on length at $t=0,1$ gives $x_i\ge0$, $y_i\le0$.
Testing at $p_i+1,-q_i$ gives $x_i\le p_i$, $y_i\ge-q_i$.
In the combined problem, at $t>0$ all $y_j$ fall short, leaving
exactly the first test for $x_i$, and no $y_i$ can qualify.
At $t\le0$ all $x_j$ qualify, leaving the second test for $y_i$.
Thus the combined column is $x\sqcup y$ by uniqueness in
Lemma~\ref{lem:diagram-signed-threshold}.

The shift for height $2h$ consists of the shift for height $h$ plus
$h$ and then the same shift minus $h$. We may put $x$ above $y$,
even at zero ties. The shifted columns thus agree. Deletion leaves
labels $p-x\ge0$ and $-(q+y)\le0$ on surviving rows, and $K_i$
drops by $h$. Induction on the columns and type A duality
$\Gamma(d,-v)=-\Gamma(d,v)$ (Section~\ref{ta:symmetry}) prove the identity.
\end{proof}

\subsubsection{Recovering the recursion in the thesis}
\begin{proof}[Proof of the remaining assertions of Theorem~\ref{thm:odd-rush}]
Let $u_i$ be the entry of Rush's central column assigned to pair $i$.
It is the first ceiling entry on $(a,w)$ minus $m+1$. Thus the
shifted central entries $u_k^\downarrow+2(m+1-k)$ are precisely the
shifted first column on $(a,w)$, where the arrow denotes decreasing
order. Applying the first test in the proof of Lemma~\ref{lem:odd-signs}
with $d=a$, $p=\nu+\mathbf1$ and $x_i=u_i+1$ gives
\[
 u_i\ge t\iff P_i(t)\ge a_i t,\qquad
 P_i(t)=\nu_i-4\sum_{u_j<t}(b_i-b_j)_+ .
\]
In particular $0\le u_i\le\lfloor\nu_i/a_i\rfloor$ by induction on
length, and $u_i=\nu_i$ for $a_i=1$. Put $r_i=\nu_i-u_i$,
$p_i=\lceil r_i/2\rceil$, $q_i=\lfloor r_i/2\rfloor$.

The thesis calls the alternating recursion on pairs of lengths
$b_i,b_i$ with labels $p_i,-q_i$ whenever $b_i>0$. Since $i$ indexes
pairs, the upper limit $(\alpha_i-1)/2$ in the row-sum formula of
\cite[p.~124]{RushThesis} should read $(\alpha_{2i-1}-1)/2=b_i$
for $\alpha=a\sqcup a$. All first rows precede all second rows, with
decreasing $u_i$ among the first and increasing $u_i$ among the second.
Equal values within either group remain tied.

To recover this order, start a floor recursion with empty initial
order on two rows of length $D_i=b_i+1$ for \emph{every} pair,
including those with $b_i=0$. Give them labels
\[
 N_i^+=\left\lceil(\nu_i+u_i)/2\right\rceil,\qquad
 N_i^-=-\left\lfloor(\nu_i+u_i)/2\right\rfloor-1 .
\]
Its first entries are $u_i,-u_i-1$. Indeed for $t\ge0$, inserting
these proposed entries into the floor test of
Lemma~\ref{lem:diagram-signed-threshold} gives numerators
$\lceil(P_i(t)+u_i)/2\rceil$ at level $t$ for the first row and
$-\lfloor(P_i(t)+u_i)/2\rfloor-1$ at level $-t$ for the second.
The sum $P_i(t)+u_i$ is at least $2D_i t$ if $u_i\ge t$,
and at most $2D_i t-2$ otherwise. The tests against $D_i t$ and
$-D_i t$ therefore give exactly the proposed entries. At negative
levels all first rows qualify, and at positive levels all second
rows fall short, since the opposite group offsets any adverse
contribution from the same group.

Deleting this column gives exactly the thesis labels and order,
with ceilings next. To start the remaining rows with floors instead,
add one to every $N_i^\pm$ and start the augmented recursion with
ceilings. The new test at $t+1$ is the old floor test at $t$ with one
added to both sides. Every first entry increases by one. The residual
labels and order are unchanged.

By Theorem~\ref{thm:alternating-columns} and
Remark~\ref{rem:diagram-inherited}, also reflected for a floor start,
we can drop the inherited order in the augmented calculation and
then delete its first column. Either remaining recursion therefore
has shifted multiset $\Gamma(b\sqcup b,p\sqcup(-q))$ by
Appendix~\ref{app:alternation}. In residual inputs we discard zero
lengths, with empty output if none survive.

The input $(a,w)$ after its first column is $(2b,r+2K(b))$, since
$K_i(a)=m+2K_i(b)$. Lemmas~\ref{lem:odd-double} and~\ref{lem:odd-signs} give
\begin{align*}
 \Gamma(2b,r+2K(b))
   &=\Gamma(b,p+K(b))\sqcup\Gamma(b,q+K(b))\\
   &=\bigl|\Gamma(b\sqcup b,p\sqcup(-q))\bigr|.
\end{align*}
The bars take absolute values entry by entry. Adjoining the common
shifted central column proves the theorem.
\end{proof}

In Example~\ref{ex:odd-rush} the central entries in input order are
$u=(0,0,2)$, giving $(8,4,2)$ after sorting and shifting. The remaining
lengths are $b=(2,1)$ with $p=(2,1)$ and $q=(1,0)$. Since $K(b)=(3,2)$,
the two smaller calculations give $\Gamma(b,(5,3))=(4,2,2)$ and
$\Gamma(b,(4,2))=(3,2,1)$. These account for all six remaining entries.

\newpage
\subsection{A cancellation on the minimal orbit of \texorpdfstring{$\Sp_4$}{Sp(4)}}

Achar identified the alternating exterior factor in the character
calculation and described the degree-one weights in type C
\cite[Eq.~(2.9), p.~22, and \S6.2, p.~57]{AcharThesis}.
We compute its effect on the ordinary AJ classes here.

Use orthonormal coordinates with $e_1-e_2$ and $2e_2$ simple.  The minimal orbit has partition $(2,1^2)$ and Dynkin characteristic $(1,0)$.  In the Jacobson--Morozov parabolic $P$ the reductive quotient is $L=\GL_1\times\Sp_2$ and the triple centralizer is $\mathrm O_1\times\Sp_2$.  Write $t=e^{-e_1}$ for the inverse of the first coordinate character; this choice fixes the sign of $a$ below.  At the positive characteristic the conormal character of $\mathfrak g(1)$ is $t\boxtimes V_1$, where $V_k$ is the irreducible $\Sp_2$ representation of highest weight $k$.

Let $F_{a,k}$ be the ordinary pushforward of $t^a\boxtimes V_k$ from $G\times^P\mathfrak g_{\ge2}$ and $A^P_{a,k}$ its cotangent pushforward from $G\times^P\mathfrak g_{\ge1}=T^*(G/P)$.  The Koszul resolution of the inclusion of the first vector bundle into the second has graded terms $\bigwedge^j\mathfrak g(1)^*$.  Clebsch--Gordan gives
\[
 F_{a,k}=A^P_{a,k}-A^P_{a+1,k+1}
       -\mathbf1_{k>0}\,A^P_{a+1,k-1}+A^P_{a+2,k}.
\]
Write $A_{b,l}$ for the ordinary Andersen--Jantzen class indexed by the decreasing rearrangement of $|b|,|l|$.  In particular the sign chosen for the first torus character disappears upon passage to this index.  The rank-one Levi alternating formula gives $A^P_{b,l}=A_{b,l}-A_{b,l+2}$, using ordinary Weyl invariance \cite[proof of Proposition~3]{Bez}.  Substitution and collection of equal indices yield
\begin{align}
 F_{a,k}={}&A_{a,k}-A_{a,k+2}
 +A_{a+1,k+3}-A_{a+1,k-1}
 +A_{a+2,k}-A_{a+2,k+2} .\label{eq:app-sp4-aj}
\end{align}
The expression also holds at $k=0$ because $A_{a+1,-1}=A_{a+1,1}$.
It is invariant under $a\mapsto-a-2$.  At $a=k+1$ the apparently largest terms $A_{k+2,k+3}$ and $-A_{k+3,k+2}$ cancel.  For example
\[
 F_{0,0}=A_{0,0}-A_{1,1}-A_{2,2}+A_{3,1},\qquad
 F_{-1,0}=A_{1,0}-2A_{2,1}+A_{3,0}.
\]
More generally at $a=0$ and $a=-1$ the unique greatest indices are $(k+3,1)$ and $(k+3,0)$.  This follows term by term from \eqref{eq:app-sp4-aj}: in the integral $C_2$ root order both the first coordinate and the sum of the two must weakly increase, and the sums have the same parity.  On the open orbit the two lifts restrict to $V_k$ with trivial and determinant characters of $\mathrm O_1$, respectively.  The resolution is an isomorphism there since the image line of a rank-one nilpotent is unique.  The only boundary is the origin, with indices $(u+4,v+2)$ for $u\ge v\ge0$.  Thus neither greatest term is a boundary index.  Ordinary triangularity identifies them with the two required bundles.  In particular a calculation using only the uncorrected Levi shift at the trivial input would return $(2,0)$.  In the actual bijection this weight belongs to the determinant bundle on the different orbit $(2^2)$.

\section{Computations in a Dynkin Levi}\label{sec:character-details}

\subsection{Integral lifts and equality on every component}
Use the notation of Section~\ref{sec:universal}, including a
Jacobson--Morozov triple, its full centralizer $H$, and its connected
Dynkin Levi $L$.  All representation rings in this appendix have
integer coefficients.

\begin{lemma}\label{lem:char-lift}
Restriction $R(L)\to R(H)$ is onto~\cite[Corollary~8.4(2)]{AdamsVogan}.
Given the regular trace of a representation of $H$ in the exact
matrix model of Theorem~\ref{thm:universal-lv}, a virtual lift in
$R(L)$ can be constructed in finite time.
\end{lemma}
\begin{proof}
Put $V=\mathfrak g(2)$.  In any adjoint triple string, the raising
operator maps the weight-zero line onto the weight-two line whenever
the latter exists.  Therefore $[\mathfrak g(0),e]=V$, and $Le$ is open
in $V$.  Its stabilizer in $L$ is $H$: two possible lowering elements
with the same $e$ and $h$ would differ by a weight-minus-two vector in
the kernel of the raising operator, which has no negative weights.
Equivariant coherent localization for $Le\subset V$ and homotopy
invariance for the vector space give
\[
 R(L)\ \xrightarrow{\ \sim\ }\ G_0^L(V)\
      \longrightarrow G_0^L(Le)\ \simeq\ R(H),
\]
with the middle arrow surjective~\cite[Theorems 2.7 and 4.1]{Thomason}.
Restriction of a constant bundle gives exactly its original
representation restricted to $H$.

Here are the effective steps for matrix input.  For the based root
datum choose a faithful matrix realization over the algebraic numbers,
with torus coordinates and a representative $e$ defined over that
field.  Such a model can be obtained, for example, from fundamental
highest-weight modules and Chevalley root subgroups.  A direct sum
on which the center acts faithfully gives a faithful representation.
The closure of the parametrized big Bruhat cell gives defining
equations by elimination in matrix entries and the inverse of the
determinant.  A triple for a surviving diagram can be chosen algebraic
by solving its polynomial equations over $\overline{\mathbb Q}$.
The centralizer equations then define $L$ and $H$.  It suffices to
give the trace $f_\tau$ of the input representation on $H$ as a
polynomial in matrix entries and the inverse of the determinant, with
algebraic coefficients specified by exact number-field data.  A matrix
representation with regular entries gives this input by taking its trace.

To see that this presentation includes every complex irreducible,
restrict a faithful algebraic matrix realization $V_0$ to $H$.
The matrix entries of $V_0$ and its dual generate the coordinate
algebra.  The space of matrix coefficients of any complex irreducible
occurs in the complex regular representation.  Its finite basis lies
in the span of products of boundedly many of these generators.  Under
translation the latter space is a quotient of a finite sum of tensor
words in $V_0,V_0^*$, with multiplicities.  By complete reducibility,
the irreducible therefore occurs in such a sum.  The sum can first be
decomposed over $\overline{\mathbb Q}$.  Its irreducible summands
remain irreducible after extension to $\mathbb C$: the endomorphism
space commutes with field extension, since commuting with the
coaction is a finite system of linear equations, and the extended
module is completely reducible.  This gives an algebraic model for
its trace on every component.

Enumerate the distinct $L$-dominant weights $\eta\in X$ by increasing
coordinate norm.  Their orbit sums
$m_\eta=\sum_{\xi\in W_L\eta}e^\xi$ give an integral basis of $R(L)$,
by unitriangularity of highest-weight characters.  With torus inverses
adjoined, form the reduced affine variety
\[
 Z=\{(k,b,t)\in H\times L\times T: bkb^{-1}=t\}.
\]
Test at each finite stage whether
$f_\tau(k)=\sum_\eta n_\eta m_\eta(t)$ on $Z$ for some integers
$n_\eta$.  Reduce the functions to normal form modulo the radical
ideal of $Z$ by polynomial elimination.  Equating the coefficients
of their finitely many standard monomials, and expanding in a
rational basis of the common coefficient number field, gives rational
linear equations for the integers $n_\eta$.  Smith normal form after
clearing denominators decides solvability and returns a solution.
Every semisimple $k\in H$ occurs in such a triple because $L$ is
connected reductive.  Traces on an arbitrary element equal their
values on its semisimple part.  Thus the test is equivalent to
equality of characters on all of $H$.  The integral surjectivity above
guarantees success after finitely many stages.
\end{proof}

A root calculation suffices for comparing two lifts whose restriction to
$H$ is given in Levi coordinates.  It also tests whether a computed
answer represents a particular named irreducible when a Levi
representative of that irreducible is known.

\begin{proposition}\label{prop:char-equality}
For each subset $J\subset\{\alpha\in\Phi:\langle\alpha,h\rangle=2\}$
put $V_J=\bigoplus_{\alpha\in J}\mathfrak g_\alpha$.  In a Chevalley
basis, test whether
\[
  \mathfrak g(0)\ \longrightarrow\ \mathfrak g(2),\qquad
  y\longmapsto [y,\sum_{\alpha\in J}u_\alpha e_\alpha]
\]
has full row rank over $\mathbb Q(u_\alpha:\alpha\in J)$.
For each $J$ passing the test, collect Laurent coefficients in the
cosets of $\sum_{\alpha\in J}\mathbb Z\alpha$ in $X$.  Two virtual
Levi characters restrict equally to $H$ precisely when their collected
coefficients agree for all such $J$.
\end{proposition}
\begin{proof}
Full rank says that $V_J$ meets the open $L$-orbit.  Every element
of $T_J=\bigcap_{\alpha\in J}\ker\alpha$ fixes all of $V_J$.  For a
successful $J$, all its elements are thus $L$-conjugate to elements
of $H$.  Conversely, a torus element conjugate to an element of $H$
fixes some open-orbit vector.  Take $J$ to be its root support.  This
$J$ passes the rank test and the element lies in $T_J$.  These
diagonalizable groups therefore detect all semisimple character
values of $H$.  The character group of $T_J$ is the integral quotient
$X/\sum_{\alpha\in J}\mathbb Z\alpha$, including its torsion.
Restricting a Laurent polynomial amounts to collecting the specified
coefficients.  This proves the test for finite and positive-dimensional
$H$, including its component characters.
\end{proof}

\subsection{Reducing the supported row}
The following reduction recovers the highest-weight formula of
\cite[Corollary~8.2(4)--(5)]{AdamsVogan} directly from the fold.
\begin{proposition}\label{prop:char-compact}
If $S=\operatorname{ch}V_\eta^L$ is the character of a Levi irreducible,
the row \eqref{eq:char-row} can be formed using the single monomial
$e^\eta$ in its place.  Furthermore the row for a desired irreducible
of $H$ may be computed with each Levi summand twisted independently by
a character of $L$ known to restrict trivially on $H$.
\end{proposition}
\begin{proof}
Put $m=|\Phi_0|$, let $\rho_L$ be half the sum of $\Phi_0$, and write
$Q=\prod_{\alpha\in\Phi_1}(1-e^{-\alpha})$.  The Weyl character
formula expands the product before folding as
\[
 (-1)^m \sum_{w\in W_L}\det(w)e^{w(\eta+\rho_L)+\rho_L}Q .
\]
All exponents appearing here are integral.  Folding is invariant under
each $w^{-1}$ and $Q$ is $W_L$-invariant.  Fold the sum after applying
$w^{-1}$ to its own summand.  The Weyl denominator then gives
$\mathcal F(e^\eta Q\prod_{\Phi_0}(1-e^\alpha))$.  For the second
claim, a twist as stated preserves the restriction on the open orbit.
Theorem~\ref{thm:universal-forward} applies to the resulting lift.
\end{proof}

There is an elementary supply of such twists.  Put
$\chi_j=\sum_{\langle\alpha,h\rangle=j}\alpha$ for $j>0$.  The
determinant of the $L$-module $\mathfrak g(j)$ has weight $\chi_j$.
Using the invariant bilinear form $\kappa$ on $\mathfrak g$, the
form $\kappa(x,(\operatorname{ad} f)^j y)$ on $\mathfrak g(j)$ is
$H$-invariant and nondegenerate.  Indeed $(\operatorname{ad} f)^j$
is an isomorphism between the weight-$j$ and weight-$(-j)$ spaces,
and $\kappa$ pairs the two perfectly.  Its transpose differs by
$(-1)^j$.  Consequently the restriction of $\chi_j$ for odd $j$,
and that of $2\chi_j$ for even $j$, is trivial on all of $H$.
Reducing input highest weights modulo the lattice that these twists
generate can shorten a calculation before constructing any ordinary
row.

\subsection{The leading moment of a supported row}
For the Dynkin cocharacter $h$ of $\mathcal O=Ge$, put
$m=|\Phi_0|$, $2d=|\Phi_1|$, and $k=m+d$.
Recall the ordinary row $R_S$ of \eqref{eq:char-row} and the
moments of \eqref{eq:char-moment}.

\begin{proposition}\label{prop:char-moment}
There is a positive constant $c_{\mathcal O}$, depending only on
the orbit and the choice of quadratic form, such that for every
$S\in R(L)$
\[
  M_j(R_S)=0\quad (0\le j<k),\qquad
  M_k(R_S)=(-1)^k c_{\mathcal O}\dim S .
\]
\end{proposition}
\begin{proof}
We first turn the moment into a Gaussian integral on the Dynkin Levi.
Choose a compact form $K$ compatible with $T$, so that
$Y\in i\operatorname{Lie}(T\cap K)$ has real root values.
Scale the invariant bilinear form $B$ on $\mathfrak g$ so that
its restriction to this real space induces the chosen dual norm on
weights.  Take $Y$ to be a standard Gaussian for this inner product.
The Gaussian identity
\[
 \mathbb E\exp(t\mu(Y))=\exp(t^2\|\mu\|^2/2)
\]
shows that expectation of a character at $\exp(tY)$ is unaffected by
folding its monomials into the dominant chamber.  Thus the coefficient
of $t^{2j}$ in the expectation of the polynomial inside the fold in
\eqref{eq:char-row} equals $M_j(R_S)/(2^j j!)$.

Both $S$ and the grade-one product are $W_L$-invariant.
By the Weyl denominator identity we may average the remaining factor
in this expectation, replacing it by
\[
 \frac1{|W_L|}\sum_{w\in W_L} w\prod_{\alpha\in\Phi_0}(1-e^\alpha)
  =\frac1{|W_L|}\prod_{\alpha\in\Phi_0}
          (1-e^\alpha)(1-e^{-\alpha}).
\]
Put $\Delta(Y)=\prod_{\alpha\in\Phi_0}\alpha(Y)$ and
$D(Y)=\operatorname{ad}(Y)|_{\mathfrak g(1)}$.
The products now vanish to order at least $2m+2d$, and
\begin{equation}\label{eq:char-gaussian}
 \frac{M_k(R_S)}{2^k k!}
  =\frac{(-1)^m\dim S}{|W_L|}
      \mathbb E\bigl[\Delta(Y)^2\det D(Y)\bigr].
\end{equation}
By the Weyl integration formula on the Lie algebra of $L\cap K$,
the expectation on the right is
$\mathbb E[\Delta(Y)^2]\,\mathbb E[\det D(Z)]$,
where $Z$ is a standard Gaussian on
$i\operatorname{Lie}(L\cap K)$ for $B$.  Indeed the Jacobian on the
Cartan subalgebra is proportional to $\Delta^2$, and integrating the
constant function one fixes the normalization.

We show that $(-1)^d\mathbb E[\det D(Z)]>0$.  For $d=0$ the
determinant is one.  Otherwise put $U=\mathfrak g(1)$ and let
$b:\bigwedge^2U\to\mathfrak g(2)$ be the bracket.  Write $\sigma$
for compact conjugation.  It sends $\mathfrak g(j)$ to
$\mathfrak g(-j)$ since the differential of $h$ belongs to
$i\operatorname{Lie}(T\cap K)$.  Use the Hermitian inner product
$(x,z)=-B(x,\sigma z)$.  For a $B$-orthonormal real basis $Z_a$ of
$i\operatorname{Lie}(L\cap K)$ put $D_a=D(Z_a)$.  On $\bigwedge^2 U$
we have
\begin{equation}\label{eq:char-bracket-square}
               \sum_a \bigwedge^2 D_a=-b^*b .
\end{equation}
Indeed $[x,\sigma z]\in\mathfrak g(0)$ and the $Z_a$ give a complex
orthonormal basis there for $B$.  The matrix entry on $x\wedge y$
and $z\wedge w$ of the left side is therefore
\begin{align*}
 &B([x,\sigma z],[y,\sigma w])-B([x,\sigma w],[y,\sigma z])\\
 &\hspace{2em}= B([x,y],[\sigma z,\sigma w])
        =-([x,y],[z,w]),
\end{align*}
by invariance and the Jacobi identity.

Identify exterior powers isometrically with alternating tensors, and
let $\Omega$ be a unit vector in $\bigwedge^{2d}U$.  Then
\[
 \det D(Z)=\bigl(D(Z)^{\otimes 2d}\Omega,\Omega\bigr).
\]
The Gaussian expectation sums over pairings of the $2d$ tensor
positions.  This follows by differentiating the Gaussian generating
function $\exp(\sum_a t_a^2/2)$ for the coordinates of $Z$.
Every pairing contributes the same scalar, since permuting the
positions gives the same sign on both copies of $\Omega$.
For the consecutive pairing, view $\Omega$ as an element of
$(\bigwedge^2U)^{\otimes d}$, since it is alternating within each pair.
On each factor $\sum_a D_a\otimes D_a$ acts by
\eqref{eq:char-bracket-square}.
Thus
\[
 \mathbb E[\det D(Z)]
     =(-1)^d(2d-1)!!\,\|b^{\otimes d}\Omega\|^2 .
\]
Finally, the functional $B(f,-)$ on $\mathfrak g(2)$ pulls back
along $b$ to the alternating form $B([f,x],y)$ on $U$.
It is nondegenerate since $\operatorname{ad} f$ maps
$\mathfrak g(1)$ isomorphically to $\mathfrak g(-1)$.
Pairing $b^{\otimes d}\Omega$ with $B(f,-)^{\otimes d}$ therefore
gives a nonzero multiple of the top exterior power of this form
evaluated on $\Omega$.  This proves the strict sign and, by
\eqref{eq:char-gaussian}, the proposition.
\end{proof}

\subsection{Streaming large Weyl sums}
Weyl symmetry saves work in the graded inverse calculation.  Store a coefficient
of $v^je^\mu$ once per orbit $W\mu$.  At $t=1$ multiply it by
$|W|/|\operatorname{Stab}_W(\mu)|$.  Once the grading $a$ of
\eqref{eq:char-fibre} is known, the only required orbit weights are
$x\in W\mu$ with $\langle x,h\rangle=a-j$.  Starting at the
antidominant endpoint, apply simple reflections at negative pairings.
Every orbit weight occurs on such a path, by reversing a path into
the antidominant chamber, and $\langle x,h\rangle$ increases weakly
at each step.  Thus one may stop above the greatest needed level.
If $a$ is determined by direct Laurent specialization, that first
calculation can likewise use orbit-level counts.

For a canonical column, the calculation of $E_{w_0\lambda}$ in
\eqref{eq:char-bar} can be organized by increasing
$\langle\eta,2\rho^\vee\rangle$.  Collect the incoming coefficient
polynomial at $\eta$ before processing it.  In
\eqref{eq:char-straighten} every successor has the form
$\eta+j\alpha_i$ with $j>0$, and its height rises by $2j$.
Thus no processed weight can receive another contribution.  Discard its
coefficient after distributing it.  Save the resulting dominant bar
column for reuse during elimination.

Consider also an ordinary pivot $\lambda$ whose simple-coroot pairings
are all at least two.  With $\nu=\lambda-2\rho$, the simple is the
bundle $V_\nu$ at the origin, as predicted in \cite[\S4.3]{Ostrik}.
Indeed the zero-section Koszul
calculation gives the ordinary class of that bundle by folding
$e^\nu\prod_{\alpha>0}(1-e^\alpha)$, up to a global sign.  The Weyl
denominator writes its leading-coefficient-one version as
\[
       \sum_{w\in W}(-1)^{\ell(w)}
           E_{\operatorname{dom}(\lambda-\rho+w\rho)}\big|_{v=1}.
\]
The term $\lambda$ is uniquely largest in norm: $\lambda-\rho$ is
strictly dominant.  Triangularity and restriction to the origin
identify the simple as claimed.
One can subtract this column lazily.  Give each $y=w\rho$ other than
$\rho$ the parent $s_i y$, where $i$ is the first negative simple
coordinate of $y$ in the fixed node numbering.  This defines a tree
with root $\rho$ since length decreases by one when passing to a
parent.  Along an edge from a parent $y$ to its child $s_i y$,
$\langle y,\alpha_i^\vee\rangle>0$ and the decrease in squared norm
of $\lambda-\rho+y$ is
\[
   2\langle y,\alpha_i^\vee\rangle(\lambda-\rho,\alpha_i)>0 .
\]
Maintain the children of already visited terms in the residual priority
queue with the ordinary pivots, processing all denominator events at
the current norm before selecting its pivots.  Every deferred
descendant has strictly lower norm.  Thus each pivot coefficient agrees
with the full subtraction, while the required open constituent can be
found before the entire tree has been visited.

\subsection{Bounds at fixed root datum}
For supplied torus Laurent polynomials or signed lists of Levi highest
weights, fix the root datum and write
$M=1+\max_\mu\max_i|\langle\mu,\alpha_i^\vee\rangle|$ over input
weights.  The forward and inverse procedures use a number of bit
operations polynomial in $M$, the sparse input length, and the bit
lengths of the input coefficients.  The exponent and constants can
depend on the root datum.  The conversion from polynomial matrix data
in Lemma~\ref{lem:char-lift} has a separate termination proof.

Indeed, all initial ordinary-row indices have norm $O_G(M)$ by
\eqref{eq:char-row} and Proposition~\ref{prop:char-compact}.
The relevant Weyl polytopes contain $O_G(M^r)$ lattice points.
For a direct bound on the straightening recursion observe that every
edge in \eqref{eq:char-straighten} increases the integral height
$\langle\eta,2\rho^\vee\rangle$ by at least two.  The height range
in the polytope is $O_G(M)$.  Each node creates at most three
successors and each coefficient acquires at most one additional
power of $q$.  Thus each bar column has absolute coefficient sum
at most $3^{O_G(M)}$ and exponents of absolute value $O_G(M)$.
Memoization uses one result per lattice point.

In bar correction, taking the negative part and inverting $v$ can
only decrease or preserve both bounds.  Propagating a coefficient
to lower indices multiplies its absolute sum by at most the bound
for a bar column and adds at most $O_G(M)$ to its exponent bound.
Since a strictly descending dominance chain has length $O_G(M)$,
summing absolute contributions by path length gives bounds
$3^{O_G(M^2)}$ and $O_G(M^2)$ for a canonical column.  Ordinary
elimination along such chains therefore increases the bit length
of the initial row's absolute coefficient sum by at most $O_G(M^3)$.
Each pivot index is processed at most once in a given elimination.

For \eqref{eq:char-ambient}, the flag Weyl character formula can be
computed by divided differences along a reduced word.  The operators
on monomials are sums on single root strings.  The number of these
operators, of factors in the exterior product and of candidate triples
is fixed.  Each string has length $O_G(M)$ and all intermediate
exponents have norm $O_G(M)$.  The remaining Laurent polynomial
operations and the extraction of a zero order therefore have polynomial
bit cost under these parameters.  A binary coordinate of length
$\ell$ can make $M$ of order $2^\ell$.

\section{Exceptional weight tables and their calculation}\label{app:exc-finite}
All weights in this appendix are Bourbaki Dynkin labels.  Thus a word such
as $10000001$ in a weight column means $\omega_1+\omega_8$.  The same word
in a characteristic column $h$ specifies the values of the simple
\emph{roots} on a cocharacter.  These are different types of data.

\subsection{The trivial bundle on every orbit}
For $h$ the Dynkin characteristic, let $R_j=\{\alpha\in\Phi^+:
\alpha(h)=j\}$.  McGovern's formula~\cite[Theorem~3.1 and
Corollary~3.2]{McGovern}, in the form used by Chmutova and
Ostrik~\cite[\S2.3]{CO}, gives the index of the trivial fibre as the leading
dominant exponent of the ordinary folded polynomial
\begin{equation}\label{eq:exc-trivial}
 \operatorname{fold}\prod_{\alpha\in R_0\cup R_1}(1-e^\alpha).
\end{equation}
One multiplies first and then folds. In this case the row itself,
up to shift, represents a simple class. Indeed, the normalization of
the orbit closure has rational singularities, so the derived pushforward
of the structure sheaf on the Dynkin resolution is the ordinary direct
image of the structure sheaf of the orbit~\cite[\S3.1]{CO}. This is
the coherent intermediate extension up to shift by
\cite[Remark~11, equation~(33)]{Bez}. Thus the leading exponent
dominates every other surviving exponent. For an even diagram the answer
is $\operatorname{dom}(2\rho_0)$ by the Levi Weyl denominator, a
special case of the Richardson calculation in~\cite[\S3.1]{CO}.
For example, the $E_8(a_6)$ diagram $00020020$ has grade-zero Levi
$A_2^2 A_1^2$.  Its eight positive Levi roots sum to $(2,1,2,0,2,2,0,1)$
in \emph{simple-root} coordinates.  The dominant conjugate has Dynkin
labels $00001000$. Wong's table gives this same weight $\omega_5$ for
$\Psi(E_8(a_6),(3))$~\cite[p.~1099]{Wong}. The entry $01100011$ for this
characteristic in the arXiv version of~\cite[p.~19]{CO} is inconsistent
with the Levi calculation. With roots of
squared length two, the sum of the eight roots has squared norm $20$,
whereas $01100011$ has squared norm $98$.

The following smaller polynomial calculation reproduces all the entries
and is convenient in $E_8$.  Let $W_0$ be the Weyl stabilizer of $h$.
Symmetrizing over $W_0$ replaces the grade-zero product by
$\prod_{\alpha\in R_0}(1-e^{\alpha})(1-e^{-\alpha})$, since $W_0$
fixes the grade-one product and the Weyl denominator is alternating.
The full Weyl sum therefore consists of one product per distinct conjugate
$h'\in Wh$.  Weyl symmetrization multiplies the coefficient of a dominant
index in the fold by its Weyl stabilizer order.  It preserves its vanishing
and its place in the dominance order.

Write $\operatorname{ht}(\sum_i b_i\alpha_i)=\sum_i b_i$.  For each $h'$
form the positive-root sum $b=\sum_{\delta>0,\ \delta(h')=0,1}\delta$,
let $s$ be $(-1)$ to the number of summands, and take
$m_\delta=2,1,0$ according as $\delta(h')=0$, $|\delta(h')|=1$, or
$|\delta(h')|>1$.  The product in this summand is
$s e^b\prod_{\delta>0}(1-e^{-\delta})^{m_\delta}$.  Put
\[
 P(z)=s\prod_{\delta>0}(1-z^{\operatorname{ht}(\delta)})^{m_\delta}.
\]
Specialization $e^u\mapsto t^{\operatorname{ht}(u)}$ gives
$t^{\operatorname{ht}(b)}P(t^{-1})$.  Applying the vector of logarithmic
derivatives with respect to the simple-root variables gives the same
leading power times
\[
 b P(z)+P(z)\sum_{\delta>0}m_\delta\delta
      \frac{z^{\operatorname{ht}(\delta)}}{1-z^{\operatorname{ht}(\delta)}}.
\]
This follows by logarithmic differentiation before specialization.
Sum the scalar and vector expressions over $h'$.  In the highest nonzero
degree the scalar is $c\ne0$ and the vector is $c\lambda$ in simple-root
coordinates: the height is strictly dominant, so the leading term in
\eqref{eq:exc-trivial} is the unique maximizer even after Weyl
symmetrization.  Divide by $c$ and convert to Dynkin labels.  It suffices
to expand downward from the largest raw height through depths
$0,1,3,7,\ldots$ until a nonzero layer survives.  This is finite, and
the partial products can be truncated at the current depth at every
stage.

One can visit the characteristics without storing a list of them.
Give each nondominant $h'$ the parent $s_i h'$ for its first negative
simple-root value. Repeatedly passing to the parent reaches $h$,
since each step increases the pairing with $\rho$. To traverse the
tree from $h$, try the reflections at positive simple-root values and
keep precisely the children for which the parent rule reverses that
step. On such an edge,
\[
 b(s_i h')=s_i b(h')+\mathbf1_{\{\alpha_i(h')=1\}}\alpha_i ,
\]
since $s_i$ permutes the positive roots other than $\alpha_i$.
A first pass finds the maximum raw height. In each subsequent pass one
forms products only for the characteristics within the current depth
of this maximum. For the minimal $E_8$ orbit one visits $240$ characteristics,
although the unsymmetrized product contains $119$ binomials.

The next tables give the input characteristic, the Bala--Carter name, and
the output of this calculation.  The type counts are $5,16,21,45,70$.
Compare the exceptional tables of Chmutova and
Ostrik~\cite[pp.~16--20]{CO}, which leave some weights blank and
mark some predictions with a question mark.
The characteristic and naming data follow the
\href{https://github.com/jeffreyadams/atlasofliegroups/blob/936c9b4ac949cf5955537f8dbd23bbf173586ad5/atlas-scripts/exceptionalNilpotentData.at}{Atlas of Lie Groups and Representations}.
The tables also give the inverse on their images.  The characteristic
column permits independent evaluation of \eqref{eq:exc-trivial} from the
Cartan matrix.

\begin{table}[htbp]\centering\small
\caption{Trivial bundles in $G_{2}$.}
\begin{tabular}{@{}lll@{\qquad}lll@{}}\toprule
Orbit & $h$ & $\lambda$ & Orbit & $h$ & $\lambda$ \\ \midrule
$0$ & $\mathtt{00}$ & $\mathtt{22}$ & $G_{2}(a_{1})$ & $\mathtt{02}$ & $\mathtt{10}$\\
$A_{1}$ & $\mathtt{01}$ & $\mathtt{30}$ & $G_{2}$ & $\mathtt{22}$ & $\mathtt{00}$\\
$\widetilde{A}_{1}$ & $\mathtt{10}$ & $\mathtt{11}$ &  & & \\
\bottomrule\end{tabular}\end{table}

\begin{table}[htbp]\centering\small
\caption{Trivial bundles in $F_{4}$.}
\begin{tabular}{@{}lll@{\qquad}lll@{}}\toprule
Orbit & $h$ & $\lambda$ & Orbit & $h$ & $\lambda$ \\ \midrule
$0$ & $\mathtt{0000}$ & $\mathtt{2222}$ & $\widetilde{A}_{2}+A_{1}$ & $\mathtt{0101}$ & $\mathtt{0110}$\\
$A_{1}$ & $\mathtt{1000}$ & $\mathtt{1122}$ & $C_{3}(a_{1})$ & $\mathtt{1010}$ & $\mathtt{1100}$\\
$\widetilde{A}_{1}$ & $\mathtt{0001}$ & $\mathtt{2103}$ & $F_{4}(a_{3})$ & $\mathtt{0200}$ & $\mathtt{0100}$\\
$A_{1}+\widetilde{A}_{1}$ & $\mathtt{0100}$ & $\mathtt{2020}$ & $B_{3}$ & $\mathtt{2200}$ & $\mathtt{0002}$\\
$A_{2}$ & $\mathtt{2000}$ & $\mathtt{0022}$ & $C_{3}$ & $\mathtt{1012}$ & $\mathtt{2000}$\\
$\widetilde{A}_{2}$ & $\mathtt{0002}$ & $\mathtt{2101}$ & $F_{4}(a_{2})$ & $\mathtt{0202}$ & $\mathtt{0010}$\\
$A_{2}+\widetilde{A}_{1}$ & $\mathtt{0010}$ & $\mathtt{0021}$ & $F_{4}(a_{1})$ & $\mathtt{2202}$ & $\mathtt{0001}$\\
$B_{2}$ & $\mathtt{2001}$ & $\mathtt{1003}$ & $F_{4}$ & $\mathtt{2222}$ & $\mathtt{0000}$\\
\bottomrule\end{tabular}\end{table}

\begin{table}[htbp]\centering\small
\caption{Trivial bundles in $E_{6}$.}
\begin{tabular}{@{}lll@{\qquad}lll@{}}\toprule
Orbit & $h$ & $\lambda$ & Orbit & $h$ & $\lambda$ \\ \midrule
$0$ & $\mathtt{000000}$ & $\mathtt{222222}$ & $D_{4}(a_{1})$ & $\mathtt{000200}$ & $\mathtt{100101}$\\
$A_{1}$ & $\mathtt{010000}$ & $\mathtt{222022}$ & $A_{4}$ & $\mathtt{220002}$ & $\mathtt{120001}$\\
$2A_{1}$ & $\mathtt{100001}$ & $\mathtt{220202}$ & $D_{4}$ & $\mathtt{020200}$ & $\mathtt{200002}$\\
$3A_{1}$ & $\mathtt{000100}$ & $\mathtt{111111}$ & $A_{4}+A_{1}$ & $\mathtt{111011}$ & $\mathtt{001010}$\\
$A_{2}$ & $\mathtt{020000}$ & $\mathtt{211012}$ & $A_{5}$ & $\mathtt{211012}$ & $\mathtt{010100}$\\
$A_{2}+A_{1}$ & $\mathtt{110001}$ & $\mathtt{121011}$ & $D_{5}(a_{1})$ & $\mathtt{121011}$ & $\mathtt{110001}$\\
$2A_{2}$ & $\mathtt{200002}$ & $\mathtt{020200}$ & $E_{6}(a_{3})$ & $\mathtt{200202}$ & $\mathtt{000100}$\\
$A_{2}+2A_{1}$ & $\mathtt{001010}$ & $\mathtt{111011}$ & $D_{5}$ & $\mathtt{220202}$ & $\mathtt{100001}$\\
$A_{3}$ & $\mathtt{120001}$ & $\mathtt{220002}$ & $E_{6}(a_{1})$ & $\mathtt{222022}$ & $\mathtt{010000}$\\
$2A_{2}+A_{1}$ & $\mathtt{100101}$ & $\mathtt{001110}$ & $E_{6}$ & $\mathtt{222222}$ & $\mathtt{000000}$\\
$A_{3}+A_{1}$ & $\mathtt{011010}$ & $\mathtt{110101}$ &  & & \\
\bottomrule\end{tabular}\end{table}

\begin{table}[htbp]\centering\small
\caption{Trivial bundles in $E_{7}$.}
\begin{tabular}{@{}lll@{\qquad}lll@{}}\toprule
Orbit & $h$ & $\lambda$ & Orbit & $h$ & $\lambda$ \\ \midrule
$0$ & $\mathtt{0000000}$ & $\mathtt{2222222}$ & $D_{4}(a_{1})+A_{1}$ & $\mathtt{0110001}$ & $\mathtt{1001020}$\\
$A_{1}$ & $\mathtt{1000000}$ & $\mathtt{2220222}$ & $A_{3}+A_{2}$ & $\mathtt{0001010}$ & $\mathtt{2000200}$\\
$2A_{1}$ & $\mathtt{0000010}$ & $\mathtt{2220202}$ & $A_{4}$ & $\mathtt{2000020}$ & $\mathtt{2110001}$\\
$(3A_{1})''$ & $\mathtt{0000002}$ & $\mathtt{2022020}$ & $A_{3}+A_{2}+A_{1}$ & $\mathtt{0000200}$ & $\mathtt{0002000}$\\
$(3A_{1})'$ & $\mathtt{0010000}$ & $\mathtt{1111112}$ & $(A_{5})''$ & $\mathtt{2000022}$ & $\mathtt{2020000}$\\
$A_{2}$ & $\mathtt{2000000}$ & $\mathtt{2110122}$ & $D_{4}+A_{1}$ & $\mathtt{2110001}$ & $\mathtt{1010020}$\\
$4A_{1}$ & $\mathtt{0100001}$ & $\mathtt{1012020}$ & $A_{4}+A_{1}$ & $\mathtt{1001010}$ & $\mathtt{1001010}$\\
$A_{2}+A_{1}$ & $\mathtt{1000010}$ & $\mathtt{2110120}$ & $D_{5}(a_{1})$ & $\mathtt{2001010}$ & $\mathtt{2000020}$\\
$A_{2}+2A_{1}$ & $\mathtt{0001000}$ & $\mathtt{2002002}$ & $A_{4}+A_{2}$ & $\mathtt{0002000}$ & $\mathtt{0000200}$\\
$A_{3}$ & $\mathtt{2000010}$ & $\mathtt{2110102}$ & $(A_{5})'$ & $\mathtt{1001020}$ & $\mathtt{1100100}$\\
$2A_{2}$ & $\mathtt{0000020}$ & $\mathtt{2110110}$ & $(A_{5}+A_{1})''$ & $\mathtt{1001012}$ & $\mathtt{0011000}$\\
$A_{2}+3A_{1}$ & $\mathtt{0200000}$ & $\mathtt{0002020}$ & $D_{5}(a_{1})+A_{1}$ & $\mathtt{2000200}$ & $\mathtt{0001010}$\\
$(A_{3}+A_{1})''$ & $\mathtt{2000002}$ & $\mathtt{2020020}$ & $D_{6}(a_{2})$ & $\mathtt{0110102}$ & $\mathtt{1010010}$\\
$2A_{2}+A_{1}$ & $\mathtt{0010010}$ & $\mathtt{0011101}$ & $E_{6}(a_{3})$ & $\mathtt{0020020}$ & $\mathtt{1000101}$\\
$(A_{3}+A_{1})'$ & $\mathtt{1001000}$ & $\mathtt{1101011}$ & $D_{5}$ & $\mathtt{2020020}$ & $\mathtt{2000002}$\\
$D_{4}(a_{1})$ & $\mathtt{0020000}$ & $\mathtt{1001012}$ & $E_{7}(a_{5})$ & $\mathtt{0002002}$ & $\mathtt{0010010}$\\
$A_{3}+2A_{1}$ & $\mathtt{1000101}$ & $\mathtt{1011010}$ & $A_{6}$ & $\mathtt{0002020}$ & $\mathtt{0200000}$\\
$D_{4}$ & $\mathtt{2020000}$ & $\mathtt{2000022}$ & $D_{5}+A_{1}$ & $\mathtt{2110110}$ & $\mathtt{0000020}$\\
\bottomrule\end{tabular}\end{table}

\begin{table}[htbp]\centering\small
\caption{Trivial bundles in $E_{7}$ (continued).}
\begin{tabular}{@{}lll@{\qquad}lll@{}}\toprule
Orbit & $h$ & $\lambda$ & Orbit & $h$ & $\lambda$ \\ \midrule
$D_{6}(a_{1})$ & $\mathtt{2110102}$ & $\mathtt{2000010}$ & $E_{7}(a_{3})$ & $\mathtt{2002022}$ & $\mathtt{0010000}$\\
$E_{7}(a_{4})$ & $\mathtt{2002002}$ & $\mathtt{0001000}$ & $E_{7}(a_{2})$ & $\mathtt{2220202}$ & $\mathtt{0000010}$\\
$D_{6}$ & $\mathtt{2110122}$ & $\mathtt{1010000}$ & $E_{7}(a_{1})$ & $\mathtt{2220222}$ & $\mathtt{1000000}$\\
$E_{6}(a_{1})$ & $\mathtt{2002020}$ & $\mathtt{0100001}$ & $E_{7}$ & $\mathtt{2222222}$ & $\mathtt{0000000}$\\
$E_{6}$ & $\mathtt{2022020}$ & $\mathtt{0000002}$ &  & & \\
\bottomrule\end{tabular}\end{table}

\begin{table}[htbp]\centering\small
\caption{Trivial bundles in $E_{8}$.}
\begin{tabular}{@{}lll@{\qquad}lll@{}}\toprule
Orbit & $h$ & $\lambda$ & Orbit & $h$ & $\lambda$ \\ \midrule
$0$ & $\mathtt{00000000}$ & $\mathtt{22222222}$ & $A_{3}+A_{2}$ & $\mathtt{10000100}$ & $\mathtt{20002002}$\\
$A_{1}$ & $\mathtt{00000001}$ & $\mathtt{22202222}$ & $A_{4}$ & $\mathtt{20000002}$ & $\mathtt{21100012}$\\
$2A_{1}$ & $\mathtt{10000000}$ & $\mathtt{22202022}$ & $A_{3}+A_{2}+A_{1}$ & $\mathtt{00010000}$ & $\mathtt{10010111}$\\
$3A_{1}$ & $\mathtt{00000010}$ & $\mathtt{11111122}$ & $D_{4}+A_{1}$ & $\mathtt{01000012}$ & $\mathtt{20000211}$\\
$A_{2}$ & $\mathtt{00000002}$ & $\mathtt{21101222}$ & $D_{4}(a_{1})+A_{2}$ & $\mathtt{02000000}$ & $\mathtt{10010110}$\\
$4A_{1}$ & $\mathtt{01000000}$ & $\mathtt{11111111}$ & $A_{4}+A_{1}$ & $\mathtt{10000101}$ & $\mathtt{11100012}$\\
$A_{2}+A_{1}$ & $\mathtt{10000001}$ & $\mathtt{20020202}$ & $2A_{3}$ & $\mathtt{10001000}$ & $\mathtt{11001100}$\\
$A_{2}+2A_{1}$ & $\mathtt{00000100}$ & $\mathtt{20020022}$ & $D_{5}(a_{1})$ & $\mathtt{10000102}$ & $\mathtt{20001012}$\\
$A_{3}$ & $\mathtt{10000002}$ & $\mathtt{21101022}$ & $A_{4}+2A_{1}$ & $\mathtt{00010001}$ & $\mathtt{10010101}$\\
$A_{2}+3A_{1}$ & $\mathtt{00100000}$ & $\mathtt{11101111}$ & $A_{4}+A_{2}$ & $\mathtt{00000200}$ & $\mathtt{00002002}$\\
$2A_{2}$ & $\mathtt{20000000}$ & $\mathtt{21101101}$ & $A_{5}$ & $\mathtt{20000101}$ & $\mathtt{11001002}$\\
$2A_{2}+A_{1}$ & $\mathtt{10000010}$ & $\mathtt{00111012}$ & $D_{5}(a_{1})+A_{1}$ & $\mathtt{00010002}$ & $\mathtt{00010102}$\\
$A_{3}+A_{1}$ & $\mathtt{00000101}$ & $\mathtt{11010112}$ & $A_{4}+A_{2}+A_{1}$ & $\mathtt{00100100}$ & $\mathtt{10010100}$\\
$D_{4}(a_{1})$ & $\mathtt{00000020}$ & $\mathtt{10010122}$ & $D_{4}+A_{2}$ & $\mathtt{02000002}$ & $\mathtt{20000200}$\\
$D_{4}$ & $\mathtt{00000022}$ & $\mathtt{20000222}$ & $E_{6}(a_{3})$ & $\mathtt{20000020}$ & $\mathtt{10001012}$\\
$2A_{2}+2A_{1}$ & $\mathtt{00001000}$ & $\mathtt{00020110}$ & $D_{5}$ & $\mathtt{20000022}$ & $\mathtt{20000022}$\\
$A_{3}+2A_{1}$ & $\mathtt{00100001}$ & $\mathtt{11101011}$ & $A_{4}+A_{3}$ & $\mathtt{00010010}$ & $\mathtt{00011000}$\\
$D_{4}(a_{1})+A_{1}$ & $\mathtt{01000010}$ & $\mathtt{00020020}$ & $A_{5}+A_{1}$ & $\mathtt{10010001}$ & $\mathtt{01100100}$\\
\bottomrule\end{tabular}\end{table}

\begin{table}[htbp]\centering\small
\caption{Trivial bundles in $E_{8}$ (continued).}
\begin{tabular}{@{}lll@{\qquad}lll@{}}\toprule
Orbit & $h$ & $\lambda$ & Orbit & $h$ & $\lambda$ \\ \midrule
$D_{5}(a_{1})+A_{2}$ & $\mathtt{00100101}$ & $\mathtt{10001100}$ & $E_{7}(a_{3})$ & $\mathtt{20010102}$ & $\mathtt{20000002}$\\
$D_{6}(a_{2})$ & $\mathtt{01100010}$ & $\mathtt{11100001}$ & $E_{8}(b_{6})$ & $\mathtt{00020002}$ & $\mathtt{00010000}$\\
$E_{6}(a_{3})+A_{1}$ & $\mathtt{10001010}$ & $\mathtt{00100110}$ & $D_{7}(a_{1})$ & $\mathtt{20002002}$ & $\mathtt{10000100}$\\
$E_{7}(a_{5})$ & $\mathtt{00010100}$ & $\mathtt{00010011}$ & $E_{6}+A_{1}$ & $\mathtt{10010122}$ & $\mathtt{00000110}$\\
$D_{5}+A_{1}$ & $\mathtt{10001012}$ & $\mathtt{10000111}$ & $E_{7}(a_{2})$ & $\mathtt{01101022}$ & $\mathtt{10000011}$\\
$E_{8}(a_{7})$ & $\mathtt{00002000}$ & $\mathtt{00010010}$ & $E_{8}(a_{6})$ & $\mathtt{00020020}$ & $\mathtt{00001000}$\\
$A_{6}$ & $\mathtt{20000200}$ & $\mathtt{02000002}$ & $D_{7}$ & $\mathtt{21101101}$ & $\mathtt{11000000}$\\
$D_{6}(a_{1})$ & $\mathtt{01100012}$ & $\mathtt{20000101}$ & $E_{8}(b_{5})$ & $\mathtt{00020022}$ & $\mathtt{10000010}$\\
$A_{6}+A_{1}$ & $\mathtt{10010100}$ & $\mathtt{00100100}$ & $E_{7}(a_{1})$ & $\mathtt{21101022}$ & $\mathtt{10000002}$\\
$E_{7}(a_{4})$ & $\mathtt{00010102}$ & $\mathtt{00010002}$ & $E_{8}(a_{5})$ & $\mathtt{20020020}$ & $\mathtt{00100000}$\\
$E_{6}(a_{1})$ & $\mathtt{20000202}$ & $\mathtt{01000012}$ & $E_{8}(b_{4})$ & $\mathtt{20020022}$ & $\mathtt{00000100}$\\
$D_{5}+A_{2}$ & $\mathtt{00002002}$ & $\mathtt{00000200}$ & $E_{7}$ & $\mathtt{21101222}$ & $\mathtt{00000011}$\\
$D_{6}$ & $\mathtt{21100012}$ & $\mathtt{20000011}$ & $E_{8}(a_{4})$ & $\mathtt{20020202}$ & $\mathtt{01000000}$\\
$E_{6}$ & $\mathtt{20000222}$ & $\mathtt{00000022}$ & $E_{8}(a_{3})$ & $\mathtt{20020222}$ & $\mathtt{00000010}$\\
$D_{7}(a_{2})$ & $\mathtt{10010101}$ & $\mathtt{10001000}$ & $E_{8}(a_{2})$ & $\mathtt{22202022}$ & $\mathtt{10000000}$\\
$A_{7}$ & $\mathtt{10010110}$ & $\mathtt{01000100}$ & $E_{8}(a_{1})$ & $\mathtt{22202222}$ & $\mathtt{00000001}$\\
$E_{6}(a_{1})+A_{1}$ & $\mathtt{10010102}$ & $\mathtt{10000101}$ & $E_{8}$ & $\mathtt{22222222}$ & $\mathtt{00000000}$\\
\bottomrule\end{tabular}\end{table}

\clearpage
\subsection{Finite component characters}
Here a local system means an irreducible fibre on which the identity
component of the full stabilizer acts trivially.  The component groups
refer to the adjoint group unless a central character is specified.
Sommers's lifting theorem and tables~\cite[Theorem~1.1 and \S\S2.1--2.2]{Sommers}
give irreducible Dynkin-Levi lifts for all these inputs.  As a recipe for
checking each row, let $I=\{i:h_i=0\}$ and let $\eta$ be the displayed
lift.  Compute
\[
 B_{h,\eta}=\operatorname{fold}\left(e^\eta
  \prod_{\alpha\in R_0}(1-e^\alpha)
  \prod_{\alpha\in R_1}(1-e^{-\alpha})\right).
\]
The elimination of Theorem~\ref{thm:universal-forward} on this finite row,
testing the support of each nonzero canonical coefficient against the
dimension $\dim\mathfrak g-\dim\mathfrak g(0)-\dim\mathfrak g(1)$,
returns the desired weight.  In the inverse computation the same
candidate has its full trace read at the fixed identity grading in
Theorem~\ref{thm:universal-inverse}.

\paragraph{All $26$ local systems in $F_4$.}
Achar's thesis~\cite[Table~B.4, p.~70]{AcharThesis} lists all $26$
inputs. We obtain the same weights in $25$ cases. His $S_4$-modules
$\tau,\eta,\sigma,\eta\otimes\varepsilon,\varepsilon$ have Specht
labels $(4),(3,1),(2,2),(2,1,1),(1^4)$ by their Levi lifts.
For the trivial fibre on
$A_2+\widetilde A_1$ he gives $1101$. Our answer $0021$ agrees with
Chmutova and Ostrik~\cite[p.~16]{CO}. Here $h=0010$, and $R_0\cup R_1$
consists of the positive roots with third simple-root coefficient
at most one. There are four of grade zero and six of grade one.
For each subset $S$ of these ten roots, fold its sum to a dominant
weight $\lambda$. The complete list at squared norm at least $38$,
with short roots of squared length two, is
\[
\begin{array}{c|rrrr}
 \lambda&1101&2002&2010&0021\\\hline
 \|\lambda\|^2&42&40&38&38\\
 \sum_{S:\,\dom(\sum S)=\lambda}t^{|S|}
 &t^7+t^8&t^6+t^7&t^5+2t^6+t^7&t^7
\end{array}
\]
At $t=-1$ only $0021$ survives in this range, with coefficient $-1$.

The $16$ trivial fibres appear above.  Six further fibres are signs of
groups of order two.  The last four are the nontrivial $S_4$ fibres
on $F_4(a_3)$ of \eqref{eq:exc-f4}.  The Levi lifts for these four in
the order $(3,1),(2,2),(2,1,1),(1^4)$ are
$\omega_4,\omega_1,\omega_3,\omega_2$, respectively. The subregular
indices $\omega_4,\omega_1$ for the trivial and sign fibres also
follow from Ostrik's calculation~\cite[\S4.6]{Ostrik}.
\[
\begin{array}{c|c|l}
 \mathcal O&\text{Levi lift of sign}&\gamma(\mathcal O,\varepsilon)\\\hline
 \widetilde A_1&\omega_4&2\omega_1+2\omega_3+2\omega_4\\
 A_2&\omega_1&\omega_1+\omega_2+2\omega_4\\
 B_2&\omega_4&\omega_2+2\omega_4\\
 C_3(a_1)&\omega_3&\omega_1+\omega_3+\omega_4\\
 F_4(a_2)&\omega_2&\omega_1+\omega_4\\
 F_4(a_1)&\omega_4&\omega_1
\end{array}
\]
For the transposition test in \eqref{eq:exc-f4}, choose $e$ to be the sum
of root vectors at the following positive roots in simple-root coordinates.
The same open Dynkin-Levi orbit contains both representatives.
\[
\begin{array}{c|c|c}
 \text{support}& (\omega_i(t))_{1\le i\le4}&
 (\chi_{(4)},\chi_{(3,1)},\chi_{(2,2)},\chi_{(2,1,1)},\chi_{(1^4)})(t)\\\hline
 0100,0110,0122,1121 &(+,-,-,-)&(1,1,0,-1,-1)\\
 0100,0110,1120,1122 &(+,+,-,+)&(1,-1,2,-1,1)
\end{array}
\]
To verify openness, quotient the derivative $[\mathfrak g(0),e]$
by the four displayed root lines; their spanning follows from the
independence of the support roots and the Cartan action.  Index the
remaining matrix by degree-zero roots $a$ and the remaining degree-two
roots $b$.  Its entry is nonzero exactly for $b-a$ in the support.
Sort the roots in each index set lexicographically by simple-root
coordinates.  The eight allowed column sets in the first matrix are
$3,15,6,37,18,2,13,458$, where a word gives the allowed column numbers
in that row.  In the second they are $24,7,6,8,18,2,13,56$.
The unique perfect matchings, in row order, are $35678214$
and $47681235$.  This gives full rank independently of the
root vector normalization.  Each support root takes value $1$ at its
specified torus element.  Thus $t$ belongs to the triple centralizer.
The lifts just listed are zero or minuscule on the derived Levi, so their
traces can also be computed by the finite sums
$\sum_{u\in W_I\eta}\prod_i\omega_i(t)^{u_i}$.  These give the last
column and distinguish the two involutions.

\paragraph{Seven fibres on $E_8(a_7)$.}
Here $h=00002000$ and the reductive stabilizer is $S_5$. The lifts
distinguish representations of equal dimension. All seven weights agree
with Wong's $\Psi$~\cite[pp.~1099--1100]{Wong}, whose horizontal
nodes run $8,7,6,5,4,3,1$ from left to right.
\[
\begin{array}{c|rcl}
 \text{Specht label}&\dim&\eta&\gamma\\\hline
 (5)&1&0&\omega_4+\omega_7\\
 (4,1)&4&\omega_8&\omega_3+\omega_6+\omega_8\\
 (3,2)&5&\omega_1&\omega_1+\omega_4+\omega_8\\
 (3,1,1)&6&\omega_7&\omega_1+\omega_5+\omega_7\\
 (2,2,1)&5&\omega_2&\omega_2+\omega_3+\omega_7\\
 (2,1,1,1)&4&\omega_6&\omega_4+\omega_6\\
 (1^5)&1&\omega_5&2\omega_5
\end{array}
\]
For instance the standard lift $\omega_8$ restricts to the
four-dimensional representation with transposition trace $2$.
The lift $\omega_6$ has trace $-2$.  The seven rows have
$74,81,95,101,107,98,100$ distinct dominant indices in $B_{h,\eta}$
before elimination, in table order.

\paragraph{Central characters in types $E_6$ and $E_7$.}
The next rows illustrate the extra fibres admitted by simply connected
equivariance.  Write $t$ for central charge $0,1,2$ in $E_6$, with
$\omega_1$ of charge one, and $0,1$ in $E_7$, with $\omega_7$ of charge
one.  The charge-$t$ lifts below are the charge-zero lifts tensored by
the Levi characters $\omega_1,\omega_6$ in $E_6$ and $\omega_7$ in $E_7$
at their indicated diagrams.  The four lifts at charge zero for the
sign on $E_6(a_3)$, the sign on $E_7(a_3)$, and the standard and sign on
$E_7(a_5)$ are $\omega_4,\omega_4,\omega_2-\omega_7,\omega_4$.
\[
\begin{array}{c|c|ccc}
\mathcal O & t &\mathbf1_t & V_t &\varepsilon_t \\\hline
 E_6(a_3)&0&\omega_4&&2\omega_2\\
          &1&\omega_3+\omega_6&&\omega_2+\omega_5\\
          &2&\omega_1+\omega_5&&\omega_2+\omega_3\\
 E_7(a_3)&0&\omega_3&&2\omega_1\\
          &1&\omega_5&&\omega_1+\omega_2\\
 E_7(a_5)&0&\omega_3+\omega_6&\omega_1+\omega_4&2\omega_3\\
          &1&\omega_4+\omega_7&\omega_1+\omega_2+\omega_6&\omega_3+\omega_5
\end{array}
\]
On $E_8(b_5)$ the trivial, standard and sign characters of $S_3$ lift
to $0,\omega_2,\omega_4$, giving $\omega_1+\omega_7,\omega_6+\omega_8,
2\omega_7$. These and the charge-zero rows agree with
Wong~\cite[pp.~1094, 1096, 1098]{Wong}.
The adjoint groups $E_6,E_7,E_8$ have $88,38,9,1$ orbits with component
groups $1,S_2,S_3,S_5$, respectively, in total. Sommers's lifts give
supported rows for all $25+60+113=198$ pairs.

\section{An atlas in small rank}\label{app:classical-atlas}

We give the complete answers in ranks one and two for $\Sp$, followed by the signed general linear inputs for every orbit and bundle in ranks three and four.  A mixed example shows where the reflection character enters the physical diagram.

\subsection{Two normalizations}

For $G=\Sp_2=\SL_2$ write a dominant weight as the integer $j$ times the fundamental weight.  The regular centralizer has reductive quotient $\{\pm1\}$, and its two characters give $j=0$ and $j=1$.  The origin with its irreducible of highest weight $a$ gives $j=a+2$.  Passage to $\mathrm{PGL}_2$ retains the regular trivial bundle and the origin bundles with $a$ even.  Thus the same diagram computation yields all even $j$ on the quotient.

For $\Sp_4$ the following array gives orthonormal coordinates.  For $a>0$ the symbol $D_a$ denotes the irreducible of $\mathrm O_2$ whose restriction to $\SO_2$ has the two characters $z^a,z^{-a}$.  The two one-dimensional extensions at $a=0$ are displayed separately.  These are the families in Achar's table \cite[Appendix~B, Table~B.1]{AcharThesis}. His Dynkin coordinates $(x,y)$ give $(x+y,y)$ here.
\[
\begin{array}{ccl}
 \text{Jordan partition}&\text{irreducible fibre}&\gamma\\\hline
 (4)&\mathbf1,\ \det &(0,0),\ (1,0)\\
 (2^2)&\mathbf1,\ \det &(1,1),\ (2,0)\\
      &D_a,\quad a>0 &(1+\lceil a/2\rceil,\,1+\lfloor a/2\rfloor)\\
 (2,1^2)&\det^\epsilon\boxtimes V_a,\quad a\ge0 &(a+3,1-\epsilon)\\
 (1^4)&V_{a,b},\quad a\ge b\ge0 &(a+4,b+2)
\end{array}
\]
For instance the $\mathrm O_2$-family at $a>0$ unfolds to two rows of size $2$ with sums $\pm a$.  One balanced split gives the positive pair in the display.  The minimal family also follows from \eqref{eq:app-sp4-aj}.  For direct inversion, remove the four isolated entries in the first two lines.  If the second coordinate is $0$ or $1$ and the first is at least $3$, the weight is on the minimal orbit.  Of the remaining weights, those with coordinate difference at most one give $D_a$ with $a=\lambda_1+\lambda_2-2$, and those with larger difference have second coordinate at least two and give the zero orbit.  Thus each boundary between the families can be read from the input pair of integers.

\subsection{Two bundles on a non-even orbit of \texorpdfstring{$\Sp_8$}{Sp(8)}}

For the partition $(3,3,2)$ the defining module of a triple has summands $U_3\otimes\mathbb C^2$ and $U_2\otimes\mathbb C$, where $\dim U_j=j$.  The Dynkin characteristic is $(2,2,1,0)$, so roots of degree one occur.  The full reductive stabilizer is $\Sp_2\times\mathrm O_1$.  Give the first factor highest weight $4$.  The two unfoldings have the following signed rows:
\[
\begin{array}{c|c|c}
 \mathrm O_1\text{ character}&\text{length and row labels in }\GL_8
       &\gamma_{\Sp_8}\\\hline
 \mathbf1 &3[5,-5]\quad 2[0] &(4,3,3,0)\\
 \det     &3[5,-5]\quad 1[0,0] &(4,3,3,1).
\end{array}
\]
\phantomsection\label{not:atlas-rows}Here $d[b_1,\ldots,b_u]$ denotes $u$ rows of length $d$, in decreasing label order.  For each input the left diagram in the following display has the raw entries $X$ in their physical rows.  Shift each column to obtain $Y=EX$ on the right.  The preceding table is obtained by sorting its eight entries and keeping the first four.
\newcommand{\atlasbox}[1]{\boxed{\vphantom{-4}\smash{\makebox[1.3em]{$#1$}}}}
\[
\begingroup\setlength{\arraycolsep}{0pt}
\begin{array}{c@{\qquad}l@{\quad}c@{\quad}l}
  &\multicolumn{1}{c}{X}&&\multicolumn{1}{c}{Y}\\[2pt]
 \mathbf1&
 \begin{array}{lll}\atlasbox2&\atlasbox1&\atlasbox2\\[-1pt]
 \atlasbox0&\atlasbox0\\[-1pt]\atlasbox{-1}&\atlasbox{-2}&\atlasbox{-2}
 \end{array}&\xrightarrow{E}&
 \begin{array}{lll}\atlasbox4&\atlasbox3&\atlasbox3\\[-1pt]
 \atlasbox0&\atlasbox0\\[-1pt]\atlasbox{-3}&\atlasbox{-4}&\atlasbox{-3}
 \end{array}\\[8pt]
 \det&
 \begin{array}{lll}\atlasbox1&\atlasbox2&\atlasbox2\\[-1pt]
 \atlasbox0\\[-1pt]\atlasbox0\\[-1pt]\atlasbox0&\atlasbox{-3}&\atlasbox{-2}
 \end{array}&\xrightarrow{E}&
 \begin{array}{lll}\atlasbox4&\atlasbox3&\atlasbox3\\[-1pt]
 \atlasbox1\\[-1pt]\atlasbox{-1}\\[-1pt]\atlasbox{-3}&\atlasbox{-4}&\atlasbox{-3}
 \end{array}
\end{array}\endgroup
\]
In reverse, start at $(4,3,3,1)$ and adjoin $(-1,-3,-3,-4)$.  Achar's successive shifted columns are $(4,1,-1,-3)$, $(3,-4)$ and $(3,-3)$.  The predecessor rule attaches the two latter columns to the first and fourth physical rows, as in the display.  Undoing their shifts gives the row sums $5,0,0,-5$. The two zero singletons are the choice of the reflection character.  For comparison, on $(4,3,3,0)$ the two central zero entries of the symmetric list make one row of length two, and the third column still has two cells.  A test only on the connected highest weight would identify the two inputs.

\subsection{Reading the families in ranks three and four}

Within each factor the connected coordinates $a,b,c,d$ decrease weakly and are nonnegative. Coordinates belonging to different factors vary independently. The subscript under each brace indicates the Jordan size that carries that factor. The signs $\sigma_e$ are reflection eigenvalues on the highest lines. In the signed input, $\pm a$ denotes the two labels $a,-a$ even when $a=0$, and $0^j$ denotes $j$ zeros. Sort all labels of a common length together in decreasing order. For instance, $1[\pm a,\pm b]$ with $a\ge b$ gives $1[a,b,-b,-a]$.

For rank three compare Achar's computation of the weights
\cite[Appendix~B, Table~B.2]{AcharThesis}. Convert Dynkin coordinates
to successive tail sums on each symplectic factor, so $(x,y,z)$
gives $(x+y+z,y+z,z)$. On $(2^3)$ his $\tau,\epsilon$ refer to
the signs $+,-$ of $-I$ in $\mathrm O_3$. This element acts by
$(-1)^a\sigma_2$, since it is the product of the chosen reflection
and a half-turn in $\SO_3$.

In the forward direction use the indicated rows in the type A map and take the upper half of its sorted output. In the other direction use the type A inverse on the signed weight, then read the corresponding line backwards. Each formula follows by substituting the displayed multiplicities and reflection characters into the fold and unfold recurrences. For example, on $(4,2,1^2)$ with $\sigma_4=+,\sigma_2=-$ and connected coordinate $a=3$, the signed data are $3[0,0]\,1[4,-4]$. The shifted physical rows are $(7)$, $(1,1,1)$, $(-1,-1,-1)$, $(-7)$ and the result is $(7,1,1,1)$.

\par\medskip\noindent\textit{Rank three.}\par\nobreak
{\footnotesize\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.1}
\noindent\begin{tabular}{@{}p{.255\linewidth}p{.305\linewidth}p{.415\linewidth}@{}}\hline
Orbit and stabilizer & Fibre condition & Signed general linear input\\\hline
$\mathrm{(6)}$&$\sigma_{6}=+$&$6\big[0\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=6}$}&$\sigma_{6}=-$&$5\big[0\big]\; 1\big[0\big]$\\
\hline
$\mathrm{(4,2)}$&$\sigma_{4}=+,\ \sigma_{2}=+$&$4\big[0\big]\; 2\big[0\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=4}\,\times\,\underbrace{\mathrm O_{1}}_{e=2}$}&$\sigma_{4}=+,\ \sigma_{2}=-$&$3\big[0\big]\; 2\big[0\big]\; 1\big[0\big]$\\
&$\sigma_{4}=-,\ \sigma_{2}=+$&$3\big[0^{2}\big]$\\
&$\sigma_{4}=-,\ \sigma_{2}=-$&$4\big[0\big]\; 1\big[0^{2}\big]$\\
\hline
$\mathrm{(4,1^{2})}$&$\sigma_{4}=+$&$3\big[0\big]\; 1\big[\pm a,0\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=4}\,\times\,\underbrace{\mathrm{Sp}_{2}(a)}_{e=1}$}&$\sigma_{4}=-$&$4\big[0\big]\; 1\big[\pm (a+1)\big]$\\
\hline
$\mathrm{(3^{2})}$\par\vspace{1pt}{\scriptsize $\underbrace{\mathrm{Sp}_{2}(a)}_{e=3}$}&$\mathrm{all}$&$3\big[\pm (a+1)\big]$\\
\hline
\end{tabular}}\par

\par\medskip\noindent\textit{Rank three (continued).}\par\nobreak
{\footnotesize\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.1}
\noindent\begin{tabular}{@{}p{.255\linewidth}p{.305\linewidth}p{.415\linewidth}@{}}\hline
Orbit and stabilizer & Fibre condition & Signed general linear input\\\hline
$\mathrm{(2^{3})}$&$a=0,\ \sigma_{2}=+$&$2\big[0^{3}\big]$\\
{\scriptsize $\underbrace{\mathrm O_{3}(a)}_{e=2}$}&$a=0,\ \sigma_{2}=-$&$2\big[0^{2}\big]\; 1\big[0^{2}\big]$\\
&$a>0,\ \sigma_{2}=+$&$2\big[\pm a,0\big]$\\
&$a>0,\ \sigma_{2}=-$&$2\big[\pm a\big]\; 1\big[0^{2}\big]$\\
\hline
$\mathrm{(2^{2},1^{2})}$&$a=0,\ \sigma_{2}=+$&$2\big[0\big]\; 1\big[\pm b,0^{2}\big]$\\
{\scriptsize $\underbrace{\mathrm O_{2}(a)}_{e=2}\,\times\,\underbrace{\mathrm{Sp}_{2}(b)}_{e=1}$}&$a=0,\ \sigma_{2}=-$&$2\big[0^{2}\big]\; 1\big[\pm (b+1)\big]$\\
&$a>0$&$2\big[\pm a\big]\; 1\big[\pm (b+1)\big]$\\
\hline
$\mathrm{(2,1^{4})}$&$\sigma_{2}=+$&$2\big[0\big]\; 1\big[\pm (a+1),\pm (b+1)\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=2}\,\times\,\underbrace{\mathrm{Sp}_{4}(a,b)}_{e=1}$}&$\sigma_{2}=-$&$1\big[\pm a,\pm b,0^{2}\big]$\\
\hline
$\mathrm{(1^{6})}$\par\vspace{1pt}{\scriptsize $\underbrace{\mathrm{Sp}_{6}(a,b,c)}_{e=1}$}&$\mathrm{all}$&$1\big[\pm (a+1),\pm (b+1),\pm (c+1)\big]$\\
\hline
\end{tabular}}\par

\par\medskip\noindent\textit{Rank four, largest Jordan size at least four.}\par\nobreak
{\footnotesize\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.1}
\noindent\begin{tabular}{@{}p{.255\linewidth}p{.305\linewidth}p{.415\linewidth}@{}}\hline
Orbit and stabilizer & Fibre condition & Signed general linear input\\\hline
$\mathrm{(8)}$&$\sigma_{8}=+$&$8\big[0\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=8}$}&$\sigma_{8}=-$&$7\big[0\big]\; 1\big[0\big]$\\
\hline
$\mathrm{(6,2)}$&$\sigma_{6}=+,\ \sigma_{2}=+$&$6\big[0\big]\; 2\big[0\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=6}\,\times\,\underbrace{\mathrm O_{1}}_{e=2}$}&$\sigma_{6}=+,\ \sigma_{2}=-$&$5\big[0\big]\; 2\big[0\big]\; 1\big[0\big]$\\
&$\sigma_{6}=-,\ \sigma_{2}=+$&$5\big[0\big]\; 3\big[0\big]$\\
&$\sigma_{6}=-,\ \sigma_{2}=-$&$6\big[0\big]\; 1\big[0^{2}\big]$\\
\hline
$\mathrm{(6,1^{2})}$&$\sigma_{6}=+$&$5\big[0\big]\; 1\big[\pm a,0\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=6}\,\times\,\underbrace{\mathrm{Sp}_{2}(a)}_{e=1}$}&$\sigma_{6}=-$&$6\big[0\big]\; 1\big[\pm (a+1)\big]$\\
\hline
$\mathrm{(4^{2})}$&$a=0,\ \sigma_{4}=+$&$4\big[0^{2}\big]$\\
{\scriptsize $\underbrace{\mathrm O_{2}(a)}_{e=4}$}&$a=0,\ \sigma_{4}=-$&$4\big[0\big]\; 3\big[0\big]\; 1\big[0\big]$\\
&$a>0$&$4\big[\pm a\big]$\\
\hline
\end{tabular}}\par

\par\medskip\noindent\textit{Rank four, largest Jordan size at least four (continued).}\par\nobreak
{\footnotesize\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.1}
\noindent\begin{tabular}{@{}p{.255\linewidth}p{.305\linewidth}p{.415\linewidth}@{}}\hline
Orbit and stabilizer & Fibre condition & Signed general linear input\\\hline
$\mathrm{(4,2^{2})}$&$\sigma_{4}=+,\ a=0,\ \sigma_{2}=+$&$4\big[0\big]\; 2\big[0^{2}\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=4}\,\times\,\underbrace{\mathrm O_{2}(a)}_{e=2}$}&$\sigma_{4}=+,\ a=0,\ \sigma_{2}=-$&$3\big[0^{2}\big]\; 1\big[0^{2}\big]$\\
&$\sigma_{4}=+,\ a>0$&$4\big[0\big]\; 2\big[\pm a\big]$\\
&$\sigma_{4}=-,\ a=0,\ \sigma_{2}=+$&$3\big[0^{2}\big]\; 2\big[0\big]$\\
&$\sigma_{4}=-,\ a=0,\ \sigma_{2}=-$&$4\big[0\big]\; 2\big[0\big]\; 1\big[0^{2}\big]$\\
&$\sigma_{4}=-,\ a>0$&$3\big[0\big]\; 2\big[\pm (a-1)\big]\; 1\big[0\big]$\\
\hline
$\mathrm{(4,2,1^{2})}$&$\sigma_{4}=+,\ \sigma_{2}=+$&$4\big[0\big]\; 1\big[\pm a,0^{2}\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=4}\,\times\,\underbrace{\mathrm O_{1}}_{e=2}\,\times\,\underbrace{\mathrm{Sp}_{2}(a)}_{e=1}$}&$\sigma_{4}=+,\ \sigma_{2}=-$&$3\big[0^{2}\big]\; 1\big[\pm (a+1)\big]$\\
&$\sigma_{4}=-,\ \sigma_{2}=+$&$3\big[0\big]\; 2\big[0\big]\; 1\big[\pm a,0\big]$\\
&$\sigma_{4}=-,\ \sigma_{2}=-$&$4\big[0\big]\; 2\big[0\big]\; 1\big[\pm (a+1)\big]$\\
\hline
$\mathrm{(4,1^{4})}$&$\sigma_{4}=+$&$4\big[0\big]\; 1\big[\pm (a+1),\pm (b+1)\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=4}\,\times\,\underbrace{\mathrm{Sp}_{4}(a,b)}_{e=1}$}&$\sigma_{4}=-$&$3\big[0\big]\; 1\big[\pm a,\pm b,0\big]$\\
\hline
\end{tabular}}\par

\par\medskip\noindent\textit{Rank four, largest Jordan size at most three.}\par\nobreak
{\footnotesize\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.1}
\noindent\begin{tabular}{@{}p{.255\linewidth}p{.305\linewidth}p{.415\linewidth}@{}}\hline
Orbit and stabilizer & Fibre condition & Signed general linear input\\\hline
$\mathrm{(3^{2},2)}$&$\sigma_{2}=+$&$3\big[\pm (a+1)\big]\; 2\big[0\big]$\\
{\scriptsize $\underbrace{\mathrm{Sp}_{2}(a)}_{e=3}\,\times\,\underbrace{\mathrm O_{1}}_{e=2}$}&$\sigma_{2}=-$&$3\big[\pm (a+1)\big]\; 1\big[0^{2}\big]$\\
\hline
$\mathrm{(3^{2},1^{2})}$\par\vspace{1pt}{\scriptsize $\underbrace{\mathrm{Sp}_{2}(a)}_{e=3}\,\times\,\underbrace{\mathrm{Sp}_{2}(b)}_{e=1}$}&$\mathrm{all}$&$3\big[\pm (a+1)\big]\; 1\big[\pm (b+1)\big]$\\
\hline
$\mathrm{(2^{4})}$&$b=0,\ \sigma_{2}=+$&$2\big[\pm a,0^{2}\big]$\\
{\scriptsize $\underbrace{\mathrm O_{4}(a,b)}_{e=2}$}&$b=0,\ \sigma_{2}=-$&$2\big[\pm a,0\big]\; 1\big[0^{2}\big]$\\
&$b>0$&$2\big[\pm a,\pm b\big]$\\
\hline
$\mathrm{(2^{3},1^{2})}$&$a=0,\ \sigma_{2}=+$&$2\big[0^{2}\big]\; 1\big[\pm b,0^{2}\big]$\\
{\scriptsize $\underbrace{\mathrm O_{3}(a)}_{e=2}\,\times\,\underbrace{\mathrm{Sp}_{2}(b)}_{e=1}$}&$a=0,\ \sigma_{2}=-$&$2\big[0^{3}\big]\; 1\big[\pm (b+1)\big]$\\
&$a>0,\ \sigma_{2}=+$&$2\big[\pm a\big]\; 1\big[\pm b,0^{2}\big]$\\
&$a>0,\ \sigma_{2}=-$&$2\big[\pm a,0\big]\; 1\big[\pm (b+1)\big]$\\
\hline
\end{tabular}}\par

\par\medskip\noindent\textit{Rank four, largest Jordan size at most three (continued).}\par\nobreak
{\footnotesize\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.1}
\noindent\begin{tabular}{@{}p{.255\linewidth}p{.305\linewidth}p{.415\linewidth}@{}}\hline
Orbit and stabilizer & Fibre condition & Signed general linear input\\\hline
$\mathrm{(2^{2},1^{4})}$&$a=0,\ \sigma_{2}=+$&$2\big[0^{2}\big]\; 1\big[\pm (b+1),\pm (c+1)\big]$\\
{\scriptsize $\underbrace{\mathrm O_{2}(a)}_{e=2}\,\times\,\underbrace{\mathrm{Sp}_{4}(b,c)}_{e=1}$}&$a=0,\ \sigma_{2}=-$&$2\big[0\big]\; 1\big[\pm b,\pm c,0^{2}\big]$\\
&$a>0$&$2\big[\pm a\big]\; 1\big[\pm (b+1),\pm (c+1)\big]$\\
\hline
$\mathrm{(2,1^{6})}$&$\sigma_{2}=+$&$1\big[\pm a,\pm b,\pm c,0^{2}\big]$\\
{\scriptsize $\underbrace{\mathrm O_{1}}_{e=2}\,\times\,\underbrace{\mathrm{Sp}_{6}(a,b,c)}_{e=1}$}&$\sigma_{2}=-$&$2\big[0\big]\; 1\big[\pm (a+1),\pm (b+1),\pm (c+1)\big]$\\
\hline
$\mathrm{(1^{8})}$\par\vspace{1pt}{\scriptsize $\underbrace{\mathrm{Sp}_{8}(a,b,c,d)}_{e=1}$}&$\mathrm{all}$&$1\big[\pm (a+1),\pm (b+1),\pm (c+1),\pm (d+1)\big]$\\
\hline
\end{tabular}}\par

\subsection{Reproducing the examples}\label{app:reproducibility}

The commands below document the checks run for this article. They
refer to a separate Python implementation. The \LaTeX{} source
contains the algorithms, tables and test ranges, but no Python code.

Integer coordinates in the classical diagrams are orthonormal.  In the root-data routines, tuples for a simple group are coefficients of the fundamental weights of the indicated based root datum.  In particular one must convert orthonormal coordinates before comparing the two answers.  For the classical diagram routines order the groups in a fibre by decreasing Jordan size, and sort weights only among rows of the same length.  The two signs on an oriented orthogonal output require the same pinning in both directions.

The following index gives the input and output of the numerical implementations. In type C the default forward routine passes the unfolded general linear rows to batched insertion in partition order. The insertion itself proceeds from shortest to longest.
\begingroup\small
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}p{.62\linewidth}@{}}\hline
Module & Calculation\\\hline
\texttt{code/}\allowbreak\texttt{type\_a\_linear\_forward.py}
 & Partition and ordered row labels to the decreasing list of $N$ integers, or either direction with the weight given by multiplicities.\\
\texttt{classical\_forms.type\_a}
 & A lift and a divisor $q\mid N$ to canonical weight or bundle coordinates on $\SL_N/\mu_q$, in either direction.\\
\texttt{classical\_forms.}\allowbreak\texttt{similitudes}
 & Projective symplectic and even special orthogonal groups, and their connected similitude groups with scalar degree $k$.\\
\texttt{type\_c\_next.bijection}
 & Symplectic partition and full label to weight, and weight to partition and label.\\
\texttt{orthogonal\_lv.bijection}
 & Special orthogonal pair with orientation when needed to integral orthonormal coordinates, in both directions.\\
\texttt{orthogonal\_lv.spin}
 & A partition, orientation when needed, and a virtual Dynkin-Levi character restricting to the fibre on the full triple centralizer in Spin, or the inverse starting from Dynkin coordinates.\\
\texttt{orthogonal\_lv.}\allowbreak\texttt{spin\_compact}
 & Genuine Spin weights in doubled orthonormal coordinates and compact stabilizer labels, in both directions in every rank (Theorem~\ref{thm:spin-identity}).\\
\texttt{orthogonal\_lv.}\allowbreak\texttt{spin\_precomputed}
 & Direct evaluation in every rank. The optional \texttt{recheck=True} verifies the finite set in Theorem~\ref{thm:spin-online} by graded computation. In type D the label records the genuine central character.\\
\texttt{exceptional\_lv.bijection}
 & Weighted diagram or orbit name and lifted character to exceptional weight, or full character and orbit from the weight.\\\hline
\end{tabular}
\end{center}
\endgroup

For example, in the first module
\texttt{type\_a\_forward\_compressed} sends the one-row partition
$(10^{12})$ with label $-1$ to $((0,10^{12}-1),(-1,1))$.
The function \texttt{type\_a\_inverse\_compressed} takes these two
value--multiplicity pairs back to the row and its label. Neither
calculation expands the list of $10^{12}$ coordinates.

The two compact Spin routines use doubled weight coordinates and
doubled fibre magnitudes. In type D, \texttt{spin\_precomputed} uses
the central bit $c$ of Section~\ref{app:spin-fold}, whereas
\texttt{spin\_compact} uses a sign. If some Jordan size has odd
multiplicity the sign is $(-1)^c$. If all multiplicities are even
the sign specifies the Siegel choice of constituent or orbit and
equals $(-1)^{c+c_+}$, where $c_+$ is computed from the undoubled
magnitudes as in Section~\ref{app:spin-fold}. For example, at $(6,6)$
with $\nu_6=0$ the positive twin has $c=1$, as in
Corollary~\ref{cor:half-spin-twins}.

There are several different checks one can make.  For example, keeping both signs in the $(3,3,2)$ example, construct $Y$ directly from the symmetric list and subtract $h_j+1-2i$ in position $i$ of the $j$th column of height $h_j$.  The resulting sums have to agree with the prescribed signed input.  The generic graded inverse gives an independent computation of both $(4,3,3,0)$ and $(4,3,3,1)$ with their whole fibres.  In the rank-three and rank-four tables, substitution of all connected coordinates in $\{0,1,2\}$, subject to dominance, and both signs wherever defined gives 55 and 149 specializations, respectively.  They agree with the unfold recurrence, including at $a=1$ where $\pm(a-1)$ gives two zero rows.

Run the following checks with Python~3.10 or later from the directory containing the source modules. The symplectic comparison uses the low-rank tables in \cite[Appendix~B]{AcharThesis} and separately computed Jacobson--Morozov classes. The orthogonal check compares compressed diagrams with supported and graded calculations and with diagrams on the larger symplectic space. The $G_2$ check uses the graded fibre to compute the transposition trace as well as the dimension.
\begin{verbatim}
python3 -B code/check_sp4_koszul.py
python3 -B -m type_c_next.check_bijection
python3 -B -m orthogonal_lv.check_bijection
python3 -B -m exceptional_lv.g2_check
\end{verbatim}
The first command tests 41,410 pairs $(a,k)$ in \eqref{eq:app-sp4-aj} and the 202 minima obtained by varying $a$ separately in each parity for $0\le k\le100$.  The second includes 66 table entries in rank two, 84 in rank three, and 41 individual orbit and fibre certificates in rank four.  The third includes 212 full comparisons and 2,768 stabilized diagrams.  The last includes the three component traces, 32 additional graded fibre checks, and 16,384 round trips for the two-parameter input.  These ranges describe the reproducible computations.  The proofs of the algorithms apply to the unbounded families.

For genuine Spin labels, the first two commands compare the compact
formulas and the diagram of Section~\ref{app:spin-fold} with independent
graded calculations and test their round trips. The next two replay the
complete finite comparisons in Propositions~\ref{prop:spin-b-core}
and~\ref{prop:spin-d-core}. The last command tests the prepared queries.
\begin{verbatim}
python3 -B -m orthogonal_lv.check_spin_compact
python3 -B -m orthogonal_lv.check_spin_wall_candidate
python3 -B -m orthogonal_lv.check_spin_b_core
python3 -B -m orthogonal_lv.check_spin_d_core
python3 -B -m orthogonal_lv.check_spin_precomputed
\end{verbatim}
An independent graded computation verifies all 161 positive-terminal
representatives in rank six for each series, including the fibre
magnitudes. The following commands use multiplication by Weyl orbit
sums to evaluate the requisite Springer numerators. A separate finite
comparison tests the possibilities allowed by Levi restriction and the
weights of the generic conormal bundle through rank nine.
\begin{verbatim}
python3 -B -m orthogonal_lv.check_spin_six B
python3 -B -m orthogonal_lv.check_spin_six D
python3 -B -m orthogonal_lv.check_spin_binary_matching 9
\end{verbatim}

\section{Compact formulas for genuine Spin bundles}\label{app:spin-families}

We first prove that the half-integral diagram of
Section~\ref{app:spin-fold} computes the ordinary correspondence.
The proof of Theorem~\ref{thm:spin-identity} uses two operations on
the list of magnitudes, removing a complete ladder and cutting at a
missing level. We then give independent calculations in two chambers,
on several families of orbits and in low rank. The complexity bounds
count arithmetic operations on ordered highest-weight labels.

\subsection{Half-integral ladders and isotropic kernels}
\label{sec:spin-ladder}

Write $s=1$ in B and $s=0$ in D.  Put
\[
 L_h=(h-\tfrac12,h-\tfrac32,\ldots,\tfrac12),\qquad
 F_j(p)=\sum_i\min(p_i,j).
\]
Thus $F_j$ is the dimension of the kernel of the $j$th power.
The following result concerns the ordinary correspondence, in advance
of its identification with the compact diagram.

\begin{theorem}\label{thm:spin-ladder}
Fix $h\ge1$. Suppose a genuine index $v$ has magnitudes at most $h-1/2$.
Let $\beta$ and $\nu$ be its ordinary orbit partition and fibre
magnitudes. Allow also the empty index, with $\beta=(1)$ in B and
$\beta=\varnothing$ in D and no fibre coordinates. Adjoin $L_h$ to
the magnitudes of $v$. In D choose the terminal
sign of the resulting dominant index $w$ in either way. Put
$\ell=\ell(\beta)$ and pad by zeros as necessary.
\begin{enumerate}
\item If $h\equiv s\pmod2$, then $\ell\le h$. Add two to each
of the first $h$ padded rows.
\item If $h\not\equiv s\pmod2$ and $\ell\le h-1$, add two to
each of the first $h-1$ padded rows and append two singletons.
Their rotation-torus magnitude is $1/2$.
\item In the remaining case $\ell=h+1$, the last row is a singleton.
Add two to the first $h$ rows and retain the last singleton.
If the old singleton multiplicity was $m$, the new multiplicity at
size three is $m-1$. All old singleton coordinates and all the new
size-three coordinates are $1/2$.
\end{enumerate}
These are the ordinary orbit partitions of $w$. In each case transport
the old magnitudes at sizes $d$ to $d+2$, apart from the change at
$d=1$ in the third case. Any added size-two symplectic factor is
trivial. In D the full parameter has central character $[w]$.
\end{theorem}

\begin{proof}
First consider any genuine index whose magnitudes belong to $L_h$.
In a partial Levi restriction, assign all occurrences in each chosen
pair of adjacent levels to a single general linear factor, omitting
empty pairs. Its local orbit is one row by Achar's
inverse, hence gives two equal rows in the defining orthogonal
module. These embedded rows, together with those of the residual
factor, give a lower bound in dominance by the same partial-Levi
argument as in Proposition~\ref{geo:bounds}. Indeed the chosen Weyl assignment of
the top index survives finite Levi restriction: its squared norm is
maximal, all contributing assignments have the same sign, and strict
triangular terms have smaller norm. Determinant translation by $1/2$
on the covering linear factor leaves its Jordan partition unchanged.
In D one may apply the outer isometry to choose the parity of a signed
assignment. For a product Levi the covering groups of the blocks
map onto its preimage with kernel the tuples of covering signs of
product one. Indeed their even Clifford lifts commute, and projection
to the vector group detects each block modulo its covering sign.
Thus the tensor product of the genuine parameters descends.

For even $h$ pair all levels starting at $1/2$. The residual space
has dimension $s$. For odd $h$ pair the levels from $3/2$ upwards and
put all occurrences of $1/2$ on the residual orthogonal factor. Its
index is minuscule, and its Springer line meets the regular orbit;
there is no smaller dominant index in its central coset. In positive
rank $r$ the regular partition is $(2r+1)$ in B and $(2r-1,1)$ in D,
including $(1,1)$ on the two-dimensional torus module. In residual
dimension one use $(1)$; in dimension zero use the empty partition.
The dominance lower bound consequently gives the following invariant
open sets containing the dense orbit of every such index:
\[
 V=\begin{cases}
 \{F_1\le h\},&h\equiv s\pmod2,\\
 \{F_1\le h+1,\ F_2\le2h+1\},&h\not\equiv s\pmod2 .
 \end{cases}
\]
Here an embedded doubled row contributes at most two to $F_1$ and
four to $F_2$. In opposite parity the residual singleton in B
contributes one to $F_2$, and the residual regular D partition
contributes at most three. Every orthogonal partition in dimension
$2r+s$ has row count congruent to $s$ modulo two. The cap shows that
the three alternatives of the theorem exhaust the possibilities and
forces an actual singleton in the last alternative.

We also bound the largest singleton magnitude $a$ when a genuine
index $v$ gives a partition $p$ with at least two singletons.
Split off a hyperbolic
singleton plane using a Levi $\GL_1\times\SO_{2r+s-2}$ downstairs,
leaving $b=p\setminus(1,1)$. On the open orbit this is a clean
fixed-locus intersection: the fixed subspace of $[\mathfrak g,x]$
is $[\mathfrak l,x]$. Choose the orientation of the scalar
cocharacter on the plane so that the highest scalar degree in the
fibre is $a$. In the spin cover double that cocharacter and divide
all degrees below by two. The moving conormal Euler factor in the
finite restriction has greatest scalar degree $\ell(b)$, by the
clean intersection formula \eqref{geo:excess} with head
partition $(1)$. The positive moving nilpotent kernel is one copy
of $\ker(x|_b)$ and its determinant has that degree. The product
of this determinant line and the highest-degree fibre space is
nonzero, so the coefficient of degree $a+\ell(b)$ restricts
nontrivially to the open embedded orbit. On the other hand every
scalar degree in the finite restriction of $C_v$ has magnitude at
most $\max_i|v_i|$, by \eqref{geo:transferformula} and dominance
triangularity. Thus
\[
             a\le\max_i|v_i|-\ell(p)+2 .
\]
At $\ell(\beta)=h+1$ this forces all singleton magnitudes to be
$1/2$. The assertion is vacuous if the multiplicity is one.

Let $X$ be the reduced closure of the specified residual orbit in
dimension $2r+s$. We may form its intermediate extension on $X$
and then take closed direct image by \cite[Lemma~4.5]{AB}.
In the group $G'$ of dimension parameter $2(r+h)+s$
use the parabolic $P$ of an isotropic $h$-plane $K$ with nilradical
$\mathfrak u$. On
\[
 Z=G'\times^P\bigl(\mathfrak u+(\{0\}\times X)\bigr)
 \xrightarrow{\ \pi\ }\mathcal N_{G'}
\]
take the pullback of the old IC on the smooth incidence atlas, twisted
by $\det(K)^{1/2}$. This expression denotes the product of the genuine
half-determinant on the covering linear factor and the old genuine
bundle. It descends through their common covering sign. For an empty
residual space take the actual preimage of $\GL_h$ in Spin, with its
half-determinant character; in residual dimension one it is the same
double cover. These conventions describe the rank-zero base with
empty connected coordinates. For a maximal plane in D fix one
component of the isotropic Grassmannian.

The ordinary point class of this covering linear group has exponents
$\tfrac12\mathbf1+\sigma\rho_{\GL_h}-\rho_{\GL_h}$ with alternating
coefficients. Strict rearrangement gives its unique norm-leading
permutation, reversal. Its magnitudes are $L_h$. Parabolic AJ induction
concatenates the exponents with the old ones as in
Theorem~\ref{height:strip}. Thus the desired magnitudes occur at the
unique norm-leading dominant index, with coefficient of absolute
value one. In D the product of the signs of the new orthonormal
coordinates is the old product times $(-1)^{\lfloor h/2\rfloor}$,
where the first $h$ torus characters are the weights on $K$ and the
others are taken on the oriented quotient $K^\perp/K$.
Outer conjugation supplies the
other ambient sign, preserving the magnitudes on old and new orbits;
it can conjugate the chosen old twin or maximal-plane component.
All exponents have magnitudes at most $h-1/2$. The cap survives
triangular conversion, since the first coordinate cannot increase in
dominance (in rank one use absolute value). All the simple classes in
the expansion therefore retain their generic orbits on $V$. Their
restrictions to $V$ are distinct simple classes, so restriction is
injective on their span.

We describe $\pi$ on $V$. For an incident $y$, let
$R=\ker y\cap\operatorname{im}y$ and let $m_1$ be its singleton
multiplicity. The quadratic form on $\ker y$ has radical $R$ and
rank $m_1$. The plane $K$ is isotropic and lies in $\ker y$.
In matching parity the cap forces $K=\ker y$ and $m_1=0$.
In opposite parity the row count is exactly $h+1$, and
$F_2=2(h+1)-m_1$ gives $m_1\ge1$. Existence of $K$ forces
$m_1\le2$. For $m_1=1$ the only possible plane is $R$; for
$m_1=2$ it is the inverse image of one of the two isotropic lines
in $\ker y/R$. Hence $\pi$ over $V$ is proper and quasi-finite,
and therefore finite. An orientation condition or a specified old
twin can reduce the number of admissible planes.

The dense orbit of the reduced image has the partition asserted in
the theorem. To check maximality, Jordan filtration bounds every
image partition by $q=(\beta_1+2,\ldots,\beta_h+2,
\beta_{h+1},\ldots)$ in ordinary partition dominance. In matching
parity and in the full-length case this bound is the asserted
partition. In the short opposite-parity case its first $h-1$ rows
give the required prefix bounds; at prefix $h$ the parity of the
row count forces at least one box to remain. This proves the asserted
upper bound on $V$. Each bound is attained: lengthen the indicated
old Jordan strings by two, add paired even strings of length two
for the padding, and, in the short opposite-parity case, add an
orthogonal singleton plane. Choose one isotropic line there. In the
full-length case retain one nondegenerate singleton line in the old
singleton multiplicity space. The indicated $K$ recovers the old
module on $K^\perp/K$. Use an oriented isometry with the prescribed
old module, extending it to the total quadratic space, to realize a
specified twin or plane component. The incidence variety is
irreducible. Its image meets $V$, and the partition bound on $V$
forces the constructed orbit to be dense there. In fact every sheet
over this orbit uses the old open orbit. Its complement in $X$ gives
a closed incidence subvariety of smaller dimension. Over $V$ its
image under the finite map is closed, invariant and of smaller
dimension, so misses the dense orbit.

We check that no boundary terms arise over $V$. On each irreducible
space $Y$ normalize the complex $B$ to have its generic bundle in
degree zero, and use the normalized coherent dual
$\mathbb D_Y B=R\mathcal Hom(B,\omega_Y^\bullet)[-\dim Y]$,
where $\omega_Y^\bullet$ is the dualizing complex over $\mathbb C$.
The two strict middle-perversity bounds for intermediate extension
from the dense orbit are
\[
 \operatorname{codim}_Y\operatorname{Supp}\mathcal H^i(B)>2i,\qquad
 \operatorname{codim}_Y\operatorname{Supp}\mathcal H^i(\mathbb D_YB)>2i
 \qquad(i>0).
\]
Indeed on a boundary orbit of codimension $c$ the upper bound is
strictly less than $c/2$ for both complexes, and degrees at most zero
satisfy it automatically. The largest nonzero cohomological degree
at a stalk is unchanged by derived restriction to its residue field,
by Nakayama's lemma in that degree. Since the supports on the orbit
closures are invariant, this gives the stated form of the two
boundary conditions of \cite[Lemmas~3.3, 4.1 and Theorem~4.2]{AB}.

Both inequalities pass from $X$ to the incidence complex over $V$.
On the atlas $G'\times(\mathfrak u\times X)$ the projection to $X$
and the torsor map to $Z$ are smooth. Smooth pullback preserves
codimensions of supports wherever they meet the image, and commutes
with normalized duality up to tensoring by the relative canonical
line. The half-determinant twist likewise leaves the bounds intact.
Now $\pi$ over $V$ is finite onto its reduced image, so source and
image have equal dimension. Direct image is exact on coherent sheaves,
preserves support dimensions and commutes with normalized duality.
Indeed for a finite ring map $A\to S$ the source dualizing complex
is $R\operatorname{Hom}_A(S,\omega_A^\bullet)$, so the last assertion
is derived adjunction with the same shift on both sides. The same inequalities
therefore hold on the reduced image. Taking closed direct image to
$V$ gives the intermediate extension of the generic pushforward
bundle, up to the common shift. This applies the boundary criterion
only on orbit closures. On the incidence space we use just the two
inequalities on dimensions of supports.

It remains to identify that bundle. On each lengthened string its
multiplicity space survives in the quotient with its form changed
only by a scalar. More intrinsically the primitive space at length
$d$ for an endomorphism $y$ is
\[
 M_d(y)=\ker y^d/(\ker y^{d-1}+y\ker y^{d+1}).
\]
Sending $[x]$ to $[yx\bmod K]$ gives a map
$M_{d+2}(y)\to M_d(y|_{K^\perp/K})$. A Jordan basis identifies it
with the indicated isometry up to scalar. For a retained singleton,
the orthogonal complement of its image at $d=1$ is the surviving
line. These maps are equivariant for the stabilizer of $(K,y)$.
The unipotent radical of the centralizer of $y$ fixes each plane
because it is connected and the set of planes is finite. It acts
trivially on the primitive spaces of $y$ and on each invariant line,
including $\det K$ and the extra orthogonal line. Thus on the quotient
it projects trivially to the old reductive stabilizer, whose vector
realization on the old primitive spaces has at most a finite kernel.
Indeed a connected unipotent group has trivial image in that kernel.
It also acts trivially on the half-determinant twist.
Over $V$ the finite map from the reduced irreducible incidence
space to its reduced image is generically étale in
characteristic zero. Equivariance makes it étale over the dense orbit,
so the generic pushforward uses the ordinary fibres on its sheets.
The generic representation is semisimple.

With a unique full kernel, the half-determinant has zero differential
on the old connected stabilizer and the padding factor. The old
magnitudes therefore transport as stated. With two singletons, its
restriction to the new rotation torus has weight $1/2$ or $-1/2$
according to the line. The residual action on that torus is trivial.
With one retained singleton and $m$ old singleton strings, the old
connected singleton factor restricts to the rotations of the
$(m-1)$-dimensional orthogonal complement of that line.
Here $\det K$ is trivial on the connected rotations, since $K$
contains one endpoint from each lengthened string. For $m\ge3$ the
singleton bound makes the old connected constituents basic spinors. The branching
inequalities~\cite[\S\S4.1--4.2, (4.4), (4.7)]{Molev} force every
remaining magnitude to be $1/2$. For $m\le2$ no coordinate remains.
This gives exactly the asserted size-three magnitudes. In every
case all other factors have the old magnitudes.

The intermediate extension of this semisimple generic bundle is a sum
of simple classes all on the displayed dense orbit. Injective
restriction and the norm-leading coefficient prove the orbit assertion
at $w$. All generic constituents have the magnitudes calculated above.
In D the entire construction has one ambient central character,
since all its AJ exponents differ by roots up to Weyl action. This
character is $[w]$. The compact labelling in
Section~\ref{app:spin-fold} specifies a single full irreducible
from these data. This also accounts for the sheet choices in D: if
the two singleton lines occur over a very-even old orbit, reflection
in the singleton plane interchanges the lines and reverses the
orientation on the residual quotient. The hyperbolic summand
$K\oplus K^*$ has its canonical orientation. The two lines then
recover opposite old twins; for empty residual space their maximal
planes belong to opposite Grassmannian components. Thus no choice
of orientation is implicit in the magnitude calculation.
The generic representation is isotypic, so finite pushforward on
$V$ gives a positive multiple of one simple class up to shift.
Injectivity of restriction and the unit norm-leading coefficient
force multiplicity one and identify the full output at $w$.
\end{proof}

\subsection{The effect of the ladder on the diagram}
\begin{lemma}[Adding a complete half-integral ladder]\label{lem:spin-ladder-diagram}
Let $L_h=(h-\tfrac12,h-\tfrac32,\ldots,\tfrac12)$, $h\ge1$.
Adjoin $L_h$ to a list of genuine weight magnitudes bounded by
$h-\tfrac12$, and sort. Write $\beta$ for the old partition of the
compact diagram in Section~\ref{app:spin-fold}, $b_d$ for its
multiplicities, and $l=\ell(\beta)$. Put $s=1$ in type B and $s=0$
in type D. Then $l\le h+1$. To get the new partition, perform the
indicated operations, discarding zero parts:
\[
\begin{array}{@{}ll@{}}
\text{Condition}&\text{Operation on }\beta\\ \hline
h\equiv s\pmod2
 &\text{Add two to every part; append $h-l$ twos.}\\
h\not\equiv s\pmod2,\ l\le h-1
 &\text{Add two to every part; append $h-1-l$ twos and two ones.}\\
h\not\equiv s\pmod2,\ l=h+1
 &\text{Keep one singleton; add two to every other part.}
\end{array}
\]
In the first two cases every old tuple of highest-weight magnitudes
moves from size $d$ to size $d+2$. The new size-two tuple is zero;
the two singletons in the second case have magnitude $\tfrac12$.
In the last case $b_1\ge1$ and all old singleton magnitudes are
$\tfrac12$. At size three keep $\lfloor(b_1-1)/2\rfloor$ of them.
The new singleton has empty tuple and each other old tuple moves up
by two. The type D sign is fixed by the central character of the
target weight. Appending the positive ladder to a signed residual
weight adds $\binom h2$ to its character bit modulo two; reversing
the final sign exchanges the two target bits.
\end{lemma}

\begin{proof}
Let $a$ be the old general linear shape, $m_d$ its multiplicities and
$k_d$ its centered row labels. On Achar's integral input the ladder
adjoins every integer from $-h$ through $h-1$ once. The old entries
all lie in this interval. The first peel starts at $h-1$ and takes
$r_i=h+1-2i$ for $1\le i\le h$. After that peel each of the
opposite-parity values $r_i-1$ is still present. The second peel,
which starts from the bottom on each run, takes exactly these values:
each run starts at its lower end with one of them and alternates.
They attach in order, the cell $r_i-1$ to $r_i$. Removing the two
columns restores the entire original input multiset and the original
peel parity. Each selected entry $v$ in the next column has a unique
predecessor among $v,v-1$ in the second column. Distinct selected
entries differ by at least two and hence attach to distinct rows in
order. Every later attachment is exactly the corresponding old one.
Subtracting the column shifts $r_i$ gives the added raw pair $(0,-1)$,
with centered sum zero. Thus $m'_{d+2}=m_d$ and $k'_{d+2}=k_d$ for
$d\ge1$, while $m'_1=0$ and the $p=h-\ell(a)$ rows of size two
all have centered label zero. The cap also gives $\ell(a)\le h$,
since the first old peel selects values at distance at least two.

Let $\delta,\delta'$ be the two deficit lists of the compact diagram.
Set $e=(s+h)\bmod2$ and $q=e\delta_1\mathbf1_{p=0}$. The odd-size
parity rule gives $\delta'_{d+2}=\delta_d$ for odd $d\ge1$ and
$\delta'_1=e$: the total number of old odd-length rows is even.
The even-size zero-label test now gives $\delta'_2=q$ and
$\delta'_{d+2}=\delta_d$ for even $d\ge2$. Taking the second
differences from the multiplicity rule yields
\[
 b'_1=2e-q,\qquad b'_2=p+2q-e-\delta_1,\qquad
 b'_3=b_1-q,\qquad b'_{d+2}=b_d\quad(d\ge2).
\]
Telescoping the old rule gives $l=\ell(a)+\delta_1\le h+1$.
Since the orthogonal partition has even multiplicity at its even
sizes, $l\equiv s\pmod2$. Thus $q=1$ exactly in the last case of
the table. The centered labels and the shifts at sizes $d,d+2$
coincide for every $d\ge1$. Only the number of padding slots at
size three can change. When $l=h+1$ the old $\delta_1$ is one and
the first old column has height $h$. Its entries $y_i$ satisfy
$r_i-1\le y_i\le r_i$, by the gap of two and the two endpoints of
the interval. Therefore every old physical singleton has centered
label $\pm\tfrac12$, and $b_1=m_1+2-\delta_2\ge1$.
The tuple rule gives precisely the stated multiplicities of halves.
At rank zero the general linear input is empty: its type B deficits
are one in every positive degree and give $(1)$ with empty tuple;
its type D deficits vanish and give the empty partition.
Finally the type D assertion follows by summing the ladder
coordinates after subtracting $\tfrac12$ from each.
\end{proof}

\subsection{Identification in every rank}\label{sec:spin-identity}

Write $P(w)$ for the compact diagram and $F(w)=\gamma^{-1}(w)$ for
the ordinary labelled orbit. There are two ways to reduce the rank.
If all levels from $1/2$ to the greatest magnitude occur, remove one
complete ladder. Otherwise a missing level separates the magnitudes
into two lists. We first describe this second operation on $P$ alone.

\begin{lemma}[Separation at a missing level]\label{lem:spin-numerical-gap}
Split the ordered magnitudes of $w$ into a nonempty head $u$ with
least entry $U$ and a possibly empty tail $v$.
For a nonempty tail require its largest entry $V$ to be at most
$U-2$. For an empty tail require $U\ge3/2$.
In the latter case use $V=-1/2$ and take the tail partition to be
$(1)$ in B or empty in D. In type D choose either terminal sign.
Write $(b,\tau)=P(v)$, suppressing the central character.
Obtain $(a,\kappa)$ from Achar's inverse on $u-\tfrac12\mathbf1$
by adding $d/2$ to each row sum of length $d$.
Then $P(w)$ has partition $D(a)\sqcup b$. At each size $d$,
prefix the magnitudes of $\tau$ by
\begin{equation}\label{eq:spin-gap-join}
 \kappa^{(d)}-\bigl(F_d(a)+F_d(b)-(d\bmod2)\bigr)\mathbf1 .
\end{equation}
The central character in D is that of $w$.
\end{lemma}

\begin{proof}
Write $c$ for the type A shape of the signed tail. The positive
head, signed tail and negative head peel independently, since their
letters lie in separate runs and attachments use only equal or
adjacent letters. For an empty tail the heads are separated by
$2U\ge3$. Opposite heads have equal column heights by type A duality.
Thus their column shifts cancel on the tail. On a positive head row
of length $d$ the extra shifts give the centered sum
\[
       x=\kappa_i^{(d)}-F_d(a)-F_d(c).
\]
Its negative occurs on the opposite head by duality. Before combining
the three diagrams, a centered head column of height $r$ has
lowest raw entry at least $U+r-1$. A centered signed tail
column of height $t$ has highest raw entry at most $V-t+1$ and
$t\le V+1/2$, by the gap of two within each column. The latter
height bound also holds for the empty tail. Consequently
\[
 x\ge d(U-1)-F_d(c)\ge d(U-V-3/2)\ge d/2.
\]
Every centered type A label of the tail at size $d$, before applying
the shift $t_d$, is at most $d(V+1)-F_d(c)\le x$.
The new pairs are nonzero, so neither the parity sums nor the zero
tests in \eqref{eq:spin-fold-deficit} change. The partition gains
$D(a)$. Summing the multiplicity formula gives
$F_d(b)=F_d(c)+\delta_d$, so $x+(d\bmod2)-\delta_d$ gives exactly
\eqref{eq:spin-gap-join}. This same shift applies to every positive
tail label at size $d$, so the order is preserved. The new entry
also precedes any padding, since it is
at least $1/2$ at odd sizes and at least $d/2-1\ge0$ at even sizes.
\end{proof}

\begin{theorem}\label{thm:spin-identity}
In types $B_n$ and $D_n$ the half-integral diagram of
Proposition~\ref{prop:spin-half-fold} computes the ordinary
Lusztig--Vogan bijection on all genuine weights and all genuine
irreducible bundles. Both directions use $O(n)$ arithmetic operations
and $O(n)$ working words on ordered compact labels, starting from the
input alone. Every correction permutation in
Theorem~\ref{thm:spin-online} is the identity.
\end{theorem}

\begin{proof}
We induct on the rank in each series. For the empty residual spaces use the
conventions of Lemma~\ref{lem:spin-ladder-diagram}. The type D torus
in rank one has zero nilpotent and the character of its input weight.
On its two-dimensional vector space the diagram gives $(1,1)$ with
that magnitude and central character. Rank one in type B is included
in the two cases below.
In type D the outer isometry commutes with $F$ by naturality and
with $P$ by its central-character rule. We can therefore take the
positive terminal sign in comparing both orbits and fibres.

If every level from $1/2$ to the greatest magnitude $h-1/2$ occurs, remove
one occurrence of each to obtain a residual weight $v$. Its rank has
decreased by $h$. By induction its full labelled orbit is the diagram
output. Lemma~\ref{lem:spin-ladder-diagram} computes the effect of
restoring these letters to the diagram. Theorem~\ref{thm:spin-ladder}
computes the effect on the actual orbit and bundle, with exactly the
same partition, connected magnitudes and central character, including
the basic spin magnitudes at a retained singleton. Hence $F(w)=P(w)$.

If a level is missing, cut there as in
Lemma~\ref{lem:spin-numerical-gap}. In particular, if $1/2$ is
missing we may take the entire list as head. The Levi downstairs
is $\GL_{|u|}$ times the orthogonal tail group, where $|u|$ counts
entries. On the covering linear factor the half-determinant twist
gives precisely $(a,\kappa)$, since each multiplicity space of size
$d$ occurs $d$ times. The tail has $(b,\tau)=F(v)=P(v)$ by induction.
The two genuine representations descend through their common covering
sign. For an empty tail use just the double cover of $\GL_{|u|}$.
Use twice the scalar cocharacter on the head to lift it to the
cover. It is dominant in both series, so no term of
\eqref{geo:triangular} can exceed the degree $2\sum_i u_i$ in
\eqref{geo:transferformula}. For $w$ the unique maximizing assignment
up to the Levi Weyl group puts the largest magnitudes on the head
with positive signs. In D this fixes the sign parity on any tail,
including a tail of rank one. Even when a lower term attains that
degree, its norm is smaller and cannot increase in the Levi triangular
conversion. Thus the product Levi simple of index $(u,v)$ occurs
with coefficient $\pm1$. The embedded Levi orbit of partition $D(a)\sqcup b$ therefore
lies in the ambient support. In both cases we have proved
\[
                 \operatorname{part} P(w)\preceq
                 \operatorname{part} F(w).
\]

We record what follows \emph{if the two partitions at this cut
coincide}. Take a point $x$ of the embedded Levi orbit. Then $x$
belongs to the open ambient orbit: containment and equality of
dimensions imply orbit equality, including the choice of twin if the
partition is very even. Consider the coefficient of maximal head
scalar degree in the transfer.
The fixed locus in the smooth open orbit has tangent
$[\mathfrak l,x]$, so the embedded Levi orbit is open in that fixed
locus. A larger Levi orbit in the restricted support cannot specialize
to $x$. Restrict this coefficient from the reduced support intersection
to the open Levi orbit and identify bundles there with their fibres
at $x$. The specified product simple contributes its irreducible fibre,
and the other simples on this orbit have distinct irreducible fibres.
The clean restriction computation
\eqref{geo:excess} identifies this maximal-degree coefficient,
up to sign, with the top scalar-degree part of the ambient fibre
tensored by the excess conormal determinant. Indeed, writing $U_0$
for the isotropic head space and $M$ for the orthogonal tail, the
positive excess is the nilpotent kernel on
$\bigwedge^2 U_0\oplus(U_0\otimes M)$. The exterior square contributes
$F_d(a)-(d\bmod2)$ to the determinant exponent at size $d$ by
Section~\ref{orth:siegel}. The tensor product contributes $F_d(b)$
since strings of lengths $d,j$ give $\min(d,j)$ kernel vectors.
The determinant is trivial on connected tail tori. Its product with
the top part of the fibre is nonzero, so its degree must be the
global maximum that survives at $x$.
Thus the prescribed product irreducible occurs on that face.

Restrict the ambient fibre first to the connected multiplicity groups.
At size $d$ write $r_d$ for the multiplicity of $d$ in $a$. In each
connected constituent the scalar cocharacter is dominant in coordinates
adapted to the $r_d$ head planes. Its maximal face has the first
$r_d$ highest-weight coordinates on the general linear block and the
rest on the tail. Indeed only roots of scalar degree zero can lower
the highest weight on this face, as in Proposition~\ref{geo:face}.
At an even-dimensional orthogonal factor a signed terminal coordinate
belongs to the head if the tail space is zero, and to the tail
otherwise. This includes a rotation torus, where the face is the
character itself. The head values obtained from the prescribed constituent by
removing the determinant are exactly \eqref{eq:spin-gap-join}.
The numerical gap inequality proves these values are nonnegative
and precede the tail values, with strictly positive values at odd row
sizes. A tie gives the same list of magnitudes. Consequently this one
constituent determines all the ambient magnitudes even if there are
several constituents on the maximal face. Together with the ambient
central character of $w$, they determine the full genuine labelled
orbit by Section~\ref{app:spin-fold}. This proves $F(w)=P(w)$
whenever their partitions coincide.

To finish, let $T=P^{-1}F$, a permutation by
Proposition~\ref{prop:spin-half-fold} and ordinary Lusztig--Vogan.
At every nonfixed input $w$ we have proved
\[
       \operatorname{part}P(w)\prec\operatorname{part}P(Tw).
\]
Since $T$ is injective, every iterate of a nonfixed input is again
nonfixed. This would give an infinite strictly increasing chain of
partitions of the same integer. Hence $T$ is the identity, completing
the induction. Proposition~\ref{prop:spin-half-fold} gives both
complexity bounds.
\end{proof}

\begin{example}[A gap of two in $\Spin_{12}$]
In $\Spin_{12}$ take $w=(7,7,3,3,1,\pm1)/2$. The missing magnitude
$5/2$ separates the two copies of $7/2$ from the remaining four
coordinates. The head has one row of length two and label $7$.
The tail has shape $(4,4)$ and its symplectic label is zero. Thus the
new shape is $(4,4,2,2)$. At size two the determinant exponent is
$F_2((2))+F_2((4,4))=2+4=6$, leaving highest weight $7-6=1$.
The sign choices have central-character bits $0$ and $1$ respectively.
Here $c_+\equiv 0+1-3\equiv0\pmod2$, so the first orbit is the
positive Siegel twin and the second is its opposite. Both have the
same two symplectic labels.
\end{example}

\subsection{The genuine chamber in odd dimension}\label{sec:spin-b-chamber}

Let $G=\Spin_{2n+1}$ and use orthonormal coordinates $w_1\ge\cdots\ge w_n$.
A genuine weight has all coordinates in $\tfrac12+\mathbb Z$.
For a partition $a$ set $D(a)=a\sqcup a$ and
$F_d(a)=\sum_{e\in a}\min(d,e)$, counting repeated parts.

\begin{proposition}\label{prop:spin-b-chamber}
Suppose $w_n\ge 3/2$. Apply Achar's inverse to the integral list
$w-\tfrac12\mathbf1$, obtaining a partition $a$ of $n$ and the tuple
$k^{(d)}$ of row labels at each size $d$. The orbit of $w$ has partition
$\beta=D(a)\sqcup(1)$. The nonnegative highest-weight coordinates on the
multiplicity space of size $d$ are
\begin{equation}\label{eq:spin-b-chamber}
 \nu^{(d)}=k^{(d)}+
   \bigl(d/2-F_d(a)-1+(d\bmod 2)\bigr)\mathbf1 .
\end{equation}
These coordinates and the genuine central character determine the full fibre.
Conversely, remove one singleton from such a partition, halve all multiplicities,
undo \eqref{eq:spin-b-chamber}, apply batched insertion, and add
$\tfrac12\mathbf1$. The terminal-coordinate test recognizes the image.
Each direction takes $O(n)$ arithmetic operations on ordered compact labels.
\end{proposition}

\begin{proof}
Use the inverse image of the Siegel Levi $\GL(U)$, $\dim U=n$, in $G$.
Its genuine character $\det^{1/2}$ has orthonormal weight
$\tfrac12\mathbf1$. Indeed the cover of the Levi is given by
$\{(g,z):z^2=\det g\}$ in the spin covering of
$U\oplus\mathbb C\oplus U^*$. Tensoring by $z$ translates every
weight by $\tfrac12\mathbf1$; on the size-$d$ multiplicity space of $U$
it translates the label by $d/2$. Thus the Levi parameter of $w$ is
$(a,k^{(d)}+\tfrac d2\mathbf1)$. At the highest scalar degree the finite
restriction argument of Section~\ref{orth:siegel} contains its simple
with unit coefficient. One may double the scalar cocharacter to lift
it to the cover. Its highest degree is still attained only by the positive
assignment since every $w_i>0$. Support preservation gives the lower
bound $D(a)\sqcup(1)$.

Let $h_i=a'_i$. Add $1/2$ to each entry in the shifted general linear
columns for $w-\tfrac12\mathbf1$ to obtain columns $C_i$. Each has gaps
at least two and all entries are at least $3/2$. For the first upper bound
take the isotropic flag with residual $\SO_{2h_1+1}$ and general linear
blocks of sizes $h_2+h_3,h_4+h_5,\ldots$. On the covering Levi put $C_1$
in the orthogonal block and $v=(C_i,-C_{i+1}^{\mathrm{rev}})$ in each
paired general linear block. A missing column is empty. Subtract $2\rho$
of the respective blocks. The result is Levi dominant, including the last
entry in the orthogonal block since its $2\rho$ ends in $1$. It belongs
to the genuine lattice because the subtracted shifts are integral. The
point-class and parabolic induction calculation of Section~\ref{orth:siegel}
therefore has unique greatest-norm dominant index $w$ with unit coefficient.
The support of this induced class contains the orbit of $w$.

For the second bound use the pairs $(1,2),(3,4),\ldots$, with the block
of size $b=h_1+h_2$ innermost next to the residual line. In the innermost
$\SO_{2b+1}$, the parabolic stabilizing a maximal isotropic subspace $U_b$
has nilradical with quotient $U_b$ and kernel $\bigwedge^2 U_b$. Retain
the inverse image of this kernel in the nilradical of the whole flag. This
is a parabolic-stable vector subbundle, and in the inner space its elements
have square zero and rank at most $b$. Its Koszul numerator introduces the
alternating exterior powers of one standard block or its dual. Choose the
orientation of this block so that the weights in the numerator are the sums
of distinct standard coordinates; replacing the block by its contragredient
is a Weyl conjugacy in type~$B$. Set $v=(C_1,-C_2^{\mathrm{rev}})$ in
this convention. In the inner block choose the highest weight
$\mu=v-2\rho_{\GL_b}-\mathbf1_{\rm pos}$, where $\mathbf1_{\rm pos}$
selects the positive coordinates of $v$. This is dominant: across the join
the gap is at least three before the subtraction. The other blocks use the
weights of the first construction with their pairs renumbered.

The exterior Pieri rule gives summands with highest weights
$\mu+\epsilon$ for zero-one vectors $\epsilon$ with $\mu+\epsilon$
dominant, each once and with sign $(-1)^{\sum\epsilon_i}$. The normalization
by a half determinant on this block preserves the ordinary Pieri rule.
The greatest-norm point-class term of each summand has weight
$\mu+\epsilon+2\rho_{\GL_b}=v-\mathbf1_{\rm pos}+\epsilon$.
Only $\epsilon=\mathbf1_{\rm pos}$ attains $\|v\|$, since every
$|v_i|\ge 3/2$; this summand occurs, as $v-2\rho_{\GL_b}$ is dominant.
The other blocks have their unique point-class maxima. The second supported
class again contains the simple at $w$ by triangularity.

For a prefix of $t$ rows the uncorrected paired blocks contribute at most
$2\min(t,h_i+h_{i+1})$ by the flag estimate of Section~\ref{orth:siegel}.
Compared with the two columns of heights $2h_i,2h_{i+1}$ in $D(a)$, the
excess can be positive only for $2h_{i+1}<t<2h_i$. These intervals have
disjoint interiors. The first bound has an additional singleton at row
$2h_1+1$ from its residual zero orbit. The second bound has the additional
singleton at row $b+1$, since its inner square-zero upper bound is $(2^b,1)$.
For $t\le b$ the extra singletons have no effect and one of the bounds is
exact. For $b<t\le2h_1$ the first bound is exact, since its paired-block
intervals end by $2h_2\le b$. For $t>2h_1$ both have counted the extra
singleton. The lower and upper bounds therefore force the partition $\beta$.

At the open embedded Levi orbit the excess conormal of Siegel restriction
has positive determinant given by the determinant of the nilpotent kernel on
$\bigwedge^2 U\oplus U$. The exterior-square exponent at size $d$ is
$F_d(a)-(d\bmod2)$ by the calculation in Section~\ref{orth:siegel}; the
summand $U$ adds one. The generic highest-degree coefficient is the maximal
scalar-degree space of the fibre times this determinant. To identify that
space, restrict the fibre to the inverse image of the connected triple
centralizer. In an odd-size multiplicity space, a rotation on one torus
coordinate is repeated $d$ times in the ambient vector representation.
Its loop lifts to the nontrivial covering element for odd $d$, so the
connected orthogonal highest-weight coordinates of a genuine fibre are
half-integral. At even sizes the factors are simply connected symplectic
groups and their coordinates are integral. At every odd size $d>1$ occurring
in $a$, the multiplicity $2m_d$ is even and the last orthogonal coordinate
is nonzero. The components may reverse its sign independently: pair its
reflection with a reflection in the size-one factor, whose dimension is odd.
Every nonidentity component downstairs reverses at least one such sign. Hence the
stabilizer of any connected highest weight in the full centralizer is the
preimage of the connected centralizer downstairs. On that preimage the
highest weight and the action of the covering kernel specify the irreducible,
including when the kernel is in a separate component. Clifford theory now
gives a unique induced genuine irreducible. Its maximal scalar-degree space
is the single Levi module obtained by taking all terminal signs positive
and the usual highest Levi space within that constituent.

As in Section~\ref{orth:siegel}, the local simple indexed by $w$ occurs
in the top transfer with unit coefficient. No larger Levi orbit can meet
the support just determined, since its doubled partition plus a singleton
would exceed $\beta$ in closure order. Restriction to the open Levi orbit
therefore identifies its fibre with the single maximal scalar-degree space
just calculated, tensored by the excess determinant. Removing this determinant
from $k^{(d)}+\tfrac d2\mathbf1$ gives \eqref{eq:spin-b-chamber}.
The inverse arithmetic in the statement recovers exactly the prescribed
weight or, on input outside the image, fails the partition, label or
terminal-coordinate test. Column heights and their prefix sums give every
$F_d(a)$ in one scan. Multiplying the labels by two throughout gives
integer arithmetic and adds only $O(n)$ work to the type~$A$ algorithm.
\end{proof}

\subsection{A linear algorithm for half-integral weights in type D}
\label{sec:spin-d-separated}

Let $w=(w_1,\ldots,w_n)$ be a dominant genuine weight of $\Spin_{2n}$,
in orthonormal coordinates.  All its entries lie in $\mathbb Z+\tfrac12$.
Put $u=(w_1,\ldots,w_{n-1},|w_n|)$ and
$t=u-\tfrac12\mathbf1$.  Compute the integral type A inverse of $t$,
with partition $a$, raw row-sum tuples $k_d$ at length $d$, and shifted
diagram $Y^0$.  Call a column of $Y^0$ a zero column if it contains a
zero.  Since $t$ is nonnegative, that zero must be the bottom entry.

\begin{theorem}\label{thm:spin-d-separated}
Suppose that no two consecutive columns of $Y^0$ are zero columns.
This includes every $w$ with $|w_n|\ge\tfrac32$.
The Jordan partition of $\gamma^{-1}_{\Spin_{2n}}(w)$ is $a\sqcup a$.
The connected highest-weight magnitudes at length $d$ are
\begin{equation}\label{eq:spin-d-row}
  \nu_d=k_d+\bigl(\tfrac d2-F_d(a)+(d\bmod 2)\bigr)\mathbf1.
\end{equation}
For $w_n>0$ take the Siegel orientation and the constituent with
positive terminal coordinates at every odd size, wherever applicable.
For $w_n<0$ apply the outer isometry reversing the final coordinate.
The covering kernel acts by its nontrivial character.

On the image, halve the Jordan multiplicities, recover $k_d$ by
\eqref{eq:spin-d-row}, and apply the batched type A algorithm.  Add
$\tfrac12$ to every output coordinate and restore the terminal sign.
Both directions take $O(n)$ arithmetic operations and $O(n)$ words on
ordered input, with the fibre specified by these tuples and its sign.
\end{theorem}

\begin{proof}
First take $w_n>0$.  The inverse image of the Siegel Levi in the spin
group is the cover of $\GL(U)$ with character $\det(U)^{1/2}$.
Indeed its maximal torus has lattice
$\mathbb Z^n+\mathbb Z(\tfrac12,\ldots,\tfrac12)$ and Levi roots
$e_i-e_j$.  Tensoring by this character sends integral to genuine
equivariant sheaves.  It commutes with the Springer pushforward and
with intermediate extension, shifting all $n$ weight coordinates
by $\tfrac12$.  At size $d$ it shifts the row labels by $d/2$, since
each multiplicity space occurs $d$ times in $U$.  Thus the shifted
diagram for this Levi calculation is $Y=Y^0+\tfrac12$ cell by cell,
with raw row sums $k_d+\tfrac d2\mathbf1$.

Use the two flags of Section~\ref{orth:siegel}, with their preimages
in the spin group.  In a paired general linear block, the gap where
one column meets the reversed negatives of its neighbor is the sum
of their bottom entries in $Y$.  The hypothesis makes that sum at
least two.  Gaps inside each column are already at least two.  The
first column on a residual even orthogonal factor is positive and has
the same internal gaps.  Hence subtracting the local $2\rho$ gives
a dominant point weight for either flag.  It is a character of the
actual Levi in the cover: the starting weight is a signed ordering
of $w$, and the subtracted vector lies in the root lattice.  The
point-class and induction argument of Section~\ref{orth:siegel}
therefore gives the same two partition bounds.  The incidence varieties
and their flags are unchanged under the central covering.

For the lower bound use the scalar cocharacter with all entries $2$,
which lifts to $\Spin_{2n}$.  This doubles the degrees of the Siegel
restriction in Section~\ref{orth:siegel} and preserves their ordering.
The transferred simple contains the Levi simple of index $u$ in its
highest degree.  Its orbit on $U$ has shape $a$ by the determinant
twist just proved.  The two bounds force the orbit of
$x\oplus(-x^{\mathsf t})$ for $x$ of shape $a$, including its Siegel
orientation in the very-even case.  The excess conormal determinant
is computed in the Lie algebra, so its exponent at size $d$ is still
$F_d(a)-(d\bmod2)$.  Removing it from the top face gives
\eqref{eq:spin-d-row}.

Let $h_j$ be the height of column $j$.  The smallest raw entry there
is the shifted bottom entry plus $h_j-1$.  It is at least
$h_j+\tfrac12$ except at zero columns, where it is $h_j-\tfrac12$.
Among the first $d$ columns at most $\lceil d/2\rceil$ are zero
columns.  Consequently each raw row sum of length $d$ is at least
$F_d(a)-(d\bmod2)/2$.  Formula~\eqref{eq:spin-d-row} gives
nonnegative integral symplectic labels at even sizes and strictly
positive half-integral orthogonal magnitudes at odd sizes.

To see that this determines the full fibre, write $m_d$ for the
multiplicity of $d$ in $a$.  The connected orthogonal factor at an
odd size is $\SO_{2m_d}$.  A loop rotating one two-plane in it
rotates $d$ such planes in the ambient vector representation.  For odd
$d$ this loop lifts to a path from $1$ to $-1$ in the spin cover.
Thus, if there is an odd size, the preimage of the identity component
is connected, and the component group still flips an even number of
orthogonal terminal signs.  Its action on the computed connected
constituents is free since each such coordinate is nonzero.  Inducing
one constituent from the identity component therefore determines a
unique full irreducible.  With no odd sizes, the stabilizer in $\SO$
is a product of simply connected symplectic factors.  Its preimage
is their product with the covering kernel, whose character is specified
in the statement.  The outer isometry gives the prescription for the
other terminal sign in both cases.

The forward instructions reverse the operations just proved.  The
column predicate is checked during Achar's peel, and the prefix sums
of $h_j$ give all $F_d(a)$ in one pass.  These scans, the type A
inverse, and batched insertion each have linear arithmetic cost.
\end{proof}

\begin{example}
For $w=(\tfrac32,\tfrac32,\tfrac32,\tfrac32)$ in type $D_4$,
the shifted general linear diagram for $t$ is one row of four ones.
Thus $k_4=4$, $F_4(a)=4$ and $\nu_4=2$.  The result is the positive
$(4,4)$ orbit with the three-dimensional $\Sp_2$ representation and
the nontrivial action of the kernel.  For $w=\tfrac12\mathbf1$, the
translated row has four consecutive zero entries.  The triality
calculation gives the regular orbit $(7,1)$ in this case.  It
illustrates precisely where allowing a gap of one in the flag argument
could give an incorrect partition.
\end{example}

\subsection{Genuine bundles on odd hooks and subregular orbits}\label{sec:spin-subregular}

Suppose the Jordan form of a nilpotent element has one odd block of
length $2m+1\ge3$ and all its other blocks are singletons. On such
a hook the genuine correspondence is a coordinate shift.
We use Bourbaki numbering and orthonormal coordinates $\varepsilon_i$.

\begin{theorem}\label{thm:spin-hooks}
For $G=\Spin_{2n+1}$, take the partition $(2m+1,1^{2r})$ with
$m+r=n$ and $m,r\ge1$. A genuine fibre is specified by
$\nu_1\ge\cdots\ge\nu_r>0$ in $\mathbb Z+\tfrac12$, the absolute
coordinates of its connected highest weight. Its LV weight is
\[
 (\nu_1+2r-1,\,\nu_2+2r-3,\,\ldots,\,\nu_r+1,\,(\tfrac12)^m).
\]
For $G=\Spin_{2n}$, take $(2m+1,1^{2r+1})$ with $m+r+1=n$ and
$m,r\ge1$. A genuine fibre is specified by such a tuple $\nu$
and its character on $Z(G)$, extending the action of $-1$.
Its LV weight has absolute coordinates
\[
 (\nu_1+2r,\,\nu_2+2r-2,\,\ldots,\,\nu_r+2,\,(\tfrac12)^{m+1}).
\]
Choose the sign of the last coordinate so that the weight has the
given central character. In both displays $(\tfrac12)^j$ denotes
$j$ copies of $\tfrac12$. To invert, count the coordinates of absolute
value greater than $\tfrac12$, subtract the displayed shifts and check
the resulting tuple and the range of $r$. In even dimension read the
central character from the input weight modulo the root lattice.
With doubled coordinates these operations take $O(n)$ integer operations.
\end{theorem}

\begin{proof}
The triple centralizer in the orthogonal group of determinant one
consists of $(\det B,B)$ on the long block and the singleton space.
In odd ambient dimension $B\in\mathrm O_{2r}$. Its connected inverse
image in $G$ is $\Spin_{2r}$, interpreted as the double rotation torus
when $r=1$. Reflection interchanges the two choices of sign for the
last connected coordinate. Genuineness makes that coordinate
half-integral and hence nonzero. Inducing either irreducible to the
whole centralizer gives the unique irreducible above the pair. Its
trace vanishes on the other component. In even ambient dimension
$B\in\mathrm O_{2r+1}$. The other component contains the scalar
$-I$ of the ambient special orthogonal group. Thus the full lifted
centralizer is $\Spin_{2r+1}Z(G)$, with intersection $\{1,-1\}$.
This proves the two descriptions of the fibres.

The Dynkin grading is even. Its positive coordinates are
$2m,2m-2,\ldots,2$, and the remaining coordinates vanish. The
semisimple root system of its Levi is $B_r$ in odd dimension and
$D_{r+1}$ in even dimension. Write $\rho_0$ for its positive
half-sum and put $u=\frac12\sum_{i=1}^m\varepsilon_i$. In odd
dimension take $S=e^u$ times the sum of the two connected characters
of highest weights $(\nu_1,\ldots,\pm\nu_r)$. All exponents are Spin
weights and the sum is invariant under the Levi Weyl group, so it is an
integral virtual Levi character. On the connected centralizer it gives
the required sum. For $B$ of determinant $-1$, the grade-zero
space of the defining representation carries $(-1)\oplus B$.
Any semisimple such $B$ has an eigenvalue $-1$, since its other
eigenvalues occur in reciprocal pairs apart from $\pm1$.
On conjugating into the Levi torus at least one grade-zero torus
coordinate is therefore $-1$. Pair the terms of $S$ by the sign
change in that coordinate. Their coefficients agree and their values
are opposite because their exponents differ by an odd integer there.
The trace vanishes, as required on the full stabilizer.

In even dimension start with the Levi representation of highest
weight $u+(\nu_1,\ldots,\nu_r,\pm\tfrac12)$, writing the two
summands on their disjoint coordinate blocks. The two signs differ
by one $\varepsilon_n$, so they give the two distinct genuine central
characters. Choose the prescribed one. The orthogonal branching rule
from $D_{r+1}$ to $B_r$~\cite[\S4.2, (4.7)]{Molev} restricts this representation to the
multiplicity-one constituents with highest weights $\nu'$ satisfying
\[
  \nu_1\ge\nu'_1\ge\nu_2\ge\nu'_2\ge\cdots
     \ge\nu_r\ge\nu'_r\ge\tfrac12,
  \qquad \nu'_i\in\mathbb Z+\tfrac12 .
\]
The coordinates $u$ restrict trivially on the connected Lie algebra.
The entire restriction has the prescribed central character.
Subtract the lifts of the strictly smaller tuples inductively,
using that same central character. This gives a virtual character
$S$ restricting to the desired full fibre. Its leading Levi
highest weight on the last coordinates is $b=(\nu,\pm\tfrac12)$;
each term subtracted has highest weight $(\nu',\pm\tfrac12)$ with
$\nu'\le\nu$ coordinatewise and strict inequality somewhere.

In either case multiply $S$ by the grade-zero denominator in
\eqref{eq:char-row}, then fold to the ambient dominant chamber.
Write $b=\nu$ in odd dimension. The terms of the denominator have
exponents $\rho_0-w\rho_0$. For a weight $z$ of the leading fibre
character on the last coordinates, its squared norm is at most
$\|b\|^2$ and both $(z,\rho_0)$ and $(z,-w\rho_0)$ are at most
$(b,\rho_0)$. These inequalities follow from the weight polytope;
in odd dimension the two connected highest weights belong to the
single $B_r$ orbit of $b$. Also $-(\rho_0,w\rho_0)\le\|\rho_0\|^2$.
Expanding the square thus gives
\[
   \|z+\rho_0-w\rho_0\|^2\le\|b+2\rho_0\|^2 .
\]
Equality requires $w\rho_0=-\rho_0$ and $z=b$, since $\rho_0$ is
regular in the Levi chamber. This extremal term has coefficient
$\pm1$. Each smaller highest weight in the even-dimensional lift
gives a strictly smaller bound. Adding the common head $u$ and
moving to the dominant chamber now gives the displayed coordinates.
In type $D$ folding preserves the central character.

The resulting maximum-norm simple occurs with unit coefficient in
the row by triangularity. The supported-basis property puts its
support inside the hook closure. For the opposite inclusion choose
the Levi with $r$ one-dimensional general linear blocks and an
orthogonal tail, putting the $r$ large coordinates on those lines.
Finite restriction~\eqref{geo:transferformula} applies also to this
Levi in $G$: its fixed flag varieties are indexed by the Weyl cosets
and the cotangent normal characters comprise both signs of every
complementary root. One can double an integral vector of distinct
positive central coordinates on the lines to obtain a Spin cocharacter
with this Levi. The term for the chosen coset occurs in the Levi
simple basis of the restriction with nonzero coefficient: all
translates of the ambient leading index have its norm and coefficient
sign, and all lower ambient terms and lower terms of Levi triangularity
have smaller norm. The derived tail is $\Spin_{2m+1}$ or $\Spin_{2m+2}$.
Its local index is a minuscule spin or half-spin weight. Its Springer
class is already simple up to sign, since no smaller dominant weight
occurs in its central coset. Over the regular orbit the Springer map
is an isomorphism and its line has rank one. This also applies to
$\Spin_3$ and to the two factors of $\Spin_4$. Hence the local
support contains the regular tail orbit. Its Jordan shape in the
ambient space is the desired hook, since each line and its dual add
two singleton blocks. By support preservation under finite restriction
the ambient simple has exactly the hook support. On the open orbit
the row restricts to the specified irreducible, whereas the different
simples with that support restrict up to shift to distinct irreducibles.
This identifies the full fibre of the maximum-norm index.
\end{proof}

In type $B_n$ the choice $r=1$ gives all genuine fibres on the
subregular orbit, over the two rotation weights $\pm t$ for
$t\in\tfrac12+\mathbb Z_{\ge0}$. Their indices are
$(t+\tfrac12)\omega_1+\omega_n$, including the example in $\Spin_7$.

\begin{proposition}\label{prop:spin-subregular}
For $\Spin_{2n}$, $n\ge4$, the subregular partition is $(2n-3,3)$.
Its two genuine fibres are the central characters $\chi_j$ of
$\omega_j$ for $j=n-1,n$, and
\[
  \gamma_G(\mathcal O_{\rm subreg},\chi_{n-1})=\omega_1+\omega_n,
  \qquad
  \gamma_G(\mathcal O_{\rm subreg},\chi_n)=\omega_1+\omega_{n-1}.
\]
\end{proposition}
\begin{proof}
Ostrik uses a parabolic of semisimple Levi rank one in the
subregular calculation~\cite[\S4.6]{Ostrik}. Here we twist the
corresponding row by a half-spin weight to prescribe the central
character. The two odd blocks have distinct sizes and occur
once. Their simultaneous orthogonal signs form $\{I,-I\}$, so the
full triple centralizer in $G$ is its center. The eigenvalues of the
characteristic on the two blocks give the positive coordinates
$2n-4,2n-6,\ldots,2$ together with a second $2$ and a last coordinate
$0$. The sole positive root of grade zero is
$\alpha=\varepsilon_{n-2}-\varepsilon_{n-1}$, and there are no
grade-one roots. Either half-spin fundamental weight $\mu$ is
orthogonal to $\alpha$, so $e^\mu$ is a Dynkin-Levi line giving the
prescribed central character. Its supported row is
$A_\mu-A_{\dom(\mu+\alpha)}$. The latter index has squared norm
$\|\mu\|^2+2$. In this central coset every coordinate is a half-integer,
the unique dominant index of minimum norm is $\mu$, and squared norms
differ by even integers because the type $D$ root lattice is even.
Hence only $\mu$ can occur strictly below $\dom(\mu+\alpha)$ in its
simple expansion. The minuscule index $\mu$ has regular support by
the preceding Springer argument. The supported row restricts to the
given nonzero line on the subregular orbit, so its index must be
$\dom(\mu+\alpha)$. Taking the dominant representative gives one
coordinate of absolute value $3/2$ and reverses the parity of the
negative signs of $\mu$. This is $\omega_1$ plus the other half-spin
fundamental weight.
\end{proof}

\subsection{Linear time on the minimal Spin orbit}\label{sec:spin-minimal}

The projection from the highest root has a particularly simple form in
orthonormal coordinates.  Its two new coordinates have the same absolute
value, and the remaining absolute values are already in order.  This gives
a linear algorithm in the rank, including for genuine fibres.  For earlier
work on the induced characters of classical minimal orbits see
Liang and Zhang~\cite{LiangZhang}.

\begin{proposition}\label{prop:spin-minimal}
Let $G=\Spin_{2n+1}$ for $n\ge3$, or $G=\Spin_{2n}$ for $n\ge4$.
On the minimal nilpotent orbit, encode a fibre by the Dynkin labels of
its highest weight away from node $2$.  In this encoding both directions
of the ordinary correspondence take $O(n)$ arithmetic operations and
$O(n)$ words.  Given any dominant weight, the inverse also decides
whether its orbit is minimal in the same bounds.
\end{proposition}

\begin{proof}
In these ranks the highest root is $\theta=e_1+e_2=\omega_2$.
For the Dynkin Levi $L=Z_G(\theta^\vee)$ the grade-two space is the
line of the highest root.  Thus the full triple centralizer is
$H=\ker(\theta:L\to\mathbb G_m)$.  Its derived roots are the roots
perpendicular to $\theta$.  The character $\omega_2$ generates the
character group of $L$, so $H$ is connected.  Restriction of torus
weights to $H$ has kernel $\mathbb Z\theta$.  Consequently every
dominant $H$-weight has a unique $L$-dominant lift $\mu$ with Dynkin
label $\mu_2=0$.  The half-integral Spin weights are included.

Put $a=\mu+\rho$ in orthonormal coordinates and define
\[
 p=a_1+a_2,\qquad s=(a_1-a_2)/2,\qquad
 U=(s,-s,a_3,\ldots,a_n),\qquad X=\dom(U).
\]
Corollary~\ref{cor:minimal-all} gives $X+\rho$ for even $p$ and $X+\rho-\alpha_i/2$ for
odd $p$, where $\alpha_i$ is the unique simple root perpendicular to
$X$ in the odd case. Indeed $U$ is the orthogonal projection of $a$
to $\theta^\perp$.
Since $s>0$ and $|a_3|,\ldots,|a_n|$ strictly decrease, the only
repetition among the absolute values in $U$ is the pair at $s$, possibly
a triple if a tail coordinate has that absolute value.  In type $B$
the tail is positive. In type $D$ there is at most one zero.
If $p$ is odd, $s$ has the opposite fractional part to
$a_3,\ldots,a_n$, so a triple is impossible.

To compute $X$, insert the two copies of $s$ in the decreasing list of
absolute tail coordinates.  In type $D$ choose the sign of the last
coordinate so that the product of the entries of $X$ has the sign of
the product of the entries of $U$; a zero last coordinate requires no
choice.  This is precisely the dominant representative for the group
of even signed permutations.

Conversely, apply the two tests of Corollary~\ref{cor:minimal-all}
to the Dynkin labels of $w$. They recognize the minimal orbit and
recover $X$ in one scan. Choose a vanishing long simple root of $X$
and delete the two absolute coordinates equal along this wall,
writing $s$ for their common value. This includes the terminal wall
$X_{n-1}=-X_n$ in type $D$.
The remaining magnitudes give $a_3,\ldots,a_n$ in order.  In type $D$
with nonzero entries assign $a_n$ the sign opposite to that of $X_n$;
if the remaining list ends in zero, leave it zero.  Recover
\[
                    a_2=a_3+1,\qquad a_1=a_2+2s .
\]
The first equality follows from $\mu_2=0$. The desired lift is $a-\rho$.
Every vanishing long simple root uses
two copies of the same $s$, even in the threefold tie.  Thus the first
such wall suffices. Reconstruction takes a constant number of passes
through the coordinates. Conversion between
Dynkin labels and orthonormal coordinates uses adjacent differences
and suffix sums in the two directions, also in $O(n)$ operations.
\end{proof}

\begin{example}
For $\Spin_7$ take $\mu=\omega_3$.  Here $a=(3,2,1)$ and $p=5$,
so $X=(1,\tfrac12,\tfrac12)$.  Correcting at $\alpha_2$ gives
$w=(\tfrac72,\tfrac32,\tfrac32)$, with Dynkin labels $(2,0,3)$.
In $\Spin_8$ the lift $\mu=\omega_4$ gives $p=6$ and
$X=(\tfrac32,\tfrac12,\tfrac12,-\tfrac12)$.  Its weight $X+\rho$
has Dynkin labels $(2,1,2,1)$.  Deleting either equal pair of magnitudes
on the two vanishing simple walls leaves the same tail
$(\tfrac32,\tfrac12)$ after the sign is restored.
\end{example}

\subsection{The first two half-integral levels in odd dimension}
\label{spin:two-levels}

In type $B_n$, a genuine weight whose largest orthonormal coordinate is
at most $3/2$ has the form
\[
       \lambda_a=((3/2)^a,(1/2)^{n-a}),\qquad 0\leq a\leq n.
\]
These weights form a chain in dominance order. This observation lets us
identify the fibres of a sequence of supported extensions without any
canonical-basis calculation.

\begin{proposition}\label{spin:b-two-levels}
Let $n\geq2$, and put $r=\lfloor n/2\rfloor$. The inverse image of
$\lambda_0$ is the genuine line on the regular orbit of $\Spin_{2n+1}$.
For $1\leq a\leq r$ the Jordan partition is
\[
                   (2n-2a+1,\,2a-1,\,1).
\]
At $a=1$ the two weights of the fibre on the covering torus of the
singleton $\SO_2$ are $\pm1/2$. For $2\leq a\leq r$ the three parts are
distinct, and the fibre is the unique genuine irreducible representation
of the finite triple centralizer, of dimension two.

For $r+1\leq a\leq n$ the partition is $(n,n,1)$. Put $m=a-r-1$.
When $n$ is even, the full triple centralizer is $\SL_2\times\mu_2$,
and the fibre has $\SL_2$ highest weight $m$ and nontrivial $\mu_2$
character. When $n$ is odd, the fibre has weights $\pm(m+1/2)$ on the
covering torus of the $\SO_2$ at size $n$. Each direction uses $O(n)$
arithmetic operations on these compact labels.
\end{proposition}

\begin{proof}
The only dominant weights in the spin coset below or equal to
$\lambda_a$ are $\lambda_b$ for $0\leq b\leq a$. Indeed a dominated
weight has largest coordinate at most $3/2$, and its coordinate sum
is at most $n/2+a$. Conversely $\lambda_a-\lambda_b$ is a sum of
positive short roots for $b\leq a$. At $a=0$ the unique minimal
index in the coset is the genuine minuscule weight. Its Springer class
restricts to the corresponding line on the regular orbit, giving the
assertion there.

For each $a>0$ we construct an irreducible representation of the
Dynkin Levi $L$ whose restriction to the full triple centralizer
contains the stated fibre. Its supported pushforward on the
Jacobson--Morozov resolution restricts on the dense orbit to that
actual representation. Every constituent of the restriction has
nonzero coefficient, up to the common shift, in the ordinary simple
basis: the boundary classes restrict to zero and the distinct
irreducible fibres are independent there. We will bound every index
in the supported row by $\lambda_a$. By triangularity the bound
also holds in the simple basis. The proposed fibres are pairwise
distinct, so induction along the chain then identifies $\lambda_a$.

Write $e_i$ for the standard orthonormal weights. For a Levi highest
weight $\eta$ use Proposition~\ref{prop:char-compact} to form the
row from the single monomial $e^\eta$. The factors multiplying it in
\eqref{eq:char-row} are $1-e^\alpha$ on positive grade-zero roots and
$1-e^{-\alpha}$ on grade-one roots. In the following calculations a
pair is a block of two equal positive entries of the characteristic.
Its grade-zero root is $e_i-e_j$, $i<j$. For highest entries
$(1/2,1/2)$ this factor can produce at most one coordinate of
absolute value $3/2$. If the entries are $(1/2,-1/2)$ it can produce
two. All coordinates in either case have absolute value $1/2$ or
$3/2$ after expansion. We take $1/2$ on every singleton block.
Each of these choices is a dominant Levi weight in the Spin lattice.

For the partition $(2n-2a+1,2a-1,1)$ with $a\leq r$, the positive
grades of an odd Jordan string of size $2s+1$ are $2,4,\ldots,2s$.
The two long strings therefore give $a-1$ pairs. The grade-zero
space in the vector representation has dimension three and gives
one further positive Levi root, the short root $e_n$. There are no
grade-one roots. Take $\eta=(1/2)^n$. Each of these $a$ factors can
produce at most one coordinate of size $3/2$, proving the row bound.
The lift acts projectively through the spin representation of the
residual $\SO_3$, since its general linear factors act by scalars.
At $a=1$ the rotations of the singleton plane have the two spin
weights $\pm1/2$, interchanged by the other component. For $a\geq2$
the three odd parts are distinct. Their sign changes of total
determinant one act on the grade-zero three-space as the diagonal
Klein four group in $\SO_3$. Its inverse image in $\Spin_3$ acts
irreducibly on the spin two-space: lifts of half-turns about two
perpendicular axes anticommute. The full triple centralizer has
order eight, and its quotient by the covering kernel has four
linear characters. The sum of squares of dimensions now gives
uniqueness of the genuine two-dimensional irreducible.

Suppose next that $n=2r+1$ and the partition is $(n,n,1)$. There
are $r$ pairs and a residual $\SO_3$, again with even grading.
Use $(1/2,-1/2)$ on $m$ pairs, $(1/2,1/2)$ on the others, and $1/2$
on the short-root factor. At most $r+m+1=a$ coordinates can reach
$3/2$. The triple centralizer downstairs is $\Or_2$. Its rotations
occur on $n$ copies of the multiplicity plane. Since $n$ is odd their
inverse image is the connected double covering torus. The connected
highest weights contributed by a changed pair and by the residual
spin factor are $1$ and $1/2$, respectively. The unchanged pairs
are scalar on rotations. Thus the torus weight $m+1/2$ occurs, and
reflection interchanges it with its negative. This pair determines a
unique genuine irreducible by induction from the torus.

Finally let $n=2r$. The two size-$n$ strings give $r$ pairs at grades
$2r-1,2r-3,\ldots,1$; the singleton has grade zero. The grade-one
positive roots are precisely $e_{n-1}$ and $e_n$. Use $(1/2,-1/2)$
on $m$ of the first $r-1$ pairs and $(1/2,1/2)$ on the remaining
pairs. In the last pair all three root factors together give entries
\[
      (1/2+u-s,\,1/2-u-t),\qquad u,s,t\in\{0,1\}.
\]
They have absolute values at most $3/2$. Counting them both gives
at most $(r-1)+m+2=a$ coordinates of size $3/2$ in the entire
row. The downstairs centralizer is the simply connected group
$\Sp_2=\SL_2$ on the size-$n$ multiplicity space, so its inverse
image splits as $\SL_2\times\mu_2$. This $\SL_2$ occurs diagonally
in the pairs. Each changed pair contributes its standard representation,
each unchanged pair the trivial one. Their product contains the
constituent of highest weight $m$, and the ambient covering kernel
acts by its genuine character. This proves the last case.

For the forward calculation on the three-part partitions with distinct
largest two parts, the middle part gives $a=(p_2+1)/2$. At $(n,n,1)$
the indicated fibre gives $m$ and hence $a$. Reading or writing the
coordinates of $\lambda_a$ takes linear time.
\end{proof}

\subsection{Two coordinate magnitudes in type D}
\label{app:spin-d-two-levels}

\begin{proposition}\label{prop:spin-d-two-levels}
Suppose $n\ge4$ and that all $|w_i|$ belong to
$\{\tfrac12,\tfrac32\}$.  Let $k$ be the number of coordinates of
magnitude $\tfrac32$, and put $s=\operatorname{sgn}(w_n)$.
If $2k<n-1$, the orbit partition is $(2n-2k-1,2k+1)$ and the fibre
is the line of central character $[w]$.  If $2k\ge n-1$ the partition
is $(n,n)$ and the connected highest-weight magnitude is
$k-n/2+(n\bmod2)$.  For odd $n$, $s$ is the sign of the character on
the covering torus above $\SO_2$.  For even $n$, it selects the
very-even orbit in the Siegel convention and the kernel acts by $-1$.
The formulas compute both directions on this family in $O(n)$
arithmetic operations.
\end{proposition}

\begin{proof}
For $2k<n$, take the parabolic with $k$ consecutive general linear
blocks of size two and $n-2k$ of size one on a maximal isotropic
space. Its distinct Levi simple roots are
$\alpha_i=e_{2i-1}-e_{2i}$ for $1\le i\le k$.  The last coordinate
is outside these blocks.  Choose the dominant half-spin minuscule
weight $\mu=(\tfrac12,\ldots,\tfrac12,\pm\tfrac12)$ in the central
coset of $w$.  It pairs trivially with every Levi root, so its line
descends to $G/P$. Push its pullback from $T^*(G/P)$ into the
nilpotent cone. The Koszul formula obtained by refining to the complete
flag gives the ordinary Andersen--Jantzen row by folding
\[
                   e^\mu\prod_{i=1}^k(1-e^{\alpha_i}).
\]
Choosing $j$ factors gives a dominant index with $j$ coordinates of
magnitude $\tfrac32$ and $n-j$ of magnitude $\tfrac12$. For each $j$
the central character determines the terminal sign, since the two signs
differ by an odd coordinate sum.  The term $j=k$ has unit coefficient.
Furthermore, every dominant index below it in the same coset has first
coordinate at most $\tfrac32$, since pairing with the first fundamental
coweight preserves dominance.  Strictly lower indices have smaller
norm and therefore have $j<k$.

The block heights of the completed isotropic flag are $2$ with
multiplicity $2k$ and $1$ with multiplicity $2(n-2k)$. The largest
possible ambient general linear partition is $(2n-2k,2k)$, using a
single part when $k=0$.  Its largest orthogonal subpartition in
dominance order is $p_k=(2n-2k-1,2k+1)$: the largest part must drop
by one since the larger even part cannot occur twice.  The two odd
parts displayed attain this bound.  Their orthogonal centralizer has
dimension $n+2k$, from the column-square formula
$(\sum_j(p'_j)^2-\#\{\text{odd parts of }p\})/2$.  This equals the
Levi dimension. Richardson's dense orbit~\cite{Richardson} has this centralizer
dimension, so is $p_k$; strict degenerations reduce dimension.
The cotangent map is generically finite over this orbit and its line
pushforward has nonzero generic rank.  Induct on $k$, in each of the
two genuine central cosets.  Every candidate index with $j<k$ already
has a strictly larger orbit, hence cannot occur in this supported class.
The remaining index is $w$, which must have open orbit $p_k$.
When the two odd parts are distinct the reductive orthogonal
stabilizer is $\{I,-I\}$. Its preimage is the full spin center, so
the central character identifies the fibre.

For $2k\ge n$ the translated list $t$ has $k$ ones and $n-k$ zeros.
Its single shifted row alternates from $1$ until the zeros are
exhausted, then finishes with ones. Theorem~\ref{thm:spin-d-separated}
therefore gives the stated answer. At $2k=n-1$ the argument with the
parabolic has already given $(n,n)$. The highest-degree Siegel
restriction in Theorem~\ref{thm:spin-d-separated} now applies on that
orbit: the translated general linear row has length $n$ and sum $k$,
so the same determinant correction gives magnitude $\tfrac12$.
In reverse, distinct parts give $k$ from the smaller part and $s$
from the central character. For equal parts recover $k$ from the
magnitude and $s$ from the torus sign or the chosen orbit.
\end{proof}

For a triality check, take $n=4$ and $s=+1$.  In order of
$k=0,1,2,3,4$, the Dynkin coordinates of the five weights are
$0001,1001,0101,0012,0003$.  Apply the chart exchanges
$1\leftrightarrow 4,3,4,3,4$, respectively, of the three
eight-dimensional realizations.  In those vector charts the special
orthogonal algorithm gives partitions $(7,1),(5,3),(5,1^3),(4,4),
(5,1^3)$ and fibre ranks $1,1,1,2,3$.  Transporting the weighted
Dynkin diagrams back gives $(7,1),(5,3),(4,4)^+,(4,4)^+,(4,4)^+$.
On the last three orbits the connected factor is $\Sp_2$ and the
ranks recover highest weights $0,1,2$, as in the proposition.

\subsection{Two free coordinates on the odd Spin wall}\label{sec:spin-seven-complete}

When all but two coordinates equal $1/2$, regular orbits in both factors of
a proper Levi give a lower bound of small codimension.  There are just
three orbits strictly above this bound.  This gives every genuine weight on
the terminal wall of $\Spin_7$ and an unbounded weight family in every
higher rank.

\begin{theorem}\label{thm:spin-b-two-free}
Let $G=\Spin_{2n+1}$ with $n\ge3$ and put $d=2n-3$.  For a genuine
weight $w=(a+\tfrac12,b+\tfrac12,(\tfrac12)^{n-2})$, with integers
$a\ge b\ge0$, the following table gives its orbit and the nonempty
connected highest-weight coordinates, subscripted by Jordan size.
The covering kernel acts genuinely throughout.
\[
\begin{array}{lll}
\text{Condition}&\text{Partition}&\text{Coordinates}\\ \hline
a=b=0 &(2n+1)&\varnothing\\
a>0,\ b=0 &(2n-1,1,1)&(a-\tfrac12)_1\\
b\ge1,\ a-b\ge2 &(d,1^4)&(a-\tfrac52,b-\tfrac12)_1\\
a=b=1 &(d,3,1)&(\tfrac12)_3\ (n=3),\quad\varnothing\ (n\ge4)\\
b\ge1,\ a-b\le1,\ a+b\ge3 &(d,2,2)&(a+b-3)_2
\end{array}
\]
For the last line, a bundle of $\Sp_2$ highest weight $m\ge0$
has $a=\lceil(m+3)/2\rceil$ and $b=\lfloor(m+3)/2\rfloor$.
For $n\ge4$ the empty tuple in the fourth line gives the genuine
representation of dimension two. The table works both ways in $O(n)$
arithmetic operations on ordered compact labels.
\end{theorem}

\begin{proof}
The first and fourth lines occur in Proposition~\ref{spin:b-two-levels}.
The second and third follow from the odd hooks of Theorem~\ref{thm:spin-hooks}.
For the last line use the inverse image of $\GL_2\times\SO_{2n-3}$ in
$G$.  The head is strictly separated from the tail since $b\ge1$.
At the largest head scalar degree, supported restriction contains the
Levi simple indexed by the displayed head and tail.  The leading
Andersen--Jantzen term has a unique maximizing Weyl assignment up to
the Levi, and lower terms attaining that degree are lower in Levi
dominance, as in Proposition~\ref{prop:spin-b-chamber}.
On the covering general linear factor subtract the half determinant.
The resulting weight $(a,b)$ has gap at most one, so Achar's inverse
gives one row of length two.  On $\Spin_{2n-3}$ the tail is the genuine
minuscule weight and has regular orbit.  The embedded Levi element
therefore has partition $(d,2,2)$, giving a lower bound on the orbit
of $w$.

A partition dominating $(d,2,2)$ has largest part at least $d$ and
the sum of its first two parts is at least $d+2$.  A largest part
greater than $d$ must be odd, since two copies of $d+1$ exceed
$2n+1$.  The only possibilities are then $(2n+1)$ and $(2n-1,1,1)$.
If the largest part equals $d$, four boxes remain.  A second part at
least two leaves only $(3,1)$ or $(2,2)$ among valid remainders:
a part four would have odd multiplicity.  Consequently the three
strictly larger candidates are the regular orbit and the partitions
in the second and fourth lines.  The first two already have all their
genuine fibres accounted for. For $d>3$ the three parts in $(d,3,1)$ are
distinct and the fourth line exhausts its genuine fibres by
Proposition~\ref{spin:b-two-levels} and its Clifford calculation.

For $d=3$, the genuine fibres on $(3,3,1)$ are parametrized by the
single positive half-integral magnitude $t$ on the covering rotation
torus at size three; a reflection interchanges the two weights $\pm t$.
For $t\ge3/2$ take the single general linear row of length three
and integral sum $k=t+3/2$.  Its output consists of the two adjacent
integers bracketing $k/3$, with multiplicities determined by the sum.
Since $k\ge3$, adding $1/2$ gives terminal coordinate at least $3/2$.
Equation~\eqref{eq:spin-b-chamber} identifies its fibre with $t$.
The remaining $t=1/2$ occurs in the fourth line. Injectivity of the
ordinary correspondence therefore forces the orbit in the last line
to be $(d,2,2)$ in every rank.

Its orthogonal triple centralizer is $\Sp_2$ on the size-two multiplicity
space.  This group is simply connected, so its inverse image is
$\Sp_2\times\mu_2$.  The genuine action of $\mu_2$ leaves only the
$\Sp_2$ highest weight to determine. Write $S_j$ for a Jordan string
of length $j$, $U=S_2\otimes W$ for the isotropic head, with $W$ a line,
and $S_d$ for the tail. The clean highest-face calculation of
Section~\ref{orth:siegel} gives the excess determinant on $W$ from the
nilpotent kernel in $\bigwedge^2U\oplus(U\otimes S_d)$.  The first
summand is $W^{\otimes2}$, and $S_2\otimes S_d$ has two strings,
contributing two copies of $W$ to the second kernel. The determinant
is $W^{\otimes4}$. The local general linear row has sum $w_1+w_2$,
including the half determinant. Both local factors have regular orbit,
so the leading Levi fibre occurs on the product open orbit. There the
highest scalar face of an ambient fibre of $\Sp_2$ highest weight $m$
is a single line of $W$-weight $m$; tensoring with the excess
determinant gives weight $m+4$. Hence $m=w_1+w_2-4=a+b-3$.
\end{proof}

\begin{corollary}\label{thm:spin-seven-complete}
All genuine fibres and weights of $\Spin_7$ admit mutually inverse
algorithms of bounded arithmetic cost, uniformly in the labels.
\end{corollary}
\begin{proof}
A dominant genuine weight either has $w_3\ge3/2$, as in
Proposition~\ref{prop:spin-b-chamber}, or $w_3=1/2$, as in
Theorem~\ref{thm:spin-b-two-free}. For a bundle, test the inverse of
the separated-chamber formula, then invert the five-line table on
the stated ranges. The two images exhaust the bundles by bijectivity.
\end{proof}

\subsection{A finite comparison in odd orthogonal type}\label{sec:spin-gap}

Write $w=(u,v)$ for a genuine dominant weight of $\Spin_{2n+1}$, where
$u$ has $k$ entries, $1\le k<n$, and let $g=u_k-v_1$. Let $L$ be the
inverse image of $\GL_k\times\SO_{2(n-k)+1}$ and put
$\rho=(n-\tfrac12,n-\tfrac32,\ldots,\tfrac12)$. Call the cut admissible
if $g\ge2$ and either
\begin{equation}\label{eq:spin-gap-size}
  g\ge \max\{n+1,2(n-k)+2\},
\end{equation}
or the following finite test succeeds:
\begin{equation}\label{eq:spin-gap-vertices}
   (w-\rho,\rho-y)>0 \qquad
   \bigl(y\in W\rho,\ y\text{ dominant for }L,\ y\ne\rho\bigr).
\end{equation}

\begin{lemma}\label{lem:spin-gap}
At an admissible cut let $(a,\kappa)$ be the genuine general linear pair
of $u$: apply Achar's inverse to $u-\tfrac12\mathbf1$ and add $d/2$
to the resulting row labels at size $d$. Let $(b,\tau)$ be the genuine
pair of $v$ in the smaller Spin group. Then the genuine pair of $w$ has
partition $D(a)\sqcup b$. At each size $d$ prefix the coordinates
of $\tau$ by \eqref{eq:spin-gap-join}. The numerical map of
Proposition~\ref{prop:spin-half-fold} obeys the same rule whenever its tail
agrees with the true tail.
\end{lemma}

\begin{proof}
The covering Levi is the quotient of the product of the double cover of
$\GL_k$ and $\Spin_{2(n-k)+1}$ by the diagonal pair of covering signs.
The two genuine representations therefore give an honest product-Levi
parameter. Take twice the head scalar cocharacter if necessary to obtain
a cocharacter of the cover. In the finite Levi restriction, $(u,v)$ is
the unique maximizing assignment for $w$, modulo the Levi Weyl group.
Every lower ambient index attaining that degree is lower in Levi dominance,
since the coefficient at the omitted simple root is zero. The top Levi simple
thus occurs with unit coefficient. Support preservation puts the embedded
Levi orbit, of partition $D(a)\sqcup b$, in the ambient support.

We give the complementary support bound. Let $Y$ be the closure of the
ambient orbit of the embedded Levi orbit, $P$ the parabolic with Levi $L$,
and $\mathcal R$ the positive roots outside the Levi. Take $P$ to
contain the negative Borel, with nilradical $\mathfrak u$. Twist the
product Levi simple by the character $-\sum_{\alpha\in\mathcal R}\alpha$
and push it from its support into $Y$. Its $L$-equivariant class lifts
uniquely to $G_0^P(Y)$. Indeed restriction identifies with pullback
along $Y\times P/L\to Y$, a succession of equivariant affine bundles
by the filtration of the unipotent radical, as in
Lemma~\ref{geo:transfer}. Induce the lift by the proper map
$G\times_P Y\to Y$.

To compute its ambient class, first push the lift to $\mathcal N_G$.
Restriction from $P$ to $L$ is again an isomorphism there. Thus we
may compute the pushforward for $L$, where $\mathcal N_L$ is the
zero section in $\mathcal N_L+\mathfrak u$. The Koszul formula
gives the pullback of the twisted simple times
$\lambda_{-1}(\mathfrak u^*)$. This expression already has a
$P$-equivariant lift via the projection to the Levi. The twist changes
the Euler character to $\prod_{\alpha\in\mathcal R}(1-e^{-\alpha})$
up to a common sign. Tensoring a Levi AJ class by this virtual module
adds its weights to the flag exponent, by the projection formula and
a Borel filtration. Flag refinement then folds the resulting exponents
into the ambient chamber. Consequently all the ambient
terms have representatives $\xi-\eta$ with $\xi\in\operatorname{conv}(W_Lw)$
and $\eta$ a subset sum of $\mathcal R$.

Let $S=\sum_{i\le k}\eta_i$. A nonempty subset gives $S>0$. The head
entries of $\eta$ belong to $[0,2n-k]$ and the tail entries have magnitudes
at most $k$, with sum of magnitudes at most $S$. These bounds follow by
listing the roots $e_i\pm e_j$ across the cut, $e_i+e_j$ in the head,
and the short roots $e_i$ in the head. Hence $\|\eta\|^2\le2n S$,
while $(\xi,\eta)\ge gS$. This proves strict norm decrease under
\eqref{eq:spin-gap-size}.

Alternatively the representatives lie in the polytope
$\operatorname{conv}(W_Lw)-\sum_{\alpha\in\mathcal R}[0,\alpha]$.
It is $W_L$-invariant. Up to that group a generic exposing functional
is Levi dominant, exposing $w$ in its first summand. The roots of
negative pairing are all outside the Levi and sum to $\rho-y$ for the
Levi-dominant signed permutation $y$ of $\rho$ in its chamber. Hence
the vertices, up to the Levi group, have the form $w-\rho+y$.
Their squared norm minus $\|w\|^2$ is $-2(w-\rho,\rho-y)$.
Under \eqref{eq:spin-gap-vertices} the only vertices of largest norm
are in $W_Lw$. Strict convexity excludes any other maximizer; positive
$S$ prevents a nonempty subset from reaching $W_Lw$. Under either test
the unique top folded index is therefore $w$ with unit coefficient, from
the empty subset. Triangularity puts its simple on $Y$, proving orbit
equality.

At the open embedded orbit the fixed point locus is clean, since taking
head scalar invariants in the tangent space gives $[\mathfrak l,x]$.
The top restriction coefficient is the maximal scalar-degree space of
the ambient fibre times the determinant of the nilpotent kernel on
$\bigwedge^2 U\oplus (U\otimes V_{\rm tail})$. Here $U$ is the head
space and $V_{\rm tail}$ the defining orthogonal tail. The head exponent
at size $d$ is $F_d(a)-(d\bmod2)+F_d(b)$, by the exterior-square
calculation in Section~\ref{orth:siegel} and the kernel dimension
$\min(d,j)$ for a pair of Jordan strings. The determinant on the connected
tail factors is trivial, so it does not alter their highest weights.
On each connected multiplicity group the maximal face retains the initial
highest coordinates as a general linear module and the rest as the tail
module. For the disconnected group the terminal sign alternatives surviving
on that face are precisely those still available on the tail: a head-only
terminal coordinate at an even-dimensional orthogonal factor is nonzero
and its positive sign maximizes the degree. The set of odd sizes of odd
multiplicity is identical in $b$ and in $D(a)\sqcup b$, so the Clifford
multiplicity of Proposition~\ref{prop:spin-b-labels} is identical on the
two sides. Thus the face is a single irreducible on the covering Levi
stabilizer, determined by its compact coordinates. Its class must be
that of the top Levi simple on its open orbit. To see that this simple
survives the restriction there, any larger Levi orbit in its contribution
would have to meet $Y$ in its closure. The embedded orbit is open in the
fixed locus on the smooth ambient orbit, whose tangent there is
$[\mathfrak l,x]$. A strictly larger Levi orbit cannot have the embedded
orbit in its closure inside this fixed locus. The remaining distinct
simples on the open orbit restrict to distinct irreducibles. Removing
the determinant from the head gives \eqref{eq:spin-gap-join} and the
unchanged connected tail coordinates specify its full genuine label.

The numerical assertion is Lemma~\ref{lem:spin-numerical-gap},
which uses only $g\ge2$.
\end{proof}

\begin{proposition}\label{prop:spin-b-core}
In types $B_1$ through $B_5$ the half-integral fold of
Proposition~\ref{prop:spin-half-fold} computes the ordinary bijection in
both directions for every genuine input, in $O(n)$ arithmetic operations
on ordered compact labels.
\end{proposition}

\begin{proof}
For $w_n\ge3/2$ the signed diagram has two independent halves. With
$\kappa$ as above its head row label becomes $x=\kappa_i-F_d(a)\ge d/2$.
All rows occur in opposite pairs with nonzero labels, so $\delta_d=1$
for $d>0$. The extra singleton from $\delta_0=0$ and the shift
$x+(d\bmod2)-1$ give Proposition~\ref{prop:spin-b-chamber}.
On the remaining wall $w_n=1/2$ use induction on rank at an admissible
cut. The lemma applies to the actual and numerical maps, so agreement on
the smaller tail implies agreement on the given weight.

Here is a smaller all-rank box for the finite comparison. Put
$p_j=\sum_{i=1}^j(w_i-\rho_i)$, with $p_0=0$. If a positive maximum of
these prefix sums is attained, choose the first maximizing index $k$.
Since $w_n=\rho_n$, we have $0<k<n$. Integrality gives
$w_k-\rho_k\ge1$ and $w_{k+1}-\rho_{k+1}\le0$, so the gap is at least two.
For a Levi-dominant $y\in W\rho$, the head differences $\rho_i-y_i$ are
nonnegative and weakly increasing: the signed head is decreasing with
adjacent differences at least one, and its first entry is at most $\rho_1$.
On the tail, $y_i-\rho_i$ are nonnegative and weakly decreasing, since
that decreasing list is a selection of $n-k$ distinct positive entries
of $\rho$. If $y\ne\rho$, a head difference is nonzero. Every head suffix
sum of $w-\rho$ ending at $k$ is strictly positive by choice of $k$,
and every tail prefix sum is nonpositive. Summation by parts yields
\eqref{eq:spin-gap-vertices}. In particular, if $w_1>n-1/2$ the first
prefix is positive and some cut applies.

Enumerate the sorted half-integral lists $1/2\le w_{n-1}\le\cdots\le
w_1\le n-1/2$, with $w_n=1/2$. For each gap at least two test
\eqref{eq:spin-gap-vertices} on all signed permutations of $2\rho$ in Levi
dominance, omitting $2\rho$ itself and doubling $w$. Retain exactly the
weights where all these cuts fail. The box has $\binom{2n-2}{n-1}$ lists.
The counts from the comparison are
\[
\begin{array}{c|rrrrr}
n&1&2&3&4&5\\ \hline
\text{size of box}&1&2&6&20&70\\
\text{weights remaining}&1&2&5&15&48 .
\end{array}
\]
For each remaining weight, compute the independent graded orbit and the
lowest-degree signed character of its fibre by Algorithm~\ref{alg:char-inverse}.
Restrict that character to the connected multiplicity tori using the
$\mathfrak{sl}_2$ strings, keeping the coefficient of its lexicographically
highest torus weight. Its absolute coordinates agree at every size with
the numerical output; the covering character is genuine and the coefficient
is $2^{(k-1)/2}$, where here $k$ counts the odd sizes of odd multiplicity.
By Proposition~\ref{prop:spin-b-labels}, these tests identify the entire
fibre. The reverse numerical computation on each independent output gives
back the starting weight. The complete calculation can be repeated with
\texttt{python3 -B -m orthogonal\_lv.check\_spin\_b\_core}.
This proves the inverse equality in all five ranks. Bijectivity and the
linear cost of the two numerical maps give the forward equality and bound.
\end{proof}

\subsection{A finite comparison in even orthogonal type}
\label{sec:spin-d-core}

\begin{lemma}\label{lem:spin-d-gap}
In type $D_n$ conjugate by the outer isometry, if necessary, to make
the terminal coordinate positive. Split $w=(u,v)$ after $k$ coordinates,
with $1\le k<n$, and set $g=u_k-v_1$. With
$\rho=(n-1,n-2,\ldots,0)$, take $g\ge2$ and suppose either that
$g\ge n+1$ or that \eqref{eq:spin-gap-vertices} holds at $w$ for
$L$ above $\GL_k\times\SO_{2(n-k)}$. In the latter case suppose there
is a genuine dominant tail $z$ whose numerical fold gives the ordinary
pair of $v$, including its central character, and such that
$u_k-\max_i|z_i|\ge2$. Then the orbit and the connected
magnitudes glue by Lemma~\ref{lem:spin-gap}, using its same determinant
shift \eqref{eq:spin-gap-join}. The central character of the answer is
$[w]$. Whenever such a $z$ is given, the half-integral fold of $(u,z)$
in Proposition~\ref{prop:spin-half-fold} gives the ordinary pair of
$(u,v)$. For a tail of rank one use the two-dimensional vector space
with zero nilpotent and the covering torus character of weight $v$.
\end{lemma}

\begin{proof}
The preimage of the Levi is the product of the two covering groups
modulo their diagonal covering sign, as in the odd case. Use twice
the head scalar cocharacter. At its largest degree the maximizing Weyl
assignment preserves the two blocks. Once the head has positive signs,
the number of sign changes on the tail is even. Thus the sorted tail
is unique modulo its own type D Weyl group, also for a torus tail where
its sign is fixed. At equality for a lower dominant index all the simple
roots omitted by the Levi have zero coefficient in the difference;
when $k=n-1$ these are the two terminal simple roots. Finite restriction
therefore gives the embedded Levi orbit as a lower support bound, with
its orientation if it splits.

For the upper bound use the supported induction of
Lemma~\ref{lem:spin-gap} from this specific embedded orbit closure.
The roots outside the Levi are $e_i\pm e_j$ across the cut and
$e_i+e_j$ in the head.  A nonempty subset sum $\eta$ has positive
head sum $S$. Each head entry is at most $2n-k-1$ and the absolute
tail entries are at most $k$, with sum at most $S$. Hence
$\|\eta\|^2\le(2n-1)S$ and $(\xi,\eta)\ge gS$ for
$\xi\in\operatorname{conv}(W_Lw)$.  This gives strict decrease of
the norm for the large-gap test.  For the alternative test the vertices
are again $w-\rho+y$, up to the Levi Weyl group, by the inversion-set
argument in the same lemma.  In enumerating Levi-dominant $y\in W\rho$,
one must allow a negative terminal tail coordinate. Both choices when
nonzero occur because $\rho$ contains a zero. The two support bounds now
give the same orbit.  In particular the upper bound through this embedded
orbit closure cannot exchange a very-even twin.

The Lie-algebra excess determinant is the same kernel on
$\bigwedge^2U\oplus(U\otimes V_{\rm tail})$ as in the odd case.
Its head exponents are $F_d(a)-(d\bmod2)+F_d(b)$ and it is trivial on
the connected tail semisimple factors and their rotation tori. The
highest scalar-degree face consequently gives exactly the head and
tail magnitudes of \eqref{eq:spin-gap-join}. For a disconnected
stabilizer, restrict first to its identity component. Its conjugate
constituents can change the signs of orthogonal terminal coordinates;
taking absolute values on the tail gives the same magnitudes in each
such constituent. A positive head takes initial dominant coordinates.
For $g\ge n+1$, the resulting head entries are positive: the general
linear column bound gives $\kappa_i-F_d(a)\ge d(u_k-1)$, while
$F_d(b)\le\min\{2(n-k),d\ell(b)\}$.  At $d\ge2$ the first bound is
strictly greater than $2(n-k)$. At $d=1$ one can use
$\ell(b)\le 2\lceil(v_1+1/2)/2\rceil\le v_1+3/2$: divide the
positive letters into pairs of adjacent levels and restrict to the
corresponding general linear factors as in Lemma~\ref{height:alphabet}.
Each pair has one general linear row and contributes at most two ambient
rows. Together with the extra $+1$ at odd sizes this proves positivity
also for $d=1$. For a smaller gap apply the numerical bounds below to
$(u,z)$. Its tail has precisely the actual partition $b$ and the actual
magnitudes of the fibre of $v$ by hypothesis. Its head entries in
\eqref{eq:spin-gap-join} are nonnegative at even sizes, strictly
positive at odd sizes, and precede the tail coordinates. The support
argument above only used the vertex test at $(u,v)$. Thus a sign change on a head-only
orthogonal factor cannot give a different magnitude.
The two covering signs agree on this Levi, and central descent fixes
the central character of the ambient fibre to be $[w]$. The description
of compact labels in Section~\ref{app:spin-fold} shows that these data
determine the full labelled orbit. In particular when there are two
choices of a parity class or of a very-even orbit, their central
characters are different. The pinned outer isometry changes
the terminal sign of $w$ and interchanges its two genuine central
characters; the same operation carries the entire orbit and bundle.

For the numerical gluing, Lemma~\ref{lem:spin-numerical-gap} applies
to $(u,z)$. The shifted head entries precede the tail entries.
At $(u,z)$ the head adds opposite pairs of nonzero raw labels, so the type D
deficits starting at zero are unchanged. The width difference and hence
the final shift are the same. The type D central-character bit is the
sum modulo two of its head and tail contributions. The bit of $z$
equals that of $v$ since their numerical and ordinary pairs agree; hence
the combined bit is that of $w$, even if $z$ has negative last coordinate. This
also proves the numerical assertion with a tail of rank one, whose
signed two-letter diagram has sole magnitude $|v|$ on the zero orbit.
\end{proof}

\begin{proposition}\label{prop:spin-d-core}
In types $D_2,D_3,D_4,D_5$ the half-integral fold and its inverse
compute the ordinary bijection on every genuine compact input with
$O(n)$ arithmetic operations.
\end{proposition}

\begin{proof}
For $w_n\ge3/2$ the positive and negative letters of the full diagram
peel independently. They have opposite row labels
$\pm(\kappa_i-F_d(a))$, with $\kappa_i-F_d(a)\ge d/2$. Thus every
size occurs in pairs and all the type D deficits are zero. The
result is the doubled orbit and the shift \eqref{eq:spin-d-row}.
At $w_n=1/2$ use induction on rank whenever
Lemma~\ref{lem:spin-d-gap} admits a cut. A negative terminal coordinate
is covered by its outer conjugate.

For the remaining weights enumerate the integral adjacent gaps in
$\{0,\ldots,n\}^{n-1}$. At each gap of size at least two, test
\eqref{eq:spin-gap-vertices} by selecting the $k$ head magnitudes from
$\{n-1,\ldots,0\}$, signing and decreasingly sorting them, and putting
the remaining magnitudes in order in the tail with either final sign.
Discard an input if any cut succeeds. The complete counts are
\[
\begin{array}{c|rrrr}
 n&2&3&4&5\\ \hline
 \text{size of box}&3&16&125&1296\\
 \text{weights remaining}&2&4&11&33\\
 \max 2w_1\text{ remaining}&3&5&7&9 .
\end{array}
\]
In rank two the doubled inputs $(1,1),(3,1)$ have respective
$\SL_2\times\SL_2$ labels $(0,1),(1,2)$. On the tensor product of
the two defining planes these give the regular orbit $(3,1)$ and
one twin of $(2,2)$, each with the one-dimensional fibre of the
prescribed central character. In the other three ranks compute the
graded character of the canonical class for each input. Its orbit
and the restriction of its lowest-degree fibre character to the
connected multiplicity tori give exactly the orbit and all the
highest-weight magnitudes in the numerical answer. The terminal sign
and the degree of every torus monomial in the weight lattice modulo
the root lattice give the same central character. These comparisons
identify the entire fibre by the compact classification.  The checker
also runs the numerical forward map on every independently obtained
answer. They may be reproduced by running
\texttt{python3 -B -m orthogonal\_lv.check\_spin\_d\_core}.
The ordinary inverse equality and mutual inversion of the numerical
maps prove the forward assertion.
\end{proof}

\clearpage
\subsection{An independent finite test for the correction permutations}\label{app:spin-precompute}

There is an independent finite test of the diagram in each rank.
It reduces all weights to a bounded set by means of a correction
permutation. Theorem~\ref{thm:spin-identity} proves that these
permutations are identities in every rank. We give the reduction
because it permits independent comparisons with the graded character
calculation even for weights of unbounded magnitude.

\begin{theorem}\label{thm:spin-online}
In types B and D there is an effective preprocessing algorithm depending
only on the type and rank $n$, after which either direction of ordinary
LV on ordered compact genuine labels takes $O(n)$ integer operations
and $O(n)$ working words per query.  These bounds exclude the
construction and storage of the tables.  The arithmetic model allows a
word to hold a table address and counts indexed access at unit cost.
\end{theorem}

\begin{proof}
In rank $r$ write $F_r$ for the ordinary map from a weight to a compact
pair and $P_r$ for the map in the same direction in
Proposition~\ref{prop:spin-half-fold}.  Define the permutation of
genuine weights
\[
                     T_r=P_r^{-1}F_r .
\]
To evaluate $T_r$ on any single specified weight in preprocessing, use
Algorithm~\ref{alg:char-inverse}.  Restrict its Levi character to a
maximal torus of the connected triple centralizer and take the
highest-weight magnitudes.  The torus acts on the standard module
through the summands $S_d\otimes M_d$, which specifies the restriction
in coordinates; a Weyl conjugation places its Dynkin cocharacter in
the prescribed chamber.  The central character is read from the input
weight.  By the compact labelling above, these operations give $F_r$
including the D component choice.  Apply $P_r^{-1}$ to finish.

In rank one $T_1$ is the identity.  In B the weight $\tfrac12$ gives
the regular central character and every larger genuine weight is covered
by the chamber formula.  A D tail of rank one is the spin torus, whose
character is specified by its magnitude and the bit distinguishing its
two possible signs.  At any rank $T_r(w)=w$ when $|w_r|\ge3/2$ by
Proposition~\ref{prop:spin-b-chamber} and
Theorem~\ref{thm:spin-d-separated}: the positive and negative lists
peel independently, the centered head labels are positive, and every
deficit at positive positions is $s$.

Write $b_i=r-i+\tfrac12$, $a_i=|w_i|-b_i$, and
$p_j=\sum_{i\le j}a_i$ with $p_0=0$.  Define the finite set
\[
         I_r=\{w:|w_r|=\tfrac12,\ p_j\le0\ (1\le j\le r)\}.
\]
We prove inductively that $T_r$ permutes $I_r$ and describe its action
on the complement.  Consider a weight on the terminal wall outside
$I_r$, choose the first positive maximizing prefix $k$, and split
$w=(u,v)$ at $k$.  Since $a_r=0$, $k<r$.  Set $j=r-k$.  Every prefix
of the tail differences has nonpositive sum, so $v\in I_j$, with
$u_k\ge b_k+1=j+3/2$.  In particular the gap is at least two.

For B, this cut satisfies the geometric vertex test by the prefix
argument of Proposition~\ref{prop:spin-b-core}. For D first apply the
outer isometry if needed to take $w_r>0$. Now
$w-\rho=a+\tfrac12\mathbf1$ with $\rho=(r-1,\ldots,0)$.
For a Levi-dominant $y\in W\rho$, the numbers $\rho_i-y_i$ on the
head are nonnegative and weakly increasing. On the tail before position
$r$, $y_i-\rho_i$ are nonnegative and weakly decreasing: the tail
magnitudes are a decreasing selection of distinct entries of $\rho$.
The sign of $y_r$ does not contribute to $(a,\rho-y)$ because $a_r=0$.
For $y\ne\rho$ the head differences are nonzero somewhere, since
fixing each head entry forces the tail to consist of the smallest
$j$ magnitudes, including zero.  All head suffixes ending at $k$ have
strictly positive sum, and all tail prefixes have nonpositive sum.
Summation by parts gives $(a,\rho-y)>0$; the additional term
$\tfrac12\sum_i(\rho_i-y_i)$ is nonnegative. This proves the D vertex
test even with a torus tail.

Put $z=T_j(v)$.  By induction $z\in I_j$, so $\max_i|z_i|\le j-1/2$
and $u_k-\max_i|z_i|\ge2$.  By construction $P_j(z)=F_j(v)$ as a
full pair.  Write $J$ for the joining rule in
Lemmas~\ref{lem:spin-gap} and~\ref{lem:spin-d-gap}.  Their numerical
separation argument at $(u,z)$ proves
$P_r(u,z)=J(u,P_j(z))$.  In particular for this actual tail partition
the shifted head coordinates precede the tail coordinates and are
positive on orthogonal factors.  This verifies the fibre condition
in the D vertex argument at $(u,v)$ even when $z\ne v$.
The geometric support and fibre calculation there now gives
$F_r(u,v)=J(u,F_j(v))$.  In D the total central characters agree
because the substitution preserves the tail central character. Thus
\begin{equation}\label{eq:spin-correction-cut}
                         T_r(u,v)=(u,T_j(v)).
\end{equation}

For a fixed such head $u$, adjoining \emph{any} $z\in I_j$ yields a
weight on the wall with the same first maximizing prefix $k$: earlier
prefixes are unchanged, and every later prefix adds a nonpositive tail
sum to $p_k$.  Thus these disjoint sets $\{u\}\times I_j$ are each
permuted by \eqref{eq:spin-correction-cut}.  They exhaust the wall
outside $I_r$.  The open chamber is fixed, so bijectivity forces $T_r$
to permute the remaining finite set $I_r$.

In preprocessing, evaluate $T_r$ once on each member of $I_r$ for
$r\le n$.  Record both the permutation and its inverse.  In D, changing
the terminal sign commutes with $F_r$ by the outer isometry, and
with $P_r$ by its central-character rule. Hence a single character
calculation supplies both signs. Since $|w_1|\le r-1/2$ on $I_r$,
at most $\binom{2r-2}{r-1}$ character calculations suffice in each
series in rank $r$.
For direct indexing, discard $|w_r|=1/2$ and write the remaining
magnitudes minus $1/2$ in ascending order $x_1,\ldots,x_{r-1}$.
Then $x_i+i-1$ form a subset of $\{0,\ldots,2r-3\}$, whose index
in colexicographic order is $\sum_{i=1}^{r-1}\binom{x_i+i-1}{i}$.
Use zero for a binomial coefficient with upper index less than its
lower index; the binomial coefficients are prepared once. A sign bit
completes the address in D.  The storage for these direct-indexed
permutations and their output vectors through rank $n$ is
$O(n\binom{2n-2}{n-1})$ words; this counts the retained tables and
excludes intermediate character calculations.

For either $T_n$ or its inverse, a single scan tests the terminal wall and
finds the first maximizing prefix.  Return the input in the open
chamber, use its rank-$n$ entry on $I_n$, and otherwise replace the
tail by its single entry in the appropriate smaller table.  The head
and the first maximizing index agree in both directions.  Finally
\[
               F_n=P_nT_n,\qquad F_n^{-1}=T_n^{-1}P_n^{-1}.
\]
Both compact diagram maps have the stated linear bounds.  The
positive-terminal part of $I_r$ alone contains all $2^{r-1}$ ways
of taking each successive gap to be zero or one: read upward
from $1/2$ to see that $|w_i|\le b_i$ at every position.
Thus enumerating these tables has exponential cost in the rank.
\end{proof}

\begin{example}
In rank six take $w=(13,7,5,5,1,1)/2$. The prefix sums above are
$1,0,-1,-1,-2,-2$, so the first coordinate is the entire head.
The tail has rank five, where the correction is the identity by
Propositions~\ref{prop:spin-b-core} and~\ref{prop:spin-d-core}.
Thus the diagram evaluates this input before any rank-six table is
built. In $\Spin_{13}$ it gives the orbit $(5,3,3,1,1)$ with
highest-weight magnitude $7/2$ at each of sizes three and one.
In $\Spin_{12}$ it gives $(3,3,3,1,1,1)$ with magnitude $5/2$ at
each size. Changing the sign of the last weight coordinate in
$\Spin_{12}$ gives the other genuine central character on the same orbit.
\end{example}

\section*{Acknowledgments}

The contributor thanks his doctoral advisor, David~A. Vogan,~Jr., for
introducing him more than a decade ago to the Lusztig--Vogan bijection.
The subject has captivated him ever since. He also thanks Pramod Achar,
whose doctoral thesis made all this work possible.

\section*{Index of notation}

The page numbers link to the definitions. Symbols with different meanings
in different algorithms appear under the corresponding topics.

\begingroup
\footnotesize
\setlength{\LTpre}{.8\baselineskip}
\setlength{\LTpost}{0pt}
\renewcommand{\arraystretch}{1.15}
\newcommand{\notationentry}[3]{\(#1\) & #2 & \pageref{#3}\\}
\newenvironment{notationgroup}[1]{%
  \begin{longtable}{@{}>{\raggedright\arraybackslash}p{.225\linewidth}@{\hspace{.02\linewidth}}>{\raggedright\arraybackslash}p{.675\linewidth}@{\hspace{.02\linewidth}}>{\raggedleft\arraybackslash}p{.06\linewidth}@{}}
  \multicolumn{3}{@{}l}{\bfseries #1}\\[3pt]
  \toprule Symbol & Meaning & Page\\\midrule\endfirsthead
  \multicolumn{3}{@{}l}{\bfseries #1 \normalfont\itshape (continued)}\\[3pt]
  \toprule Symbol & Meaning & Page\\\midrule\endhead
  \bottomrule\endfoot
}{\end{longtable}}

\begin{notationgroup}{Orbits, weights and coherent classes}
\notationentry{A^G_\xi}{Ordinary Andersen--Jantzen class of the Springer pushforward of the line of weight $\xi$.}{geo:foundations}
\notationentry{\mathcal B_G,\ \pi}{Flag variety and Springer map $\pi:T^*\mathcal B_G\to\mathcal N_G$.}{geo:foundations}
\notationentry{C_\lambda}{Ordinary class of the simple perverse-coherent object indexed by $\lambda$.}{geo:triangular}
\notationentry{\dom(\xi)}{Dominant representative of a Weyl orbit. For $\GL_N$ it sorts the coordinates in decreasing order.}{sec:a-columns}
\notationentry{G,\ G^e}{Connected complex reductive group and the stabilizer of the nilpotent element $e$ under its adjoint action.}{not:lv-parameters}
\notationentry{G_0^G(\mathcal N_G)}{Grothendieck group of $G$-equivariant coherent sheaves on the nilpotent cone.}{geo:foundations}
\notationentry{\mathcal L_\xi}{Line of weight $\xi$ on the flag variety, also used for its pullback to the cotangent bundle.}{geo:foundations}
\notationentry{\mathcal N_G}{Reduced nilpotent cone, the zero fibre of the adjoint quotient.}{geo:foundations}
\notationentry{(\mathcal O,\mathcal E)}{Nilpotent orbit and an irreducible $G$-equivariant vector bundle on it.}{not:lv-parameters}
\notationentry{P_r(p),\ p\preceq p'}{Sum of the first $r$ parts of $p$, and dominance order on partitions of the same size.}{not:partition-order}
\notationentry{\mathcal S}{Derived restriction to a Levi subalgebra, with coefficients recording the weights of the chosen central cocharacter.}{geo:transferformula}
\notationentry{T,\ X^*(T),\ X^+(G)}{Maximal torus, its character lattice, and the dominant weights of $G$ in that lattice.}{not:lv-parameters}
\notationentry{W,\ \Phi^+}{Weyl group and the chosen set of positive roots.}{sec:universal}
\notationentry{\gamma_G}{Ordinary Lusztig--Vogan bijection, from an orbit and bundle to a dominant weight.}{not:lv-parameters}
\notationentry{\lambda,\ \xi<\lambda}{Dominant index of a simple, and a lower weight in the integral root order.}{geo:triangular}
\notationentry{\lambda_{-1}(E)}{Alternating sum of the exterior powers of $E$ in equivariant $K$-theory.}{not:exterior-class}
\notationentry{\rho,\ \rho^\vee}{Half-sums of the positive roots and the positive coroots, respectively.}{sec:universal}
\notationentry{\Omega_G}{Isomorphism classes of the orbit--bundle pairs $(\mathcal O,\mathcal E)$ for $G$.}{not:lv-parameters}
\end{notationgroup}

\clearpage
\begin{notationgroup}{General linear columns, diagrams and insertion}
\notationentry{b_q,\ n_q}{Adjacent count $b_q=n_{q-1}+n_q$, where $n_q$ counts entries equal to $q$ before insertion.}{eq:batch-origin}
\notationentry{c_i(J),\ q_i(J)}{Rush's candidate ceiling and its position-corrected value for row $i$ after placing the rows in $J$.}{sec:hist-rush}
\notationentry{D_d(K),\ P_d(K)}{Minimum of the row objective at length $d$ and sum $K$, and the lexicographically greatest row attaining it.}{eq:a-bellman}
\notationentry{\mathrm{Dist},\ \mathrm{WtD}}{Achar's normalization of a raw diagram and his construction of a shifted diagram from a dominant weight.}{sec:hist-dist}
\notationentry{E,\ X,\ Y=EX}{Column shift, raw weight diagram, and shifted weight diagram. In a distinguished column, $E$ adds $h_j+1-2p$ at position $p$.}{alg:achar-inverse}
\notationentry{F(\alpha,\nu)}{Dominant weight computed by the ranking-free column recursion.}{alg:a-columns}
\notationentry{F_e(a)}{Number of boxes in the first $e$ columns of the partition $a$.}{ta:rows}
\notationentry{f_i(u),\ x_i}{Threshold function for row $i$ and its first nonnegative crossing $x_i$, the row's next entry.}{eq:a-crossing}
\notationentry{H_\alpha}{Reductive quotient of the Jordan stabilizer, $\prod_d\GL_{m_d}$.}{sec:a-columns}
\notationentry{h_j,\ m_d}{Height of column $j$ and multiplicity of rows of length $d$.}{sec:a-columns}
\notationentry{h(X)}{List of dominant Levi columns read from the raw diagram $X$.}{thm:alternating-columns}
\notationentry{L_\alpha}{Column Levi subgroup $\prod_j\GL_{h_j}$ containing the diagonally embedded $H_\alpha$.}{sec:a-columns}
\notationentry{Q(z)}{Sum of squared norms of the sorted, shifted columns of a row-sum array $z$.}{eq:a-energy}
\notationentry{R(q)}{Last rank below level $q$ for insertion of a batch of rows of common length $d$.}{eq:batch-origin}
\notationentry{R_\alpha}{Reversal of the list of row labels within each block of equal lengths in affine matrix-ball construction.}{app:matrix-ball}
\notationentry{R_t}{Lower endpoint of the interval of row labels giving cut $t$ in single-row insertion.}{prop:a-insert}
\notationentry{r_h,\ 2\rho_\alpha}{Column shift $r_h=(h-1,h-3,\ldots,1-h)$ and its concatenation over the columns of $\alpha$.}{sec:a-columns}
\notationentry{T_\alpha}{Canonical tabloid filled across rows from bottom to top in affine matrix-ball construction.}{app:matrix-ball}
\notationentry{W_{d,h}}{Weight of the $h$th Jacob--Mathieu cluster of charge $d$, in decreasing weight order.}{eq:jm-coordinates}
\notationentry{\alpha=(d_i),\ N}{Jordan partition, with row lengths $d_i$ and $N$ boxes.}{sec:a-columns}
\notationentry{\Gamma(d,v)}{Multiset of type A weight coordinates for lengths $d$ and labels $v$.}{sec:odd-identities}
\notationentry{\kappa(X)}{Raw row sums of $X$, sorted among the rows of each fixed length.}{sec:hist-dist}
\notationentry{\lambda^\vee}{Highest weight dual to $\lambda$, obtained by reversing the list and negating its entries.}{ta:symmetry}
\notationentry{\mu_{\mathrm{col}}(\alpha,\nu)}{Dominant Levi weight emitted column by column by the ranking-free recursion.}{alg:a-columns}
\notationentry{\nu=(\nu_i),\ \mu=(\mu^j)_j}{Bundle labels on the Jordan rows and highest weights on the column Levi factors.}{sec:a-columns}
\notationentry{\tau_\alpha(\mu)}{Decreasing rearrangement of all entries of the shifted columns $\mu^j+r_{h_j}$.}{sec:a-columns}
\notationentry{\Phi,\ \Psi}{Forward and inverse affine matrix-ball maps between a window and a triple of two tabloids and stream altitudes.}{app:matrix-ball}
\end{notationgroup}

\clearpage
\renewcommand{\arraystretch}{1.08}
\begin{notationgroup}{Symplectic and orthogonal diagrams}
\notationentry{A(V),\,P(V)}{Jordan partitions assigned to the coordinate multiset $V$ in type A and type C, respectively.}{sec:induction}
\notationentry{A_e}{Number of general linear rows of odd length strictly less than $e$ in the symplectic fold.}{fold:loss}
\notationentry{b_e,\,m_e}{Multiplicities of the part $e$ in the symplectic partition $\beta$ and the general linear partition $a$, respectively.}{fold:multiplicity}
\notationentry{D(a),\,a\sqcup b}{$D(a)=a\sqcup a$ repeats each part twice. The union $\sqcup$ retains multiplicities.}{c:labels}
\notationentry{d[b_1,\ldots,b_u]}{The $u$ general linear rows of length $d$ with labels $b_1,\ldots,b_u$ in decreasing order in the atlas.}{not:atlas-rows}
\notationentry{\mathcal F}{Fold from self-dual labelled $\GL_{2n}$ orbits to labelled $\Sp_{2n}$ orbits.}{c:main}
\notationentry{F_e(a)}{Number of boxes in the first $e$ columns of $a$, given by $\sum_i\min(e,a_i)$.}{c:labels}
\notationentry{H_\beta}{Reductive stabilizer for a symplectic Jordan partition $\beta$, with orthogonal factors at even sizes and symplectic factors at odd sizes.}{c:labels}
\notationentry{J_H,\,\Psi_H(\mu)}{The positive ladder $H,H-2,\ldots$ and the dominant symplectic weight obtained by adjoining it to the absolute coordinates of $\mu$ in stable transfer.}{orth:extremal}
\notationentry{K_i(a),\,w_i}{$K_i(a)=F_{a_i}(a)$ and $w_i=\nu_i+1+K_i(a)$ for the reduction from $a\sqcup a$ to $a$ when all parts are odd.}{sec:odd-rush}
\notationentry{M_d,\,S_d}{Multiplicity space of size $d$ and irreducible $d$-dimensional $\mathfrak{sl}_2$-module, giving the summand $S_d\otimes M_d$ of the defining representation.}{sec:orthogonal}
\notationentry{p_e}{Reflection bit at a marked even size, normalized by subtracting half the number of shorter odd rows in $\beta$, modulo two.}{fold:normalized}
\notationentry{p^{+h},\,Q_h,\,Q_h^+}{$p^{+h}$ adds two boxes to each of $h$ rows after padding. The strip weights are the sorted absolute entries of $2\rho_{\GL_h}$ and $2\rho_{\GL_h}+\mathbf1$.}{height:section}
\notationentry{R_e,\,S}{Shifted general linear row labels and the set of odd lengths with a floor row in the positive symplectic weight formula.}{sec:positive}
\notationentry{w^\pm,\,\iota(w)}{Self-dual weight $(w_1,\ldots,w_n,-w_n,\ldots,-w_1)$ attached to a symplectic weight $w$.}{sec:fold}
\notationentry{x_e,\,\nu_e}{General linear label tuple at size $e$ before folding and the connected highest-weight coordinates at that size after folding.}{fold:multiplicity}
\notationentry{Z}{General linear weight of length $M-1$ used for $\SO_M$ in type B and on the wall $w_n=0$ in type D.}{orth:algorithm}
\notationentry{\delta_e}{Binary deficit $F_e(a)-F_e(\beta)$ in the symplectic fold.}{fold:width}
\notationentry{\delta_d}{Binary excess $F_d(\beta)-F_d(a)$ in the fold of the full orthogonal weight diagram.}{app:orth-direct}
\notationentry{\epsilon_e,\,\varepsilon_e}{Reflection bit at an orthogonal multiplicity factor of $\Sp_{2n}$. The chosen reflection acts on an extendible highest line by $(-1)^{\epsilon_e}$.}{c:labels}
\notationentry{\varepsilon_d\;(\SO_M)}{Relative reflection bit at a marked odd size. Simultaneously complementing all bits gives the same bundle.}{sec:orthogonal}
\notationentry{\kappa^{(e)}}{Tuple of general linear row labels at length $e$ in the positive-weight calculation.}{sec:positive}
\notationentry{\sigma\;(\SO_{2n})}{Sign in the absence of marks. It selects the very-even orbit or the parity of the terminal signs of the connected highest weights.}{sec:orthogonal}
\notationentry{\phi,\,\psi,\,\Theta}{The two Gram maps $T\mapsto T^*T$ and $T\mapsto TT^*$ and the coherent theta transfer $\Theta(F)=(\psi_*\phi^*F)^G$.}{orth:theta}
\notationentry{\Omega_A^{\rm sd}}{Self-dual general linear orbit--bundle pairs, whose label tuple at each size equals its reversed negative.}{c:main}
\end{notationgroup}

\clearpage
\renewcommand{\arraystretch}{1.08}
\begin{notationgroup}{Graded characters, Spin bundles and central descent}
\notationentry{a_{\mu,\lambda}}{Coefficient of $E_\mu$ in the canonical class $C_\lambda$, evaluated at $v=1$.}{not:canonical-column}
\notationentry{B_\lambda,\,\overline{B_\lambda}}{Normalized class $(-v)^{\delta_\lambda}E_\lambda$ and its image under the bar involution.}{eq:char-bar}
\notationentry{c}{Order of vanishing of $P(v,1)$ at $v=1$, equal to the codimension of the orbit in $\mathfrak g$.}{alg:char-inverse}
\notationentry{c\;(\Spin_{2n})}{Parity $\sum_i(w_i-1/2)\bmod 2$ distinguishing the two genuine central characters.}{app:spin-fold}
\notationentry{C_\lambda}{Bar-invariant canonical class with leading term $B_\lambda$. At $v=1$ it gives the ordinary simple class up to sign.}{not:canonical-column}
\notationentry{e^\mu,\,E_\mu}{Torus character of weight $\mu$ and the graded Springer pushforward of its line bundle.}{eq:char-straighten}
\notationentry{\mathcal F,\,\operatorname{fold}}{Linear map sending each $e^\eta$ to the ordinary Springer class of $\operatorname{dom}(\eta)$.}{eq:char-row}
\notationentry{\mathfrak g(j)}{Weight-$j$ space of the Dynkin cocharacter in the adjoint representation.}{alg:char-inverse}
\notationentry{\mathfrak g^e[m]}{Weight-$m$ space of the Dynkin cocharacter in the Lie algebra centralizing $e$.}{eq:char-koszul}
\notationentry{G_q,\,\mu_q}{Quotient $\SL_n/\mu_q$, where $\mu_q$ consists of the scalar $q$th roots of unity and $q\mid n$.}{thm:special-linear}
\notationentry{h,\,H,\,L}{Dominant Dynkin cocharacter, full triple centralizer $Z_G(e,dh(1),f)$, and Dynkin Levi $Z_G(h)$.}{eq:char-fibre}
\notationentry{\widetilde H}{Inverse image of the special orthogonal triple centralizer in the spin group.}{sec:spin}
\notationentry{I_r,\,T_r}{Finite set of wall weights in rank $r$ and the correction permutation, proved to be the identity.}{thm:spin-online}
\notationentry{K,\,p}{Finite central kernel and quotient map $p:\widetilde G\to G$.}{eq:forms-lattice}
\notationentry{M_j,\,c_{\mathcal O}}{Moment of order $j$ of an ordinary class and the absolute first nonzero moment for the trivial bundle on $\mathcal O$.}{thm:char-moment}
\notationentry{p,\,X}{For the minimal nonzero orbit, $p=\langle\mu+\rho,\theta^\vee\rangle$ and $X=\operatorname{dom}(\mu+\rho-p\theta/2)$.}{thm:exc-minimal}
\notationentry{P,\,P_\lambda,\,P_{E_\mu}}{Ambient numerator $P(v,t)$ of a graded class on $\mathfrak g$. For $C_\lambda$ it is $P_\lambda$, and for a Springer class $E_\mu$ it is $P_{E_\mu}$.}{eq:char-ambient}
\notationentry{R_S}{Ordinary Andersen--Jantzen row obtained by pushing a Levi lift $S$ to the nilpotent cone.}{eq:char-row}
\notationentry{R(L),\,R(H)}{Integral representation rings of the Dynkin Levi and the full triple centralizer.}{lem:char-lift}
\notationentry{S,\,\tau}{Virtual Levi character and the irreducible fibre character obtained by restricting it to $H$.}{eq:char-row}
\notationentry{S_a(t),\,a,\,\epsilon}{Levi character extracted from the ambient numerator in the lowest degree $a$ of $P(v,h(v))$, with coefficient sign $\epsilon$.}{eq:char-fibre}
\notationentry{T_0,\,G_i^{\mathrm{sc}}}{Torus and simply connected simple factors in a finite central cover of $G$.}{thm:all-forms}
\notationentry{v,\,q}{Dilation character for the action $x\mapsto v^{-2}x$ and the cotangent grading variable $q=v^2$.}{eq:char-straighten}
\notationentry{\delta_\lambda}{Number of positive roots whose coroots pair nontrivially with $\lambda$.}{eq:char-bar}
\notationentry{\delta_d\;(\Spin)}{Binary correction at row size $d$ in the diagram on the half-integral lattice.}{eq:spin-fold-deficit}
\notationentry{\theta,\,\theta^\vee}{Highest root and its coroot in the exceptional minimal-orbit formula.}{thm:exc-minimal}
\notationentry{\Phi_j,\,R_j}{Positive roots of degree $j$ for $h$, written $R_j$ in the exceptional tables.}{eq:char-row}
\notationentry{\chi_{\tau_i},\,\eta}{Scalar central character of the $i$th fibre and character of the torus factor in central descent.}{eq:forms-kernel}
\end{notationgroup}
\endgroup

\end{document}